\documentclass[11pt,letterpaper]{report}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[margin=1.00in,headheight=15pt,headsep=15pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{mathtools,amssymb,amsthm,newtxtext,newtxmath}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz,listings,array,graphicx,booktabs,tabularx,enumitem,titlesec,fancyhdr,microtype,needspace,placeins}
\makeatletter
\def\SourceSansPro@scale{.95}
\makeatother

\usepackage[font={small,sf},labelfont=bf,justification=raggedright,singlelinecheck=false]{caption}
\definecolor{ink}{HTML}{142F46}
\definecolor{accent}{HTML}{006963}
\definecolor{grayink}{HTML}{435969}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\colorlet{sea}{accent}
\definecolor{sand}{HTML}{B85525}
\definecolor{clay}{HTML}{A44822}
\definecolor{mist}{HTML}{E8F2F1}
\usepackage{xurl,hyperref,bookmark}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdfauthor={Serafim Batzoglou},pdftitle={Approximability of HP Folding on Four Lattices: Improved Algorithms and APX-Completeness},
pdfsubject={Improved algorithms and APX-completeness},
pdfkeywords={lattice protein folding, square, triangular, simple cubic, FCC, APX-hardness, Lean 4},
bookmarksnumbered=true,bookmarksdepth=2}
\setlist{leftmargin=1.65em,itemsep=3pt,topsep=3pt,parsep=0pt}
\setlist[enumerate]{label=\textcolor{accent}{\sffamily\bfseries\arabic*.}}
\setlist[itemize]{label=\textcolor{accent}{\small\textbullet}}
\titleformat{\chapter}[display]{\sffamily\bfseries\color{ink}}{\large\color{accent}\chaptertitlename\ \thechapter}{4pt}{\fontsize{23}{26}\selectfont}[\vspace{5pt}{\color{accent}\titlerule}]
\titlespacing*{\chapter}{0pt}{-14pt}{13pt}
\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\color{accent}\thesection}{.65em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\color{accent}}{\thesubsection}{.6em}{}
\titleformat{\subsubsection}{\sffamily\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{13pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt}{3pt}
\titlespacing*{\subsubsection}{0pt}{7pt}{2pt}
\renewcommand{\subsectionmark}[1]{}

\newcommand{\proofstep}[1]{\subsubsection*{\leavevmode\phantomsection #1}\addcontentsline{toc}{subsection}{#1}}
\newcommand{\prooflead}[1]{\par\phantomsection\addcontentsline{toc}{subsection}{#1}\textbf{#1.}}
\input{contents}

\fancypagestyle{start}{\fancyhead{}}
\newcommand{\diagram}[2]{\begin{figure}[!htb]\centering
\includegraphics[width=.98\linewidth]{figures/#1.pdf}\par
\caption{#2}\label{fig:#1}\end{figure}}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{checklem}[theorem]{Certificate}

\newtheorem{computation}[theorem]{Finite check}
\newtheorem{example}[theorem]{Example}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{example}{Example}{Examples}
\crefname{computation}{Finite check}{Finite checks}
\newcommand{\opt}{\OPT}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\HH}{\mathrm{H}}
\newcommand{\PP}{\mathrm{P}}
\newcommand{\apxref}[2]{\if\relax\detokenize{#2}\relax
  \hyperref[app:#1]{Appendix~\ref*{app:#1}}%
  \else\hyperref[route:#1#2]{Appendix~\ref*{app:#1}#2}\fi}
\newcommand{\hpGit}{https://github.com/SerafimBatzoglou/hp-folding}
\newcommand{\hpSnapshot}{5b8652a87a3c8d34a1846fe30bf9052513555cb3}
\newcommand{\repo}[2]{\href{\hpGit/blob/\hpSnapshot/#1}{\texttt{#2}}}
\makeatletter
\def\@textbottom{\vskip 0pt plus 28pt\relax}
\makeatother
\allowdisplaybreaks[2]
\fancypagestyle{plain}{\fancyhead{}}
\begin{document}
\pagenumbering{roman}
\thispagestyle{empty}
\pdfbookmark[0]{Approximability of HP folding on four lattices}{title}
{\color{accent}\rule{\linewidth}{1.4pt}}\par
\vspace{12pt}
{\sffamily\bfseries\fontsize{31}{33}\selectfont\color{ink}
Approximability of HP Folding\\on Four Lattices\par}
\vspace{5pt}
{\sffamily\fontsize{18}{22}\selectfont\color{accent}
Improved Algorithms and APX-Completeness\par}
\vspace{17pt}
{\large\bfseries Serafim Batzoglou\par}
{\sffamily\small\color{grayink}
Mathematical discovery, proofs and writing with \textbf{OpenAI Codex using GPT-6.3 Astra}\\
Formal verification in \textbf{Lean 4}\enspace$\cdot$\enspace Scope and contributions in Appendix~\ref{sec:record}\\
Paper, code and proof files at \href{\hpGit}{\texttt{github.com/SerafimBatzoglou/hp-folding}}\par}
\vfill
\begingroup
\centering
\newcommand{\miniword}[4]{%
\begin{minipage}[c]{.244\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,baseline=0pt]
\path[use as bounding box](-1.65,-.27) rectangle (1.65,2.94);
\foreach \x/\y [count=\i] in {#1} \coordinate (p\i) at (\x,\y);
\foreach \i/\j in {#2}\draw[clay,line width=1.05pt,dash pattern=on 2.1pt off 1.6pt] (p\i)--(p\j);
\draw[ink,line width=1.3pt,line join=round] (p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7);
\foreach \i in {1,2,4,6,7}\node[circle,inner sep=0pt,minimum size=10pt,text=white,fill=sea,font=\sffamily\bfseries\scriptsize] at (p\i) {\i};
\foreach \i in {3,5}\node[circle,inner sep=0pt,minimum size=9.4pt,text=ink,fill=white,draw=ink,line width=.7pt,font=\sffamily\bfseries\scriptsize] at (p\i) {\i};
\end{tikzpicture}\par
{\sffamily\small\bfseries\color{ink}#3\hspace{5pt}\textcolor{clay}{#4}}\par
\end{minipage}}
\miniword{-1.2/2.48,0/2.48,1.2/2.48,1.2/1.28,1.2/.08,0/.08,0/1.28}{2/7,4/7}{Square}{2}%
\miniword{-1/.86,-.5/1.726,0/2.592,.5/1.726,1/.86,0/.86,-.5/-.006}{1/6,1/7,2/4,2/6,4/6}{Triangular}{5}%
\miniword{.46/.20,-1.15/.20,-1.15/1.81,.46/1.81,1.19/2.53,1.19/.92,-.42/.92}{1/4,1/6,2/7}{Simple cubic}{3}%
\miniword{0/2.62,-1.3/1.32,-1.32/.14,0/.02,.33/.73,0/1.32,1.3/1.32}{1/6,1/7,2/4,2/6,4/6,4/7}{FCC}{6}\par
\smallskip
{\sffamily\small\color{grayink}One word, $\HH\HH\PP\HH\PP\HH\HH$, and four optimal scores. Filled sites are H. Dashed edges score.\\
The drawings show the backbone and contacts only. See Proposition~\ref{prop:seven} for coordinates.\par}
\endgroup

\vfill
{\sffamily\large\bfseries\color{accent}Abstract\par}
In the hydrophobic--polar model a binary word folds into a self-avoiding lattice walk. Its score counts pairs of hydrophobic residues that occupy neighboring sites and are nonconsecutive in the word. We give deterministic polynomial-time algorithms achieving at least $69/200$, $2/3$, $199/500$ and $3/4$ of the optimum on the square, triangular, simple cubic and face-centered cubic lattices, respectively. These guarantees hold for every finite word. On the triangular lattice the same fold also scores at least $(5\OPT-39)/7$.

We prove that all four maximization problems are APX-complete under deterministic many-one PTAS-reductions. On both planar lattices hardness persists when all hydrophobic letters are isolated and the chain has polar ends. We give explicit constant gaps on each lattice.

Polar residues earn no contacts, yet the space they occupy controls the score. Our algorithms reserve routes for polar runs of arbitrary length. Our reductions use the same spatial constraints to recover a witness from any sufficiently good fold. A common counting identity bounds both the attainable score and the number of sites at which local constraints can fail. Lean verifies all four algorithmic guarantees and all four APX-hardness reductions. The independent kernel Nanoda also checked the approximation proofs.
\vfill
{\color{ink}\rule{\linewidth}{.55pt}}\par
{\sffamily\small\color{grayink}\hyperref[contentsanchor]{Contents}\hfill
\hyperref[sec:intro]{Main results}\hfill\hyperref[ch:sq]{Approximation algorithms}\hfill
\hyperref[ch:hard]{APX-completeness}\hfill\hyperref[sec:record]{Verification}}

\clearpage
\pdfbookmark[0]{Contents}{contents}
\phantomsection\label{contentsanchor}\proofcontents
\pagenumbering{arabic}
\bookmark[level=part,dest=chapter.1]{Main results and proof methods}
\addtocontents{toc}{\protect\tocgroup{Main results and proof methods}}
\chapter{HP folding on four lattices}\label{sec:intro}
How many contacts can five hydrophobic residues make in a chain of seven? In the word $\mathtt{HHPHPHH}$, two of the ten pairs are already neighbors along the chain. Of the other eight, five can meet on the triangular lattice and only three on the simple cubic lattice. Both lattices have six neighbors per site. What distinguishes them here is parity. Every cubic step changes checkerboard color, whereas three triangular steps can close a cycle.

\section{The HP model and the main theorems}
In the HP model~\cite{dill} a word $w=w_1\cdots w_n$ over $\{\HH,\PP\}$ specifies hydrophobic and polar residues. A \emph{fold} in a lattice graph $L$ is an injection $x:\{1,\ldots,n\}\to V(L)$ with $x_i\sim x_{i+1}$ for $1\le i<n$. Its \emph{contacts} are the pairs counted by
\[
 S_w(x)=\#\{(i,j):1\le i<j\le n,\ j-i>1,\ w_i=w_j=\HH,\ x_i\sim x_j\}.
\]
Write $\OPT_L(w)=\max_x S_w(x)$, suppressing $L$ when clear. The input is a single explicitly written word. Both ends are free. There are no prescribed contacts, obstacles or pins. Translating the first site to the origin leaves finitely many step lists, each of $O(n)$ bits. Distinctness and the score can be checked in polynomial time. The empty word has score zero.
\begin{table}[!htb]\centering
\small\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}l l X r@{}}
\toprule
Lattice & Sites & Allowed steps & Degree\\ \midrule
Square & $\mathbb Z^2$ & $\pm e_1,\pm e_2$ & 4\\
Triangular & $\mathbb Z^2$ & $\pm e_1,\pm e_2,\pm(e_1+e_2)$ & 6\\
Simple cubic & $\mathbb Z^3$ & $\pm e_1,\pm e_2,\pm e_3$ & 6\\
Face-centered cubic (FCC) & $\{z\in\mathbb Z^3:\sum_i z_i\ \text{even}\}$ & signed permutations of $(1,1,0)$ & 12\\
\bottomrule
\end{tabularx}
\caption{The triangular basis vectors make an angle of $120^\circ$. In FCC the squared length of a step is two. Throughout, adjacency refers to the indicated step set.}\label{tab:lattices}
\end{table}

\begin{theorem}[Approximation]\label{thm:positive}
For each lattice a single deterministic polynomial-time algorithm returns a fold of score $S\ge\rho\OPT$ for every finite word. In the order of Table~\ref{tab:lattices} the guarantees are
\[
 \rho=\frac{69}{200},\qquad\frac23,\qquad\frac{199}{500},\qquad\frac34 .
\]
The same triangular algorithm also gives $7S\ge5\OPT-39$.
\end{theorem}
Theorems~\ref{sq:thm:main}, \ref{tr:thm:main}, \ref{cu:thm:main} and~\ref{fc:thm:main} prove the four assertions. The second triangular bound is stronger for $\OPT>117$ before rounding. All scores are integers, so lower bounds round up.

A polynomial-time approximation scheme (PTAS) would guarantee $(1-\epsilon)\OPT$ in polynomial time for each fixed $0<\epsilon<1$. The class APX consists of NP optimization problems admitting a constant-factor polynomial-time approximation.

\begin{theorem}[APX-completeness]\label{thm:main}
For every lattice in Table~\ref{tab:lattices}, maximizing $S_w$ on one explicitly written word is APX-complete under deterministic many-one PTAS-reductions. On each of the two planar lattices hardness holds even when all H letters are isolated and both ends are P.
\end{theorem}
\pagebreak
\begin{theorem}[Fixed gap]\label{thm:gap}
For each of the four lattices there is a constant $\eta>0$ and a polynomially computable positive threshold $B$ on the constructed instances such that it is NP-hard to distinguish $\OPT\ge B$ from $\OPT\le(1-\eta)B$. On the square and triangular lattices $B$ is an upper bound attained in the yes case. On the triangular lattice one may take
\[
 B=2h-\tfrac12 b ,
\]
where $h$ counts H letters and $b$ counts maximal blocks $\HH(\PP\HH)^*$ separated by at least two P letters.
\end{theorem}

The reduction in Theorem~\ref{thm:main} encodes one source instance at a requested accuracy in one word. Any sufficiently good fold yields a feasible source solution at that accuracy. Theorem~\ref{thm:gap} already rules out a PTAS unless $\mathrm P=\mathrm{NP}$. For the constants in Table~\ref{tab:main}, Corollary~\ref{cor:numbers} proves the strict no-case bound $\OPT<(1-\eta)B$, excluding even the stated endpoint.

\begin{table}[!htb]
\centering\small\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
Lattice & Earlier benchmark & Guaranteed $\rho$ & Excluded $1-\eta$ & Proofs\\\midrule
Square & $1/3$ \cite{newman} & $69/200$ & $1-2\cdot10^{-12}$ & \ref{ch:sq}, \ref{sec:square}, \ref{app:sq}\\
Triangular & $6/11$ \cite{conference} & $2/3$ & $1-10^{-11}$ & \ref{ch:tr}, \ref{sec:tri}, \ref{app:tri}\\
Simple cubic & $0.37501$ \cite{NR} & $199/500$ & $1-10^{-22}$ & \ref{ch:cu}, \ref{sec:cu}, \ref{app:cu}\\
FCC & $3/5$ \cite{conference} & $3/4$ & $1-10^{-87}$ & \ref{ch:fc}, \ref{sec:fcc}, \ref{app:fcc}\\
\bottomrule
\end{tabular*}
\caption{Our guarantees hold for every word. The bounds in~\cite{conference} require sufficiently many H letters. The cubic bound in~\cite{NR} allows a constant additive loss. Exclusion assumes $\mathrm P\ne\mathrm{NP}$. The links give the algorithm, reduction and geometric proof. Chapter~\ref{sec:numbers} derives the gaps.}\label{tab:main}
\end{table}

\section{One word on four lattices}
\begin{proposition}\label{prop:seven}
For $\HH\HH\PP\HH\PP\HH\HH$ the four optima are $2,5,3,6$ in the order of Table~\ref{tab:lattices}.
\end{proposition}
\begin{proof}
Here are coordinates for the drawings. Read each row from left to right, using $\bar 1=-1$ and $\bar 2=-2$.
\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccccc@{}}
\toprule
 & $\HH_1$ & $\HH_2$ & $\PP_3$ & $\HH_4$ & $\PP_5$ & $\HH_6$ & $\HH_7$\\\midrule
Square & $(0,0)$ & $(1,0)$ & $(2,0)$ & $(2,1)$ & $(2,2)$ & $(1,2)$ & $(1,1)$\\
Triangular & $(0,0)$ & $(\bar1,\bar1)$ & $(\bar2,\bar2)$ & $(\bar2,\bar1)$ & $(\bar2,0)$ & $(\bar1,0)$ & $(0,1)$\\
Cubic & $(0,0,0)$ & $(1,0,0)$ & $(1,1,0)$ & $(0,1,0)$ & $(0,1,1)$ & $(0,0,1)$ & $(1,0,1)$\\
FCC & $(0,0,0)$ & $(\bar1,\bar1,0)$ & $(\bar1,\bar2,\bar1)$ & $(0,\bar2,0)$ & $(1,\bar2,1)$ & $(0,\bar1,1)$ & $(1,\bar1,0)$\\
\bottomrule
\end{tabular*}
\end{center}
Direct subtraction gives the indicated contacts. On either bipartite grid all six possible H adjacencies join $\{1,7\}$ to $\{2,4,6\}$. Two are backbone bonds. Sites 1 and 7 have at most two common neighbors, so at most three contacts can score.

Three contacts require five of the six adjacencies, so two of $2,4,6$ must neighbor both ends. On the square grid the ends would be opposite corners of a unit square and the two common neighbors its other corners. These neighbors cannot be $2,4$ or $4,6$, since the intervening P would need a third common neighbor of those corners. Thus they are $2,6$. By reversal assume 4 touches 1. Of the two neighbors of 1 still free for 4, each is opposite either 2 or 6 across 1. The P between that site and 4 would have to occupy 1, a contradiction.

On the triangular lattice sort the numbers of distinct values of $x,y,x-y$ as $a\le b\le c$. Any two projections determine a site, so $ab\ge5$ and $a+b+c\ge8$. Along each direction a line with $s>0$ sites supplies at most $s-1$ edges. The five sites therefore span at most $15-8=7$ edges. In FCC at least nine edges would give a triangle with two common neighbors. Indeed, take the three vertices outside the missing pair, choosing any pair if none is missing. But each triangle lies in just one tetrahedron. Normalize one edge to $0,(1,1,0)$. Its four common neighbors $(1,0,\pm1),(0,1,\pm1)$ form two disjoint edges, pairing equal signs. Choosing the third vertex forces the fourth. Thus there are at most eight edges. Subtract the two backbone bonds in each case.
\end{proof}

\paragraph{The effect of changing the order.}
On the cubic grid rearrange the letters to $\mathtt{HPHHHPH}$. There are still three H runs and two HH bonds. Now 4 is the only even H index. It can score only with 1 and 7 since 3 and 5 are its chain neighbors. Both contacts occur in a coordinate plane,
\[
 (1,0),\ (1,1),\ (0,1),\ (0,0),\ (0,-1),\ (-1,-1),\ (-1,0).
\]
The same number of nonconsecutive H pairs now gives an optimum of two instead of three.

\section{Approximation algorithms and APX-hardness reductions}
An algorithm needs one good fold. A reduction must interpret every sufficiently good fold, even one of an unforeseen shape. Both tasks begin by asking which contacts the backbone makes impossible. A useful bound records \emph{where} contacts are lost. For example, a P forced to touch two H sites occupies space on their boundary. Counting these sites limits the score. Near the limit, few sites can deviate from the local pattern. The remaining sites carry information.

\paragraph{Building a fold.}
Chapter~\ref{ch:common} develops the counting, routing and averaging arguments. Chapters~\ref{ch:sq}--\ref{ch:fc} can then be read independently. On the square lattice we match intervals of two arms and exploit the order of the unused letters. On the triangular lattice we keep a finite record of the occupied sites that can affect the next choice. In the cubic case two constructions exploit complementary spacings between hydrophobic letters. On FCC we price runs of polar gaps, compare several layered folds, and turn the comparison into one uniform algorithm. The accompanying offline viewers show the walks of Figures~\ref{cu:fig:folds} and~\ref{fc:fig:walks} from any angle. The polynomial running times are worst-case existence bounds. Some of the fixed constants are very large.

\paragraph{Reading a fold.}
Chapter~\ref{ch:hard} begins with the common reduction from an arbitrary problem in APX. It explains why a gap in optimum values alone would be insufficient for the solution map. Sections~\ref{sec:planar}--\ref{sec:fcc} give the four geometric arguments, with complete constructions and loss estimates in Appendices~\ref{app:sq}--\ref{app:fcc}. Chapter~\ref{sec:numbers} derives a concrete gap for each lattice. Appendix~\ref{sec:record} separates the mathematical arguments, finite calculations and formal theorems.

\paragraph{Earlier results.}
Hart and Istrail~\cite{hart} established constant guarantees on the square and cubic lattices. Agarwala et al.~\cite{conference,agarwala} introduced local rules on triangular lattices in two and three dimensions. See also the survey of Istrail and Lam~\cite{survey}. The threshold problem is NP-complete on the cubic and square grids~\cite{berger,crescenzi}. A companion paper proves the corresponding triangular and FCC results~\cite{hexagon}. Those reductions recognize special shapes at equality. Here a positive fraction of the contacts can be lost.

Nayak, Sinclair and Zwick~\cite{nsz} proved approximation hardness by randomized reductions for related folding problems over a larger fixed alphabet. Their spatial codes address the possibility that the embedding is chosen after the codewords are known. In HP folding every profitable pair has the same type. In space we use geometry to compare binary messages, recovering even the locations of the symbols from the fold.

\chapter{Counting contacts and routing polar runs}\label{ch:common}
Write $A$ for the set of H sites of a fold, $h=|A|$, $e$ for its induced edge count, $a$ for the number of maximal H runs in the word and $\delta$ for the number of lattice edges leaving $A$. On a regular lattice of degree $d$ we have
\begin{equation}\label{eq:common}
 S=e-(h-a)=(d/2-1)h+a-\delta/2 .
\end{equation}
Indeed $dh=2e+\delta$, and an H run of length $s$ uses $s-1$ of the induced edges as backbone bonds. The empty H set satisfies the identity as well. In particular the best fold minimizes the edge boundary of its H sites subject to a constraint that is easy to overlook. Every intervening subword must fit in the remaining space, with its specified length and endpoints.

In the two bipartite lattices let $k$ be the smaller H population on even and odd indices. Each contact has just one end in that class. Its internal sites have at most $d-2$ contact slots each, with one extra slot at each chain end belonging to the class. Thus $S\le(d-2)k+2$, with $S=0$ when $k=0$. At a tie one can charge the class with fewer endpoints and replace $+2$ by $+1$. The square and cubic algorithms use this estimate in different ways. Their reductions use the missing slots to locate mistakes in the encoded solution.

\section{APX membership by folding nested pairs}\label{sec:membership}
The following elementary construction gives a quick proof of membership in APX. We include it because it isolates the space needed to route a polar interval, and gives a useful estimate when the optimum is small.

\begin{proposition}\label{prop:approx}
There is a deterministic polynomial-time algorithm returning a fold of score at least $\OPT/96$ on each lattice in Table~\ref{tab:lattices}.
\end{proposition}
\begin{proof}
Use a plane with steps $\pm(1,0),\pm(0,1)$. On the triangular lattice the extra step $(1,1)$ is available. In FCC take the two basis vectors $(1,1,0),(-1,0,1)$, whose sum is also a step. Call these last two lattices the diagonal cases. In the other cases every contact joins indices of opposite parity.

Suppose we have chosen $k$ nested pairs of H indices
\[
 i_k<\cdots<i_1<j_1<\cdots<j_k
\]
with each successive difference on either side even and at least four. Let $L=j_1-i_1\ge2$, required to be odd in the cases without a diagonal. Place the pair of rank $a$ at $(2a-2,0),(2a-2,1)$. For $L=2m+1$ go left $m$ steps, up one and right $m$. For $L=2m$ go left $m$, step by $(1,1)$ and go right $m-1$. The connecting path has no interior point in a positive column. To go outwards along either row by two columns in $2b$ steps, go $b-1$ steps away from the other row, one right, $b-1$ back and one right. The detours use disjoint pairs of columns. Continue both unused tails straight to the right. Reading the lower portion backwards gives one self-avoiding walk scoring at least $k$. Other H letters need no special treatment.

\diagram{nested}{Realizing nested HH pairs on two rows. Dashed segments are the guaranteed contacts. The left turn uses three steps and the right turn uses a diagonal to spend two. Other letters, shown as open circles, may be H or P.}

Let $M$ be the smaller of the two H parity counts in the bipartite cases, and the larger in the diagonal cases. In the former $\OPT\le 6M$ by counting contacts at the minority parity. In the latter the total H count is at most $2M$, hence $\OPT\le12M$.

If $M\ge8$, split the word so that at least $\lfloor M/2\rfloor$ H letters of one parity are on the left and as many of the required parity are on the right. In a bipartite lattice cut at the first time either parity reaches that count and use the other on the right. In the diagonal cases use the larger class on both sides. Take the nearest $\lfloor M/2\rfloor$ eligible letters on each side, discard the nearest one on each side and select every other remaining letter starting with the first. Pair in order of distance from the cut. This gives $k=\lceil(\lfloor M/2\rfloor-1)/2\rceil\ge M/8$ with the required gaps. Thus $k\ge M/8\ge\OPT/96$. If $M<8$, look for a single nonconsecutive HH pair of admissible parity. The same construction realizes it, and one contact suffices since $\OPT\le12M\le84$. If none exists the optimum is zero and a straight line suffices.
\end{proof}

\section{Counting exterior sites on the triangular lattice}
One P site can serve two H sites when it forms the middle of $\HH\PP\HH$. Two different P letters must still occupy different sites. The following count converts an edge boundary into a bound on the number of available sites, including those in holes.

\begin{lemma}[Triangular exterior]\label{lem:outer}
Let $A$ be a finite nonempty connected set of $n$ sites in the triangular lattice with $e$ induced edges. Let $b$ count the sites outside $A$ adjacent to it. In the induced planar drawing let $p$ count bounded faces other than unit triangles, and let $z$ count outside sites with all six neighbors in $A$. Then
\[
 b\le 3n+3-e-3p+z,\qquad z\le p .
\]
\end{lemma}
\begin{proof}
At an outside site with $j>0$ occupied neighbors, those neighbors induce a subgraph of the six-cycle. It has at most $j-1$ edges unless the cycle is full, in which case it has $j$. Summing gives at most $6n-2e-b+z$ edges with multiplicity.

Count the same sum by the two sides of each occupied edge. Each side specifies a common neighbor of its endpoints. The sides whose neighbor belongs to $A$ occur in threes, one triple for each occupied unit triangle. Since the graph is induced, these triangles are precisely its unit triangular faces. Euler's formula gives $f=e-n+1-p$ of them. Thus $2e-3f\le6n-2e-b+z$, proving the first inequality. Each full six-cycle encloses a hexagonal face with its center as the only interior lattice site. Distinct centers give distinct faces.
\end{proof}

In Section~\ref{tr:sec:components} it will suffice to drop the correction $-3p+z$ and optimize over component sizes. In Appendix~\ref{app:tri} a small deficit must constrain the possible shapes of the components. Retaining the correction charges at least two units for each nontriangular bounded face.

\section{A contact bound and its local losses}\label{sec:commonfcc}
A site just outside the H set may be vacant or occupied by a P. We can forget this distinction if we remember which edges the chain uses. Color the H sites black and every other site white. Mark the backbone edges with unlike letters. The word determines both the number $m$ of marks and the number $b$ of sites incident to two marks.

At a site $v$ let $O_v$ be the directions to neighbors of the opposite color and $M_v\subseteq O_v$ the marked directions. In the set $\mathcal D$ of allowed steps, the \emph{crown} of $p$ consists of $p$ and its neighbors,
\[
 C(p)=\{u\in\mathcal D:u=p\ \text{or}\ u-p\in\mathcal D\}.
\]
A mark in direction $p$ claims the incidences in $O_v\cap C(p)$. Let $\lambda$ count common neighbors of the ends of an edge, and let $\kappa$ be the maximum size of the intersection of distinct crowns.

\begin{lemma}[Local loss identity]\label{lem:crown}
On every lattice in Table~\ref{tab:lattices}, put
\[
 U=(d/2-1)h+a-\tfrac{\lambda+2}{4}m+\tfrac{\kappa}{4}b,\qquad
 d_v=|O_v|+\kappa\mathbf 1_{\{|M_v|=2\}}-\sum_{p\in M_v}|O_v\cap C(p)|.
\]
Each loss $d_v$ is a nonnegative integer and
\begin{equation}\label{eq:lossall}
 4(U-S)=\sum_v d_v=2\delta-(\lambda+2)m+\kappa b.
\end{equation}
The constants and ceilings are
\[
\begin{array}{l|ccc|l}
 &d&\lambda&\kappa&U\\ \hline
 \text{Square}&4&0&0&h+a-m/2\\
 \text{Triangular}&6&2&2&2h+a-m+b/2\\
 \text{Simple cubic}&6&0&0&2h+a-m/2\\
 \text{FCC}&12&4&3&5h+a-3m/2+3b/4 .
\end{array}
\]
\end{lemma}
\begin{proof}
A site has at most two marks. Their claims lie in $O_v$ and overlap in at most $\kappa$ directions. Hence $d_v\ge0$. Summing $|O_v|$ gives $2\delta$. A marked edge claims its own two incidences. Each common neighbor contributes exactly one more, at the endpoint of opposite color. Thus every mark accounts for $\lambda+2$ claims. Only finitely many terms are nonzero. Substitute~\eqref{eq:common}.

On either bipartite grid the crowns are singletons. On the triangular lattice the six neighbors form a cycle, so the crowns are three consecutive sites and intersect in at most two. In FCC fix $p=(1,1,0)$. Its neighbors in $\mathcal D$ are $(1,0,\pm1),(0,1,\pm1)$. Listing $q\ne p$ gives
\[
\begin{array}{c|rrrr}
 \|p-q\|^2&2&4&6&8\\ \hline
 \text{number of choices of }q&4&2&4&1\\
 |C(p)\cap C(q)|&3&2&1&0 .
\end{array}
\]
Signed permutations give every $p$.
\end{proof}

\paragraph{The parity refinement.}
On a bipartite grid fix either index parity and let $A_c$ be its H sites. Write $e_c$ for the number of chain ends among them, counting a one-letter chain twice. Each contact has one end in $A_c$, and $d_v=|O_v|-|M_v|$ counts unused contact slots at $v$. Consequently
\[
 S=(d-2)|A_c|+e_c-\sum_{v\in A_c}d_v .
\]
Charging the smaller class recovers the estimates at the start of this chapter.

\paragraph{The two lattices with triangles.}
For a word beginning and ending in H, let $g$ count positive gaps between successive H letters, $\ell$ the gaps of length at least two, and $r$ the runs of positive entries in the gap list. Then $a=g+1$, $m=2g$ and $b=(g-r)+(g-\ell)$. A doubly marked H lies between positive gaps, and a doubly marked P fills a singleton gap. With $D_*=\sum_v d_v$ the two specializations read
\begin{equation}\label{eq:commonprice}
\begin{aligned}
 S_{\rm tri}&=2h+1 &&{}-\tfrac12(r+\ell) &&{}-\tfrac14 D_*,\\
 S_{\rm FCC}&=5h+1-\tfrac12g &&{}-\tfrac34(r+\ell) &&{}-\tfrac14 D_* .
\end{aligned}
\end{equation}
In each row the losses refer to the fold on that lattice. The same statistic $r+\ell$ penalizes starting a run and extending a gap beyond one P. Chapters~\ref{ch:tr} and~\ref{ch:fc} use this cost to compare their constructions with arbitrary folds.

\paragraph{Reading equality.}
At most $4(U-S)$ sites have positive loss. At every other site the marks cover $O_v$. If there are two marks, their claims must also overlap in exactly $\kappa$ directions. On either lattice with triangles this forces their other endpoints to be adjacent. The FCC reduction uses this constraint to follow a turn along an interface. The triangular reduction keeps the terminal P letters and applies~\eqref{eq:lossall} directly to count alternating blocks. See Sections~\ref{sec:tri} and~\ref{sec:fcc}.

\section{Preserving a fixed number of contacts in space}\label{sec:truncate}
Large length need not mean large optimum. For instance $\HH\PP^{2s}\HH$ has optimum one on all four lattices for every $s\ge1$, by the turn used in Proposition~\ref{prop:approx}. An additive error in a construction can therefore survive at arbitrarily large input lengths. The two spatial routing arguments give a useful common conclusion.

\begin{proposition}[Truncation in space]\label{prop:truncate}
Fix an integer $K\ge0$. On either spatial lattice a polynomial-time algorithm returns a fold of score at least $\min\{K,\OPT\}$ on every word.
\end{proposition}
\begin{proof}
Take an optimum and mark the endpoints of any $\min\{K,\OPT\}$ of its contacts, together with the ends of the chain. We need only preserve adjacency between those marked times. The cases of zero or one letter are immediate. On the simple cubic lattice Lemma~\ref{cu:lem:runs} bounds the required number of straight runs by a function of $2K+2$.

On FCC let $m=2K+2$ and take the threshold $t(m)$ from Lemma~\ref{fc:lem:separated}. If two consecutive marks are separated by at least two but fewer than $t(m)$ steps, mark all intermediate times and replace $m$ by $m+t(m)$. This maintains the bound on the number of marks and destroys one nonunit interval, creating only unit intervals. Even if the threshold increases, at most $2K+1$ such operations are possible. At termination the lemma gives at most $t(m)$ runs per interval. Maximizing the product $m\,t(m)$ over these finitely many stages gives a bound depending only on $K$.

In either case enumerate all lists of directions and positive run lengths up to the resulting bound, with lengths summing to $n-1$. Check simplicity and return a highest-scoring survivor. With $n\ge2$ and a budget of $R$ runs there are at most $\sum_{j=1}^{\min(R,n-1)}d^j\binom{n-2}{j-1}$ lists, a polynomial bound for fixed $K$. The redrawn walk is represented, so no choice of marks has to be guessed.
\end{proof}

For example, a spatial guarantee $S\ge\rho\OPT-c$ with $c\ge0$ gives an all-input guarantee $\rho-\epsilon$ for any fixed $\epsilon>0$ and $0\le\rho\le1$. Take the better of that fold and Proposition~\ref{prop:truncate} with $K=\lceil c/\epsilon\rceil$. Below $K$ the latter is exact, and above it the additive error is absorbed. To achieve the precise constants of Theorem~\ref{thm:positive} the spatial chapters use their own cutoffs and keep track of the slack at the transition.

\section{Choosing a cut on the square and cubic lattices}\label{sec:cut}
The square and cubic constructions both place two arms of a chain side by side. Their usable sites occur in an order fixed by the input. Where should the chain turn? The following averaging argument separates that choice from the geometry.

\begin{lemma}[Cyclic cuts]\label{lem:cuts}
Place $p$ objects of type X and $q$ of type Y around a circle, with $p,q>0$. Starting at each of the $p+q$ ranks in turn, read the X's in the next $q$ positions forward and the Y's in the complementary interval backward, both starting at the cut. The lists have equal length. Pair them in order. Every X--Y pair occurs exactly once. If the objects have signed weights with totals $W_X,W_Y$, the mean selected weight is $(qW_X+pW_Y)/(p+q)$.
\end{lemma}
\begin{proof}
A window containing $b$ Y's selects $q-b$ objects of each type. Number the positions from zero. Let $A(i)$ count the X's strictly before $i$, extended to all integers by $A(i+p+q)=A(i)+p$. For an X at $i$, represent each cut selecting it by the unique start $i-q+1\le j\le i$. This representative may be negative when the window wraps around. The last Y before $j$ has Y-rank $j-A(j)-1$ modulo $q$. Skip the $A(i)-A(j)$ partners of earlier X's in the window. The partner of $i$ therefore has rank $j-1-A(i)$ modulo $q$. The $q$ starts give all $q$ partners. Each X is selected $q$ times and each Y $p$ times, giving the mean.
\end{proof}

\begin{center}
\begin{minipage}{.60\linewidth}
\centering
\begin{tikzpicture}[x=.86cm,y=.77cm,font=\small]
\fill[mist,rounded corners=3pt](-.45,-.47) rectangle(2.45,1.98);
\draw[grayink!45](-.5,0)--(7.45,0);
\foreach \i in {0,...,7}\node[below,grayink,font=\scriptsize] at (\i,-.27){\i};
\draw[sea,thick](0,0) to[out=90,in=90,looseness=.73] (6,0);
\draw[sea,thick](2,0) to[out=90,in=90,looseness=.95] (4,0);
\foreach \i/\k in {0/0,2/1,3/2,5/3,7/4}
 \node[circle,fill=white,draw=sea,inner sep=1.5pt] at (\i,0){$X_{\k}$};
\foreach \i/\k in {1/0,4/1,6/2}
 \node[fill=white,draw=clay,inner sep=2.7pt] at (\i,0){$Y_{\k}$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.36\linewidth}
\centering\small
\begin{tabular}{@{}lrrr@{}}\toprule
&$Y_0$&$Y_1$&$Y_2$\\\midrule
$X_0$&6&7&\textcolor{sea}{\textbf{0}}\\
$X_1$&2&\textcolor{sea}{\textbf{0}}&1\\
$X_2$&3&1&2\\
$X_3$&4&5&3\\
$X_4$&5&6&7\\\bottomrule
\end{tabular}
\end{minipage}
\captionsetup{type=figure,hypcap=false}\caption{The cut at rank zero selects $X_0,X_1$ inside the shaded window and $Y_2,Y_1$ outside. Each table entry gives the unique start matching its row to its column.}\label{fig:pairs}
\end{center}
The table also illustrates why averaging over cuts is useful. The 15 entries give $15/8$ pairs per cut on average. Some cut must realize at least two pairs, even without looking at the order of the letters.

The square proof assigns a value to a \emph{pair}, so it uses the full table. The cubic proof prices each \emph{slot} separately and needs only the average.

\subsection*{A guide to the algorithmic proofs}
\begin{center}
\small\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}lXX@{}}
\toprule
Chapter & How a walk is built & How the comparison closes\\\midrule
\ref{ch:sq}~~Square & Place two arms by intervals, then exploit consecutive H pairs. & Split by the smaller parity count. The intermediate cases require integer scores.\\
\ref{ch:tr}~~Triangular & Extend a partial walk while reserving room to expand polar gaps. & Transfer a bound along every gap list and refine the short lists by component sizes.\\
\ref{ch:cu}~~Simple cubic & Try a mixed and a circular arrangement of centers. & A common price forces at least one of the two scores to be large.\\
\ref{ch:fc}~~FCC & Concatenate bridges found by searches over a bounded number of runs. & Compare the gains of different arrangements using frequencies in subblocks.\\
\bottomrule
\end{tabularx}
\end{center}
Only the constructive side restricts the walk. An optimal competitor can use every legal site and turn.

\begingroup
\titleformat{\chapter}[display]{\sffamily\bfseries\color{ink}}{\large\color{accent}\chaptertitlename\ \thechapter}{4pt}{\fontsize{21.3}{26}\selectfont}[\vspace{5pt}{\color{accent}\titlerule}]
\begingroup
\bookmark[level=part,dest=chapter.3]{Approximation algorithms}
\addtocontents{toc}{\protect\tocgroup{Approximation algorithms in the plane}}
\chapter{A 69/200-approximation on the square lattice}\label{ch:sq}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\supp}[1]{\textsc{#1}}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\section{Folding two arms of the chain side by side}
Use the model of Chapter~\ref{sec:intro} with zero-based indices $0,\ldots,\ell-1$. We write $C_w(f)$ for $S_w(f)$. On this grid a cut of the chain exposes two arms. We can match their H sites in order, or shift the matching to exploit the pattern of consecutive H letters. Both operations have to leave room for every intervening step.

\begin{theorem}\label{sq:thm:main}
There is a deterministic polynomial-time algorithm returning a fold
\(f\) for every finite word \(w\) with
\[
                    C_w(f)\ \ge\ \ceil{\frac{69}{200}\opt(w)} .
\]
\end{theorem}

The decision version of this problem is NP-complete
\cite{crescenzi}. Hart and Istrail obtained a one-quarter
approximation in two dimensions \cite{hart}. Newman raised the guarantee
to one third \cite{newman}. See also Istrail and Lam
\cite[Theorems 3.6 and 3.9]{survey}. Theorem~\ref{sq:thm:main}
improves the one-third guarantee by \(7/600\) of the optimum.
Newman's algorithm runs in linear time. Our polynomial bound is larger.

We give two implementations in Section~\ref{sq:sec:implementation}. One constructs the candidate walks directly. The formal proof uses them as comparisons and optimizes over walks crossing each horizontal cut at most twelve times. Both are compared with the unrestricted optimum.

The distinction between a bound for large words and a bound for
every word matters here. For instance, a guarantee of \(10/29\)
permits a score of 20 when the optimum is 58. A guarantee of
\(69/200\) requires 21. A word with a given optimal score can have
arbitrarily long stretches of P's. A finite check on the length
of the input would leave this issue open.

\section{Three ranges of the minority parity count}\label{sq:sec:reduce}

Color each H by the parity of its index. Let \(m\le M\) be the
two color counts and put
\[
              U=2m+1+\mathbf 1_{\{M>m\}} .
\]
Each contact uses opposite colors. Every interior H has at most two
contact edges and each H endpoint has at most three. At a tie at least
one color has at most one endpoint. Thus \(\opt(w)\le U\).
If \(M=m\) and the two ends are not H's of opposite colors, one
color has no H endpoint, giving the stronger bound \(2m\).
These assertions also hold for the empty word and for a single letter.

A \emph{selection} changes some H's to P's for the purpose of
constructing a fold. It leaves every backbone position intact. A
walk for a selection has at least its certified score when the
original H's are restored. We often append a few P's, construct a
simple even cycle and remove the added arc. The closing edge of a
cycle is counted as a backbone edge until the cycle is opened.

\begin{figure}[ht]
\centering\includegraphics[width=.98\linewidth]{figures/example.pdf}
\caption{An example for \(\mathtt{HHPHPHHPPHHPHPHPHHHPPH}\).
In (a) the labels are the original indices. The ten dashed edges score.
Panel (b) uses the same word to illustrate the counting argument of
Section~\ref{sq:sec:product}. A row or column names a unit by its indices.
Each cell gives the starting rank of the unique cut using that pair
of units. Shading identifies the two pairs of nonempty outgoing gaps.
The two panels illustrate different parts of the algorithm.}
\label{sq:fig:word}
\end{figure}

The following statements separate the proof. The small range
concerns an arbitrary word. The other two use selected populations,
with both the order and the lengths of all gaps unrestricted.

\begin{proposition}[Small populations]\label{sq:prop:small}
The constructions of Section~\ref{sq:sec:small} give at least
\(3\opt(w)/8\) if \(m\le25\), and at least 21 contacts if \(m\ge26\).
\end{proposition}

\begin{proposition}[Large populations]\label{sq:prop:large}
For \(m\ge450\), select \(m\) H's on the smaller parity and
\(m+\mathbf 1_{\{M>m\}}\) on the other. The constructions of
Sections~\ref{sq:sec:product}--\ref{sq:sec:directed} give a score at least
\(69U/200\).
\end{proposition}

\pagebreak
\begin{proposition}[Intermediate populations]\label{sq:prop:middle}
For each integer \(22\le W\le311\) let
\[
               c_W=1+\floor{\frac{200(W-1)}{69}} .
\]
Form the 292 requests \((c_W,W)\) and \((62,22),(68,24)\).
For any such request the score \(W\) is attainable by the algorithm
on any word with H counts
\(\floor{(c-1)/2},\floor{c/2}\), subject to one condition.
For \(c=61,67\) the two endpoints must be H's of opposite parities.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{sq:thm:main} from the propositions]
Use Proposition~\ref{sq:prop:small} for \(m\le25\) and
Proposition~\ref{sq:prop:large} for \(m\ge450\). For \(26\le m<450\)
set \(B=U\), decreasing it by one when \(U\in\{61,67\}\) and
the endpoint condition fails. We have \(\opt(w)\le B\le900\).
For \(B\le60\), the 21 contacts of Proposition~\ref{sq:prop:small}
suffice, since \(69\cdot60/200=20.7\).

Otherwise let \(W=\ceil{69B/200}\). The least integer capacity
requiring \(W\) contacts is \(c_W\). Take \(c=c_W\), except that
if \(c_W\in\{61,67\}\) and \(B>c_W\) take \(c=c_W+1\).
The latter choice is exactly one of the two extra requests.
In either case \(c\le B\). The two required populations are available
because their sizes are nondecreasing in \(c\), and at \(U\) they
are \(m,m+\mathbf 1_{\{M>m\}}\). Take the first required number of
H's of each color in input order. If \(c=61\) or 67 we must have
\(B=U=c\), and the entire H set and the two required endpoints
are present. Apply Proposition~\ref{sq:prop:middle} and restore the
discarded labels. The score is at least \(W\).

The algorithm uses the actual word to score each walk and can stop
as soon as it reaches the prescribed bound. Ties may be broken by
the order in which candidates are generated. The construction costs
are discussed in Section~\ref{sq:sec:implementation}.
\end{proof}

The 292 requests arise from changes in an integer score. Throughout
the reduction every omitted position remains part of the walk.

\section{Rungs with arbitrary backbone spacings}\label{sq:sec:small}

\pagebreak
\subsection{One and two minority sites}
Call two H indices eligible if their distance is odd and at least
three. An eligible pair can be placed at \((0,0),(1,0)\), with a
U-shaped path of the required odd length between them and parallel
tails on the other side. Two eligible pairs sharing an index can
also be realized together. Order the three indices \(i<j<k\),
reversing the word if necessary to put their common index at \(i\)
or \(j\). Join \(i,j\) by a U below the same two points. Put
\(x=0\) or 1 according as the common index is \(i\) or \(j\).
Then \(k-j=2b+x\) with \(b\ge1\). Continue from \((1,0)\) through
\((b+x,0),(b+x,1),(x,1)\). Extend the prefix left and the suffix
up. These paths meet only at their intended joins.

If the optimum is at least three and \(m\le2\), two contacts must
share a minority index. Thus these constructions suffice through
optimum five. An optimum of six requires \(m=2\) and both minority
sites at the two ends. Take three eligible partners of the initial
site at indices \(2u+1,2u+1+2v,2u+1+2v+2z\), with \(u,v,z\ge1\).
Join the successive points
\[
 (0,0),(0,-u),(1,-u),(1,0),(v,0),(v,1),(0,1),
 (0,z),(-1,z),(-1,0)
\]
by straight unit steps, omitting empty segments. The partners are
the three neighbors \((1,0),(0,1),(-1,0)\). The suffix extends
left. This gives three contacts. If \(m=0\) a straight walk suffices.

\subsection{The interval algorithm}
Append two P's at even length and three at odd length. On the resulting
circle choose H pairs in the order
\(i_1,\ldots,i_t,j_t,\ldots,j_1\), allowing arbitrary skips.
The pair \(i_s,j_s\) is a \emph{rung}. Its sites have opposite colors.
The two arms advance inward in opposite backbone directions. The
two advances \(d,e\) from one rung to the next have the same parity.

After translation put the current rung at \((0,0),(1,0)\). All
higher rows are empty. Keep two bits recording whether the left and
right exterior rays of the current row are empty. A set bit can
always be forgotten. Every new rung earns one contact, except that
a closing arc of length one uses that rung as a backbone edge. Longer
closing arcs are odd and are drawn as a U entirely on the unused
side of the rung. The following moves give bonuses in addition to
the new rung.

\begin{figure}[ht]
\centering\includegraphics[width=.96\linewidth]{figures/moves.pdf}
\caption{Three transitions, read upward. Dark vertices are required
H's and open vertices may have either label. Dashed horizontal edges
at the bottom and top are rungs. The orange edges are additional
contacts. The advances in (a), (b) and (c) are \(5,5\), \(4,4\)
and \(8,8\), respectively.}
\label{sq:fig:moves}
\end{figure}

\smallhead{Links and switches.}
For even advances rise two rows on each side. An advance of two goes
straight and frees its exterior ray. A longer left advance puts
\(a=(d-2)/2\) extra horizontal steps in each direction. If its
ray is free, pass through \((-a,0),(-a,1),(0,1),(0,2)\).
Otherwise pass through \((0,1),(-a,1),(-a,2),(0,2)\).
Thus a free ray stays free. For two even advances at least four,
rise four rows and put the excursions on rows 1 and 2, freeing both
rays. Two odd advances at least three admit the analogous rise of
three rows. Reflect the left-arm formula in \(x=1/2\) for the right arm.

For odd advances one can instead rise one row, using an exterior ray
on each side longer than one. The left path goes through
\((-a,0),(-a,1),(0,1)\) with \(a=(d-1)/2\). Each side longer than
one earns one contact with its old endpoint. A unit side frees its ray.

\smallhead{Slides.}
For a right slide put \(a=d/2-1,\ b=e/2-1\) with both advances
even. Use
\[
 (0,0),(-a,0),(-a,1),(1,1)
 \quad\hbox{and}\quad
 (1,0),(2+b,0),(2+b,1),(2,1).
\]
This needs the right ray and, if \(d>2\), the left ray.
The new left endpoint touches the old right endpoint. The right
ray remains free when \(e=2\). Include the reflection.

\smallhead{Hooks and a second partner.}
For a left hook take an interior H at odd distance \(u\ge3\) with
\(d-u\ge3\) odd. With \(a=(u-1)/2,\ b=(d-u-3)/2\), pass through
\[
 (-a,0),(-a,1),(0,1),(0,2),(-b,2),(-b,3),(0,3),(0,4).
\]
The interior H scores against the old left endpoint. Two hooks
also score across row 1. The other side can use a height-four link.
A further move uses an intermediate H splitting the right advance
as \(e=v+s\), \(s\ge2\) even. For the even case used below require
\(d\ge4,\ v\ge2\), and either a free right ray, \(d\ge6\), or
\(v=2\). This earns one contact for the intermediate site against
the new left endpoint. The bent paths, including the reflected case,
are given in the supplement, \supp{Capacity}, under \emph{Drawing a list}.
All moves place new vertices in previously empty rows or on promised
empty rays. Each bonus uses a newly placed site, and the two endpoints
are separated by at least three steps on either arc.

For the actual word store, for each ordered pair of opposite H's
and each input mask, the best score on its inward interval.
Maximize over stopping and moving to a strictly inner rung, trying
the permitted intermediate H sites. Take the largest value with
both rays free at the opening, deducting a unit outer cap if present.
Induction on interval length proves the recurrence. Storing maximizing
choices reconstructs the walk. Even direct enumeration of all such
transitions is polynomial. The range maxima in \file{sublist.py}
give the faster implementation described in \supp{Sublist}.

\subsection{A certificate for all spacings}\label{sq:sec:spacings}
For \(3\le m\le6\) retain the \(m\) minority H's and \(m+j\)
others, \(j=\min(2,M-m)\). For \(7\le m\le26\) retain \(m\)
of each. For larger \(m\) use any 26 of each when invoking the
absolute score bound. Let \(n\) be the number retained. Their
circular order gives a binary list of colors. Equal successive colors
require a positive even gap, distinct colors a positive odd gap.
At a color change indicate whether the gap is one by a bit that
may still be unknown. At least one gap is nonunit because of the
padding.

The usual target with minority count \(m\) is
\(g_m=\ceil{3(2m+2)/8}\). When \(m\le6,\ j<2\) all H's are
retained. After exposing \(u\) unit gaps we may substitute
\[
      \min\{2m+1+j,\ m(m+j)-u,\ 2n-\ceil{2\sqrt n}-u\}
\]
for \(2m+2\). Indeed the occupied H rows and columns, in numbers
\(r,s\), support at most \(2n-r-s\) grid edges between H's, with
\(rs\ge n\). The \(u\) known backbone edges cannot score.

Here is the first test, for a partially specified list. Use two
states, both rays clear or no promise. Only anchor a rung when
its inner cap is certainly nonunit, and require this of the outer
cap at the root. For a rung at ranks \(i,j\), expose the first and
last inward unit bits \(l,r\). For each allowed pair of bits,
maximize over stopping and choosing a rung \(i<x<y<j\).
Then minimize over those bits. The child table uses only the old
information. In particular, the algorithm may choose different
drawings for different physical spacings.

If the left color stays the same, even links preserve the state
and a slide from clear earns one bonus. A reset is possible when
\(x-i\ge2+l,\ j-y\ge2+r\), since each even advance must then
be at least four. If the color changes, the left advance is long
exactly when \(x-i>l\), and similarly on the right. Use the odd
moves above. These tests follow by adding the positive gaps and
using their known parities. For every realization the actual bits
are among those minimized over. Thus induction on the interval
gives a certified lower bound.

On failure of the test branch on an unknown unit bit. When all
bits are known, code odd gaps by 1 or 3, with 3 meaning at least
three. An unsplit even gap has lower bound two but does not certify
equality. If needed, split it into exactly two or at least four.
At each node use the interval moves with lower bounds, exploiting
an equality only when forced. A sum of lower bounds equal to two
is exact for two unit steps or a known two. In particular the
calculation never assumes that a drawing at a shortest even gap
extends automatically to larger ones.

There is a useful extra test at 26. For a cut of the 52 sites take
the zeros in the first half and the ones in the other half in
reverse. The counts agree. Pair in order, dropping a rung at a unit
cap. Each drop enlarges the cap. If no rungs remain the test gives
zero. Between retained rungs let \(S\) be the sides known to advance
exactly two, and \(F\) the free rays. An even link returns \(F\cup S\),
or both rays if both lower lengths are at least four. A slide toward
side \(s\) is allowed if \(s\in F\) and \(F\cup S\) contains both
sides. It earns one and returns \(S\cap\{s\}\). Keeping the best
score for each output mask suffices. The independent calculation
works from the last rung backward.

\subsection{Projecting an unknown suffix}
For balanced lists take the lexicographically first representative
under rotation, reversal and exchange of colors. It starts at zero
and ends at one, since otherwise a rotation extends the first run
of zeros. Suppose prefix \(P\) leaves \(a\) zeros and \(b\) ones,
including the last one. Every completion contains \(P1^b\) and
\(P0^a1\) as subsequences. A successful unknown-spacing test on
either proves the target for the entire prefix. For \(1\le i\le a\),
\(2\le j\le b\), there is also a disjunction
\[
             P0^i1^j\qquad\text{or}\qquad P1^{b-j+1}0^{a-i+1}1 .
\]
Look at the \(i\)-th remaining zero. If fewer than \(j\) ones follow
it, at least \(b-j+1\) precede it. This proves the disjunction.
Both tests must pass when it is used. Skipping an H merges gaps and
preserves the parity rule.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
H's per parity & Prefix tests & Successful projections & Full orders & Leaves\\
\midrule
17--23 & 256,151,178 & 185,099,497 & 3,777 & 152,216\\
24 & 320,320,101 & 232,069,791 & 394 & 15,467\\
25 & 1,387,726,940 & 1,008,380,451 & 3,405 & 185,719\\
26 & 2,429,851,283 & 1,783,128,569 & 27,990 & 1,704,774\\
\bottomrule
\end{tabular}
\caption{The small-population calculation. Full orders are those
sent to the spacing test after projection. Leaves are residual
even-gap classes, each verified by a separate scalar program.}
\label{sq:tab:prefix}
\end{table}

\begin{proof}[Proof of Proposition~\ref{sq:prop:small}]
The computation through 16 visits 25,946,081 circular lists and
leaves 585 spacing classes for the additional moves. The prefix
calculation above gives Table~\ref{sq:tab:prefix}. In the last two
rows the 16-bit prefixes, with first bit zero, are partitioned by
their last six bits. Thus there are 64 disjoint classes before any
further pruning. At 26, the 41,143 refinement roots produce
3,368,405 nodes and 1,704,774 leaves, consistent with a binary
forest. Of these leaves 23,917 use consecutive slides, 520,851
use the two-ray recurrence and 1,160,006 use the interval paths.
There are zero unresolved cases. Section~\ref{sq:sec:implementation}
identifies the reproduction programs. These computations give
\(g_m\) through 25 subject to the small-count adjustment above,
and \(g_{26}=21\). Taking a selection of 26 of each color proves
the last assertion.
\end{proof}

In particular the small-population construction alone gives three
eighths whenever \(\opt(w)\le56\), since \(8\cdot21=3\cdot56\).

\section{Matching two arms by cyclic cuts}\label{sq:sec:product}

For the rest of the proof we work with the selected H's, adding
four P's for even length and five for odd length. An H below means
a selected H. All backbone distances count steps, including steps
through unselected positions.

\subsection{Cuts and charges}

On each parity separately form maximal clusters of H's with successive
distances two. Read the X parity forward and the Y parity backward.
A cluster of odd size starts with a singleton. Pair the remaining
sites consecutively into doubles. Call a singleton or a double a
\emph{unit}. Use both readings, reversing the two directions together
and regrouping the clusters. We use the notation
\[
\begin{array}{c|ccc}
 & \text{sites} & \text{doubles} & \text{units}\\ \hline
 X&N&x&a=N-x\\
 Y&L&y&b=L-y
\end{array}
\qquad a\ge b,\qquad m=\min(N,L).
\]
Here \(m\) is the smaller count \emph{after} selection. All six
counts are independent of the reading. Write \(u\) for the number of
HH backbone edges.

Represent each unit by its first site in its own reading. At each of
the \(a+b\) cuts of the circular list of representatives, take the X's
among the next \(b\) representatives in order and the Y's on the
complementary arc in reverse. The counts agree. Match them in order.
This gives a nested list, possibly empty.

\begin{lemma}[Product of the cuts]\label{sq:lem:prod}
Across the cuts each ordered pair of an X unit and a Y unit occurs exactly once.
Among the pairs in any subproduct of \(r\) X units and \(s\) Y units,
at most \(r+s\) occur as the first pair of a cut.
\end{lemma}
\begin{proof}
The first assertion is Lemma~\ref{lem:cuts} with $(p,q)=(a,b)$. For the second assertion the opening coordinates are the next X and the last preceding Y.
Each moves once around its list as the cut moves around the circle.
Keep only openings in the subproduct. Between consecutive retained
pairs at least one coordinate changes, and there are at most \(r\)
and \(s\) changes respectively. The cases of zero or one retained
pair are immediate.
\end{proof}

It is useful to count in half contacts. Give a match of units
\(g,h\) the charge \(2+|g||h|\), hence \(3,4,6\) for two singles,
one double or two doubles. The total base charge over the cuts is
\[
                         NL+2ab .
\]
The geometry can realize a sum \(H\) of admissible charges to within
one half contact, with a separate deduction of one contact per
unit-length cap. Individual matches need not realize their charges
separately. This is the reason for keeping a short list of pending
sites in the drawing algorithm.

\subsection{How a list becomes a walk}\label{sq:sec:schedule}

We specify the computer-assisted drawing lemma used below. Its
coordinate tables and separate finite inductions are included in
the mathematical supplement. The only data read from the input
are the ordered sites, gaps, and the H indicators carried by certain
gaps. A gap label 1 or 2 is exact. Larger labels are lower bounds
of the indicated parity.

\pagebreak
\begin{lemma}[Drawing lists]\label{sq:lem:schedule}
For the nested lists described below the drawing algorithm realizes
at least \(\floor{H/2}-c\) contacts, where \(c\) counts unit caps.
The permitted charges are the base charges with the marked and
terminal rules of Section~\ref{sq:sec:marks}, the two alternatives
for inserted blocks in Section~\ref{sq:sec:insert}, and the separate
directed charges of Section~\ref{sq:sec:directed}. An outside cap
credit, where applicable, is additional.
\end{lemma}

\begin{proof}[Proof by finite induction]
We give the induction, the interface with the geometric moves and
the sizes of the closure computations. In the supplement the full
move lists and their coordinate proofs appear in \supp{Bilateral},
\supp{Swing} \S1, \supp{Unit Switch} \S2 and \supp{Coupled Marks}
\S1. The proof guide gives the source for each extension.

A record consists of a contact interface, two pending suffixes of
advances, and an integer lower bound on
\[
       2\,(\text{contacts obtained so far})-
                         (\text{charges read so far}).
\]
There are four horizontal interfaces with the two ray bits and two
vertical ones distinguished by which arm ends lower. The vertical
case makes it possible to turn around the second site of a double.
A record describes a partial drawing, with the unused upper region
and any promised exterior rays free. Different records may represent
different drawings. In particular a state is a \emph{set} of records.

Open on the first sites of the two arms, or use a second partner in
a horizontal or vertical opening. Leave unused sites pending. On the
next input subtract its charge and append the advances on the two
arms. Close under the legal moves. Each move consumes nonempty
prefixes on both arms, using the last consumed site on either arm
as center against the last and possibly one earlier site on the
other. Add twice the guaranteed contact gain to the balance.
A move shortens the pending lists, so this closure terminates.
If the orientation changes, the preceding block must have started
physically. Any unconsumed sites from that block are included in the
new odd advances according to the switch rule. A terminal overlap
is handled by a separate last input.

For instance a marked even advance of two has a prescribed H in
the middle. When several even advances are combined, a mark on the
first interior step is guaranteed if the first advance is a marked
two. A mark on the last interior step is guaranteed if the final
advance is marked. These are sufficient data for the marked
single-partner moves. The actual excursions use the physical lengths.
Increasing a long gap by an even amount lengthens a pair of parallel
segments in the free region. The coordinate tables check the occupied
sites, incoming rays and outgoing promises for each move.

After closure keep at most two pending advances per arm and the
highest balance for a given key. Discarding records or lowering a
balance can only weaken a guarantee. For the same input context a
new state covers an old one if it supplies each old record with
the same pending data, at least the same free-region promises and
at least the same balance. Every continuation of an old record
is then available. The context includes the orientation and any
restrictions on the next labels. Start at the root, examine every
allowed next input and retain uncovered successors. The check must
terminate with all successors covered and every nonempty prefix
allowing termination at balance at least \(-1\). Pending sites at
termination are included in the closing arc. Since the realized
score is integral this proves the floor in the lemma. A cap using
a rung as a backbone edge accounts for the stated deduction.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Forward}&\multicolumn{2}{c}{Replay}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Family & States & Transitions & States & Transitions\\
\midrule
Base product &126&1,134&69&625\\
Changes of orientation &410&6,748&310&5,090\\
Directed end charges &174&1,559&26&227\\
Marked units &850&32,266&588&22,310\\
Isolated insertions &323&2,995&243&2,205\\
Marked units with insertions &1,176&36,406&885&25,677\\
\bottomrule
\end{tabular}
\caption{Selected closure calculations. The two programs use
different reductions of the sets of records. The last row also
has 20,904 and 9,600 terminal checks, respectively.}
\label{sq:tab:closure}
\end{table}

Table~\ref{sq:tab:closure} records the results. For example, for the
marked-unit calculation the first program clips upper balances at
\(2+(\text{balance}\bmod 2)\) and drops balances below \(-10\).
The replay clips above 1, drops below \(-12\), uses signed gap
coordinates, and rechecks the retained states. For the version
with insertions the replay checks all sixteen terminal choices.
The supplementary checkers enumerate the finite inputs and verify
these closure conditions. For an actual list one can keep the
attaining predecessor of every record and draw its moves in order.
\end{proof}

\subsection{Consecutive H's pay for marked moves}\label{sq:sec:marks}

In either reading mark an H if the preceding site in its own reading
is an H of the other parity. Each backbone HH edge marks both its
endpoints in exactly one of the readings. Write \(q_+,q_-\) for
the respective numbers of such edges, so \(q_++q_-=u\).
An entry to a first site is short if the previous site of that parity
is two steps away in the reading, and long otherwise.

Here are the ordinary bonus rules in half contacts. On a noninitial
match of two marked units credit at least one, except for a short
first-only double facing a long second-only double. Credit two for
two fully marked doubles or a marked singleton against a marked unit.
The full table used in the finite range is given in
\supp{Matched Edges} \S1. A double with its first site marked
and a long entry can also earn credit against an unmarked double. At an ordinary opening
use only the outside credit. When the two first sites are marked
and the outer cap has length at least five, the two adjacent H's
inside that cap touch and are nonconsecutive. They earn one actual
contact. The same two sites touch in the double openings
(\supp{Outer Cap}).

Only the innermost units can overlap. Let \(D_0\) be the inward
distance between their representatives. If it is at most the sum of
the two extensions, each zero or two, retain just the first sites.
At \(D_0=1\) with one double there are two backbone edges between
the units. With two doubles there are three, for \(D_0=1\) or 3.
These edges pay the full base price of the overlapping pair at two
per edge. For a noninitial overlap the terminal rule charges four
if one unit is a marked singleton or both doubles are fully marked,
and three otherwise. At distance one the first condition always
holds in one of its two forms. Deducting two for its unit cap leaves
two. At distance three the net credit is at least three. In
particular the ordinary marked bonus survives. A cut consisting
only of the overlap can be bounded directly by allowing a score of
two in the comparison. The actual algorithm needs no special move
at the root.

Every other unit cap uses an HH edge of the retained pair. These
payments are disjoint over the cuts since each pair occurs once and
a site belongs to one unit. Let \(G\) be the total net extra credit
in a reading, including the opening and terminal rules. If all
scores are at most \(t\ge2\), put
\begin{equation}\label{sq:eq:jk}
 T=2t+1,\qquad J=NL+2ab-T(a+b),\qquad K=2u-J.
\end{equation}
The floor costs at most \(a+b\) half contacts. Thus
\begin{equation}\label{sq:eq:marked}
 NL+2ab-2u+G\le T(a+b),\qquad G\le K.
\end{equation}

\begin{lemma}\label{sq:lem:bonus}
In a reading with \(q\) marking edges, \(G\ge7q^2/16-2q\).
\end{lemma}
\begin{proof}
Let \(r,s\) count marked units, with \(v=2r-q,\ w=2s-q\)
units having one mark. The other \(q-r,q-s\) units have two
marks. On the two sides let \(c,d\) count short first-only
doubles, and \(e,h\) long second-only doubles. We have
\(c+e\le v,\ d+h\le w\), and also
\[
                 c+d+h\le s,\qquad d+c+e\le r.
\]
Indeed an X double of the first kind starting at \(i\) has a
selected Y at \(i-1\) and none at \(i+1\). Hence \(i-1\) is
the first site of a backward Y cluster with a marked long entry.
Different such X units force distinct Y units outside the two
exceptional kinds. Reverse roles for the other inequality.

Before opening losses, the available bonus is at least
\[
       rs+(q-r)(q-s)-ch-de=(q^2+vw)/2-ch-de .
\]
If \(c\le v/2,\ d\le w/2\), then
\(ch+de\le c(w-d)+d(v-c)\le vw/2\) by monotonicity on this rectangle.
If \(c\ge v/2\), then
\[
 ch+de\le c(q/2-c)+cw/2+d(v-2c)\le q^2/16+vw/2.
\]
The case \(d\ge w/2\) follows by symmetry. This gives \(7q^2/16\).
Lemma~\ref{sq:lem:prod} loses at most \(r+s\) first credits at
openings and \((q-r)+(q-s)\) second credits. The terminal rule
has already protected the overlap credits. The sum lost is at most
\(2q\).
\end{proof}

\subsection{Filling the opposite gaps}\label{sq:sec:insert}

The estimate above improves when many consecutive H's are available.
When \(u\) is small there is a different source of contacts. Call an
H \emph{isolated} if neither backbone neighbor is an H. On the
circular list of all selected H's, split into maximal runs of one
parity. Keep the isolated counts of the runs that contain at least
one isolated site. Write these counts as \(e_1,\ldots,e_P\) and
\(f_1,\ldots,f_Q\) for X and Y, with totals \(E,F\). Put
\[
 Z=\sum_{i=1}^P\sum_{j=1}^Q\min(e_i,f_j),\qquad
 \delta=\pos{a+b-(N-2x)(L-2y)} .
\]
In particular \(Z\ge\min(E,F)\ge m-u\). For the first inequality
use \(\sum_j\min(d,f_j)\ge\min(d,F)\), then sum over \(i\).
For the second, each backbone edge excludes at most one site on
each parity.

\begin{lemma}[Insertion inequalities]\label{sq:lem:insert}
If none of the drawing procedures scores more than \(t\ge2\), then
in each reading
\begin{equation}\label{sq:eq:insert}
            2Z+2PQ+\delta\le K,\qquad G+2Z-PQ\le K .
\end{equation}
\end{lemma}

\begin{proof}
In forward order assign every isolated Y to the preceding X
representative. Assign every isolated X to the following Y
representative, so the assignment is forward in that arm's own
reading. Each resulting nonempty list is one run's isolated sites.
Indeed between two successive X representatives the only possible
other X is the second site of the first unit, two steps after its
representative. Any Y before this second site is adjacent to X and
cannot be isolated. Likewise on the other arm. The representative
of an isolated member's own unit lies in the same gap, since a move
by two steps to its mate cannot cross an opposite site without
violating isolation.

For every base pair match its two outgoing lists in their inward
orders, stopping when one ends. A nonempty block reverses the roles
of X and Y. Before a following base pair the block fits because
all switches to or from the isolated sites have length at least
three on each arm. For the final base pair consider the division
between the two arcs of representatives. After the last X on the
first arc there are only Y's, and before the first Y on the second
arc there are only X's. When both lists are nonempty either both
these intervening segments are nonempty or both are empty. Indeed
the next representative on each arm must be of opposite color.

In the first case insert the block at the end. The sites may differ
from their representatives by two, but cannot cross. A crossing
would require opposite representatives one or three steps apart.
At distance one an inward move by two would be adjacent to the
opposite representative, and the same is true at distance three.
In the second case the division is an X-to-Y boundary. Move the
block to the opening of the cut starting at that boundary. It now
fits before the first base pair, or constitutes the whole list.
This reassignment is unique because the first arc has length \(b\).
Lemma~\ref{sq:lem:prod} now counts each pair of nonempty lists once.
Thus there are \(PQ\) inserted blocks with \(Z\) pairs in all.

First use the unmarked rule, which charges \(2h+2\) for a reversed
block of \(h\ge1\) pairs. Drop an overlapping final base pair.
Its entire charge is covered by its two or three backbone edges.
No inserted site can incur an end cost. The only possible source
of odd total charge is a singleton facing a singleton. These
pairs number \((N-2x)(L-2y)\) over the entire product, so the
rounding allowance drops by \(\delta\). A list consisting solely of
a single reversed pair has charge four and is covered by \(t\ge2\).
This proves the first inequality.

Now give the reversed block charge \(2h+1\), keeping ordinary
marked bonuses except at the return to base. A block may lose
at most two units of bonus on that next pair. This also covers the
opening credit when the block moves to the front. At a terminal
overlap following a reversed block the two first sites receive
charge three before the cap deduction, losing at most one from
the marked rule. There is no loss after a final block. Thus each
block adds at least \(2h-1\) to the marked comparison. With a
rounding allowance of one per cut we obtain the second inequality.
The two block rules use the last two finite inductions in
Table~\ref{sq:tab:closure}. The proof of their input conditions is
given in \supp{Inserts} \S\S1--2 and \supp{Five} \S1.
\end{proof}

Adding the first inequality to twice the second cancels the run
product \(PQ\). This cancellation lets the same argument handle
words dominated by isolated H's and words with many HH edges.

\begin{corollary}\label{sq:cor:J}
Under the same score assumption,
\[
    3K\ge6Z+2G+\delta,\qquad
    J\le -2m+\frac{14}{3}u-\frac7{96}u^2 .
\]
\end{corollary}
\begin{proof}
Take the reading with larger \(G\). Its credit is at least the
mean of the bounds in Lemma~\ref{sq:lem:bonus}, which is at least
\(7u^2/64-u\) since \(q_++q_-=u\). Use \(K=2u-J\),
\(Z\ge m-u\) and \(\delta\ge0\).
\end{proof}

\section{Separated centers against units}\label{sq:sec:directed}

The symmetric bound is weakest when the two unit counts differ
substantially. In that case we can keep just one site of each X
unit and use the resulting separation. In the forward X clusters
choose the first, third and subsequent alternate sites. The set
of \(a\) centers so obtained is fixed in both directions.
Its sites are at least four steps apart around the padded circle.
Let \(p\) count backbone edges joining centers to Y sites.
In particular \(p\le\min(u,L)\) since a Y cannot touch two centers.

\begin{lemma}[Directed estimate]\label{sq:lem:D}
If all the directed lists have score at most \(t\), then
\begin{equation}\label{sq:eq:directed}
           D=2a(L+2b-T)-4b^2\ \le\ 4p .
\end{equation}
\end{lemma}

\begin{proof}
We give the alignment and its accounting. The full local
conditions and the construction at the ends of an alignment are
in \supp{Long Entry} \S2 and \supp{Switch Ends} \S\S1--2.

Make two rows by reading the circle in opposite directions.
In each regroup Y in that reading. Order the centers and Y units
by their last site, placing a center inside a double before its
Y token. Suppose first \(a>b\). Starting after a minimum of the
running count of centers minus tokens, cancel each Y against the
latest uncanceled center. Put each surviving center in a plain
slot. Between plain slots end a marked slot at each Y, including
the centers since the preceding slot. There are \(a\) slots and
\(b\) marks in each row. A run of \(v\) marked slots has \(v\)
centers and at least \(i\) in its first \(i\) slots. Indeed no
cancellation crosses a surviving center.

Align the rows at all \(a\) shifts. A singly marked column uses
the Y against the opposite plain center. In a doubly marked column
of ranks \(i,j\) in the two runs, use the partner of larger rank
against the center of smaller \emph{ordinal} in the other run.
Break all equal ranks by a fixed priority and try both priorities.
This respects circular order. A run supplies centers only at an
initial overlap, and supplying its \(i\)-th center leaves unused
its partners through rank \(i\).

Charge four for an accepted double, three for a singleton. The
drawing rules for these lists are as follows. Let \(d,e\) be the
advances to the new X and the first new Y from the last used
sites on their respective arms. A switch means the X side changes.
\[
\begin{array}{lccc}
\toprule
 &\text{Y size}&(d,e)&\text{charge}\\ \midrule
 \text{same}&1&(4,4)&3\\
 \text{same}&2&(4,2),(4,4)&4\\
 \text{switch}&2&(1,3),(3,3)&4\\
 \text{switch}&1&(3,5)&3\\
 \text{switch}&1&(1,3)&2\\
 \text{switch}&1&(3,3)&1\\
\bottomrule
\end{array}
\]
As before 3, 4 and 5 are lower bounds with parity fixed. A used
center and an immediately following Y token cannot both be used
in that row, by the cancellation and ordinal rule. This excludes
a center inside a used double or one step before a used partner.
Three steps before a used singleton is impossible as well. No
other center can intervene, and an intervening Y token would end
two steps before a singleton, contrary to the grouping. Hence the
only ordinary loss is one on a singleton at a switch with \(d=1\).
Such a center is plain, for a marked center would have left the
preceding partner unused. Flag a run if its final Y is followed
one step later by the next plain center.

When two run ends align and the row supplying the center is
flagged, pair its unused last Y site with the next plain center
in the opposite row. Both following slots are plain. The advance
to the inserted Y is at least three by center separation. The
opposite advance is one exactly when its run is flagged. Thus
the insertion earns two with both flags and one otherwise, using
the last two rows of the table. The skipped plain center ensures
the next used center in that row is at least five steps beyond
the insertion. These insertions use disjoint doubly plain columns.

Before resolving double marks, the total charge over all shifts
is \(2a(3b+y)=2a(L+2b)\). Deduct four for each of the \(b^2\)
double marks, saving one whenever the discarded partner is a
singleton. Average over the two priorities. We check that savings
and insertions cover the switch losses.

Fix runs of lengths \(v,w\) in the two rows. A loss after the first
run requires its flag and an opposite singleton of rank \(j\).
There is at most one such shift per \(j\). For \(j>1\) the preceding
column has ranks \(v,j-1\) and must have used the first partner.
The loss has weight at most one for \(j\le v\), one half for
\(j=v+1\), and zero later. Compare that singleton with the
\emph{last} partner of the first run, possibly at a different shift.

If the last partner is a double, the comparison saves one for
\(j<v\) and one half for \(j=v\). The unpaid amount is at most
zero, one half, or one according as \(v>w,v=w,v<w\). Those are
exactly the probabilities that the flagged row supplies the center
when the ends align. The insertion then covers the balance.
If the last partner is a singleton the comparison saves one
whichever partner is discarded. Only the two final singletons
could use the same saving twice. When both flags occur the
insertion there earns two. In the two-double case the two sets
of singleton savings are disjoint, and either only the shorter
run needs the insertion or the two priorities pay separately.
Thus the average net charge is at least \(2a(L+2b)-4b^2\).

To split an alignment into nested lists, represent the used units
by their first sites in their own readings. The circular
correspondence is order reversing. Interpolate it by a decreasing
circle homeomorphism. Its two fixed points follow by subtracting
the identity from a decreasing lift, which drops the difference by
two circumferences per turn. No paired representative is fixed,
since its partner has opposite parity. The two intervening arcs
are exchanged. Each gives a nested list on its own copy of the
word. Only a last match can overlap after a double expands. Drop
it at cost four, paid by the two edges from the center between
the Y sites. A unit cap costs two, paid by its edge. For a given
supplying direction the center slot and partner slot determine the
shift. Summing over directions costs at most \(4p\) for each
priority. The extra insertion cannot use a cap edge. Its only
possible adjacent center is the skipped one, which in the opposite
order would be canceled against the following token and could not
be the plain center of the insertion.

For \(a=b\) simply shift all centers against all opposite partners.
The total charge is \(a(L+2b)\ge2a(L+2b)-4b^2\), since \(L\le2b\).
The same split and end bounds apply. There are at most \(2a\)
lists, so rounding costs at most \(2a\) half contacts. Consequently
\(4at\ge2a(L+2b)-4b^2-4p-2a\), as required.
\end{proof}

\section{Eliminating the unit counts for large inputs}\label{sq:sec:large}

\begin{proof}[Proof of Proposition~\ref{sq:prop:large}]
Suppose \(m\ge450\) and the best score \(t\) is strictly below
\(69U/200\), where \(U=N+L+1\). We can replace \(t\) by
\(\max(2,t)\) if needed. By Corollary~\ref{sq:cor:J} and
Lemma~\ref{sq:lem:D},
\begin{equation}\label{sq:eq:two}
 J\le-2m+\frac{14}{3}u-\frac7{96}u^2,\qquad D\le4u.
\end{equation}
Both left sides decrease when \(T\) increases, so these inequalities
remain true with
\[
 T=1+69U/100\le1.38m+2.38\le1.386m .
\]
Set \(s=2b,\ d=T-s,\ A=2(L-d)\). Then
\[
             J=NL-Ts/2-da,\qquad D=Aa-s^2.
\]
If \(d\le0\), use \(a\ge s/2\) to obtain
\(J\ge NL-Ts+s^2/2\ge NL-T^2/2>0\). The right side of the
first inequality in \eqref{sq:eq:two} is negative, a contradiction.

We therefore have \(0<d\le0.386m\) since \(s\ge L\).
It follows that \(A\ge1.228m\) and \(4d/A\le4/3\).
Adding \(d/A\) times the second inequality to the first eliminates
\(a\) and gives
\[
 J+\frac dA D\le -2m+6u-\frac7{96}u^2
       \le -2m+\frac{864}{7}<-2m+124.
\]
Multiplying by \(A>0\) and collecting terms would give
\begin{equation}\label{sq:eq:cubic}
 \mathcal F=(2(NL+2m-124)-Ts)(L+s-T)-s^2(T-s)<0 .
\end{equation}
Put \(r=m-450,\ k=s-L\), both nonnegative. In all three assignments
of the selected counts, the coefficients of \(10^4\mathcal F\)
are positive, as shown in Table~\ref{sq:tab:coeff}. This contradicts
\eqref{sq:eq:cubic}.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Monomial & \(N=L=m\) & \(N=m+1,\ L=m\) & \(N=m,\ L=m+1\)\\
\midrule
\(1\)&660363650&22032200&1295647044\\
\(r\)&13402961&10605444&16256532\\
\(k\)&7423361&9496244&5357244\\
\(r^2\)&46344&43288&49532\\
\(rk\)&41744&46288&37288\\
\(k^2\)&1046200&1032400&1062400\\
\(r^3\)&44&44&44\\
\(r^2 k\)&44&44&44\\
\(r k^2\)&2400&2400&2400\\
\(k^3\)&10000&10000&10000\\
\bottomrule
\end{tabular}
\caption{Complete expansion of \(10^4\mathcal F\). Integer polynomial
multiplication gives the displayed coefficients. A second check
takes exact finite differences in the two variables and verifies
positivity in the binomial basis.}
\label{sq:tab:coeff}
\end{table}

\section{Verifying the intermediate range}\label{sq:sec:middle}

We now prove Proposition~\ref{sq:prop:middle}. This part uses a finite
calculation on necessary conditions for failure. We give the
variables, the bounds, the structure of both enumerations and the
final rejection tests. The accompanying mathematical supplement
is part of the proof. Its guide \file{proof/README.md} identifies
the precise sections containing the additional drawing and counting
lemmas, including the finite matching tables.

\subsection{What a counterexample would have to satisfy}

For a request \((c,W)\) put \(t=W-1\) and let \(N,L\) be the
requested counts, in either order. Throughout this section
\(T=2t+1\) is an integer. For each
\[
 0\le x\le\floor{N/2},\quad 0\le y\le\floor{L/2},\quad
 a=N-x\ge b=L-y,\quad k=L-2y ,
\]
form \(J,K,D,\delta\) as above for
\(0\le u\le\min(N+2y,L+2x)\). To see the bound on \(u\), count
HH edges at X sites. An X with two adjacent Y's uses two successive
members of a spacing-two Y cluster. A cluster of size \(j\) has
\(j-1\le2\floor{j/2}\) such pairs. This proves \(u\le N+2y\),
and reversing colors proves the other bound.

The first filters are
\begin{equation}\label{sq:eq:first}
 \begin{gathered}
 (7u-224)^2\le224^2-7\cdot96(J+2m),\quad D\le4\min(u,L),\\
 7u^2\le64(K+u),\qquad
 2u-10\le\max(G_+,G_-)\le K,\qquad J\le10.
 \end{gathered}
\end{equation}
The first line is \eqref{sq:eq:two} after completing a square and
using \(p\le L\). The first inequality of the second line follows
by averaging Lemma~\ref{sq:lem:bonus}. The joint credit bound is
explained below. It implies \(J\le10\).

For \(a>b\) the finite algorithm also aligns rows of whole X units
against Y units. A usable second X can be restored if the preceding
column supplied a double partner in the same orientation. The
comparison also distinguishes a change of orientation at a flagged
end. The constructions and the two counts of these gains are
proved in \supp{Flag Pairs} \S\S1--4 and \supp{Prior Double}
\S\S1--2. We state the precise numerical tests. Write
\[
 Q_0=2aL-2b^2+k^2-2at,\qquad
              H(v)=\pos{v-x}\pos{v-3}.
\]
The product and restored-center bounds require
\begin{align}
 \max\{0,u-2x,\ceil{D/4},\ceil{Q_0/2}\}
                &\le p\le\min(u,L),\label{sq:eq:inc}\\
 H(\floor{p/2})+H(\ceil{p/2})&\le K.\label{sq:eq:h}
\end{align}
Here \(u-2x\) follows by omitting \(x\) X sites. The last bound
uses the two readings, splitting the incidence as evenly as possible
in the convex function \(H\). The proof is in \supp{Matched Edges}
\S3. For the flag counts \(i\ge j\) in the two rows, we need
\[
  0\le j\le i\le\min(u,a-b,b),\quad i+j\le u,\quad i(i-3)\le K.
\]
Set \(\lambda=\pos{x-k-i},\ \mu=\pos{x-k-j}\). The flag comparison is
\[
 2\big(D-4u-2x+\pos{k-i}\pos{k-j}+ij\big)
                   +\min(4\lambda\mu,y\lambda)\le0 .
\]
It suffices to keep the smallest \(p\) passing the lower bounds.
Reducing required total incidence can only weaken the later
requirements on the two readings. When \(a=b\) omit the strict
alignment tests and retain \eqref{sq:eq:first} and \(p\ge\max(0,u-2x)\).

\subsection{Which marked edges can occur together?}

In a reading with \(q\) directed edges count the marked units
according to the following disjoint classes. All entries are
nonnegative integers.
\[
\begin{array}{lcc}
\toprule
 & X &Y\\
\midrule
\text{Both sites marked} &f&g\\
\text{Only first marked, short entry} &d_X&d_Y\\
\text{Only second marked} &i&j\\
\text{Only first marked, long entry, including singles} &A&B\\
\bottomrule
\end{array}
\]
Thus \(2f+d_X+i+A=2g+d_Y+j+B=q\). In this subsection write
\(d_X=c_1,d_Y=c_2\) to distinguish these counts from the request.
Put \(r=q-f,\ s=q-g,\ v=r-i,\ w=s-j\).
If \(z\) edges join two second sites, the matrix of edge counts
by endpoint rank within the X and Y units is
\[
 \begin{pmatrix}
  e & g+j-z\\ f+i-z & z
 \end{pmatrix},\qquad e=q-f-i-g-j+z .
\]
All entries must be nonnegative. A mixed edge gives an overlap at
representative distance one. If both units are doubles there are
two such mixed edges and both units are fully marked. Let \(h\)
count these paired occurrences. Every other mixed edge uses a
singleton on the first-site side. The long-entry constraint used
in Lemma~\ref{sq:lem:bonus} also applies. In all,
\begin{equation}\label{sq:eq:types}
 \begin{gathered}
  e\ge c_1+c_2,\quad 0\le h\le\min(f,g,g+j-z,f+i-z),\\
  g+j-z-h\le A,\qquad f+i-z-h\le B,\qquad f+c_1+i\le x .
 \end{gathered}
\end{equation}
In a single direction the edges incident to the spaced centers
use distinct units on both sides. Their incidence is therefore
at most \(\min(r,s)=q-\max(f,g)\).

For completeness we give the numerical credit function used in
the first pass. Let \(n_1,n_2\) count long-entry fully marked
doubles. For a relaxation use \(n_1=\pos{c_2-A}\),
\(n_2=\pos{c_1-B}\), since each short first-only mark forces a
distinct long first mark across its edge. For the detailed pass
let these counts range from those lower bounds through \(f,g\).
Set
\begin{align*}
 S_0&=\min(f+c_1-n_1,g+c_2-n_2,v+c_1-e,w+c_2-e),\\
 I&=\pos{i-z}+\pos{j-z},\qquad R_0=i(g+B)+j(f+A)+ij,\\
 Z_0&=\pos{z-\min(f,g)+h},\\
 F_0&=fg+Aw+(f+c_1)B+n_1c_2+c_1n_2 .
\end{align*}
When \(h=f=g>0\) and \(A=B=c_1=c_2=0\), further cap
\(S_0\) by \(h-1\). A lower bound on \(G\) is
\begin{align}
 G_0={}&2z+I+\pos{F_0-e-\min(S_0,f-n_1,g-n_2)}
 \nonumber\\[-2pt]
 &+\max\{rs-c_1j-c_2i-r-s,\,
       vw-e-S_0+\max(I+Z_0,R_0-r-s)\}.                  \label{sq:eq:credit}
\end{align}
Here \(S_0\) bounds losses at the short outside openings.
A second--second edge gives an overlap at distance three, accounting
for \(2z\). At least \(I\) second-only units meet singletons, and
at least \(Z_0\) of the distance-three overlaps have a second-only
unit. The maximum counts first credits in two ways, either by
the entire marked product or by first treating units with marked
first sites. The positive part counts the protected second credits.
The opening count, the special \(h-1\) bound and the disjointness of
these charges are proved in \supp{Inner Turn} \S2, equations (4)--(6).

\smallhead{Joint credit.}
Minimizing \eqref{sq:eq:credit} over the relaxed profiles for
\(q=0,\ldots,11\) gives, in order,
\[
             0,\ 0,\ 2,\ 3,\ 6,\ 9,\ 13,\ 17,\ 24,\ 30,\ 39,\ 47 .
\]
For \(q\ge12\) Lemma~\ref{sq:lem:bonus} gives at least \(4q-10\).
The lower bound \(4q-11\) therefore holds throughout. If the two
directed counts differ, the larger is at least \((u+1)/2\).
Otherwise the only way to violate the joint bound in
\eqref{sq:eq:first} is equality at \(4q-11\) in both directions,
with \(q\in\{5,6,7\}\).

For these three values enumerate the long fully marked counts in
\eqref{sq:eq:credit}. Equality forces \(A+B+n_1+n_2\le2\) per
reading. Over the two readings this quantity counts twice the
number of maximal consecutive H blocks of length at least two.
Indeed the other endpoint of a long first mark has exactly one
backbone H neighbor. Hence there are at most two such blocks.
The check of their two extension parities and their orientations
in \supp{Short Runs} \S2 gives respective minima \(11,14,22\)
for one block and \(12,15,20\) for two. Each exceeds \(4q-11\).
This proves the joint lower bound.

\subsection{From directed edges to isolated sites}\label{sq:sec:profile}

For each directed count \(q\), form a table of minimum credits
for an upper bound on X doubles and a lower bound on incidence.
The first enumeration uses \eqref{sq:eq:types}--\eqref{sq:eq:credit}.
The second starts with the four entries of the edge matrix,
separates the paired mixed edges and infers the possible unit types.
Up to \(q=42\) they compute the preliminary table. For every \(q\)
use Lemma~\ref{sq:lem:bonus}. With \(Z_*\) a lower bound on \(Z\),
retain a split \(q_++q_-=u\) only if both readings can meet the
credit budget
\begin{equation}\label{sq:eq:budget}
        C_*=\min\{K,\floor{(3K-\delta)/2}-3Z_*\}
\end{equation}
and the sum of their possible incidences reaches \(p\).
The validity of this test follows from Corollary~\ref{sq:cor:J}.
Start with \(Z_*=\max(0,m-u)\). Repeat the test after bounding
the size of one run as below. This repetition uses the same
incidence constraint with a smaller budget.

For the remaining cases keep actual long-entry counts. Restrict
\(f+i-z-h\le k\) since that many Y singletons are required.
Let \(\sigma_X=\max(r-x,g+j-z-h)\),
\(\sigma_Y=\max(s-y,f+i-z-h)\). These bound the marked
singletons from below. A second lower bound on the credit in
the product of marked units is
\[
 G_1=rs-c_1j-c_2i+F_0+\sigma_Xj+\sigma_Yi-2(r+s)+2z .
\]
A marked singleton facing a second-only unit earns a second credit,
outside the first-marked product counted in \(F_0\).
At most \(r+s\) openings lose at most two credits apiece, and
the distance-three terminal rule leaves at least two more per
second--second edge. In addition, at least \(b_0=\pos{y-s}\)
Y doubles are unmarked. Their pairs with the \(n_1\) long-entry
fully marked X doubles supply one credit apiece except possibly
at \(n_1+b_0\) openings, by Lemma~\ref{sq:lem:prod}. This uses a
disjoint product. The resulting lower bound is
\[
                g_*=\max(G_0,G_1)+\pos{n_1 b_0-n_1-b_0}.
\]
The detailed counting proofs are in \supp{Blocks} and
\supp{Slots} \S4.

For each reading record the lower credit \(g_*\), the incidence
capacity \(v_*=q-\max(f,g)\) and the two long first counts
\(\lambda_X=A+n_1,\lambda_Y=B+n_2\).
If another record has at most the credit and at least the other
three coordinates, it is sufficient to keep that other record.
The comparison uses only upper bounds on these three coordinates.
For the two retained readings require \(v_++v_-\ge p\) and set
\begin{align*}
 G_*&=\max(2u-10,g_+,g_-),\\
 E_*&=N-\floor{(u+\lambda_{Y,+}+\lambda_{Y,-})/2},\\
 F_*&=L-\floor{(u+\lambda_{X,+}+\lambda_{X,-})/2}.
\end{align*}
The last two expressions lower bound the isolated populations.
Indeed, for actual counts a degree-one X in the backbone HH graph
gives one long first mark on Y across the two readings, and every
such mark comes from exactly one degree-one X. The other nonisolated
X's have degree two, and the sum of X degrees is \(u\). This proves
the formula for \(E_*\), with equality for the actual data. The
same argument applies to \(F_*\). Replacing actual counts by upper
bounds allows us to select just the guaranteed numbers of isolated
sites for a weaker comparison.

Require \(p\le L-F_*\). Among the \(x\) sites omitted from the fixed
X centers, the number of isolated ones is at most
\begin{equation}\label{sq:eq:omit}
 d_*=x-\max\{q_+-v_+,q_--v_-,\ceil{(u-L+F_*)/2}\}.
\end{equation}
Each omitted site meets at most one edge in each direction and at
most two overall. At least \(u-L+F_*\) edges miss the centers,
proving the bound. Discard a negative \(d_*\). At least
\(\max(E_*-d_*,a-L+F_*)\) centers are free of adjacent Y sites.

\subsection{Run sizes and auxiliary matchings}

The following tests use two additional interval searches. In the
first, select H sites with no two consecutive, group them into
units as before, and permit at most one singleton in each
spacing-two cluster. Match disjoint opposite units in nested order.
The orientation can change between matches. The charge
\(2+|g||h|\) is valid by the orientation-change induction
in Table~\ref{sq:tab:closure}. In the second search take an X center
against one or two Y sites, allowing a one-step advance to a center
on a change of orientation. The input restrictions and the interval
recurrences are in \supp{Swing} \S1 and \supp{Unit Switch}
\S\S2--3. These searches optimize over choices of sites. They
therefore include the specific sublists used in the tests.

Here is an example of a run bound. Write \(h_0=\ceil{W/2}\).
If \(y\ge h_0\), a run of \(r_0\) isolated X sites can have at
most \(\floor{(t+x)/2}\) members under failure. Group its sites
into \(j_0\) doubles and \(r_0-2j_0\) singletons. All Y doubles
lie on the complementary arc, since a Y double cannot straddle an
isolated X. If there are at least \(h_0\) X units, match that
many against Y doubles to earn \(2h_0\) contacts. Otherwise use
all the X units to earn
\(2(r_0-2j_0)+3j_0=2r_0-j_0\ge2r_0-x\).
This proves the bound. After \eqref{sq:eq:omit} use \(d_*\) in
place of \(x\), since each isolated double contains an omitted
site. Other useful run bounds split the opposite units into two
blocks or match the entire run while giving priority to doubles.
Their statements, with the ranges in which they apply, are in
\supp{Concentration} \S2, \supp{Blocks}, \supp{Slots} \S\S2--3
and \supp{Retain} \S4.

The small requests require some information about the order of
free centers and Y units. We illustrate the finite matching method
at \(c=90,\ W=32\). Pick \(t_0\) isolated centers and retain the
\(y\) doubles. In their circular order let \(r_0\) count the runs
of Y tokens and \(S_i\) be the sum of the \(i\) largest such run
sizes, taking all runs if fewer. The following conditions suffice
for sixteen nested pairs, hence 32 contacts.
\[
\begin{array}{rrrl}
\toprule
 y&t_0&\text{minimum }a&\text{condition}\\ \midrule
 19&26&37&S_2\ge10\\
 20&24&35&r_0\le8\ \text{or}\ S_2\ge9\\
 21&22&33&r_0\le8\ \text{or}\ S_2\ge10\ \text{or}\ S_3\ge12\\
\bottomrule
\end{array}
\]
The proof of this table in \supp{Gaps} \S\S2--3 first tests the
chosen circular orders. For a given order the interval recurrence
allows deletion of either end or pairing of opposite ends, then
maximizes over rotations. Any deficient order with more free centers
remains deficient on deleting some of them. It can therefore be
generated by inserting centers in smaller deficient orders.
A blocked center may replace the one or two adjacent tokens it
touches. Make a graph of possible replacements that leave the
order deficient. Join replacements using disjoint places when
performing both also leaves it deficient. If all repairs by at most
two replacements fail, the actual blocked centers must give a
clique. Bounding this clique eliminates the deficient orders.
Only the repairs enter the folding algorithm, through the interval
search. The graph enumeration is a proof calculation.

In applying the table, \(E_*-d_*\) supplies isolated centers.
Each represented Y run fits in one gap between retained centers.
Of the chosen \(F_*\) sites at least \(F_*-k\) lie in doubles, so
at least \(\ceil{(F_*-k)/2}\) different doubles are represented
when \(F_*>k\). For example if \(y=19,\ E_*-d_*\ge26,\ a\ge40\),
at most two represented Y runs and \(F_*-k\ge19\) suffice.
The programs use the conservative thresholds stated in
\supp{Gaps} \S4. The other small tables and their hypotheses
are in \supp{Center Circles}, \supp{Slack}, \supp{Blocked Centers},
\supp{Twelve}, \supp{Retain} and \supp{Mixed Gaps}. These include
cases where some partners are singletons. The loss relative to
a double partner is at most one half contact per singleton in the
center matching.

\subsection{End conditions and final exclusion}

At \(c=61,67\) both ends are H's on opposite parities. In addition
to the padded construction, run a symmetric pairing on the unpadded
even cycle. On opening this cycle its closing HH edge scores one.
An all-H cycle can use the perimeter of a two-row rectangle.
Otherwise each parity has a break in its clusters. Closing the
chain adds one HH edge. On either parity the double count stays
fixed or increases by one, since joining two clusters of sizes
\(i,j\) changes
\(\floor{i/2}+\floor{j/2}\) to \(\floor{(i+j)/2}\).
Try all four possibilities, regrouping in both directions.
The tests for failure of this extra drawing are those of
\supp{Open Cycle} at 67 and the marked version of \supp{Ring}
\S2 at 61. If every possible closed inventory forces success the
padded inventory is excluded.

For the final test let \(P,Q\) now count runs represented by the
chosen lower totals \(E_*,F_*\), respectively. Restricting to these
sites weakens the unmarked bound. For the marked comparison one
can use the selected subsets in their gaps, retaining all base
units. Equivalently, \(2Z-PQ\) cannot decrease when one adds
a site, even in a new run. Adding a new positive part against
\(Q\) positive parts adds at least \(Q\) to \(Z\).
The allowed integers satisfy
\begin{align*}
 P-Q&\le\min(L-F_*,\, b-\ceil{F_*/2}),\\
 Q-P&\le\min(N-E_*,\, a-\ceil{E_*/2}).
\end{align*}
For instance between consecutive represented X runs a Y run
must occur. A Y run without chosen sites uses at least one
unchosen Y site. For the unit bound, separate the Y units
needed for the chosen sites from those between the remaining
represented X runs, as proved in \supp{Retain} \S2. Additional
limits from alternating centers and partner tokens are given in
\supp{Extended} \S2.

Fix the number of positive parts on each side, the largest X part
and the upper bounds on the others. Concentrate the remaining
mass as far as the bounds permit. For fixed opposite entries the
function \(z\mapsto\sum_j\min(z,f_j)\) is concave, so moving
a unit from a smaller part to a larger one, respecting positivity
and the cap, cannot increase the sum. Apply this argument on both
sides. It gives the minimum \(Z_{\min}\) under the relaxed bounds.
The first calculation works with the parts, the second with their
column heights, using
\[
 Z=\sum_{h\ge1}\#\{i:e_i\ge h\}\,\#\{j:f_j\ge h\}.
\]
In particular \(Z\ge PQ+\min(E_*-P,F_*-Q)\) by removing one
from each part. This also gives a useful early rejection test.

\begin{proof}[Proof of Proposition~\ref{sq:prop:middle}]
Suppose all walks fail a request. The selected sites give an
inventory satisfying \eqref{sq:eq:first} and the applicable directed
tests. Its two directed edge profiles must pass
\eqref{sq:eq:budget} and \eqref{sq:eq:omit}. The actual runs supply
admissible positive parts. Both computations verify \(u<m\)
before invoking positivity of the isolated totals. A tie \(a=b\)
can reach the detailed comparison only at \(c=64\).
From Lemma~\ref{sq:lem:insert} failure requires both
\begin{equation}\label{sq:eq:last}
             2Z_{\min}+2PQ+\delta\le K,\qquad
             2Z_{\min}-PQ+G_*\le K .
\end{equation}
The programs exhaust the following loops.
\begin{enumerate}
\item Generate the requests, enumerate the two double counts and
the HH count, and apply the cap and incidence inequalities.
\item Split the edges into their two orientations. Bound each
credit and apply the incidence test, first at the elementary
isolated lower bound and again under the single-run caps.
\item Combine the undominated directional profiles. Compute the
isolated totals, omitted-site bounds and stronger run caps.
Use the small matching tests when their hypotheses hold.
\item For each remaining number of parts and largest X part,
test \eqref{sq:eq:last}. A surviving choice terminates the
verification with the offending data.
\end{enumerate}
The unit enumeration examines 3,955,372 assignments of the two
unit counts before filtering. It uses 11,660 distinct detailed
table keys and tests 214,367,988,811 detailed profiles. The largest
directed count needed in this table is 34. No request has a
surviving choice. The edge enumeration independently recovers the
requests in reverse order from the largest possible failing score.
It too excludes all 292 requests. Thus a failing inventory cannot
exist.
\end{proof}

\section{Implementing and checking the algorithm}\label{sq:sec:implementation}

\subsection{Optimizing over walks with few crossings}\label{sq:sec:row}
There are two ways to turn the comparison walks into an algorithm. We first describe the one used for formal verification. A horizontal cut is the line $y=j+1/2$. Count only \emph{backbone} edges crossing it. Contacts across a cut are unrestricted.

\begin{lemma}\label{sq:lem:rows}
For fixed $b$, one can maximize the score in polynomial time over square walks with at most $b$ backbone crossings of each horizontal cut.
\end{lemma}
\begin{proof}
Return the empty fold if the input is empty. Otherwise translate the walk into $[-\ell,\ell]^2$. Sweep the rows from bottom to top. At each cut record which times lie below it by a bit for the first time and a list of at most $b$ changes in that bit along the word. These records describe exactly the subsets of times with at most $b$ crossing steps. Use the empty subset below the box and the full subset above it. Require inclusion at each transition. The difference is the set of times in the new row.

That difference consists of at most $2b+1$ intervals of consecutive times because changes can occur only at the two cuts. Each interval must run monotonically along the row, since a reversal would revisit a site. Enumerate a starting abscissa and a direction per interval, rejecting overlaps and positions outside the box. The state consists of the upper cut record and the intervals of the most recent row, each with its starting abscissa and direction. For a time in the new row whose predecessor or successor lies below, require that neighbor to occur in the preceding row at the same abscissa. Check every such pair, in either order of time. Successive times in the row itself already take unit steps.

Add all contacts within the new row and between it and the preceding row, excluding consecutive times. No other newly determined pair can score. Keep the best total for each state, with a predecessor for reconstruction. Future transitions use only that state. In particular, a neighbor required from an older row would fail the preceding-row test for every history of the state. Nested subsets assign each time once, row disjointness implies injection, and the tests account for every bond. Conversely any eligible walk induces an accepted sequence with its true score. The number of states and transitions is polynomial in $\ell$ for fixed $b$.
\end{proof}

The formal development uses $b=12$. It proves the crossing bound for its comparison walks and compares the row optimum with every unrestricted competitor. The restriction is internal to the construction. The direct algorithm below realizes the score estimates by following the individual constructions instead. Its external tables and Python implementation have a separate verification record.

\subsection{The direct construction}

The entry point is \file{fold} in \file{direct_fold.py}. We summarize
its control flow to distinguish the work on a word from the offline
verification.
\begin{enumerate}
\item Compute the parity counts and the degree bound. For \(m\le2\)
use the one-, two- and three-contact constructions. For \(3\le m\)
with adjusted bound at most 60 use the interval algorithm on all
H's of the original word.
\item Otherwise form the selection of Section~\ref{sq:sec:reduce}.
For a special endpoint request try the unpadded cycle construction.
Run the marked cuts in each reading, the fixed-center alignments
and the two insertion constructions on the selection.
\item For the intermediate requests include the whole-unit
alignments, the restored pairs and the two additional interval
searches. Evaluate the candidates in the original word. Stop as
soon as the required integer score is reached.
\end{enumerate}
In the intermediate and large ranges the target is determined
by the degree bound. At small populations even the simplest
three-site construction may give the required guarantee without
reaching that degree-based target. The interval calculation returns
its best walk there. No part of the algorithm queries the optimum.

For a polynomial bound, an interval table has \(O(\ell^2)\)
intervals and a bounded number of interface states. Even trying
all inner rungs and two intermediate sites by direct enumeration
takes at most \(O(\ell^6)\) arithmetic operations on indices and
scores. The auxiliary interval searches also use intervals and a
bounded number of states. There are \(O(\ell)\) cuts or shifts for
each of a constant number of families. Each list has \(O(\ell)\)
sites. In scheduling a list, the pending suffix on each arm has
length at most two between inputs. Before each closure it has
length at most four. For a fixed input prefix and pending lengths
the pending sites are determined. The best balance for each
interface and pending pair suffices, with boundedly many consumption
choices. Storing predecessors and expanding the chosen unit steps
takes polynomial time. Coordinates relative to the first vertex
and all scores are \(O(\ell)\) in magnitude. This proves the
polynomial running-time assertion, also with binary arithmetic.

\subsection{What is checked}

The proof supplement includes the human-readable supporting lemmas,
the construction, the verification programs and the manifests of
the two largest prefix calculations. All integer and polynomial
comparisons use exact arithmetic. The following distinctions are
important for evaluating the computer-assisted parts.

\begin{itemize}
\item \emph{Geometry.} The coordinate formulas apply to unbounded
lengths of the indicated parity. The finite checks prove closure
on the specified input alphabets. Different state reductions in
Table~\ref{sq:tab:closure} yield different counts. Each retained
transition must still meet its promised output condition.
\item \emph{Orders and spacings.} The tree generator proves coverage
by symmetry, projection and exhaustive splits. The scalar replay
checks every residual even-gap leaf. The vectorized projection
test was compared with a scalar recurrence on 33,486 inputs.
This last comparison is a test of the implementation. Exhaustive
prefix coverage rests on the generator and its recurrence.
\item \emph{Counts.} The two proofs of the finite exclusion use
different parametrizations of the same necessary conditions.
The first enumerates marked units and then edge types. The second
starts with edges and reconstructs possible units. The preliminary
tables have different symmetries. The programs compare the
compiled detailed calculations with direct Python enumeration for
small directed counts. Their final tests use independently written
run calculations.
\item \emph{End-to-end checks.} The driver was compared with exact
optima on all 65,534 nonempty words of lengths at most 15.
Independent scoring checks injectivity, unit steps, and each
nonconsecutive H pair. Further tests cover 2,532 selections, 232
driver outputs, 1,847 component walks and 72 small-population
examples. The last prefix calculation also checks two physical
realizations of each of 96 sampled leaves. These tests supplement
the proof by computation.
\end{itemize}

\subsection{Comparing the two enumerations}

A key \((q,x,k,y)\) may serve many inventories. The preliminary unit pass exchanges the two marked classes within one iteration, updating both directions. The edge pass counts orientations separately. This explains why the first profile counts in Table~\ref{sq:tab:audits} differ.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & Unit enumeration & Edge enumeration\\
\midrule
Requests & 292 & 292\\
Preliminary profiles & 1,276,837,506 & 2,552,071,964\\
Distinct detailed keys & 11,660 & 11,632\\
Detailed profiles & 214,367,988,811 & 214,356,967,790\\
Largest detailed \(q\) & 34 & 34\\
Surviving requests & 0 & 0\\
\bottomrule
\end{tabular}
\caption{Independent computations for the intermediate range.
The counts quantify verification work. None of these tables is
needed to fold an input.}
\label{sq:tab:audits}
\end{table}

The difference in the detailed totals has a specific explanation.
At \(c=64\) the populations are 31 and 32. When \(a=b\), the unit
enumeration allows both names for X. The edge enumeration assigns
X to the smaller population at a tie, as does the implementation.
The additional orientation \(N=32,\ L=31,\ a=b\) contributes
28 keys. None is needed by another request, since \(L=k+2y\)
is fixed by the key and \(N\ge x+k+y=32\) is necessary.
The separate check \file{audit_direct_ties.py} recomputes all
28 keys using both generators. Their counts and undominated
bounds agree in each case. The additional 11,021,021 profiles
account for the entire difference in the two detailed totals.

The supplement's \file{proof/README.md} describes the replay. Use \file{verify_direct.sh} to repeat individual stages, resuming the prefix computation at class boundaries. The digests identify residual leaf files. The checks use the lines themselves. The separate Lean proof uses verified intervals and the row optimizer of Section~\ref{sq:sec:row}.

\paragraph{What the two products buy.}
Many HH bonds force quadratically many marked bonuses. Few leave isolated sites for reversed insertions. Combining the insertion inequalities removes the run-pair count, and the directed estimate cancels the remaining linear dependence on the larger unit count. This is why a cubic polynomial suffices in the large range. Integer rounding in the middle range is the main obstacle to a shorter proof.

\clearpage\endgroup
\begingroup
\chapter{A 2/3-approximation on the triangular lattice}\label{ch:tr}
\newcommand{\z}{\mathsf{0}}
\newcommand{\sflag}{\mathsf{S}}
\newcommand{\ellf}{\mathsf{L}}
\newcommand{\word}[1]{\mathsf{#1}}
\newcommand{\alphab}{\{\z,\sflag,\ellf\}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\emp}{\varepsilon}
\newcommand{\rev}[1]{#1^{\mathrm{rev}}}
\newcommand{\start}{i_\ast}
\newcommand{\go}[2]{\xrightarrow{#1,#2}}
\newcommand{\st}[1]{\texttt{#1}}
\newcommand{\XX}{\mathcal{X}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\Uconf}{U_{\mathrm{tr}}}
\newcommand{\Ucomp}{U_{\mathrm{co}}}
\newcommand{\cprice}{\delta}
\newcommand{\bb}{\mathcal B}
\newcommand{\nm}[1]{\textnormal{\textsc{#1}}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\dataref}{\href{\hpGit/tree/\hpSnapshot/HP2DTri}{\texttt{HP2DTri} (source \texttt{6376bc05})}}
\section{One folding algorithm with two guarantees}\label{tr:sec:intro}

How much of the optimal score can we recover from a bounded amount of
geometric information? The difficulty is illustrated by a run of polar
residues between two hydrophobic ones. Bringing the two hydrophobic
sites together can earn a contact immediately. But the intervening run
must go somewhere, and routing it through a region needed later may
cost several contacts or even prevent completion of the walk.

Write $x=x_1\cdots x_n$ for the input word and $S$ for the score of the returned fold. We use the triangular steps of Table~\ref{tab:lattices}.

\begin{theorem}\label{tr:thm:main}
There is a deterministic polynomial-time algorithm that, on every finite
HP word $x$, outputs a fold of score $S$ satisfying
\begin{equation}\label{tr:eq:main}
             3S\ \ge\ 2\OPT(x)
       \qquad\text{and}\qquad
             7S\ \ge\ 5\OPT(x)-39 .
\end{equation}
\end{theorem}

The first bound has no additive loss. The second gives a ratio tending
to at least $5/7$ as the optimum grows, and improves the real-valued
lower bound once $\OPT(x)>117$. The distinction between length and
optimum is essential. Appending a long polar tail can increase the
length without creating a single new hydrophobic pair.

\lead{Prior work}
Hart and Istrail \cite{hart} introduced performance guarantees for HP
folding on the square and cubic lattices. On those lattices the parity
of the chain index restricts which pairs can meet. The triangular lattice
has no such obstruction. Agarwala et al.\ \cite[Corollary~2.4]{conference}
obtained $6/11$ by improved arrow folding for large numbers of
hydrophobic residues.
We use their idea of counting unavailable contacts near letter
changes, keeping the contributions at both ends. Islam and Rahman
\cite{IR} studied an expected approximation ratio under probabilistic
assumptions. Our inequalities hold separately for each input.

A local construction therefore has to cope with words chosen
adversarially. In particular, reducing each long polar run to two
letters is useful only if one can later restore \emph{all} the runs
simultaneously. The geometry of this extension will be our starting
point for the algorithm.

\lead{The strategy}
We keep two different kinds of information about the past. For safety we may
declare more sites occupied than the walk has used. For scoring we may
remember fewer hydrophobic sites than it has placed. Both errors are
harmless in these directions. This asymmetry makes it possible to forget
almost all the geometry. The remaining state follows the last hydrophobic
site, which can move between rows. A path in the resulting graph specifies
a walk and a lower bound on its score.

The graph solves a construction problem. The proof must also solve a
comparison problem over \emph{all} strings. We bound the optimum by an
expression whose increment on prepending a gap depends on a single bit
of the suffix. We then propagate vectors of lower bounds on the excess
of graph credit over this expression. A finite collection of vectors
closed under the three prepending operations proves the second inequality
in \eqref{tr:eq:main}. It also proves the first for 73 or more hydrophobic
residues.

For the remaining lengths we need to recover losses of just a few
contacts. A common lower bound can be too weak for a family even though
each word in it has a good fold. We retain the construction history of
each family, expose a prefix when necessary, and use exact prefix
credits to test whole subfamilies. Only $41\,754$ individual comparisons
remain. A geometric bound that counts the space required by polar sites,
reversal of the chain, and a small collection of additional walks finish
the proof.

\lead{Reading the proof}
\Cref{tr:sec:upper} derives the comparison quantity.
\Cref{tr:sec:route,tr:sec:graph} construct the folds and specify the algorithm.
\Cref{tr:sec:rate} proves the all-length estimate.
\Cref{tr:sec:components,tr:sec:short} remove the additive loss.
We state the finite computations separately, give generation and
checking procedures in \cref{tr:sec:reproduce}, and explain the scope of
the formal verification in \cref{tr:sec:lean}.

\section{A bound that can be read one gap at a time}\label{tr:sec:upper}

In integer coordinates the six unit directions, in cyclic order, are
\[
 (D_0,\ldots,D_5)=
 \big((1,0),(1,1),(0,1),(-1,0),(-1,-1),(0,-1)\big).
\]
Thus $p\sim q$ means that $q-p$ belongs to this list. For an equilateral
drawing, send $(x,y)$ to $(x-y/2,\sqrt{3}\,y/2)$.
An elementary triangle has three mutually adjacent sites.

A word with $h<2$ letters $\HH$ has optimum zero and is folded straight.
For $h\ge2$ put $N=h-1$ and uniquely write
\[
 x=\PP^{\lambda}\HH\PP^{n_1}\HH\cdots\PP^{n_N}\HH\PP^{\rho}.
\]
Its \emph{gap word} $w$ has $N$ flags in $\alphab$, denoting respectively
$n_i=0$, $n_i=1$, and $n_i\ge2$. We keep the actual integers for
constructing the output. For instance, the word
$\word{PHH\,PH\,PPPH\,HP}$, with spaces for readability, has gap
word $\word{0SL0}$ and tails of length one.
Use the following statistics of $w$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$Z,\ R$ & number of zeros, number of maximal nonempty runs of zeros\\
$g,\ L$ & number of positive gaps $N-Z$, number of long gaps\\
$a,\ b$ & indicators that the first and last gaps, respectively, are positive\\
$B$ & $4N-R-L$\\
\bottomrule
\end{tabular}
\end{center}
When $N=1$ both end indicators refer to the same gap. If the set of
$\HH$ sites induces $E$ edges, the score is $E-Z$, since exactly $Z$
of those edges are chain edges. Removing the two polar tails from
any fold leaves the score unchanged. We can therefore use the trimmed
chain for upper bounds. We must still construct both tails in the output.

\begin{lemma}[Triangle count]\label[lemma]{tr:lem:conflict}
Every fold of score $T$ satisfies
\begin{equation}\label{tr:eq:bound}
                      2T\le B+7-a-b .
\end{equation}
\end{lemma}
\begin{proof}
Apply the first row of~\eqref{eq:commonprice} to the trimmed chain. Its number of long gaps is $L$. Let $r$ count runs of positive flags. These alternate with the $R$ runs of zeros, so $r=R+a+b-1$, also when all flags are zero or all are positive. Discarding the nonnegative local losses gives
\[
 2T\le4h+2-r-L=4N-R-L+7-a-b .\qedhere
\]
\end{proof}

Why use the zero runs when the cost in Chapter~\ref{ch:common} counts positive ones? Each long gap costs one unit in $B$ and each run of zeros costs just one, irrespective of length. We can charge a run at its rightmost zero. Put $B(\emp)=b(\emp)=0$ for the empty word
and define
\[
 p(t)=
 \begin{cases}
 1 & t=\emp\text{ or }t\text{ begins with a positive flag},\\
 0 & \text{otherwise}.
 \end{cases}
\]
For a flag $k$ and suffix $t$ we obtain the exact increment
\begin{equation}\label{tr:eq:cost}
 B(kt)-B(t)=c(k,p(t)),\qquad
 c(k,p)=4-\ind{k=\ellf}-p\ind{k=\z}.
\end{equation}
Here brackets denote indicators. Also $R+L\le Z+L\le N$, so $B\ge3N$.
These two properties will allow us to pay for the whole word using
only local inequalities.

\section{One geometric plan for many strings}\label{tr:sec:route}

To obtain a lower bound it is enough to construct one
\emph{plan} for each gap word. Replace every long gap by exactly two
polar sites, remove the tails, and draw this representative chain. A
plan specifies this walk together with enough space to expand every
long gap and attach both tails. The hydrophobic sites will never move
during expansion. In particular the score of the plan is the same
for every choice of lengths consistent with its flags.

\subsection{Reserving space for a long gap}

Let $A,B'$ be the two adjacent polar sites of a representative long
gap, in chain order. For a chosen direction $d=D_i$, let
$Q^+=\{Q+jd:j\ge0\}$. The reservation consists of $A^+\cup(B')^+$
and, in the parallel case below, a third ray.

\begin{lemma}[Gap expansion]\label[lemma]{tr:lem:expand}
For each $m\ge2$ the reservation contains a simple path of exactly
$m$ sites from $A$ to $B'$, endpoints included.
\end{lemma}
\begin{proof}
Suppose first that the two lines parallel to $d$ are distinct.
For $m=2s$, use the first $s$ sites of $A^+$ in increasing order
of the ray parameter followed by the first $s$ sites of $(B')^+$ in
decreasing order. The middle edge is a translate of the base edge.
For $m=2s+1$, use one more site on the first ray if $A+d\sim B'$,
and on the second otherwise. Exactly one of
\[
                    A+d\sim B',\qquad A\sim B'+d
\]
holds. Indeed, the step $B'-A$ makes an angle of either $60^\circ$ or
$120^\circ$ with $d$. Respectively its difference from $d$ or its sum
with $d$ is a unit step. The rays are disjoint, so the path is simple.

If the base edge is parallel to $d$, order its ends as $U,V$ with
$V=U+d$. Set $C=V+D_{i-2}$, taking indices modulo six. Then $C$ is
adjacent to $V$ and to $U$ since $D_i+D_{i-2}=D_{i-1}$. Reserve $C^+$
as well. For two sites use $U,V$. For $m\ge3$ start at $U$ and use
the first construction for $m-1$ sites from $C$ to $V$. Neither ray
in this construction contains $U$. Reverse the path if $A=V$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.91\linewidth]{figures/routes.pdf}
\caption{A long gap uses the solid path. The arrows indicate the common
ray direction. In the parallel case the dashed edge joins the original
base sites. Starting with $U,C$ permits a return along the ray from $V$.}
\label{tr:fig:rays}
\end{figure}

\subsection{Checking a whole plan}\label{tr:sec:plan}
Assign a singleton reservation to each $\HH$ and to each polar site in
a one-site gap. Assign the reservation of \cref{tr:lem:expand} to each long
gap. At each end choose a ray from the endpoint $\HH$, excluding its
base site. Require the reservations of these different objects to be
pairwise disjoint. Rays \emph{within} one long gap can overlap.

\begin{lemma}\label[lemma]{tr:lem:plan}
A unit-step representative walk satisfying these tests gives a valid
fold for arbitrary compatible gap lengths and tails, with the same score.
The tests are finite.
\end{lemma}
\begin{proof}
Use \cref{tr:lem:expand} separately in each long gap. Its two endpoints
are unchanged, so both chain edges to the flanking $\HH$ sites remain
valid. Use the required number of sites of each tail ray, traversing
the first tail inward. Disjointness proves self-avoidance. Both the
hydrophobic adjacency graph and the number $Z$ are unchanged.

For finiteness, start the representative walk at the origin and let $M$
be its number of sites plus one. All singleton sites and ray bases have
both coordinates bounded in absolute value by $M$, including the extra
corners and the first sites of the tail rays. A ray reaching a singleton
does so by parameter $2M$. For two nonparallel directions the determinant
is $\pm1$. Solving the two linear equations for a meeting point gives
parameters of absolute value at most $4M$, since each coordinate of the
difference of the bases is bounded by $2M$. If parallel rays intersect,
one contains the other's base, at parameter at most $2M$. Thus testing
parameters $0$ through $4M$ inclusive suffices.
\end{proof}

This construction handles the quantifiers on polar lengths. Even when
the proof below singles out one word of flags, that word can represent
infinitely many different input strings.

\section{A graph of realizable folds}\label{tr:sec:graph}

We now impose a particular discipline on the reservations. The walk
advances across columns, but it may double back within a narrow window.
All long-gap rays point in direction $D_2$ or $D_5$, so they stay in
one column each. We call them vertical in the integer coordinates.
The first tail extends to the left in direction $D_3$ and the last
to the right in direction $D_0$.

\subsection{The state}

Use coordinates relative to the current $\HH$ site $O=(0,0)$. The
\emph{frontier} is the rightmost column of any site used or reserved
so far, including the first tail but excluding the future last tail.
Call its relative coordinate $r$ and require $0\le r\le2$.
The state consists of $r$ and two masks.
\begin{enumerate}
\item The \emph{occupancy mask} stores 15 bits, in columns $r-2,r-1,r$
and row labels $\lambda_0(y)=\max(-2,\min(2,y))$. A set bit blocks
every site with that column and label. Thus a bit at label $2$ blocks
the whole half-line $y\ge2$. All columns to the left of $r-2$ are
blocked, and all columns to the right of $r$ are free.
\item The \emph{hydrophobic mask} $K$ stores exact sites in columns
$r-3,\ldots,r$ and rows $-2,\ldots,2$. Here a bit in row $2$ means
just one site. The extra column can earn contacts across the left
boundary of the occupancy mask.
\end{enumerate}
The invariant is that every used or reserved site is blocked, and
every member of $K$ is a real $\HH$ site, with $O\in K$.
Initially $r=0$, $K=\{O\}$, and the occupancy bits are
$(-2,0),(-1,0),(0,0)$. These bits and the blocked half-plane protect
the entire first tail ray, independently of the length of that tail.

For example, a bit at $(-1,2)$ in the occupancy mask might stand for
a single polar site at height two or for an entire ray starting at that
height. Future moves must avoid both possibilities. The same bit in
$K$ would certify a hydrophobic site at height two, so a future move
could count a contact with that specific site.

\subsection{Transitions and credits}\label{tr:sec:moves}

For a flag $\z,\sflag,\ellf$, enumerate all sequences of one, two,
or three unit steps, respectively, from $O$ to a proposed next $\HH$
site $q$. For $\sflag$ reserve the intermediate site. For $\ellf$ use
the two intermediate sites as the bases of \cref{tr:lem:expand}, trying
both vertical directions. Let $P'$ denote the new polar reservation,
empty for $\z$. Keep the move precisely when the following tests pass.
\begin{enumerate}
\item $q\ne O$, $|q_y|\le1$, and $q\notin P'$.
\item No site of $P'\cup\{q\}$ is blocked.
\item If $f$ is the maximum of $r$ and the column coordinates in
$P'\cup\{q\}$, then $q_x\ge f-2$.
\end{enumerate}
These tests only use the state. The polar bases are at most two steps
from $O$. The extra corner for vertical rays is horizontally adjacent
to a base, on the right for $D_2$ and on the left for $D_5$.
One can mark the labels of each ray by following it until it leaves
$[-2,2]$ in the row coordinate. The horizontal test uses just the
columns of $q$ and the bases, including any extra corner.

Set $r'=f-q_x$. First mark the labels of $P'\cup\{q\}$ in the
\emph{old} coordinates, allowing temporary columns to the right.
Adjoin the entire sets represented by these labels to the old
blocked set. Translate this union by $-q$ and block the entire
half-plane to the left of $r'-2$. In each of the three retained
columns mark every label met by the translated union. Also
mark all labels between the lowest and highest marked labels of that
column, leaving an empty column empty.

For example, when $q_y=1$
the old upper half-line becomes $y\ge1$, so \emph{both} labels 1 and
2 have to be marked. The new hydrophobic mask is
\begin{equation}\label{tr:eq:update}
 K'=\big((K\cup\{q\})-q\big)\cap
 \big([r'-3,r']\times[-2,2]\big).
\end{equation}
For this mask there is no rounding or filling. Give the move credit
\begin{equation}\label{tr:eq:credit}
          v=|\{z\in K:z\sim q\}|-\ind{k=\z}.
\end{equation}

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/window.pdf}
\caption{The masks in integer coordinates. Start at $(0,0)$, put the
first two polar sites at $(0,1),(1,1)$ with upward rays, and place
$\HH_2$ at $(1,0)$. Then take a zero gap to $(2,1)$. Pale cells are
blocked and the gray column belongs to the blocked half-plane. Dots
are free. Numbered sites are exact hydrophobic positions. The axes
recenter on each new $\HH$. The second move earns zero because its
only remembered neighbor is its chain predecessor.}
\label{tr:fig:window}
\end{figure}

Finally, declare a state terminal if $(1,0)$ and $(2,0)$ are free.

\pagebreak
\begin{lemma}[Geometric realization]\label[lemma]{tr:lem:realize}
Each path from the initial state to a terminal state reading $w$
gives a plan for $w$. Its score is at least the sum of the credits.
\end{lemma}
\begin{proof}
The invariant holds initially. By the second move test the new
reservations avoid every earlier one, and the first test separates
the new $\HH$ from its own polar sites. The third test and the
definition of $f$ give $0\le r'\le2$. The absolute frontier never
retreats, so every column previously blocked by the left cutoff
remains blocked. Translation followed by rounding and filling can
only enlarge the set that must be blocked. No actual site or
reservation can be to the right of the new frontier. Equation
\eqref{tr:eq:update} only discards old information and adds the new
$\HH$ at the origin. This proves the invariant by induction.

For a zero gap the old origin is a remembered neighbor of $q$, so
the subtraction in \eqref{tr:eq:credit} is possible and removes precisely
the covalent edge. All other credited pairs are contacts, counted
only upon placing their later endpoint. An unremembered $\HH$ can
only increase the true score relative to the credit. At a terminal
state the first two positions of the last tail are free, and all
subsequent ones lie beyond the frontier. Apply \cref{tr:lem:plan}.
\end{proof}

\subsection{Compression without losing the ability to continue}

Explore all states reachable from the initial state. Separate terminal
from nonterminal states. For each state, flag $k$ and class $j$,
record the largest credit of a $k$-move into $j$ or $-\infty$ if none
exists. Call this value an \emph{offer}.

Split each class by its full list of offers. Recompute offers and
repeat until no class splits. This terminates since each strict
refinement increases the number of classes in a finite graph.

Write $i\go{k}{v}j$ for a finite offer in the stable partition and
$\start$ for the initial class. Store one witnessing move for every
offer \emph{at each physical state} in its source class.
This last requirement matters. For example, two moves into the same class
may end in different physical states. It must be possible to continue
from either of them. Otherwise the optimal continuation computed
backwards could be unavailable during reconstruction.

\begin{lemma}\label[lemma]{tr:lem:lift}
From any physical state in a class $i$, every path starting at $i$
can be lifted with exactly the specified credits. A terminal class
path lifts to a terminal physical path.
\end{lemma}
\begin{proof}
Use a witnessing move at the current physical state, obtaining a
member of the specified target class. Iterate. Terminal status was
constant on every class of the initial partition and remains so.
\end{proof}

\begin{computation}[Graph]\label[computation]{tr:chk:graph}
There are $207\,909$ reachable states and $4\,779\,769$ physical edges.
The stable graph has $7\,227$ classes and $247\,036$ finite offers.
The terminal status and list of offers agree for all members of each
class.
\end{computation}
For the proof it suffices to have verified witnesses for a graph with
enough good paths. We will never need an assertion that every possible
fold is expressible in the graph.

\subsection{Choosing a path and returning a fold}\label{tr:sec:solver}

Let $G_i(w)$ be the maximum credit of a path from class $i$ to a terminal
class reading $w$. Use $-\infty$ for an empty maximum, with addition of
a finite number leaving $-\infty$ unchanged. The recursion is
\begin{equation}\label{tr:eq:bellman}
 G_i(\emp)=\begin{cases}0&i\text{ terminal},\\-\infty&\text{otherwise},\end{cases}
 \qquad
 G_i(kt)=\max_{i\go{k}{v}j}\{v+G_j(t)\}.
\end{equation}
This is the usual path calculation for a weighted automaton over the
max-plus semiring \cite{Mohri}. It follows directly by separating the
first edge. A backward scan computes the values. A forward scan
follows maximizing choices and lifts them by \cref{tr:lem:lift}.
\Cref{tr:sec:rate} will show that $G_{\start}(w)$ is always finite.

Maximizing the credit and maximizing the score are different tasks.
The graph may forget an adjacency that will be visible in the final
coordinates. Also, the window constrains how the chain can turn.
We exploit two more opportunities to find a good fold.
First, run the same calculation on $\rev w$, reversing the gap lengths
and exchanging the tails. Reversing the resulting walk gives a fold
of the original word of identical score, since adjacency and
nonconsecutiveness are invariant under reversal.
Second, consult a fixed catalogue of plans for some words of at most
25 gaps. These plans may use all six ray directions. They obey
\cref{tr:lem:plan} without the window restrictions.

\begin{computation}[Additional plans]\label[computation]{tr:chk:catalogue}
The catalogue contains 519 representative walks. Each passes the
tests in \cref{tr:sec:plan}. With reversals there are $1\,008$ distinct
flag words of lengths 7 through 25. The score attached to each is
its number of induced hydrophobic edges minus $Z$.
\end{computation}

\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/comparison.pdf}
\caption{Two folds for $\word{LLLLLSS}$ with two polar sites in each
long gap and no tails. The solid line follows the chain. Numbered
disks are hydrophobic, open circles polar, and dashed edges contacts.
The additional plan earns two more contacts. Each drawing extends to
all compatible gap and tail lengths.}
\label{tr:fig:example}
\end{figure}

\lead{Output rule}
For $h\ge2$ construct the forward graph fold, the reversed graph fold,
and the catalogue fold if present. Return a candidate of largest
actual score, resolving ties in that order. One can fix arbitrary
orders on states and moves for the graph ties. If $C(w)$ is the
catalogue score or $-\infty$ when absent, the output satisfies
\begin{equation}\label{tr:eq:dom}
 S\ge \max\big\{G_{\start}(w), G_{\start}(\rev w), C(w)\big\}.
\end{equation}
The proof uses only \eqref{tr:eq:dom} from the output rule. \Cref{tr:fig:solverfolds} shows three examples.

\pagebreak[3]
\begin{figure}[p]
\centering
\includegraphics[width=.99\linewidth]{figures/folds.pdf}
\caption{Three solver outputs. In A all twelve $\word{HPH}$ triples
form triangles, and eight more contacts join letters farther apart along
the chain. In B the solid edge between $\HH_3$ and $\HH_4$ is a chain
edge, so it earns no contact. In C the gaps after $\HH_2$, $\HH_{11}$
and $\HH_{15}$ contain twelve extra $\PP$ sites in total. All eighteen
$\HH$ sites stay fixed. In both B and C the reverse fold scores 28,
one more than the forward fold.}
\label{tr:fig:solverfolds}
\end{figure}

\lead{Running time}
The graph and catalogue are independent of $x$. Each orientation
uses $O(N)$ stages, each scanning at most the fixed graph. Reconstruction
and expansion take $O(n)$ steps on a word RAM. Scores and coordinates
use $O(\log(n+2))$ bits. Even inspecting all pairs to evaluate each
candidate gives polynomial time. Alternatively, sort the hydrophobic
coordinates and their six translates by the two integer coordinates,
each in $[-n-1,n+1]$ when anchored at the first $\HH$. Two stable
counting sorts suffice. Count matches of sites with translates, divide
by two, and subtract $Z$. This gives linear word-RAM time with a large
constant. The theorem requires only the polynomial bound, including
the time to write the fold. No certificate search depends on the
input to be folded.

The backward table need not be kept in full. Divide the flag word into
blocks of length $\lceil\sqrt{N}\rceil$, allowing a shorter last block.
Save the suffix values at the right boundary of each block. During
reconstruction, recompute the choices for just the current block
from its saved values and discard them after traversing it. Each
stage is computed at most twice. This reduces the working storage
for the graph calculation to $O(|I|\sqrt{N})$ words, where $I$ is
the class set. The input and the fold themselves take $O(n)$ words.

\section{The 5/7 bound with an additive loss}\label{tr:sec:rate}

The upper and lower bounds now have compatible recursions.
\Cref{tr:eq:cost} charges a cost for prepending one flag.
\Cref{tr:eq:bellman} gives a choice of moves that earn credit for that
same flag. The problem is that the best choice depends on the entire
suffix. We keep lower bounds on the score attainable from
\emph{each} starting class. An edge into an inconvenient class may
earn a high immediate credit but leave too little credit available later.

\subsection{Profiles and transfers}

Let $I$ be the set of classes. A \emph{profile} consists of a tag
$p\in\{0,1\}$ and a vector $V\in(\mathbb Z\cup\{-\infty\})^I$.
A finite entry is a claim. A missing entry $-\infty$ makes no claim,
even about feasibility. We order vectors coordinatewise, with
$-\infty$ least. Comparisons of profiles always require equal tags.
Let $V^0$ be zero on terminal classes and $-\infty$ elsewhere. Its
tag is one.

Here is a common rule for both parts of the proof. Let $D$ be an
integer-valued function on gap words with $D(\emp)=0$, and let
$\alpha$ be a positive integer. Say that $(p,V)$ is valid for $t$ if
\begin{equation}\label{tr:eq:valid}
 p=p(t),\qquad V_i\le \alpha G_i(t)-D(t)\quad(i\in I).
\end{equation}
For a flag $k$, a vector $V$, and a fee $e$, write
\begin{equation}\label{tr:eq:transfer}
  \mathcal T_{\alpha,k,e}(V)_i
   =\max_{i\go{k}{v}j,\ V_j>-\infty}
             \big(\alpha v+V_j-e\big).
\end{equation}
The tag of the result is $\ind{k\ne\z}$.

\begin{lemma}[Transfer]\label[lemma]{tr:lem:transfer}
Suppose $V$ is valid for a suffix $t$ and $e=D(kt)-D(t)$. Any vector
$W\le\mathcal T_{\alpha,k,e}(V)$ with the new tag is valid for $kt$.
The assertion holds simultaneously for a family of suffixes if $V$
is valid for each of them and the fee is common to the family.
\end{lemma}
\begin{proof}
For any finite $W_i$, choose an edge witnessing \eqref{tr:eq:transfer}.
Its target $j$ has a finite claim and hence a terminal continuation
on $t$. By \eqref{tr:eq:valid} and \eqref{tr:eq:bellman},
\[
 W_i\le\alpha v+V_j-e
     \le\alpha(v+G_j(t))-D(kt)
     \le\alpha G_i(kt)-D(kt).
\]
The same edge works for each suffix in the family. Its continuation
can depend on the suffix. Different starting classes may use different
edges, because only one starting class is needed for a particular walk.
\end{proof}

\subsection{A finite invariant}\label{tr:sec:invariant}
To get a ratio $5/7$ against an upper bound of about $B/2$, the
quantity to control is $14G_i-5B$. Thus take $\alpha=14$, $D=5B$.
The fee $5c(k,p)$ is determined by $k$ and the tag of the old profile.
For instance, a long gap costs 15. A move of credit one falls short
by one unit and must draw on its continuation. A move of credit two
leaves 13 units to spare. The invariant below bounds how much can
be lost over an arbitrary sequence of moves chosen with this information.

\begin{computation}[Certificate A]\label[computation]{tr:chk:rate}
A collection $\mathcal A$ of $4\,442$ profiles has these properties.
\begin{enumerate}
\item It contains $(1,V^0)$.
\item Every $(p,V)\in\mathcal A$ satisfies $V_{\start}\ge-43$.
\item For every $(p,V)\in\mathcal A$ and $k\in\alphab$, some
$(\ind{k\ne\z},W)\in\mathcal A$ satisfies
\begin{equation}\label{tr:eq:A}
                  W\le\mathcal T_{14,k,5c(k,p)}(V).
\end{equation}
\end{enumerate}
There are $13\,326$ transfer tests. Each tests all finite entries of
one target vector against the corresponding maxima.
\end{computation}

A weaker vector can stand for more words. For example, if a candidate
transfer produces $(5,2,-\infty)$ on three coordinates and a stored
vector has $(4,2,-\infty)$ there, the latter suffices on those
coordinates. If the comparison holds everywhere and the tags agree,
one may reuse the stored vector. The danger is losing too much at
$\start$. The second test in \cref{tr:chk:rate} measures the worst loss
after all such identifications. \Cref{tr:sec:reproduce} specifies how
to reconstruct the collection.

\begin{proposition}\label[proposition]{tr:prop:rate}
For every gap word $w$, the forward graph has a terminal path and
\begin{equation}\label{tr:eq:Aresult}
                  14G_{\start}(w)\ge 5B(w)-43 .
\end{equation}
\end{proposition}
\begin{proof}
The empty word has the valid profile $(1,V^0)$. Reading $w$ from
right to left, at each step choose the target profile in
\cref{tr:chk:rate}. By \cref{tr:lem:transfer} it is valid for the new
suffix. At the end the claim at $\start$ is finite and at least
$-43$, giving both conclusions.
\end{proof}

\begin{corollary}\label[corollary]{tr:cor:large}
The algorithm satisfies $7S\ge 5\OPT-39$ on every input and
$3S\ge2\OPT$ when $N\ge72$.
\end{corollary}
\begin{proof}
The straight-line cases are immediate. For the rest, combine
\eqref{tr:eq:dom}, \eqref{tr:eq:Aresult}, and \eqref{tr:eq:bound} to get
\[
 14S\ge 5B-43
      \ge 10\OPT-78+5(a+b)
      \ge 10\OPT-78 .
\]
For the ratio $2/3$, the same estimate gives
\begin{equation}\label{tr:eq:cut}
 14(3S-B)\ge B-129\ge3N-129 .
\end{equation}
At $N=72$ the last expression is 87, strictly greater than $14\cdot6$.
Integrality now gives $3S-B\ge7$ for all $N\ge72$.
Apply \cref{tr:lem:conflict}.
\end{proof}

The strict inequality in this rounding step saves several lengths.
At $N=71$ the last expression in \eqref{tr:eq:cut} is exactly 84.
That calculation alone would permit $3S-B=6$, one short of what is
needed when both end gaps are zero.

\section{The space required by polar sites}\label{tr:sec:components}

Consider the opening word $\mathtt{HHPHPHH}$ with flags $\word{0SS0}$. Here $N=4$, $R=2$ and $L=a=b=0$. The triangle count permits $\lfloor21/2\rfloor=10$ contacts. The five H sites span at most seven edges, and two of these are chain edges, giving the sharp bound five. We now generalize the projection count in Proposition~\ref{prop:seven} and combine it with the exterior estimate of Lemma~\ref{lem:outer}.

The two restrictions pull in opposite directions. Many hydrophobic
contacts require a small edge boundary. Many intervening polar
residues require a large set of distinct sites on that boundary.
We turn both restrictions into lower bounds on the same quantity,
then optimize over the unknown sizes of the connected components.

For a nonempty set $A$ of $t$ sites inducing $e$ lattice edges, let
$u(A)=3t-e$. It equals half the number of lattice edges with just one
endpoint in $A$. Define
\[
      d(t)=\left\lceil\sqrt{12t-3}\right\rceil,\qquad
      j(t)=\min\{3,\,2t-d(t)\}.
\]
We use two facts about $u$. The first is the triangular-lattice case
of Harborth's contact bound for equal disks \cite{Harborth}. We give
a short line-counting proof to make the constants explicit.

\pagebreak
\begin{lemma}[Lines]\label[lemma]{tr:lem:lines}
Every nonempty set of $t$ sites satisfies $u\ge d(t)$.
\end{lemma}
\begin{proof}
Count the distinct values of $x,y,x-y$ on the set. We may take these
counts to be $a_1\le a_2\le a_3$, respectively. Swapping the coordinates
and sending $(x,y)$ to $(x,x-y)$ preserve the lattice and generate all
permutations of the three projections up to signs. In any one direction
a line containing $s>0$ sites contributes at most $s-1$ edges. Summing
over the three directions gives $u\ge a_1+a_2+a_3$.

Form the rectangular array of the $a_1a_2$ possible pairs $(x,y)$,
with $x$ increasing down the rows and $y$ decreasing along each row.
Take the first row followed by the rest of the last column. Remove
this path and repeat in the remaining rectangle. The path lengths
are $a_1+a_2-1-2i$ for $0\le i<a_1$. Along each path $x-y$ strictly
increases, so at most $a_3$ entries can belong to our set.

If $m=a_1+a_2-a_3>0$, then $m\le a_1$. The sum of the positive
terms in $m-1,m-3,\ldots$ is $\lfloor m^2/4\rfloor$. Consequently
$t\le a_1a_2-\lfloor m^2/4\rfloor$. Now
\[
 (a_1+a_2+a_3)^2-12a_1a_2+3m^2
 =2\big((a_1-a_2)^2+(a_2-a_3)^2+(a_3-a_1)^2\big).
\]
Since $4\lfloor m^2/4\rfloor\ge m^2-1$, we obtain
$12t\le(a_1+a_2+a_3)^2+3$. If $m\le0$, the sum of the three counts
is at least $2(a_1+a_2)$, so $t\le a_1a_2$ already suffices.
The result follows since $u$ is an integer.
\end{proof}

\begin{lemma}[Exterior sites]\label[lemma]{tr:lem:outside}
If $A$ is connected, at most $u(A)+3$ distinct sites outside $A$
are adjacent to it, including sites in holes.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:outer} with $n=|A|$. Since $z\le p$,
its estimate is at most $3|A|+3-e=u(A)+3$.
\end{proof}

\subsection{Combining the bounds}

Exactly $P=g+L$ distinct polar sites on the trimmed chain have a
hydrophobic chain neighbor. A singleton gap supplies one, a long gap
two. Partition the hydrophobic set into connected components of its
induced lattice graph, \emph{including} covalent edges. Write their
sizes and deficits as $t_i,u_i$. Assign each of the $P$ polar sites
to one component containing a chain neighbor. If $p_i$ sites are
assigned to component $i$, then
\[
      p_i\le u_i+3,\qquad p_i\le2t_i,\qquad u_i\ge d(t_i).
\]
The first inequality is \cref{tr:lem:outside}. For the second, charge
each assigned site to one incident chain edge. A hydrophobic letter
has at most two such edges. Thus $p_i-u_i\le j(t_i)$, even when
$j(t_i)$ is negative.

\begin{proposition}[Component bound]\label[proposition]{tr:prop:component}
Set
\begin{align}
 D_\ast(h,P)
   &=\min_{\substack{\sum_i t_i=h\\t_i\ge1}}
     \max\left\{\sum_i d(t_i),\; P-\sum_i j(t_i)\right\},\label{tr:eq:partition}\\
 \Ucomp(w)&=3h-Z-D_\ast(h,P),\qquad
 \Uconf(w)=\left\lfloor\frac{B+7-a-b}{2}\right\rfloor .\label{tr:eq:upper}
\end{align}
Then every compatible input satisfies
$\OPT\le U(w):=\min\{\Uconf(w),\Ucomp(w)\}$.
\end{proposition}
\begin{proof}
For the actual component sizes each argument of the maximum in
\eqref{tr:eq:partition} is at most $\sum_i u_i$. The score is
$3h-Z-\sum_i u_i$, giving the component bound. The other bound follows
from \cref{tr:lem:conflict}.
\end{proof}

We evaluate \eqref{tr:eq:partition} only when $h\le35$. For completeness,
let $A(s,r)$ be the minimum sum of $d$ over partitions of $s$ with
sum of $j(t_i)$ equal to $r$. Start with $A(0,0)=0$ and all other
entries infinite. Appending a last part gives
\[
 A(s,r)=\min_{1\le t\le s}\big\{A(s-t,r-j(t))+d(t)\big\},\qquad
 D_\ast(h,P)=\min_r\max\{A(h,r),P-r\}.
\]
It is enough to store finite entries. For fixed $r$ increasing the sum
of $d$ cannot decrease the maximum, which explains the minimization
inside the recurrence.

\begin{example}\label[example]{tr:ex:port}
Take $w=\z\z\ellf^9$. There are 12 hydrophobic sites, two covalent
hydrophobic edges and 18 polar sites requiring a place next to an
$\HH$. The triangle count gives 20, and the line bound on all 12 sites
alone gives $36-2-12=22$. A connected set needs $u\ge18-3=15$.
A disconnected set also needs at least 15. Indeed,
$\sum_i\sqrt{12t_i-3}$ for a partition into at least two parts is
minimized at $1+11$ by concavity and the fact that merging two parts
decreases the sum. This gives $3+\sqrt{129}>14$ before rounding.
The one-part choice attains 15 in \eqref{tr:eq:partition}, so $U=19$.
The forward graph earns 13, enough since $39\ge38$. With the triangle
bound alone it would have needed 14.
\end{example}

\section{The 2/3 guarantee for every word}\label{tr:sec:short}

We must still prove $3S\ge2\OPT$ for $1\le N\le71$. There are more
than $10^{33}$ gap words of length 71 alone. To handle these words,
we first change the potential so that its target is exactly the desired
inequality. We then keep enough information about each grouping of
words to undo it selectively.

\subsection{A partition by suffix length}

Use \cref{tr:lem:transfer} with $\alpha=3$ and $D(t)=B(t)-b(t)$. The
right endpoint is determined as soon as the first flag is prepended
to the empty word. Thereafter it never changes. Consequently the fee
for a letter $k$ prepended to a suffix in a node $Y$ is
\begin{equation}\label{tr:eq:fee}
 e(k,Y)=c(k,p_Y)-\ind{|Y|=0\ \text{and}\ k\ne\z}.
\end{equation}
Here $|Y|$ denotes the common length of the words at $Y$, and $p_Y$
is their tag.

Layer zero has a single node with profile $(1,V^0)$ and family
$\{\emp\}$. For $m=1,\ldots,71$, each node $X$ in layer $m$ has a
profile $(p_X,V(X))$ and a nonempty list of links $(k,Y)$ to nodes
in layer $m-1$. Define its family by
\[
       \FF(X)=\bigcup_{(k,Y)\text{ at }X}
                   \{kt:t\in\FF(Y)\}.
\]
We require each pair $(k,Y)$ to occur at exactly one $X$ in layer $m$,
and there only once. For each link require
\begin{equation}\label{tr:eq:B}
      p_X=\ind{k\ne\z},\qquad
      V(X)\le\mathcal T_{3,k,e(k,Y)}(V(Y)).
\end{equation}

\begin{lemma}\label[lemma]{tr:lem:partition}
If these tests pass, the families in a layer partition all gap words
of that length. For each $t\in\FF(X)$ and class $i$,
\begin{equation}\label{tr:eq:scoreB}
               3G_i(t)\ge V_i(X)+B(t)-b(t).
\end{equation}
\end{lemma}
\begin{proof}
Every nonempty word has a unique first flag and shorter suffix. By
induction that suffix has a unique node. The requirement on pairs
then gives exactly one parent. The empty profile gives the base case
of the inequality and \cref{tr:lem:transfer} gives the step for each link.
\end{proof}

For example, the first two layers contain three and nine nodes.
At length three, $\word{L00},\word{L0S},\word{L0L}$ belong to the
same node, with three links labelled $\ellf$. Those links remember
which two-flag families were joined. The graph credits from $\start$
for these three words are $3,4,4$. A common lower bound need not give
the best estimate for each of them.

For a nonempty word at $X$ the tag $p_X$ is its left endpoint
indicator $a$. By \eqref{tr:eq:scoreB} the single test
\begin{equation}\label{tr:eq:root}
                         V_{\start}(X)+p_X\ge7
\end{equation}
certifies the whole family. Indeed, $3G_{\start}(t)\ge
B(t)+7-a(t)-b(t)\ge2\OPT$ for every input represented there.

\begin{computation}[Certificate B, layers]\label[computation]{tr:chk:layers}
The 71 nonempty layers have $138\,580$ nodes and $407\,055$ links.
The partition tests and \eqref{tr:eq:B} hold. Every node at lengths
35 through 71 passes \eqref{tr:eq:root}. At the shorter lengths precisely
$4\,762$ nodes fail this sufficient test.
\end{computation}

\subsection{When a common estimate fails}

Suppose a root $X_0$ fails \eqref{tr:eq:root}. Instead of seeking a
better profile for the whole family, expose the beginning of the word.
A subproblem has the form
\[
                   u\,\FF(X)=\{ut:t\in\FF(X)\}.
\]
Here $u$ is an exposed prefix, and $X$ holds all suffixes still
possible in this subproblem. Maintain
\[
 F_i(u)=3\max\{\text{credit of a path from }\start\text{ to }i
                                      \text{ reading }u\}.
\]
The path need not be terminal. Initially $F_{\start}(\emp)=0$ and
all other entries are $-\infty$. The forward recurrence is
\begin{equation}\label{tr:eq:forward}
              F_j(uk)=\max_{i\go{k}{v}j}\{F_i(u)+3v\}.
\end{equation}
Set $T_0=7-p_{X_0}$. Each time we follow a link $(k,Y)$ out of $X$,
replace $(u,X,T)$ by $(uk,Y,T+e(k,Y))$.

\begin{lemma}[Joining a prefix to a family]\label[lemma]{tr:lem:join}
If, for some class $i$, both entries are finite and
\begin{equation}\label{tr:eq:join}
                         F_i(u)+V_i(X)\ge T,
\end{equation}
then the forward graph alone certifies $3S\ge2\OPT$ throughout
$u\,\FF(X)$.
\end{lemma}
\begin{proof}
Fix $t\in\FF(X)$ and write $w=ut$. The threshold is exactly
\begin{equation}\label{tr:eq:telescope}
       T=7-a(w)+D(w)-D(t),\qquad D=B-b .
\end{equation}
It has this value at the root. Upon following $(k,Y)$, the suffix
$kt'$ becomes $t'$ and the fee is precisely $D(kt')-D(t')$,
so the identity persists. The left indicator $a(w)$ is that of
the original word and is never reset.

Concatenate a path attaining $F_i(u)$ with a terminal continuation
attaining $G_i(t)$. The continuation exists by the finite claim in
\eqref{tr:eq:scoreB}. It can be taken from the actual endpoint of the
prefix by \cref{tr:lem:lift}. Thus
\[
\begin{aligned}
 3G_{\start}(w)&\ge F_i(u)+3G_i(t)\\
                &\ge F_i(u)+V_i(X)+D(t)\\
                &\ge T+D(t)=B(w)+7-a(w)-b(w).
\end{aligned}
\]
Use \eqref{tr:eq:dom} and \cref{tr:lem:conflict}.
\end{proof}

\lead{A join in layer six}
The node containing $\word{0L00SS}$ represents 25 words through
nine links. Its initial entry is zero, and $T_0=7$. One link exposes
a zero gap and leaves the two suffixes
$\word{L00SS}$ and $\word{L00LS}$ together at $Y$.
Their first flag is positive, so the fee is three and the threshold
rises to ten. A step from the origin to $(1,0)$ puts us in class 1
with no credit. But $V_1(Y)=10$, exactly what is needed to join.
Here the two values of $B(w)+7-a(w)-b(w)$ are 27 and 26.
The join proves a credit of at least nine in both cases, using a
single suffix entry even though the two continuations can differ.

\lead{The individual test}
If no join works and $|X|>0$, visit \emph{every} link of $X$.
The resulting subproblems partition the old one. If $|X|=0$, only
$w=u$ remains. Here the threshold is $B(w)+7-a(w)-b(w)$, which can
be recomputed directly as a consistency check. Use the sharper
comparison
\begin{equation}\label{tr:eq:leaf}
   \max\left\{\max_{i\ {\rm terminal}} F_i(w),\
         3G_{\start}(\rev w),\ 3C(w)\right\}\ \ge\ 2U(w).
\end{equation}
In particular, a catalogue score can only be used for the specific
flag word under test, in one of its two orientations.

\begin{example}\label[example]{tr:ex:layout}
For the word $\word{LLLLLSS}$ of \cref{tr:fig:example}, we have $h=8$,
$B=23$, $a=b=1$ and $P=12$. The triangle bound gives 14. The one-part
choice in \eqref{tr:eq:partition} gives a deficit of 10, so the component
bound cannot lower 14. Both orientations of the graph earn credit 9.
This falls short since $3\cdot9<2\cdot14$. The plan on the right of
\cref{tr:fig:example} scores 11. The same $11$ contacts are present if,
for instance, the five long gaps have lengths $2,3,2,5,6$.
\end{example}

\begin{computation}[Certificate B, refinement]\label[computation]{tr:chk:prefix}
Starting at the $4\,762$ roots that fail \eqref{tr:eq:root}, the recursion
visits $3\,037\,579$ subproblems. Of these, $41\,754$ require the
individual test \eqref{tr:eq:leaf}. The first term suffices in $40\,426$
cases. Of the remaining $1\,328$, the second term suffices in 320
and the catalogue settles all $1\,008$ others. No subproblem remains.
\end{computation}

\begin{table}[htbp]
\centering\small
\caption{Finite coverage by gap length. A root is counted as opened
when \eqref{tr:eq:root} fails. Leaves count individual comparisons, and
the last column counts uses of the catalogue. A link belongs to the
layer containing its longer word.}
\label{tr:tab:layers}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Gaps & Nodes & Links & Opened roots & Leaves & Catalogue\\
\midrule
1--6    & 410 & 609 & 303 & 504 & 0\\
7--12   & $4\,502$ & $10\,860$ & $1\,729$ & $7\,252$ & 317\\
13--18  & $10\,969$ & $28\,944$ & $1\,638$ & $19\,879$ & 558\\
19--25  & $23\,919$ & $68\,640$ & 949 & $13\,263$ & 133\\
26--34  & $23\,087$ & $73\,905$ & 143 & 856 & 0\\
35--71  & $75\,693$ & $224\,097$ & 0 & 0 & 0\\
\midrule
Total & $138\,580$ & $407\,055$ & $4\,762$ & $41\,754$ & $1\,008$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of \cref{tr:thm:main}]
The straight walk handles zero or one hydrophobic site. Otherwise
\cref{tr:lem:realize,tr:lem:lift,tr:lem:plan} justify the construction and
\cref{tr:prop:rate} ensures feasibility. The running-time argument is
in \cref{tr:sec:solver}. \Cref{tr:cor:large} proves the second inequality
at all lengths and the first for $N\ge72$.

For $1\le N\le71$, \cref{tr:chk:layers} and \cref{tr:lem:partition} put
the given gap word in a root family. If \eqref{tr:eq:root} holds we are
done. Otherwise follow the refinement containing the word. Each step
removes a flag from its suffix. By \cref{tr:chk:prefix} we reach either
a successful join or a successful individual comparison. The former
suffices by \cref{tr:lem:join}. In the latter case \eqref{tr:eq:leaf},
\cref{tr:prop:component}, and \eqref{tr:eq:dom} give $3S\ge2\OPT$.
In both arguments the score $S$ refers to the same output fold.
\end{proof}

\lead{What the stronger bound contributes}
Among the $41\,754$ individual words, $\Ucomp$ strictly improves
$\Uconf$ on $38\,938$. In $2\,136$ cases $U$ is strictly below
\emph{both} $\Uconf$ and the simple estimate $3h-Z-d(h)$ obtained by
applying the line bound to the whole set. In $1\,518$ of these cases
the improvement lowers the integer target $\lceil2U/3\rceil$.
These counts measure the effect of the estimate in this proof.
They make no assertion that the upper bounds are attained.

\section{Reconstructing the finite checks}\label{tr:sec:reproduce}

This section gives the finite algorithms behind the five checks.
In particular, one need not take on trust a list of lower bounds found
by a search. A proposed vector has to pass an inequality at each
coordinate it claims. A proposed layout has to pass a geometric test.
All arithmetic in the proof checks is integral.

\subsection{Graph and additional plans}

The graph is specified by \cref{tr:sec:graph}. To reproduce the indexing
in the supplement, begin with state zero. Scan discovered states in
order of discovery, appending new states as they first occur. Try
$\z,\sflag,\ellf$ in that order, directions in increasing index order
for each step, and the upward ray before the downward ray. For each
long gap enumerate the ray choice before the last step. Equal states
have identical $r$ and both masks identical. Assign class numbers in
order of first occurrence on each refinement pass. For the stability
test, recompute all offers from the physical edges and compare the
entire list for each class member with the one stored for the class.
In particular an absent edge and an edge of credit zero are different.

The sole external list of geometric examples is the plain-text
catalogue \st{mobile.txt} supplied with the paper. Each record has
three fields, illustrated by the right-hand walk of \cref{tr:fig:example}.
\begin{center}
\st{LLLLLSS\quad 4313102055022151553\quad 5422525}
\end{center}
The first field is the gap word. The second lists the directions of
all representative chain steps starting at the first $\HH$ at $(0,0)$.
For each flag consume respectively one, two, or three digits to reach
the next $\HH$. The third field gives the direction of the first tail
pointing outward, then one direction for each long gap in order, then
the outward direction of the last tail. The record above therefore uses
$D_5$ at both ends and $D_4,D_2,D_2,D_5,D_2$ for its five long gaps.

Reject a malformed record, repeated site, or intersection forbidden by
\cref{tr:lem:plan}. Count adjacent hydrophobic pairs from the coordinates
and subtract the covalent pairs. Insert the record in both
orientations, inserting a palindrome just once. Check that no two
distinct records supply the same oriented word. This gives
\cref{tr:chk:catalogue}. The catalogue is only 31,226 bytes. Its SHA-256
digest is printed here to identify the exact data used.
\begin{center}
{\footnotesize\ttfamily c74a267724e7f22b506eef27c2de6cd02a99dac07ee45d57ec816c0dd33c957b}
\end{center}

The mathematical search space for a missing layout is elementary.
For any leaf of length at most 25 for which both graph tests fail,
one can enumerate direction strings of lengths $N+g+L$ and $2+L$
over the six directions, retaining the first legal pair of score at
least $\lceil2U/3\rceil$. The supplied records are explicit witnesses
to existence, avoiding this very expensive enumeration. Nothing about
how a witness was found is used when verifying it.

\subsection{Construction of the two profile systems}\label{tr:sec:generation}

The following instructions specify the searches as well as the final
checks. For integers $l\le u$ write $Q_{l,u}$ for the coordinatewise
operation that changes entries below $l$ to $-\infty$ and entries
above $u$ to $u$. It leaves $-\infty$ unchanged.
The search uses two ordered lists, one per tag. To insert a vector
$W$ into the appropriate list, use the following rule.
\begin{enumerate}
\item If some stored $A$ satisfies $A\le W$, choose the first such
$A$ as the destination and leave the list unchanged.
\item Otherwise delete every stored $A$ with $W\le A$, append $W$,
and use it as the destination. When links are being kept, transfer
all the deleted entries' links to $W$ before adding the new link.
\end{enumerate}
The direction of comparison is important. One might prefer a large
credit when choosing a fold, but here the aim is to retain a common
lower bound for several families. Weakening preserves every transfer
\emph{into} the stored vector. Transfers \emph{out of} a replacement
must be computed afresh. We use
\[
 A\le W \ \Longrightarrow\
 \mathcal T_{\alpha,k,e}(A)\le\mathcal T_{\alpha,k,e}(W)
\]
only for identical fees.

\lead{Certificate A}
Keep $(1,V^0)$ permanently, outside the two initially empty lists.
Put it on a first-in, first-out queue. For each live profile $(p,V)$
removed from the queue, try the three flags in order. Insert
\[
        Q_{-76,80}\big(\mathcal T_{14,k,5c(k,p)}(V)\big)
\]
into the list with tag $\ind{k\ne\z}$. Enqueue each new insertion.
Skip deleted profiles when their queue entries are reached.
After any insertion there will always be a vector at least as weak
as that insertion in the same list, since deletion requires such a
replacement. Thus a deleted vector never reenters. The clipped universe
is finite, so the process terminates.

Take the union of the final lists and the permanent base profile.
Check the base and the initial-class minimum. For each profile and
flag compute the right side of \eqref{tr:eq:A} again, \emph{without}
$Q$. Scan the list of the required tag, including the base where
applicable, for a vector below it. Reject if none is found.
This last loop proves the finite assertion in \cref{tr:chk:rate}
without depending on the search's handling of deleted entries.

\lead{Certificate B}
Construct layers in increasing order of length, starting with the
single base node. For each new layer begin with two empty lists.
Loop first over flags in order and then over the previous layer in
list order, tag zero first. For $(k,Y)$ insert
\[
             Q_{-17,26}\big(\mathcal T_{3,k,e(k,Y)}(V(Y))\big)
\]
using the new tag. Append the link $(k,Y)$ to the destination.
A new node inherits all links from the nodes it replaces. Upon
finishing a layer, concatenate its two lists, tag zero first. The
resulting layer is fixed before constructing the next one.

Validate the layers from scratch. For each child keep three initially
unset bits. A link must point to a node of the preceding layer, have
the right tag at its parent, and set a previously unset bit of the
child. Require all bits set at the end. For every link, recompute
\eqref{tr:eq:B} without clipping. Test \eqref{tr:eq:root} node by node.
All arithmetic with a missing claim can be implemented by skipping
the corresponding term in a maximum. In particular, a move of high
credit cannot resurrect a missing continuation.

\subsection{Checking all the refinements}\label{tr:sec:visit}
The procedure below tests whether the stored lower bounds suffice for all continuations from a node $X$. At a successful early return, one coordinate certifies every continuation. At a leaf the word is known, so the test may use the component bound, the reversed word and the catalogue.

The vector $F^0$ has entry zero at $\start$ and missing entries elsewhere. Let $\nm{Step}(F,k)$ be the update in \eqref{tr:eq:forward}. Every recursive call must pass.
\begin{center}
\begin{minipage}{.96\linewidth}
\hrule\smallskip
\noindent\textbf{Procedure} $\nm{Visit}(X,u,F,T)$\par\smallskip
\small
\begin{tabbing}
\hspace{1.25em}\=\hspace{1.25em}\=\hspace{1.25em}\=\kill
\textbf{if} some $i$ has $F_i,V_i(X)$ finite and $F_i+V_i(X)\ge T$ \textbf{then return} success\\
\textbf{if} $|X|=0$ \textbf{then}\\
\> \textbf{require} $u\ne\emp$ and $T=B(u)+7-a(u)-b(u)$\\
\> compute $U(u)$ from \eqref{tr:eq:partition} and \eqref{tr:eq:upper}\\
\> \textbf{if} $\max_{i\ {\rm terminal}}F_i\ge2U(u)$ \textbf{then return} success\\
\> \textbf{if} $3G_{\start}(\rev u)\ge2U(u)$ \textbf{then return} success\\
\> \textbf{return} whether the catalogue contains $u$ with $3C(u)\ge2U(u)$\\
\textbf{for each} link $(k,Y)$ at $X$ \textbf{do}\\
\> \textbf{require} $\nm{Visit}(Y,uk,\nm{Step}(F,k),T+e(k,Y))$ to succeed\\
\textbf{return} success
\end{tabbing}
\hrule
\end{minipage}
\end{center}
For each positive-length node failing \eqref{tr:eq:root}, require
$\nm{Visit}(X,\emp,F^0,7-p_X)$ to succeed. At a leaf, compute the
backward credit by \eqref{tr:eq:bellman} on the reversed flag word.
The proof of \cref{tr:lem:join} explains the early return. The recursion
has depth at most 34 here. There is no depth cutoff in the test that
could hide an unresolved family.

\subsection{Replay and consistency checks}

The electronic supplement contains the constructor, the catalogue,
the finite checks, and the formal proof. The proof and solver files are fixed at
\dataref. The following files specify the main operations.
\begin{center}
\small
\begin{tabularx}{.985\linewidth}{@{}lX@{}}
\toprule
File & Role\\
\midrule
\st{mobile.hpp} & State exploration, masks, refinement and offers\\
\st{layouts.py}, \st{mobile.txt} & Expansion, separation tests and catalogue\\
\st{mobile\_solver.cpp}, \st{mobile.py} & Reconstruction and comparison of folds\\
\st{mobile\_rate.cpp} & Search and final check for certificate A\\
\st{component.hpp} & Integer dynamic program for \eqref{tr:eq:partition}\\
\st{mobile\_cover.cpp} & Layers, prefix traversal and leaf comparisons\\
\bottomrule
\end{tabularx}
\end{center}

Run \st{./replay\_mobile.sh} from \st{HP2DTri} with C++20, Python
3.10 or later, and assertions enabled. The expected transcript is
\st{MOBILE\_REPLAY.txt}. The script also tests the geometry by a
separate coordinate calculation of physical edges, enumerates integer
partitions to recompute the individual upper bounds, and checks
actual folds for concrete lengths and tails. These last experiments
test the implementation. The uniform argument for all lengths is
\cref{tr:lem:expand,tr:lem:plan}.

For example, after building the solver one can run
\begin{center}
\st{echo HPPHPPHPPHPPHPPHPHPH | python3 -B mobile.py}
\end{center}
to obtain score 11 followed by the twenty coordinate pairs for
\cref{tr:fig:example}. Integer sizes in the running-time analysis grow
with the input. The example executable uses 64-bit path credits.
The accompanying \st{Paper/paper\_checks.py} derives \cref{tr:tab:layers}
and the comparison counts of \cref{tr:sec:short} from the replay
transcript and leaf file. It also checks the worked examples.
One can recover the number of nodes even from a transcript that
omits some layer sizes. If $n_m$ is the number of nodes in layer $m$,
then $n_0=1$ and each layer $m>0$ has $3n_{m-1}$ links. Thus
\[
     \sum_{m=1}^{71} n_m
     =\frac{407\,055}{3}+n_{71}-n_0
     =135\,685+2\,896-1=138\,580 .
\]

\section{Lean and Nanoda verification}\label{tr:sec:lean}

The mathematical conclusion of the formal development is
\cref{tr:thm:main}, including the time bound. We describe its interface,
the choice of algorithm, and how the finite computations enter the proof.
The accompanying code uses Lean~4 \cite{lean}. File names below are
relative to the supplement's \st{Lean} directory.

\subsection{The statement and the algorithm}

In \st{Ratio/Target.lean}, an input is a list of bits, one per letter.
The output represents the consecutive displacements of the fold.
A step $(x,y)$ is coded by the three bits
\[
            \big(\ind{x=0},\,\ind{y=0},\,\ind{x<0\ \mathrm{or}\ y<0}\big).
\]
These distinguish the six possibilities. For a given input the
$3\max\{n-1,0\}$ output bits determine the fold up to translation
and hence determine its score. The predicate \st{Ratio.Timed} requires
a deterministic single-tape Turing machine with finite support and
a polynomial bound on its running time in $n$. It uses the machine
interface from the pinned
\href{https://github.com/starpos/lean-np-complete/tree/72a959ca6179763ede06f869588fc400b659fc32}{\st{lean-np-complete}}
library.

The closed theorem \st{Ratio.twoThirds} asserts the existence of one
such solver whose fold satisfies both inequalities against the score
of \emph{every} competing fold. The equivalent theorem \st{Ratio.t13}
in \st{Ratio/Final.lean} compares directly with the maximum. The
competitor is free of the window and reservation restrictions.

There is a useful simplification for proving an existence theorem.
The proof of \cref{tr:lem:transfer} supplies an edge at each finite claim.
Fix a target profile for each profile and flag in certificate A. In a
backward pass, associate the resulting profile with each suffix. Now
start at the initial state and read forward. The geometric state, next
flag and profile of the remaining suffix determine a sufficient move
by a fixed choice of witness. Its target again has a finite claim.
Iterating the transfer inequality gives \eqref{tr:eq:Aresult} for the
credit actually earned, since the last claim is on a terminal state.
Thus even the values of the maxima in \eqref{tr:eq:bellman} need never be
computed by this solver.

For each word of one to 71 flags, certificate B also supplies a fixed
plan in one orientation with enough credit for the first guarantee.
Compare its credit with that of the plan supplied by A and keep the
larger, breaking ties arbitrarily.
The selected credit then suffices for both bounds. This finite choice
is indexed by flags alone. Its table can be enormous, but its size
is independent of the input. The proof implements the two passes by stack programs and compiles
these to a single tape. The work of expanding the actual polar runs
is included. Each detour has two straight legs with a bounded number
of steps for the turn and the possible extra corner. The leg lengths
can be calculated from the polar run in unary. Reversing a plan
amounts to reversing its step list and negating each displacement. In particular, the formal
solver and the maximizer of \cref{tr:sec:solver} may return different
folds. The latter is the one implemented for use in experiments.

\subsection{From finite data to proofs}

\lead{Geometry}
It suffices to realize each offer from every permitted source state.
For this purpose the formal proof uses $8\,431$ geometric variants
of the $7\,227$ classes. One can obtain candidate variants by grouping
states of equal frontier in a class, taking the union of their blocked
sites and the intersection of their remembered hydrophobic sets,
then splitting groups as necessary to find common witnesses.
Lean checks the initial and terminal conditions and $281\,266$
witnesses for the $247\,036$ offers. Each witness gives a legal move,
a target variant in the required class, and enough real neighbors to
pay its credit. This proves the lifting property directly. It requires
neither minimality of the quotient nor verification of the search
that proposed the groups.

\lead{Numerical claims}
A finite claim needs just one paying offer. For A the retained claims
use $6\,194$ class coordinates and $80\,387$ offers. Missing coordinates
carry no obligation and cannot supply a payment. To check many
inequalities at once, the proof packs integers into ten-bit fields,
one per profile slot. Zero denotes absence. A present value is stored
with 174 added for A or 115 for B. Range and bit-operation lemmas
justify the comparisons field by field. For example, the smallest
present code for A is 98, larger than the greatest possible move
contribution $14\cdot6$. Adding a move to a missing continuation
cannot pay a claim.

For A, copies of the empty profile fill out $8\,192$ slots. For each
flag a verified map sends old slots to new ones. It is crucial that
the \emph{same} map is used for every class coordinate. Otherwise
different coordinates could refer to different target profiles.
The tests cover the padding as well. For B the maps run between
successive layers. It suffices to check the coordinates used in the
proof and the payments that justify them, recursively back to the base.

\lead{Coverage}
A dictionary of prefix paths provides witnesses for \eqref{tr:eq:join}.
Each entry starts at the initial class with the empty word or extends
an earlier entry by a checked offer. The proof recovers a path by
strong induction on the entry index, checking its final class, credit
and exact flag word. A leading one followed by one base-four digit per
flag gives an injective word code. Each outstanding request at a node
is discharged by a join, by an individual proof at the empty suffix,
or by checking the corresponding extended request for every incoming
choice of suffix and flag, with the fee in \eqref{tr:eq:fee} added.
In particular the $41\,754$ individual witnesses are tied to the words
actually requested. Counting successful tests would not prove coverage.
The first 34 layers use this argument. The last 37 use the root bound
directly.

\subsection{Replay and trust assumptions}

The generators produce proposed data and proof terms. The kernel
checks the reasoning connecting the data to the theorem, including
the finite reductions via \st{decide +kernel}. Neither the search
programs nor the numerical transcripts are axioms. The certified
conclusion concerns existence of the timed solver. It does not certify
the source or binaries of the separate C++ and Python implementation,
the minimality of any constant, or the descriptive statistics in
\cref{tr:tab:layers}.

Use the pinned Lean 4.36.0 toolchain and Lake manifest. From \st{Lean}
run \st{lake exe cache get} and then \st{./verify.sh}. The recorded
audit covers $232\,324$ local declarations in 755 project modules.
The two final theorems use only \st{propext}, \st{Classical.choice}
and \st{Quot.sound} as axioms. The generated proof modules can be
recreated from the supplement.

After the Lean build, \st{python3 -B nanoda.py} on a fresh Git checkout
exports the two theorems and their transitive dependencies for the
independent kernel Nanoda \cite{Nanoda}. Nanoda accepted the export
with the same three axioms. The $244\,261$ declarations in this export
include library dependencies, explaining the different scope from
the project audit. The supplement includes the build report
\st{VERIFICATION.txt}, the inventory \st{NANODA\_INPUT.json}, and the
receipt \st{NANODA\_ACCEPTED.json}.

\paragraph{Two ways to gain a contact.}
The examples in Sections~\ref{tr:sec:components} and~\ref{tr:sec:short} show two different ways to repair a failed comparison. In \cref{tr:ex:port} the triangle bound permits 20 contacts. The 18 polar sites that need places around the H set lower the ceiling to $36-2-15=19$. The construction can stand unchanged. In \cref{tr:ex:layout} a sharper ceiling of this kind buys nothing. The two orientations give credit 9 against a bound of 14. One more contact would suffice, and the extra layout supplies two.

For a new word the same distinction is useful. A poor comparison can point either to a geometric restriction missing from the upper bound or to a turn missing from the construction. The graph of realizable folds and the component bound can be improved independently. In the first example $3\cdot13=39$ falls one unit below $2\cdot20$ and one above $2\cdot19$. In the second $3\cdot9=27$ falls one unit below $2\cdot14$. The same single unit of shortfall has two quite different explanations.

\clearpage\endgroup
\begingroup
\addtocontents{toc}{\protect\tocnext{Approximation algorithms in space}{11.6pt}}
\chapter{A 199/500-approximation on the simple cubic lattice}\label{ch:cu}
\newcommand{\score}{\operatorname{score}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\file}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\mref}[1]{\textup{\textsf{\small #1}}}

\section{The mixed and circular algorithms}\label{cu:sec:intro}
We number the $N$ letters from $0$ to $N-1$ and write $\score(f)$ for $S_w(f)$. Passing from the square grid to the cubic grid preserves the parity constraint. The extra axis lets us draw detours in disjoint columns and place additional centers between two matched arms.

\begin{theorem}\label{cu:thm:main}
One deterministic polynomial-time algorithm, on every finite linear HP word
\(w\), outputs the steps of a fold \(f\) satisfying
\[
                       500\,\score(f)\ \ge\ 199\,\OPT(w).
\]
\end{theorem}

Berger and Leighton proved NP-completeness for the cubic lattice
decision problem \cite{berger}. Hart and Istrail obtained the factor \(3/8\)
\cite{hart}. Newman and Ruhl used a subsequence problem on binary strings
to obtain \(0.37501\OPT-O(1)\) contacts \cite[Lemma 15]{NR}. We retain the
idea of exploiting the order of the two parities but use the actual
spacings as well. A short gap can force a turn in the walk. A longer
gap can make room for a contact or a new center. We account for these
effects before deciding where to fold the chain back on itself.

\subsection{Why the two constructions fit together}
Let \(k\) be the smaller of the two \(\HH\) counts at even and odd indices,
breaking ties arbitrarily. Lattice color alternates along the backbone, so every contact
has exactly one endpoint in this smaller class. An internal residue
uses two neighbors on the backbone, and the two ends can contribute at most
two extra opportunities in total. Hence
\begin{equation}\label{cu:eq:parity}
              \OPT(w)\le 4k+2,\qquad k=0\ \Longrightarrow\ \OPT(w)=0.
\end{equation}
Putting approximately \(k\) centers in a diagonal strip with three
neighbors each gives about \(3k/2\) contacts, the natural \(3/8\)
benchmark. To get to \(199/500\) we need slightly more than another
\(0.092k\) contacts, or a saving in the upper bound. We take the first route.

Our first construction, called the \emph{mixed fold}, chooses a direction
for each of two parts of the word. In each part it promotes one parity
to centers. The remaining \(\HH\)'s can be used by branches that leave
and return to the strip. Long runs of these remaining residues work well.
Short, interspersed runs can be too expensive to collect. We assign a
nonnegative integer price \(P\) to the word at the chosen cut, in units
of one third. The second construction, called the \emph{circular fold},
prices small edits to the two lists of centers and chooses a cut
\emph{after} the edits. The crucial point is that the very runs charged
to \(P\) give opportunities for edits.

\begin{proposition}\label[proposition]{cu:prop:pair}
For \(k\ge K=25\,000\,000\) both constructions take polynomial time.
Write \(M,C\) for their respective scores. There exist nonnegative
integers \(d,V,P\) such that
\begin{align}
 3(k-d)&\le P+10V+2,&
 3(k+d)+V&\le 2(M+2424).\label{cu:eq:mixed}\\[-2pt]
 \intertext{With \(\tau=921/10000\), the same \(P\) satisfies}
 C+232&\ge(3/2+\tau)k
 &\text{or}\qquad P&\le54+\tfrac{579}{500}k.\label{cu:eq:circ}
\end{align}
\end{proposition}
Here \(k+d\) counts potential centers in the mixed fold, and \(V\)
is twice the net payment for its branches and ordinary intervals.
The first inequality charges every remaining residue either to a
price or to a payment. The second realizes the payments. We prove
\eqref{cu:eq:mixed} in \cref{cu:sec:frame,cu:sec:mixed} and \eqref{cu:eq:circ}
in \cref{cu:sec:circular,cu:sec:comparison}. We isolate the two finite
computations and the local drawings at the end of the chapter. Their complete
proof objects accompany the paper.

\begin{proof}[Deduction of \cref{cu:thm:main}]
In the low-price alternative,
\[
 M\ \ge\ \frac{3k}{2}+\frac{3k-P-2}{20}
              +\frac{27d}{20}-2424
     \ \ge\ \frac{15921}{10000}k-2427 .
\]
In the other alternative \(C\) already suffices. The small margin in
the coefficient is deliberate. With \(r=199/500\),
\[
       (1.5921-4r)k=k/10000\ \ge\ 2500>2427+2r
       \qquad(k\ge K).
\]
Now apply \eqref{cu:eq:parity}. For \(0<k<K\) use the exact algorithm
of \cref{cu:thm:fixed} with the fixed bound \(K-1\). This gives the
following complete algorithm. A straight walk is an admissible default
when a construction is outside its range.
\begin{lstlisting}
Fold(w)
    k = min(number of even H, number of odd H)
    if k = 0 then return a straight walk
    if k >= K then
        A = Mixed(w)
        B = Circular(w)
        return the higher scoring of A and B
    return Exact(w, K-1)
\end{lstlisting}
A solver may first try any legal fold on a small instance and accept it
if \(500\,\score\ge199(4k+2)\). The formal solver permits this shortcut.
The exact search has an enormous fixed exponent. Our result concerns
worst-case approximation in polynomial time, with no claim of practical
performance for that search.
\end{proof}

\section{One geometry for both folds}\label{cu:sec:frame}

\paragraph{Times and colors.}
List the \(\HH\)'s in order of their original indices, called their
\emph{times}. Keep \(k\) of each parity. For definiteness keep both
ends of every even-to-odd change in the list first, then fill each quota
from the left. These changes are disjoint, so neither quota is exceeded.
Unselected residues still take their original time. Only the lower
bound on score ignores them.

Pad the word on the right with polar letters to the even period
\(T=N+2+(N\bmod 2)\). We construct a simple lattice cycle of length
\(T\) with the specified times, then read off times \(0,\ldots,N-1\).
Every contact we count joins original \(\HH\)'s separated by at least two
steps in \emph{both} directions around the cycle. This proves that
cutting through any part of the drawing loses none of them.

\paragraph{The centers.}
A marker is a prescribed time at a prescribed center. Usually its
letter is \(\HH\). A dummy marker requires no particular letter.
There are two arms numbered \(o=0,1\), each with \(2n\) markers
of parity \(o\) in its own traversal order. Put \(t=n-1\) and
\(E(x,y,z)=(y+1,x,z)\). For \(0\le i<2n\) set
\[
   b=[i\ge n],\qquad r=\min(i,2n-1-i),\qquad
   c_o(i)=E^{[o\ne b]}(r,r,b).
\]
Here brackets are indicators. Each arm ascends along the diagonal
on layer 0 and returns on layer 1. We call each half a track.
A \emph{turn} joins the two tracks of one arm. Two \emph{links}
connect the arms. In the mixed cycle we reverse the second arm,
whereas the circular cycle traverses both arms in order.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.78cm,y=.78cm,thick,>=Latex]
\foreach \b/\off/\labelname in {0/0/Lower,1/8.2/Upper}{
 \begin{scope}[shift={(\off,0)},x={(.69cm,-.41cm)},y={(.69cm,.41cm)}]
 \foreach \i in {0,...,4}{
   \draw[ink!22,thin] (\i,0)--(\i,3);
 }
 \foreach \i in {0,...,3}{
   \draw[ink!22,thin] (0,\i)--(4,\i);
   \draw[ink,densely dashed] (\i,\i)--(\i+1,\i);
 }
 \foreach \i in {0,...,2}{
   \draw[ink,densely dashed] (\i+1,\i)--(\i+1,\i+1);
   \ifnum\b=0
    \draw[sea,line width=1.4pt] (\i,\i)--(\i,\i+1)--(\i+1,\i+1);
    \draw[clay,line width=1.4pt] (\i+1,\i)--(\i+2,\i)--(\i+2,\i+1);
   \else
    \draw[clay,line width=1.4pt] (\i,\i)--(\i,\i+1)--(\i+1,\i+1);
    \draw[sea,line width=1.4pt] (\i+1,\i)--(\i+2,\i)--(\i+2,\i+1);
   \fi
 }
 \foreach \i in {0,...,3}{
   \ifnum\b=0
     \node[circle,fill=sea,inner sep=2.7pt] at (\i,\i) {};
     \node[rectangle,fill=clay,inner sep=2.45pt] at (\i+1,\i) {};
   \else
     \node[circle,fill=sea,inner sep=2.7pt] at (\i+1,\i) {};
     \node[rectangle,fill=clay,inner sep=2.45pt] at (\i,\i) {};
   \fi
 }
 \end{scope}
}
\node[font=\small,ink] at (3.1,2.08) {Layer 0};
\node[font=\small,ink] at (11.3,2.08) {Layer 1};
\draw[ink,->] (1.2,-2.45)--(5,-2.45);
\draw[ink,<-] (9.4,-2.45)--(13.2,-2.45);
\end{tikzpicture}
\caption{Plan views of the tracks for \(n=4\). Circles and squares
belong to arms 0 and 1. Solid lines show minimum-length intervals.
Dashed segments join neighboring centers. Superposing the panels gives
the third matching, joining equal projections on opposite layers.
The arrows show increasing arm rank. Turns and links are omitted.}
\label{cu:fig:tracks}
\end{figure}

\pagebreak
\begin{lemma}[Assembly]\label[lemma]{cu:lem:frame}
Suppose each track is simple and reaches its centers on time. In
coordinates before applying \(E\), require \(x\le y\) and
\begin{equation}\label{cu:eq:bounds}
  (y>0\ \text{or}\ x=y=0),\qquad
  (x<t\ \text{or}\ x=y=t).
\end{equation}
Suppose the two tracks on each side of the diagonal are disjoint.
Given even turn lengths at least eight and positive odd link lengths,
these tracks form a simple cycle in either traversal order.
\end{lemma}
\begin{proof}
The image of \(x\le y\) under \(E\) lies in \(x>y\).
For the turns, subtract \((t,t,0)\). Write \(X,Y,Z\) for positive
unit steps, with overbars for negative steps. For arm 0 and arm 1,
respectively, use
\[
\begin{array}{ccl}
 2s+2 & (0,0,0)\to(1,0,1) &
 Y^s X\bar Y^{s-1} Z\bar Y,\\
 2s+6 & (1,0,0)\to(0,0,1) &
 X^s Y\bar X^{s-1} Z^2\bar X^2\bar Z\bar Y .
\end{array}
\]
The two \(s\)'s are independent. In absolute coordinates the interiors
lie in \(\{y>t,x\ge t\}\cup\{x>t+1,y\ge t\}\), which misses both
images of \eqref{cu:eq:bounds} with \(x\le y\). In these interiors the
second turn is distinguished by \(x>t+1\), \(z=2\) or \((x,z)=(t,1)\).
Each displayed word is simple by following its straight segments.

For a link of length \(2a+1\), go \(a\) steps out, one across, \(a\)
back. In mixed order the endpoints have projections \((0,0),(1,0)\)
at the same height, and the outward direction is \(\bar Y\).
In circular order link the two heights at \((1,0)\) through negative
\(y\), and those at \((0,0)\) through negative \(x\). The stated
bounds exclude all link interiors. For \(a=0\) there is no interior.
The joins identify only the prescribed endpoints.
\end{proof}

\paragraph{The three matchings.}
For each arm-0 index \(i\) use the following neighbors on arm 1.
\[
\begin{array}{lll}
  \toprule
  \text{arm-1 index}&\text{omit these }i&\text{number}\\
  \midrule
  i&\varnothing&2n\\
  i-1&0,n&2n-2\\
  2n-1-i&0,2n-1&2n-2\\
  \bottomrule
\end{array}
\]
These are lattice neighbors by substitution. The exclusions remove
the ends of the vertical matching, which might be backbone pairs in
circular order. The only coincident partner formulas would be the
last two at \(i=n\), already excluded. Every remaining circular pair
has another center between its two times in each direction. A dummy
destroys at most three pairs. Thus the circular count is at least
\(6n-4-3D\) with \(D\) dummies. In mixed order use all three
neighbors only for \(i\notin\{0,n,2n-1\}\). Neither end can then
be a terminal dummy or form a link edge, giving \(3(2n-3)\)
contacts for \(n\ge2\). All further contacts will be internal to
an arm, so they are distinct from these.

\paragraph{A basic interval.}
Use local coordinates from \((0,0,0)\) to \((1,1,0)\). For an
interval of \(2a+2\) steps take \(\bar Z^aY Z^aX\). Its half-open
trace uses only the downward rays at the start and the corner
\((0,1,0)\). If \(a>0\), an \(\HH\) at the start and another one
step before the endpoint earn a contact. Translate by \((r,r,0)\)
on ascent. On descent use \((x,y,z)\mapsto(r-y,r-x,1-z)\) at the
starting row \(r\). Apply \(E\) last when required. Each interval
owns its start but leaves its endpoint to the next interval. Closed
intervals can share one time, never an entire contact.

\section{The mixed fold}\label{cu:sec:mixed}

\subsection{Reading from opposite ends}
In the retained list give even times sign \(+1\) and odd times sign
\(-1\). Rotate immediately after the shortest prefix of minimum sum.
On wrapping around add \(T\) to the times. Every prefix now has
nonnegative sum, and the total is zero. Cut this list after any
\(j\) letters. Read the first \(j\) forward, calling evens primary,
and the rest backward, calling odds primary. In either reading call
the other parity secondary and use elapsed time in that direction.
Both readings have the same nonnegative excess \(d\) of primaries
over secondaries. Every prefix of either reading also has nonnegative
excess. Together they contain \(k+d\) primaries and \(k-d\) secondaries.

Give a primary weight 5 and a secondary weight \(-3\). On each
reading split off the shortest nonempty suffix of nonnegative weight
and repeat to the left. Every prefix has nonnegative weight, so this
works. In a piece every proper nonempty suffix has negative weight.
Its first letter is primary, and if the last is primary the piece is
that single letter. In a nonsingleton piece with \(b\) primaries and
\(a\) secondaries, removing the first letter leaves negative weight, so
\begin{equation}\label{cu:eq:piece}
 0\le5b-3a<5,\qquad
 \#\{\text{secondaries in last }z\text{ letters}\}>5z/8
\end{equation}
for every proper nonempty suffix of length \(z\). Every prefix of
the piece has nonnegative weight by subtraction.

Call a primary a \emph{site} and the run of secondaries immediately
after it its \emph{target}, possibly empty. Denote the target size
at site \(i\) by \(y_i\), numbering sites from 0 within the piece.
Charge that site
\begin{equation}\label{cu:eq:bill}
 p_i=3\min(2,y_i)+2
 [\,y_i\ge3,\ i>0,\ y_{i-1}=0,\ \text{previous nonempty target
 was not a singleton}\,].
\end{equation}
The history test looks back through the whole reading, and passes if
there was no such target. The other tests are local to the piece.
Let \(p=\sum_i p_i\) and let \(P\) sum these prices over both readings.
For example, targets \(0,3\) at the start of a reading have price
\(0+8\), leaving one third of a secondary uncharged. A preceding
singleton suppresses the extra two units. The next rule makes an
extra site available precisely when this exception could matter.

\subsection{What a piece can earn}
Process the pieces from left to right. A site may be kept as a marker
or omitted. Omitting it leaves its time available for an excursion.
A marker with no excursion is ordinary. It earns one direct contact
when the next site exists in this piece, the target is nonempty,
the time gap exceeds two and the last target time is one step before
the next site. This is the basic interval of \cref{cu:sec:frame}.
The last site has no direct credit.

On a nonsingleton piece with \(b<228\), if the previous piece paid
zero, borrow its last marker. Remove that marker and prefix the current
list by it with empty target and no direct credit. This only changes
the optimization, never \eqref{cu:eq:bill}. As shown below the borrowed
marker was ordinary with no credit and will be kept. Write \(l\) for
the number of sites including any loan. The phase is the number of
markers already kept, modulo four, after removing the loan.

An action either keeps one ordinary site or keeps one or two ordinary
\emph{reserves}, keeps a branch start \(j\), and omits the next \(q\)
sites. Its endpoint will be the next kept marker. Reserves precede the
start immediately and belong to the action. Write \(h\ge1\) for the
height parameter. Define \(A(u,v)\) to mean that \(q\ge u\) and
\[
                         \sum_{i=j+u}^{j+q} y_i\ge v .
\]
Thus we can use \(u\) omitted primaries followed by \(v\) secondaries
before the endpoint. Put \(a_0=y_j\), \(a_1=y_{j+1}\), and \(a_q=y_{j+q}\).
A start is in phase 2 when its \emph{emitted} zero-based rank is
2 modulo 4, counting the reserves.

\begin{table}[tb]
\centering\small
\caption{Actions in the mixed fold. A branch needs \(h\le q\),
\(a_q>0\) and a strictly positive payment \(2(c-f)-3q\).
Here \(c\) is the contact count and \(f\) a collision allowance.
Only the last row takes two reserves.}\label{cu:tab:menu}
\begin{tabular}{@{}lccp{.56\linewidth}@{}}
\toprule
Action & \(c\)&\(f\)& Further conditions\\
\midrule
Plain & \(2h-1\)&0& \(A(h,h+1)\), phase 2 if \(h>4\)\\
Tip & \(2h\)&0& \(A(h,h+2)\), phase 2 if \(h>4\)\\
Extra & \(2h+1\)&0& \(A(h,h+3)\). For \(h=2,3\) require \(q\le h+1\).
Otherwise \(4\le h\le28,\ q\le37\), phase 2\\
Coupled & \(2q+1\)&0& \(h=q\le3,\ a_0\ge3,\ a_q\ge q+2\)\\
Boosted & \(2q+2\)&0& \(h=q\le3,\ a_0\ge3,\ a_q\ge q+3\)\\
Octet & 8 &0& \(h=q=2\) and the test below\\
Double & \(3h\)&16& \(A(h+2,h+4)\), phase 2\\
Double & \(3h\)&8& \(A(h+2,h+4)\), phase 2\\
\bottomrule
\end{tabular}
\end{table}

The optimizer distinguishes two boosted cases according to whether \(a_0=3\)
and the last secondary there immediately precedes the next primary.
The octet requires \((a_0,a_1,a_q)\) to dominate one of
\((7,0,7),(4,6,6),(6,6,4)\), or to have a 3 at one end with both
other entries at least 6. In the latter case require that end to
lack direct credit, and for a final 3 require another site in the
piece after it. These tests specify the full menu in the verified
implementation. The numerical argument uses only tips, extras,
coupled and boosted actions and doubles.

For \(b<228\) maximize the sum \(v\) of the doubled payments from
\cref{cu:tab:menu}, adding twice every direct credit on ordinary sites,
including reserves. Break ties by maximizing the number of kept
markers. A suffix table indexed by the next site and phase suffices.
For each fitting action add its value to the best value on the suffix
after it, advancing the phase by the number kept. The empty suffix
pays zero. This recurrence is exact by splitting at the first action.
Payment zero forces an all-ordinary schedule, justifying the loan rule.

For \(b\ge228\) do not borrow. Keep the first \(c_0\in\{2,3,4,5\}\)
sites so the last is in phase 2. If \(m\) secondaries occur among
the last \(b\) letters, take a one-reserve double at this last kept
site with
\[
             h=m-c_0-2,\qquad q=b-c_0 .
\]
Ignore all direct credits in this case. Before that suffix there
are exactly \(m=c_0+h+2\) primary sites, and the suffix supplies
at least \(h+4\) secondaries. By \eqref{cu:eq:piece},
\begin{equation}\label{cu:eq:long}
 v=6h-32-3q\ \ge\ 6\floor{5b/8}-3b-53 .
\end{equation}
Thus \(10v\ge3\floor{5b/3}+1\ge3a+1\). For \(b=228,\ldots,233\)
the margins from \eqref{cu:eq:long} are \(9,36,0,24,51,15\), respectively.
For \(b\ge234\) use \(8\floor{5b/8}\ge5b-7\), which gives
\(10v\ge(15b-1165)/2\ge5b+1\).

\begin{lemma}[Local payment]\label[lemma]{cu:lem:payment}
Let \(u=1\) initially and after a positive piece, and \(u=0\)
after a zero piece. For each piece,
\[
 v>0\ \Longrightarrow\ 3a+1\le p+10v,\qquad
 v=0\ \Longrightarrow\ 3a\le p+u .
\]
\end{lemma}
\begin{proof}
The long case follows from \eqref{cu:eq:long}. In a zero piece a target
of size at least three cannot end at or beyond the third site counting
any loan. Otherwise one reserve and a height-one tip omitting the site
with that target earn \(4-3=1\). By prefix capacity the only remaining
possibility is \(0,3\) at the first two sites with no loan. If the last
nonempty target before the piece was a singleton, the preceding piece
was either a single primary or a primary followed by one secondary.
Indeed that last pair already has nonnegative weight. Even with a
loan either piece pays zero, forcing a loan now. Thus the extra two
units in \eqref{cu:eq:bill} apply, and absence of a loan gives \(u=1\).
All other entries are covered in full. For positive pieces the finite
argument in \cref{cu:app:trial} proves the first inequality.
\end{proof}

A positive piece leaves one unit for the next piece. A zero piece
leaves none. Summing the lemma, using one initial unit on each arm,
gives \(3(k-d)\le P+10V+2\) where \(V\) is the total of the \(v\)'s.

\subsection{Finding the meeting point}
Write \(S(j)\) for the number of markers after processing a prefix
of length \(j\) in one reading. A piece contributes between 1 and
\(\min(b,227)\) net markers. A loan still leaves a positive increment
since at least two markers are kept in an extended piece.
Omissions number at most \(b-1\le3a/5\) per piece. If a prefix has
\(p_0\) primaries it follows that \(S(j)\ge2p_0/5\).

Appending a primary adds exactly one marker. Appending a secondary
can increase the count by at most 226, even though it may change
many earlier decisions. Indeed let \(i\) start the new last piece.
Writing \(W\) for cumulative weight, we have
\(W(i)\le W(j+1)< W(s)\) for \(i<s<j+1\).
Thus \(i\) was a boundary at the previous end \(j\) as well.
To see this, a backward shortest-suffix split cannot step past \(i\)
while starting from a later endpoint of weight at least \(W(i)\).
The old count was at least \(S(i)+1\), the new one at most
\(S(i)+227\).

At cut \(j\) subtract the reverse count on \(2k-j\) letters from
the forward count on \(j\). The difference starts negative and ends
positive. Its upward steps are at most \(1+226\) since the letter
crossing the cut is primary in exactly one reading. Take the closer
to zero of the first nonnegative difference and its predecessor.
The counts differ by at most 113. Computing every prefix from scratch
is already polynomial.

\subsection{Keeping four tracks of equal length}
Let \(s\) be the smaller count at this meeting, put
\(\ell=\floor{s/8}-1\) and retain \(m=8\ell\) markers per arm,
so that \(n=m/2\) in \cref{cu:sec:frame}. We have \(s\ge2086\)
even for \(k\ge11000\), since the sum of the counts is at least
\(2k/5\). Each arm has at most \(5(s+114)/2\) secondaries, less than
both \(22\ell\) and \(12(2\ell+1)\) at these sizes.

For each marker let its net credit be \(c-f\), using \(c=0,1\)
on ordinary markers. If \(S_0,S_1\) are the two original counts, then
\begin{equation}\label{cu:eq:emitted}
              3(k+d)+V=3(S_0+S_1)+2\sum(c-f).
\end{equation}
This counts the cost of the omissions once. Borrowing rewrites a
zero-credit marker and leaves the identity unchanged. Charge a
\emph{demand} of \(h+4\) secondaries to a double, \(\ceil{c/2}\)
otherwise. The action tests provide this many from disjoint targets,
reserving the ordinary targets separately. A double has \(h\ge8\)
by positive payment. Off phase 2 every marker earns at most eight.
A single earns at most 62 anywhere. Indeed for a plain or tipped
single with \(h\ge32\), a one-reserve double of height \(h-3\)
uses weaker supplies at the same phase with the same omissions,
and \(6h-50>4h\) improves the optimum.

Group markers by fours. Protect a block containing a double of
height at least 18. Such a double starts at offset 2, so if it is
terminal append one dummy to complete the block. Discard the remaining
incomplete tail, losing at most \(3\cdot62\) per arm. With \(B\)
complete blocks there are at least \(2\ell+1\), fewer than \(\ell\)
protected ones and at most \(2\ell+1\) of demand at least 12.
Remove the first \(u=B-2\ell-1\) blocks of demand below 12.
Each costs at most 22 since it contains no double. From the remaining
\(2\ell+1\) remove the first unprotected block of zero-based index
at least \(\ell\). This costs at most \(8+8+62+8=86\), also
covering any unprotected double. The first \(\ell\) surviving blocks
form the ascending track and the rest the descending track.

Make the intervals starting at both track ends, the first marker,
the first two markers of the descending track and the predecessor
of every broken block join ordinary with no credit. Each affected
start is off phase 2, so the loss is at most \(8(u+1+5)\).
No active start loses its preceding ordinary interval, and two-reserve
starts retain both within their block. Including incomplete tails,
the per-arm loss is at most \(30u+320\). Since \(8\le s-m\le15\)
and the discrepancy is at most 113, the total excess count over
\(2m\) is at most 144, and the two \(u\)'s sum to at most 34,
even with dummies. The loss in score units in \eqref{cu:eq:emitted}
is therefore at most
\[
                 30\cdot34+640+3\cdot144/2=1876.
\]

If no block was skipped at the turn, the first descending block
is protected by the deletion rule. In this case advance the first
three descending markers by three \emph{primary ranks} each. The
double at the third can give up three omitted primaries by reducing
its height by three. The two preceding intervals were silenced.
The turn now spans at least four primary ranks in either case and
has even length at least eight. A terminal dummy takes the last
time of primary parity at or before the last retained letter of
the arm. Reduce the preceding double's height by one and leave one
last secondary unused. Its preceding secondary is at least two steps
earlier. Thus even the shortened double has its required samples
strictly before the dummy. The two changes cost at most 12 per arm.
All other surviving branches retain their actual sites and supplies.
Both gaps joining the arms are positive odd lengths because the arms
occupy disjoint arcs with opposite endpoint parities.

\subsection{Resolving collisions simultaneously}\label{cu:sec:shift}
For a branch starting at rank \(i\) call its effective rank \(u=i\)
unless it moves, in which case \(u=i-1\). In the coordinates of
\cref{cu:lem:frame} before exchange, the private rays of a basic interval
belong to its rank alone. Other points of a branch lie in
\[
    x+2\le y,\quad x<t,\quad y\ge1,\quad
    0\le x+y-2r'<4,\qquad
    r'=\begin{cases}u&\text{ascent},\\m-2-u&\text{descent}.\end{cases}
\]
Singles remain in \(z\le0\) on ascent and \(z\ge1\) on descent.
Only doubles may cross layers. The local drawings in \cref{cu:app:routes}
allow a double to move its exterior one rank earlier while keeping
both endpoints and its payment. This is why two reserves are valuable.

Two effective starts at distance at least two on one track have
disjoint exterior bands. Across arms on the same side, only a sum
of effective ranks in \([m-3,m-1]\) can overlap. For a double at \(i\)
put \(j=m-2-i\). Its possible opposite hits before any moves are
\(j-1,j,j+1\), all off phase 2. At most two are active. If there
are two and the double has two reserves, move it and erase just
the branch at \(j+1\). Indeed the two hits must be \(j-1,j+1\),
and \(j,j+2\) are inactive by spacing. Otherwise erase all hits.
Erasing means using a basic interval at the same times. Charge at
most eight per erasure to the corresponding double's allowance.

All decisions use the original lists. The two reserves make the
new same-track spacing at least two. Two opposite doubles originally
have rank sum divisible by four, so a conflict after moving would
require original sum \(m\). But the hit at \(j+1\) necessary for
either move would then be adjacent to the other double. Thus this
case cannot occur. The remaining gross credits cover the former
net credits, and \cref{cu:lem:frame} applies. The three matchings lose
at most nine contacts from \(3m\). Together with the two height
adjustments this costs at most \(9+24\le548\). Adding 1876 proves
the second inequality of \eqref{cu:eq:mixed}.

\pagebreak
\section{The circular fold}\label{cu:sec:circular}
The first construction decided where to split the word by comparing
marker counts. We now modify the two parity lists independently, even
allowing different numbers of markers. Moving a window of just the
right length then gives equal counts at \emph{every} cut. This makes
a signed average possible.

\subsection{The two interval words}
In the original linear order take as centers the \(k\) retained
times of one parity. The \(k-1\) intervals between consecutive
centers form a row. One may also read the row in reverse, measuring
time in that direction. An interval with no intervening retained
letter is called empty and has code 0 for length two, 10 otherwise.
In a nonempty interval all intervening retained letters have the
opposite parity. Give the entry and exit bits value one if the
first and last steps between successive retained times in the
interval have length one. The code is
\begin{equation}\label{cu:eq:code}
\begin{array}{c|rrrr}
 \text{number inside}\ \backslash\ \text{entry, exit}&00&01&10&11\\ \hline
 1&2&6&4&1\\
 2&3&7&5&8\\
 \ge3&13&17&15&18
\end{array}
\end{equation}
Codes 0 and 1 are precisely the intervals of length two. The others
have even length at least four. Reversal exchanges the two bits.
For example, for the word \(\HH\PP\PP\HH\HH\HH\) the even row consists of
one interval of code 6. Its reverse has code 4. The elementary path
\(\bar Z Y Z X\) earns a contact between times 0 and 3.

\paragraph{Offers and edits.}
The catalogue in \cref{cu:app:catalogue} gives four prices per pattern,
one for each combination of a small or large table and a low or high
sign. The names refer to the multiplier ranges in \cref{cu:sec:compare}.
For each of the four choices in each direction, partition the row into
blocks maximizing the total price. A block may be ordinary at price zero.
For the suffix beginning at \(i\) compute
\[
 D(i)=\max_{j>i}\{D(j)+
       \max(\{0\}\cup\{\text{price of a rule fitting }[i,j)\})\},
                 \qquad D(k-1)=0.
\]
Store the maximizing partition by predecessor pointers. Each parity
therefore has eight candidate rows. A test for a pattern extending
up to the next short interval takes at most a linear scan.

A block of \(w\) intervals owns the first \(w\) of its \(w+1\)
markers. Keep its start, delete the listed internal markers, and
assign the indicated contacts to the surviving anchors. If requested
and the last interval is long, insert a dummy two steps after its
start in reading time. There are at least two steps left. The final
endpoint of the row survives with zero credit. Write \(r,u,B\) for
deletions, insertions and total bonus contacts in a block. Define
\[
                \Delta=r-u,\qquad G=B-3(r+u)/2 .
\]
For instance, rule 100 deletes offset 1 and credits four contacts
at offset 0. A long final interval requires one insertion.
It gives \((G,\Delta)=(1,0)\) in that case and \((5/2,1)\) otherwise. \Cref{cu:fig:folds} shows rule 101 on a short word.
We also use \(G,\Delta\) for sums over a row. Its size is
\(p=k-\Delta>0\). A slot with bonus \(b\) and dummy bit \(e\) gets
weight \(3/2+b-3e\). Thus the full row has weight
\begin{equation}\label{cu:eq:gain}
                \tfrac32 p+B-3u=\tfrac32 k+G .
\end{equation}
The deduction for an insertion is necessary because a dummy can
invalidate one edge in each of the three matchings.

\subsection{A cut with equal populations}
Restore both directions to increasing original time and merge any
two edited rows. Their times cannot tie because the parities differ.
Let their sizes be \(p,q\), with the even row first. From a cyclic
window of \(q\) consecutive slots take the even slots inside and the
odd slots outside. If the window contains \(b\) odd slots, each
selected count is \(a=q-b\).

This is the cut of Lemma~\ref{lem:cuts}. In the square construction we needed each matched pair. Here the edits have already assigned signed weights to individual slots.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.82cm,y=.75cm,thick,>=Latex]
\fill[sea!9,rounded corners=4pt] (1.52,-.48) rectangle (6.48,.59);
\draw[ink!50] (0,0)--(11,0);
\foreach \i in {0,2,3,5,7,8,10} \draw[sea,fill=white] (\i,0) circle(3.4pt);
\foreach \i in {1,4,6,9,11} \draw[clay,fill=white] (\i-.14,-.14) rectangle (\i+.14,.14);
\foreach \i in {2,3,5} \fill[sea] (\i,0) circle(3.4pt);
\foreach \i in {1,9,11} \fill[clay] (\i-.14,-.14) rectangle (\i+.14,.14);
\draw[decorate,decoration={brace,amplitude=4pt},sea] (1.55,.74)--(6.45,.74)
node[midway,above=5pt,font=\small] {window of \(q=5\)};
\draw[->,thin,clay] (9,-.7)--(11,-.7)--(11.55,-.7)
   --(11.55,-1.25)--(-.6,-1.25)--(-.6,-.7)--(1,-.7);
\node[font=\small,clay] at (5.5,-1.78) {complement in cyclic order};
\end{tikzpicture}
\caption{A cut with \(p=7\), \(q=5\). The selected markers are filled.
The window contributes three even markers and its complement three odd
ones. The equality holds regardless of order or individual weights.}
\label{cu:fig:cut}
\end{figure}
\begin{figure}[p]
\centering
\newcommand{\foldpanel}[1]{%
  \begin{tikzpicture}
    \node[anchor=south west,inner sep=0] (panel) at (0,0)
      {\includegraphics[width=.45\linewidth]{figures/#1.png}};
    \begin{scope}[x={(panel.south east)},y={(panel.north west)},
                  every node/.style={inner sep=0pt,text=white,font=\sffamily\bfseries\footnotesize}]
       \input{cubic/#1.tex}
    \end{scope}
  \end{tikzpicture}}
{\Large\bfseries\color{ink}Four contacts from one change of centers\par}
\vspace{9pt}
{\small
\tikz[baseline=-2.6pt]\shade[ball color=sea] (0,0) circle (4.5pt);
\enspace Hydrophobic (\(\HH\))\hfill
\tikz[baseline=-2.6pt]\shade[ball color=blue!18!gray!40] (0,0) circle (3.4pt);
\enspace Polar (\(\PP\))\hfill
\tikz[baseline=-2.6pt]\draw[ink!77,line width=2.3pt,line cap=round] (0,0)--(18pt,0);
\enspace Backbone\hfill
\tikz[baseline=-2.6pt]\draw[orange!84!clay,line width=1.9pt,line cap=round,
 dash pattern=on 3pt off 4pt] (0,0)--(18pt,0);
\enspace Contact\par}
\vspace{4pt}
{\color{ink!25}\rule{\linewidth}{.45pt}\par}
\vspace{6pt}
\(s=\mathsf{HPHPPHPHPPHHH}\)\qquad
{\small The numbers give positions in \(s\), starting at zero.}\par
\vspace{12pt}
\makebox[.48\linewidth]{\textbf{\color{ink}(a) Basic intervals}\enspace\textperiodcentered\enspace 0 contacts}%
\hfill
\makebox[.48\linewidth]{\textbf{\color{ink}(b) Rule 101}\enspace\textperiodcentered\enspace 4 contacts}\par
\vspace{8pt}
\makebox[.48\linewidth]{%
  \begin{tikzpicture}
    \node[anchor=south west,inner sep=0] (panel) at (0,0)
      {\includegraphics[width=.45\linewidth]{figures/basic.png}};
    \begin{scope}[x={(panel.south east)},y={(panel.north west)},
                  every node/.style={inner sep=0pt,text=white,font=\sffamily\bfseries\footnotesize}]
       \input{cubic/basic.tex}
    \end{scope}
  \end{tikzpicture}}\hfill
\makebox[.48\linewidth]{%
  \begin{tikzpicture}
    \node[anchor=south west,inner sep=0] (panel) at (0,0)
      {\includegraphics[width=.45\linewidth]{figures/exchange.png}};
    \begin{scope}[x={(panel.south east)},y={(panel.north west)},
                  every node/.style={inner sep=0pt,text=white,font=\sffamily\bfseries\footnotesize}]
       \input{cubic/exchange.tex}
    \end{scope}
  \end{tikzpicture}}\par
\vspace{4pt}
{\color{ink!25}\rule{\linewidth}{.45pt}\par}
\vspace{8pt}
\textbf{\color{ink}(c) A circular candidate}\enspace\textperiodcentered\enspace
62 residues\enspace\textperiodcentered\enspace 34 contacts\par
\vspace{5pt}
\(w=\HH\PP\,\textcolor{sea}{s}\,(\PP\HH)^{11}(\HH\PP)^{12}\HH\)\par
\vspace{4pt}
\begin{tikzpicture}
  \node[anchor=south west,inner sep=0] (panel) at (0,0)
      {\includegraphics[width=.975\linewidth]{figures/strip.png}};
  \begin{scope}[x={(panel.south east)},y={(panel.north west)}]
    \input{cubic/strip.tex}
    \draw[ink!75,shorten >=9pt] (.036,.56) node[left,ink,font=\small]{0} -- (end0);
    \draw[ink!75,shorten >=9pt] (.036,.35) node[left,ink,font=\small]{61} -- (end61);
  \end{scope}
\end{tikzpicture}
\caption{Two folds of \(s\) and a full chain containing the second.
In (a) the centers are \(0,2,10,12\). In (b) rule 101 frees residue
\(2\) from its center while keeping it on the chain. Residue \(5\)
now touches \(0,2,10\), and \(2\) also touches \(7\).
In (c) the dark blue segment is the same walk as (b), seen from
below at positions \(2\) through \(14\) of \(w\). Its four contacts
are orange. The other 30 are in light orange. The labels mark the ends
after removing the padding. This cut has \(n=5\), no dummies and
four bonus contacts, so \eqref{cu:eq:draw} guarantees \(30\).
The actual score \(34\) passes the shortcut in \cref{cu:sec:intro}
since \(k=16\).}
\label{cu:fig:folds}
\end{figure}

By Lemma~\ref{lem:cuts} and \eqref{cu:eq:gain} the average selected weight is
\begin{equation}\label{cu:eq:average}
          \frac32 k+\frac{qG_0+pG_1}{p+q}.
\end{equation}
This averaging identity holds even for negative individual weights.

\begin{lemma}\label[lemma]{cu:lem:cut}
The circular algorithm obtains score \(C\) such that for each of
the 64 pairs of rows,
\[
            C+232\ \ge\ \frac32 k+\frac{qG_0+pG_1}{p+q}.
\]
\end{lemma}
\begin{proof}
Consider one cut. Its selected weight is \(3a+B-3D\), with selected
bonus \(B\) and dummy count \(D\). If \(a<5\), this is at most
\(21a\le84\) since every bonus is at most nine. Otherwise put
\(n=\floor{(a-3)/2}\). On each selected arm take the first and
last \(n\) slots in cyclic order for the two tracks. The gap between
them is at least four ranks, giving a turn of length at least eight.
One arm precedes the other, with positive odd connecting gaps.

On each track retain bonuses only at indices \(1,\ldots,n-4\)
in its pricing direction. Write \(B_*\) for their sum and \(D_*\)
for the dummies among the \(4n\) drawn centers. We claim a score of
at least
\begin{equation}\label{cu:eq:draw}
                         6n-4-3D_*+B_* .
\end{equation}
To see this, work first on an individual track in its pricing
direction. Split the intervals at changes of owner, giving each
block both endpoint centers. A block of \(w\) remaining intervals
is drawn from \((0,0,0)\) to \((w,w,0)\), hitting all its centers
on time, and paying at least the required sum on bonuses
inside that block. Before the final endpoint require
\begin{equation}\label{cu:eq:slab}
              x\le y,\quad z\le0,\quad 0\le x+y<2w .
\end{equation}
At the track end allow equality \(x+y=2w\).
The route proof, including the case of a cut through a block,
is in \cref{cu:app:routes}. A zero-bonus block just uses basic intervals.

Translate a block starting at rank \(i\) by \((i,i,0)\).
The half-open sum ranges in \eqref{cu:eq:slab} are disjoint, so the
concatenation is simple, pays distinct contacts and satisfies
\eqref{cu:eq:bounds}. For a reversed row read the drawing backward
with \((x,y,z)\mapsto(t-y,t-x,z)\). This preserves the conditions
at the two ends by exchanging them. For the second layer apply
\((x,y,z)\mapsto(t-y,t-x,1-z)\). Apply \(E\) as in \cref{cu:sec:frame}.
The layers are disjoint by height. Assembly and the three matchings
now prove \eqref{cu:eq:draw}.

There are at most \(2a-4n+16\le24\) selected slots whose bonuses are
not required. Thus \(B-B_*\le216\), \(3a-6n\le12\) and \(D_*\le D\).
The loss from selected weight to \eqref{cu:eq:draw} is at most
\(216+12+4=232\). For each pair choose a cut maximizing the
nonnegative part of \eqref{cu:eq:draw}, using zero for short cuts,
and draw it. The best actual score over all pairs dominates the
average \eqref{cu:eq:average} minus 232, as required.
\end{proof}

\section{Combining the two approximation bounds}\label{cu:sec:comparison}

A price in the mixed fold is attached to a run, while a price in the
circular fold is earned by editing one or more intervals. We first
compare the two without choosing any cut in the circular construction.
Then we use the cut average to translate the comparison into contacts.

\subsection{Reading the same changes of parity}
Call a transition from even to odd in the retained, original linear
order a switch. A nonempty target in either mixed reading starts at
a switch when viewed in the original direction, including possibly
a transition over the end. Indeed the reverse reading reverses
both the order and the roles. No switch is charged twice since the
two readings use disjoint arcs. Include the last retained position
if even as a possible switch over the end. Remove the first and last
switches, costing at most 16 units of \(P\). A remaining switch
has a previous odd and a subsequent even and crosses no end.

Partition the remaining switches at the rotation and meeting cuts
of the mixed fold into at most three consecutive groups in the
original order. Assign a switch on a cut by its even position,
charging zero if it straddles the cut. Inside a group read the
switches in the mixed direction. For each use the \emph{full} run
of primaries immediately followed by the full run of secondaries.
Here full runs use the original linear list even if a cut shortens
one in the mixed reading. In reverse order these are the original
odd and even runs, respectively, reversed.

Write \(x,y\in\{1,2,3\}\) for the run lengths truncated at 3,
and \(d,e,f\) for the three unit-gap bits entering, between and
leaving the two runs. The outgoing \(f\) becomes the next \(d\).
A flag \(u\) records whether the preceding secondary run was
nonsingleton, initially 1. Charge
\[
 c(x,y,u)=
 \begin{cases}
 3& y=1,\\
 8& y=3,\ x\ge2,\ u=1,\\
 6& \text{otherwise}.
 \end{cases}
 \qquad u_{\rm next}=[y\ge2].
\]
This dominates the charge in \eqref{cu:eq:bill}. A price of eight
requires at least two consecutive primaries and a visible third
secondary. If the preceding full secondary run within this group
is a singleton, it is also the previous nonempty target seen at
this switch, including across a piece boundary. At the first
switch of a group we deliberately allow the larger charge.
Extending the runs at an endpoint can only supply missing length.

Compress one empty interval to 0 and a sequence of at least two
empty intervals in a run to 9. Write \(U(1)=\varnothing\),
\(U(2)=(0)\), \(U(3)=(9)\), and \(X(y,e,f)\) for the crossing code
in \eqref{cu:eq:code}. In reading order the two rows receive the blocks
\begin{equation}\label{cu:eq:feed}
            U(x)\,X(y,e,f),\qquad X(x,d,e)\,U(y).
\end{equation}
Indeed the first row goes from the first primary through the next
primary after the run pair. The second goes from the previous
secondary through the last secondary. Consecutive blocks therefore
share just a marker in each row. For switches in different groups
the same physical intervals are disjoint, as can be seen by restoring
the order and the row names. The graphs need only 36 possible
inputs per state, given by \(x,y,e,f\).

\subsection{Expanding a compressed match}\label{cu:sec:expansion}
In each row price the two directions separately. The compressed
dictionary consists of the 85 entries specified in
\cref{cu:app:catalogue}. A tiling uses disjoint matches or skipped
letters worth zero. Its price is attainable on the actual row
by the following substitutions. Crossings remain unchanged. A
compressed 0 expands to one of \(0,10\), a 9 to two or more such
letters. For the 67 shared rules only initial stars and a possible
last star can match a 9. Take the necessary number of physical
intervals immediately before the first specified letter, and the
first available interval for a last star. Interior masks consume
one interval each. The physical tests for these rules treat 10 as 0.

For the other 18 entries we give the complete reductions. Use the
mask names in \cref{cu:app:catalogue}. A reset means the first physical
0 or 1 in the specified suffix. Skipped letters retain zero price.
\begin{itemize}
\item For 106 and 157 take the first interval of the continuation
after the second 2. If the intervening empty block ends in 10 use
rule 5 at that last empty. A single 0 gives rule 7. Otherwise it
ends in 0 and there are at least two empties. Use rule 2 starting
at the first 2 with a reset after the first empty.
\item For 111 and 162--164 use the last predecessor of \texttt{A}
and wait to the next reset after \texttt{A}. If immediate, use
4, otherwise 3. For 147 and 165--168 use 1 through the first
reset, except that 8 and 18 already earn as much from 120.
For 169--172 use 2, taking one physical interval after the
initial 2 before seeking the reset. The terminal 1 guarantees
a reset in every such search.
\item In 141, with one empty use 4 on the left for 0 or 6 on the
right for 10. With more, use 121 with the first empty and 126 with
the last. In 142 use 6 if the last empty is 10, otherwise 1 up
to the first reset and 120 on the \texttt{F}.
\item In 153, with one empty take 4 for 0 or 8 for 10.
With more take 121 with the first empty and 100 with the last.
\end{itemize}
The sums dominate the printed prices column by column. For instance
the split for 141 earns at least \((46,47,44,47)\), which covers
\((46,46,44,44)\). There is no need to assume that a long empty
interval can serve as a short reset.

\subsection{The finite comparison}\label{cu:sec:graph}
Choose one parity as high, the other as low. Write \(H,L\) for
the two sums of optimal prices, each sum over both directions
on its parity at the indicated table size and sign.

\begin{lemma}\label[lemma]{cu:lem:graph}
For either assignment of parities and each line of the table,
\begin{equation}\label{cu:eq:graph}
                  a(P-54)\le hH+lL .
\end{equation}
\[
\begin{array}{lrrrrr}
\toprule
\text{table}&a&h&l&\text{first row low, states}&
                       \text{first row high, states}\\
\midrule
\text{small}&233&30&30&1013&1001\\
\text{large, middle range}&216&27&30&700&995\\
\text{large, last range}&24&3&6&40&126\\
\bottomrule
\end{array}
\]
\end{lemma}
\begin{proof}
We give the full induction verified by the six finite certificates.
On a group process four streams, one per row and direction.
For the reverse price on a stream interchange the entry and exit
bits of each code and reverse every dictionary pattern. This is
equivalent to reading the reversed stream in the ordinary dictionary.

A state consists of \(d,u\), a debt \(0\le D\le12a\), and four
lists of offers. An offer \((m,v)\) allows the stream to start by
finishing the mask suffix \(m\) for value \(v\), then tile normally.
One may instead start fresh, so \emph{at most one} such offer
can be used on each stream. Both possible \(d\)'s have a start
state with \(u=1\) and no offers.

Given a state and an input, process \eqref{cu:eq:feed} on each stream.
Here is the entire update for one stream. A map on suffixes stores
the maximum attainable value. Its empty key is a completed tiling.
\begin{lstlisting}
F = { empty: 0 } together with the incoming offers
for each letter x of this block:
    R = { empty: F[empty] }                    // skip
    try each nonempty (word, value) in F
    also try each rule (word, price) with value F[empty]+price
    for each try whose first mask contains x:
        maximize R[tail(word)] with the tried value
    F = R
\end{lstlisting}
Set \(g=F(\varnothing)\), \(A(m)=\max(0,F(m)-g)\), taking zero
for a missing entry. For the successor's requested list \(Q\)
put
\[
                   \lambda=\max\big(\{0\}\cup
                  \{v-A(m):(m,v)\in Q\}\big).
\]
Every continuation worth \(t\) at the successor is worth at least
\(t+g-\lambda\) from the source with this block prefixed. Indeed
one can complete the block for \(g\) if the continuation starts
fresh. Otherwise realize the requested suffix at its available
value, or complete the block and skip the letters of that suffix
if the available value is zero. This proves the assertion even
for a negative transfer.

Let \(W\) be the sum of the four transfers weighted by \(h\) or
\(l\) on their respective rows. For every input we check that the
proposed successor has the correct exit bit \(f\), a flag at least
\([y\ge2]\), and debt \(D'\) satisfying
\begin{equation}\label{cu:eq:edge}
                         D+a\,c(x,y,u)\le D'+W .
\end{equation}
A larger flag can only raise the next charge and never changes a
letter. The state counts in the table give 3,875 states in total.
The supplied list of successors satisfies \eqref{cu:eq:edge} on all
\(36\cdot3875=139\,500\) inputs. The program \file{rows.py}
recomputes the four transfers from the printed rules and checks
each inequality using integer arithmetic. The data and the formal
check are described in \cref{cu:sec:verification}.

Induction backwards from the empty continuation now gives tilings
whose weighted total plus \(12a\) dominates the initial debt plus
\(a\) times the entire group charge. This uses the debt ceiling at
the last state and \eqref{cu:eq:edge} at every earlier one. At a
start state the tilings use no unfinished rules. Undo any reversal
and permute the rows back to their fixed parities. In each of the
four physical readings concatenate the expanded tilings in order,
skipping unassigned intervals. The corresponding optimum covers
their sum. At most three groups and two discarded switches cost
\(3\cdot12+16=52\le54\) price units, proving \eqref{cu:eq:graph}.
\end{proof}

\subsection{Balancing gains against changes of length}\label{cu:sec:compare}
Assume \(C+232<(3/2+\tau)k\). A bound on \(G_0+G_1\) alone would
not follow from \cref{cu:lem:cut}, since each gain is weighted by the
other row's edited size. Instead assign to each candidate the rate
\[
                     \rho=(G-\tau k)/(k-\Delta).
\]
Then \(\rho_0+\rho_1<0\) for every pair, by multiplying by
the positive product of the sizes. Every block satisfies
\(G\ge\tau\Delta\) by the catalogue, so every rate is at least
\(-\tau\). Choose the parity with larger maximum rate to be high.
Let \(w\) be this maximum or zero, whichever is greater.
Then \(0\le w\le\tau\), and for every candidate on the indicated side
\begin{equation}\label{cu:eq:balance}
     G+w\Delta\le(\tau+w)k\quad\text{(high)},\qquad
     G-w\Delta\le(\tau-w)k\quad\text{(low)}.
\end{equation}

Put \(z=1/24,\ x=1/12\). For the price \(p\) of any single block,
\(s_Hp\le G+w\Delta\) on high and \(s_Lp\le G-w\Delta\) on low,
with these multipliers.
\[
\begin{array}{ccrr}
\toprule
 w&\text{table}&s_H&s_L\\ \midrule
 {[0,z]}&\text{small}&1/24&1/24\\
 {[z,x]}&\text{large}&1/24&1/24\\
 {[x,\tau]}&\text{large}&(1/2-w)/10&(1/6-w)/2\\
\bottomrule
\end{array}
\]
This is a finite arithmetic check. For each row of the physical
catalogue take the indicated deletion count, both permitted insertion
counts and the sum of both bonuses. Substitute in the two inequalities
at the endpoints of each interval. For example tag 159 has
\(G=1/2,\Delta=3\). At \(w=x\) the two large prices, 15 and 6,
cost \(15/24\le3/4\) and \(6/24=1/4\). All intermediate values
follow by affinity, and summation gives the inequalities for each
complete row.

Use both directions in \eqref{cu:eq:balance}. In the first two ranges
we get \(H\le48(\tau+w)k\), \(L\le48(\tau-w)k\).
In the last range put \(b_H=2s_H,b_L=2s_L\). Then
\(b_H H\le4(\tau+w)k\), \(b_L L\le4(\tau-w)k\).
These imply \(H\le10k,\ L\le k\) throughout this range by the
endpoint tests. Both \(b\)'s equal \(x\) at \(w=x\). Consequently
\begin{align*}
 x(H+2L)&\le4(3\tau-x)k+(w-x)(H/5+2L-4k)\\
         &\le4(3\tau-x)k.
\end{align*}
Substituting in \cref{cu:lem:graph} bounds \((P-54)/(3k)\) as follows.
\[
\begin{array}{clc}
\toprule
 w&\text{upper bound}&\text{distance below }193/500\\ \midrule
 {[0,z]}&960\tau/233&761/116500\\
 {[z,x]}&48(19\tau-z)/216&863/135000\\
 {[x,\tau]}&(3\tau-x)/(6x)&1/15000\\
\bottomrule
\end{array}
\]
In particular \(P\le54+(579/500)k\), as asserted in
\eqref{cu:eq:circ}. The small margin in the last line is the reason
for keeping the signed length changes and using exact fractions.

\paragraph{Time bound for the two constructions.}
The mixed algorithm may try every cut, recompute both partitions
and solve the bounded tables from left to right. Its long pieces
require counts, rank selection and arithmetic on the input length.
The circular algorithm tries a constant number of table and direction
choices, polynomially many interval tests per choice and a linear
number of cuts per pair. Every drawing in \cref{cu:app:routes} is
evaluated by finite choices and bounded scans with at most polynomial
work per residue. Counting contacts by testing all pairs also costs
polynomial time. All coordinates may be translated to within \(T\)
of the origin along each axis, and the computed counts and indices
are polynomially bounded. These algorithms thus have polynomial bit
complexity. This completes \cref{cu:prop:pair}.

\section{The 199/500 guarantee for every word}\label{cu:sec:exact}

The obstacle at small \(k\) is that an arbitrary number of \(\HH\)'s of
the other parity and an arbitrary number of \(\PP\)'s may remain. One
cannot enumerate all folds up to a fixed input length. Instead we bound
the number of changes of direction needed by \emph{some} optimum.

\begin{theorem}\label{cu:thm:fixed}
For each fixed \(K_0\) there is a polynomial-time algorithm that returns
a legal fold on every input and is exact whenever \(k\le K_0\).
\end{theorem}

In an optimum mark every minority \(\HH\) and each of its contact
partners. By \eqref{cu:eq:parity} at most \(5k+2\) positions are marked.
Preserving all adjacencies among their images at the same times
preserves every contact. Other residues retain their letters and may
only add contacts. The algorithm will never have to guess the marks.

\begin{lemma}[Bounded runs]\label[lemma]{cu:lem:runs}
For a simple cubic walk with at most \(m\) marked times, there is a
simple walk of the same length preserving every adjacency between
marked times and having at most \(F(m)\) straight runs, for a computable
function \(F\) independent of length.
\end{lemma}

\begin{proof}
Include both endpoints as anchors, increasing the initial bound by two.
Empty and one-vertex walks need no construction. Let \(a\) bound the
current number of anchors. Tile space by cubes of \(L=6a+3\) lattice
sites per side. Use the same offset modulo \(L\) on the three axes.
Each anchor excludes at most six offsets that would put it on a face,
so choose an offset leaving all anchors strictly inside. Every neighbor
of an anchor is in its cube.

Keep the at most \(a\) cubes containing anchors. Number them from zero
and translate cube \(j\), formerly centered at \(z\), to center
\[
          (u,u,u),\qquad u=2jL+\big((z_1+z_2+z_3)\bmod 2\big).
\]
This preserves the color of every translated point and separates the
cubes' projections on each axis. In particular it preserves all
adjacencies between anchors. We need the following routing fact.

\medskip\noindent
\emph{Routing fact.} Distinct boundary sites of these cubes, paired in
any way, can be joined simultaneously outside the cubes by disjoint
paths of any prescribed sufficiently large lengths of the correct
parities. Both the threshold \(B(a)\) and the number of runs per path
are bounded computably in \(a\).

\smallskip
Choose one outward face normal at each site. Extend along it to a common
larger cube centered at zero, of radius at least two beyond all the
small cubes. On leaving a small cube the signed normal coordinate
relative to its center strictly dominates both tangents. Thus different
faces cannot conflict, and extensions from one face are parallel.
Lines from different cubes have at least one common fixed coordinate
axis, with disjoint projections. The same observation excludes any
other small cube.

On each face of the large cube fix tangent axes \(u,v\).
Order the exits by \((u,v)\), and assign increasing distinct new
\(u\)-coordinates above all old ones. Extend normally until all
assigned coordinates are strictly inside the new face. In decreasing
order of the keys, use successive outer radii to move one exit at a time
along \(u\) to its new coordinate. Between moves continue normally.
An unmoved exit at the same \(v\) is behind the moving point, and
a moved one is beyond its destination. Equal \(u\)'s at different
\(v\)'s cause no intersection. Strict face dominance separates faces.
Thus in a bounded number of steps we have distinct lanes indexed by
the face and the first tangent.

Assign one further, distinct cube radius to each pair, increasing
the radius by at least two before the first pair. Both ends follow
their lanes to that shell. Keeping \(u\) fixed, move each toward
the positive \(v\)-rim. Connect the two rim points by a simple path
in the connected edge graph of the cube. Approaches to the rim have
strictly dominant normals and distinct lanes. Rims at different
radii are disjoint and meet no such approach in its interior.

On one approach replace its first tangential edge by a ladder.
After reaching the shell, go \(b\) further steps outward, take
that edge, and return \(b\) steps parallel to the first part
(\cref{cu:fig:route}). Both columns stay in the same reserved face
and lane and strictly off every rim, including those of later pairs.
The first edge is chosen with its two ends strictly inside the face.
The parallel columns meet the old path only at the two desired ends.
This adds exactly \(2b\) steps with at most two additional turns
in the replacement itself. Color preservation makes the required
increment even. All construction before extension is bounded in
terms of \(a\). For instance, with \(E=2a\) available exits for
gaps between anchors, one may take a starting radius
\(R=2(a+1)L+2\), ramp coordinates \(R+1,\ldots,R+E\), and complete
all ramps and shells by radius \(R+4E+6\). For arbitrary boundary
pairings use \(E=aL^3\) instead. The number of sites of this last
cube bounds the length of each unextended simple connection, so
this number suffices as \(B(a)\), and \(B(a)+3\) bounds its runs.
This proves the routing fact.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.78cm,y=.55cm,>=Latex,thick]
\fill[mist] (-.25,-.2) rectangle (5.3,1.9);
\draw[ink,thin] (-.25,1.9)--(5.3,1.9);
\draw[ink,dashed] (1.25,1.9)--(2.25,1.9);
\draw[sea,very thick] (1.25,.15)--(1.25,4.8)--(2.25,4.8)--(2.25,1.9)--(4.8,1.9);
\foreach \x/\y in {1.25/1.9,2.25/1.9,1.25/4.8,2.25/4.8}
 \fill[sea] (\x,\y) circle(2pt);
\draw[<->,clay] (.8,1.9)--node[left,font=\small] {\(b\)}(.8,4.8);
\node[font=\small,ink] at (3.8,.9) {inside shell};
\node[font=\small,ink,above] at (4,2.05) {to rim};
\begin{scope}[xshift=5.5cm]
\draw[->,thin,ink] (-.3,0)--(5,0) node[right] {\(u\)};
\draw[->,thin,ink] (0,-.1)--(0,5.1) node[above,font=\small] {radius};
\foreach \y in {1.3,2.5,3.7}\draw[dashed,ink!38] (0,\y)--(4.9,\y);
\draw[clay,very thick] (2.3,0)--(2.3,1.3)--(4.6,1.3)--(4.6,4.85);
\draw[sea,very thick] (1.5,0)--(1.5,2.5)--(3.8,2.5)--(3.8,4.85);
\draw[ink,very thick] (.7,0)--(.7,3.7)--(3,3.7)--(3,4.85);
\end{scope}
\end{tikzpicture}
\caption{Prescribing the exact length. Left, replacing one edge by three
segments adds any even number of steps. Right, exits on a common tangent
line enter separate lanes, with the rightmost exit moving first.}
\label{cu:fig:route}
\end{figure}

Return to the consecutive anchor times. Leave unit gaps unchanged.
For any gap of at least \(T(a)=2L^3+B(a)+1\) steps, follow the old
walk inward from both ends of the time interval until first reaching
the respective cube boundaries. Each retained part takes at most
\(L^3\) steps by simplicity. A lattice step cannot jump the boundary.
Translate these parts with their cubes. They are mutually disjoint
except for intended joins at anchors, and their boundary exits are
distinct. The remaining gap exceeds \(B(a)\) and has the correct
parity because translation preserved both colors. Apply the routing
fact to all such gaps at once. If all gaps are now handled, the
total number of runs is at most \(a(2L^3+B(a)+4)\).

If a nonunit gap shorter than \(T(a)\) occurs, add all its interior
times as anchors and start over on the original walk. This increases
the cardinality bound by at most \(T(a)\) and reduces the number
of nonunit gaps by one. Starting with \(a=m+2\), iterate the bound
\(a\mapsto a+T(a)\) at most \(m+1\) times and take the maximum of
the stopping bounds at all stages. This defines \(F(m)\) and proves
the lemma.
\end{proof}

\begin{proof}[Proof of \cref{cu:thm:fixed}]
Enumerate \(F(5K_0+2)\) directions and lengths from \(0\) through \(N\),
allowing zero-length runs to pad a description. Include the straight
walk, discard illegal walks and maximize the true score. There are at
most \((6(N+1))^{F(5K_0+2)}\) descriptions. Testing every pair of times
takes polynomial time with signed coordinates of polynomial bit length.
The lemma applied to an optimum proves exactness in the promised range.
The machine can include one extra virtual initial step without changing
the argument.
\end{proof}

\section{Verification and reproducibility}\label{cu:sec:verification}
The electronic appendix is part of the proof. It contains the finite
witnesses, the symbolic local drawings, independent arithmetic and
geometry checks, and the full Lean sources. It takes no input from
an optimizer, a search for counterexamples or an external proof log.

\paragraph{Replaying the finite arguments.}
From \file{Paper/}, run \file{make check} with Python 3.11 or later.
The checks use only the standard library. The mixed check
reconstructs the 646 trials of \cref{cu:app:trial}, verifies 647,975
inferences and rejects any undischarged assumption at a root.
The row check verifies the edit prices at the multiplier endpoints.
Of each 94-bit edge record it uses only the ten bits naming the
successor. It recomputes all four transfers, so it need not trust
the stored optimization hints. The drawing check reads the single
paths without their lists of contact witnesses and also checks
the two-turn table. The table check compares \cref{cu:app:catalogue}
with the export of the four Lean catalogues. The proofs for
arbitrary input words, including all fixed circular drawings, are
checked by \file{make formal}.

\paragraph{Correspondence to the formal statement.}
The Lean project uses version 4.36.0 with pinned dependencies.
The main declaration is \file{CubicHP.Ratio.cubic_199_500_optimum}
in \file{Lean/CubicHP/Verified.lean}. The theorem
\file{all_words} in \file{CheckStatement.lean} spells this out in
terms of injections, Manhattan distance and a set of ordered index
pairs with \(i+1<j\). A single deterministic Turing machine and
a single polynomial precede the quantifier over words. Input is
one bit per residue. Each output step uses three bits indicating
the \(x\)-axis, the \(y\)-axis and the negative direction, with
both axis bits zero for the \(z\)-axis. This specifies the walk
up to translation.

The short file \file{PaperProof.lean} reassembles the circular cases
and proves \cref{cu:prop:pair} directly as \file{paired}. In particular,
the mixed and circular estimates use the very same \(P\).
The formal small-case theorem is \file{exact_fixed} in \file{Turns.lean}.
The proof of \cref{cu:lem:runs} here uses coarse explicit size bounds
for the same routing construction. Tie choices among maximizing
schedules and the order in which the fallback is tried can differ
without affecting the proof. The machine theorem concerns the
mathematical algorithm. The accompanying Python programs check
certificates.

\paragraph{Independent kernel check.}
The dependency audit of the original theorem reaches all 646 trials,
406 extra drawings and 971 graph batches. Nanoda 0.4.33 checked
31,651 exported declarations, comprising 31,077 reachable declarations
and 574 additional recursors. The only allowed axioms were
\file{propext}, \file{Classical.choice} and \file{Quot.sound}.
The export identity, coverage and checker results are recorded in
\file{Lean/NANODA_RESULT.json}. This independent run covers the
original theorem, including its time bound. The new assembly in
\file{PaperProof.lean} is checked with Lean. The verification guide
also includes negative controls. For instance one mutated edge
agrees with a legal drawing at all 23 minimum-length sites but
creates two collisions when the final gap increases by two.
The verifier rejects it.

\fontsize{10.1pt}{11.96pt}\selectfont
\section{A finite proof of the local payment bound}\label{cu:app:trial}

We finish \cref{cu:lem:payment} using only integer inequalities. No lattice
walks are needed for this calculation. Suppose a short piece fails at positive payment
\(v\), so its excess \(3a-p\) is at least \(10v\).
Call a target of size at least three a \emph{mark}. Other targets
contribute zero excess, so there is at least one mark.

\subsection{Uniform bounds}
Number marks from 1. Write \(b_j\) for the number of sites through
mark \(j\), including the loan if present, \(y'_j\) for its size,
\(v_j\) for the optimum through that site, and \(E_j\) for the
cumulative excess. Prefix optima use the original action data,
including the direct bits. They are nondecreasing since ordinary
sites can be appended. Let \(R_j\) count gaps \(b_i-b_{i-1}\ge2\)
through \(j\). All four cumulative quantities start at zero,
\(b_1\ge2\) by capacity, and
\begin{align}
 3y'_j-8&\le E_j-E_{j-1}\le3y'_j-6,\\
 E_j+6j+2R_j&\le3\floor{5b_j/3}.\label{cu:eq:wide}
\end{align}
Indeed each mark pays at least six. After a wide gap either a
nonempty intervening target pays at least three, or the mark gets
the extra two in \eqref{cu:eq:bill}. In the latter case the preceding
nonempty target is a mark. At the first mark, the only obstruction
when the gap is all empty is a singleton in an earlier piece, which
forces a loan. The extra site then supplies the two units via prefix
capacity. These arguments charge disjoint gaps. In particular
\(10v+6j+2\le3\floor{5l/3}\) for every available \(j\).

For \(l\ge6\) choose \(c_0\) from 3 through 6 so the last of these
first \(c_0\) sites is in phase 2. Put \(q=l-c_0\).
The last \(q+2\) letters of the original piece contain at least
\(\floor{5(q+2)/8}+1\) secondaries by \eqref{cu:eq:piece}. If
\(h=\floor{5(q+2)/8}-3\), there are at least
\(l-(q+2)+h+4=c_0+h+2\) sites before these letters, counting the
loan. Whenever positive, \(6h-16-3q\) is therefore available from
a two-reserve double. Positivity itself implies \(h\ge1\)
and the formula gives \(h+2\le q\) in that case.

The following short computation suffices. A failure with at least
\(j\) marks is included among the lengths accepted for \(j\).
\begin{lstlisting}
for j = 1,...,38:
    for l = 1,...,228:
        upper = floor((3 floor(5 l/3) - 6 j - 2)/10)
        lower = 1
        if l >= 6:
            lower = max(1, min over q = l-6,...,l-3 of
                               6 floor(5(q+2)/8) - 34 - 3 q)
        if lower <= upper: keep (j,l,upper)
\end{lstlisting}
The largest length is 138 and no entry survives for \(j=38\).
For \(j=1,\ldots,11\) the largest upper bounds are respectively
\[
                68,\ 66,\ 65,\ 62,\ 60,\ 59,\ 56,\ 54,\ 53,\ 53,\ 50.
\]
All subsequent bounds are at most 50 by monotonicity. These caps
hold for every prefix score through the corresponding mark, because
the hypothesis of failure concerns the whole piece.

\subsection{Pooling targets}
Suppose a prefix, possibly empty, is followed by at least \(I(t)+1\) available
sites and then \(J(t)+1\) secondaries in the last site's target.
For each nonnegative integer \(t\) the following table guarantees
\emph{more} than \(t\) additional doubled units for every entering
phase. Write \(D=\floor{(t+28)/3}+6\).
\[
\begin{array}{c|ccccccc}
 t&0&1&2,3&4&5\text{--}17&18,19&\ge20\\ \hline
 I&2&3&3&4&t+3&t+2&D\\
 J&2&3&4&5&t+3&20&D-2
\end{array}
\]
To verify this, use the last \(I+1\) sites numbered from 0. At
start \(a\) omit \(q=I-a\). For \(t\le4\) start at 1 and take,
respectively, tips of heights 1 and 2, then extras of heights 2
and 3. For \(5\le t\le17\) take the phase-2 start among
\(1,\ldots,4\), using a tip of height \(q\) at the first two
positions and an extra of height \(q\) at the last two.
For 18 use the same start, taking a tip of height 19 at position
1 and a two-reserve double of height \(q-2\) elsewhere.
For \(t\ge19\) take the phase-2 start among \(2,\ldots,5\)
and a two-reserve double of height \(\min(q-2,I-5)\).
Substitution in \cref{cu:tab:menu} gives the asserted strict inequalities.

Now allow the secondary supply to extend over \(e\) more sites,
ending on a mark. Use the table at \(t+3e\), extending the
omission by \(e\). All required early primaries are still available.
The extra cost is exactly \(3e\), and strict positivity ensures
the omission bounds for extras (for \(h=2,3\) these are 3 and 4,
and for \(h\le28\) at most 37). Thus for \(m<i\le j\) put
\(z=v_j-v_m+3(b_j-b_i)\). We get the disjunction
\begin{equation}\label{cu:eq:pool}
 b_i-b_m\le I(z)\quad\text{or}\quad
 E_j-E_{i-1}+6(j-i+1)+2(R_j-R_i)\le3J(z).
\end{equation}
Indeed, otherwise the count of secondaries from mark \(i\) through
mark \(j\) exceeds \(J(z)\), by the same disjoint wide-gap
accounting as in \eqref{cu:eq:wide}, now charging only six at \(i\).
The resulting schedule would beat \(v_j\).
For \(i=j\) the stronger alternative \(y'_j\le J(z)\) also holds
if the first inequality fails.

A second test handles close marks. If \(m<i<j\),
\(b_i-b_m\ge2\) and \(q=b_j-b_i\le3\), the site immediately
before mark \(i\) is available as a reserve. Starting at mark \(i\)
gives by the coupled and boosted rows
\[
 v_j-v_m\ \ge\
 \begin{cases}
   q+4 & y'_j\ge q+3,\\
   q+2 & y'_j=q+2.
 \end{cases}
\]
These bounds use \(y'_i\ge3\) and allow intervening marks.

\subsection{The 646 contradictions}
If \(v_j=0\) then \(E_j\le1\) by the height-one tip argument
in \cref{cu:lem:payment}. The excess at the last mark equals the full
excess. Hence there is a first mark \(k'\) with positive score
and \(E_{k'}\ge10v_{k'}\). Retain only the last
\(n=\min(k',11)\) marks through \(k'\) and index them by
\(1,\ldots,n\), keeping index 0 at the original origin.
Do not subtract the discarded prefix from any of the four counters.
Writing \(s=v_{k'}\), one has
\[
 v_n=s,\quad E_n\ge10s,\qquad
 E_i\le\max(1,10v_i-1)\quad(0\le i<n).
\]
The eleven caps above sum to 646. For \(n=11\) we never use a
length bound on the first increment or a pool beginning at 1.
The actual predecessor of that mark may have been lost. The origin
is still a valid earlier prefix. In \eqref{cu:eq:wide} the new \(j\)
only weakens the inequality.

For clarity, the following is the full logic of the finite check.
It stores upper bounds for differences \(f_j-f_i\) separately
for \(f=b,v,E,R\). Reverse entries give lower bounds.
Initialize with the displayed conditions, \(b_n\le138\),
\(E_n\le690\), monotonicity, strict increases of \(b,E\),
and \(b_1\ge2\).
\begin{enumerate}
\item Add bounds along two successive differences. Reject a branch
if opposite bounds sum to a negative number.
\item Each certified gap of at least two forces an increment of
\(R\). Apply \eqref{cu:eq:wide} to bound \(E\) above or \(b\) below.
Use the prior-excess bound to bound \(E\) above or \(v\) below.
\item For \eqref{cu:eq:pool}, substitute any upper bound for \(z\),
since \(I,J\) are nondecreasing. If one alternative fails impose
the other. If both fail, \(z\) exceeds that upper-bound candidate,
giving a lower bound on either summand from an upper bound on the
other. For the close-mark test use
\(y'_j\ge2+\ceil{(E_j-E_{j-1})/3}\).
\item Split on an integer difference \(\Delta\) by proving both
\(\Delta\le a\) and \(-\Delta\le-a-1\) lead to contradiction.
\end{enumerate}

For example \(n=s=1\) forces \(E_1\ge10\), excluding the second
alternative in \eqref{cu:eq:pool} since \(3J(1)=9\). Then
\(b_1\le I(1)=3\), but \eqref{cu:eq:wide} requires \(18\le15\).
The electronic appendix supplies all the splits and inferences in
\file{CubicHP/Trials/Batch01.lean} through \file{Batch15.lean}.
Each proof has conclusion \(\mathrm{Trial}(n,s)\to\bot\).
The replay applies the proved rules in \file{TrialFacts.lean} and
\file{TrialRect.lean} to integer differences stored with offset 1024.
Thus the check is a finite proof of impossibility, independent of
the order in which a search found the splits. This proves the positive
case of \cref{cu:lem:payment}.

\section{Local drawings and their certificates}\label{cu:app:routes}

We describe the drawings in the local coordinates of \cref{cu:sec:frame}.
All sample times are actual elapsed times. Unspecified letters may be
polar. No test of the arrangement of polar letters between samples
is needed. We use depth for \(-z\). The electronic supplement supplies the coordinate tables and the proofs for the fixed
families. Filenames below are relative to \file{Lean/CubicHP}.

\subsection{Singles on two rising arms}
A single goes from the origin to \((1,1,0)\) in an even time \(D\).
The half-open walk uses the two private columns of the basic interval
or the exterior
\[
     x\le0,\quad y\ge1,\quad x+2\le y,\quad 0\le x+y\le3 .
\]
Depth is nonnegative. For descent, first replace just the exterior
points by \((1-y,1-x,z)\), then apply the descent map. This changes
the local sum range to \([-1,2]\) before descent. It preserves all
adjacencies since a site outside the exterior that touches it must
be on the fixed corner column.

\paragraph{The ground return.}
From \((0,2,-1)\), suppose \(2a+3\) steps remain. Put
\(T(j)=(-\floor{j/2},\ceil{j/2})\). On the ground plane visit
\[
\begin{array}{ll}
 (0,2)+T(j) & j=0,\ldots,a-1,\\
 (-\ceil{a/2},2+\floor{a/2}) & \text{once},\\
 (-1,1)+T(j)& j=a-1,\ldots,0,\\
 (0,1),\ (1,1).&
\end{array}
\]
Call this list \(J_a\), starting at index 0. The first and third
parts have disjoint sums and increasing or decreasing \(y-x\).
The pivot has larger \(y-x\) than either, and the indicated steps
are unit even for \(a=0\). Time \(D-1\) is next to the origin.
For \(a\ge1\) time \(D-3\) is at \((-1,2,0)\).

\paragraph{The climb.}
Take \(r=n+1\) increasing even primary samples \(u_0,\ldots,u_n\)
and \(r\) subsequent odd secondary samples \(b_n<\cdots<b_0\),
where \(u_0>0,\ b_0\le D-3\). Draw two arms outwards on the
following columns, placing the samples on the anchors at depth one.
\[
\begin{array}{lll}
\toprule
 &\text{corner at level }i&\text{anchor at level }i\\ \midrule
\text{outgoing}&(-i,i)&(-i,i+1)\\
\text{return, drawn backwards}&(1-i,i+2)&(-i,i+2)\\ \bottomrule
\end{array}
\]
Use clocks \(a_i=u_i\) and \(a_i=b_0-b_i\), respectively. At time
\(j\) use the first level \(i\) with \(a_i\ge j\) and set
\(p=a_{i-1}\), or 0 at level zero. Up to \(2j\le p+a_i\) take
the corner at depth \(j-p\), thereafter the anchor at depth
\(a_i+1-j\). The returning level zero uses only its anchor at depth
one. At the middle step the depths agree. The next corner after
an anchor is reached at depth one. The four sums \(0,1,3,2\)
separate the types of columns, and on any one column depth is
strictly monotone. Only the start touches the ground.

For the odd separation \(g=b_n-u_n\) extend the clocks by increments
of two for \(\floor{(g+1)/4}\) and \(\floor{g/4}\) more levels,
respectively. The resulting last anchors are adjacent, and crossing
between them takes the one remaining step. Finish by \(J_a\) after
\(b_0\). The \(2r-1\) pairs
\[
       (u_i,b_i)\quad(0\le i\le n),\qquad
       (u_{i+1},b_i)\quad(0\le i<n)
\]
are distinct adjacencies. Only \((u_n,b_n)\) can be covalent.

\paragraph{One additional corner.}
Here \(u_0=2\) and an extra odd sample \(e\) satisfies
\(u_n+3\le e<b_n\). We can put it at the outgoing corner of level
\(n+1\) at depth one, next to \(u_n\). Set
\[
 L=n+\floor{(b_n-e+2)/4},\qquad R=n+\floor{(b_n-e+1)/4}.
\]
Extend the reversed arm to \(R\) as before. For the outgoing part
take one step down, then use the reversed-arm formula translated by
\((0,-2,0)\) with clock \(u_i-2\) through \(n\) and
\(e-1+2(i-n-1)\) for \(n<i\le L\). Its anchors are outgoing
corners and its next corners are outgoing anchors. This places
the genuine samples at \(u_i\) and the new one at \(e\).
Step to the as yet unused outgoing anchor at level \(L\), then
across to level \(R\). Indeed \(L-R\in\{0,1\}\) and
\(e+2(L-n)+2(R-n)=b_n\). This gives \(2r\) contacts.

\paragraph{Selecting the samples.}
Use the first \(h\) omitted primaries and the required number of
following secondaries furnished by the action. Label the latter in
\emph{increasing} order \(v_0,v_1,\ldots\), and put \(l=D-v_{\rm last}\).
To use a list on return assign it to the \(b\)'s in reverse order.
\begin{itemize}
\item For plain, if \(l=1\) return on \(v_0,\ldots,v_{h-1}\),
drop the tip pair and count \((0,D-1)\). Otherwise return on
\(v_1,\ldots,v_h\). Skipping \(v_0\) separates the tip. Both pay
\(2h-1\).
\item For a tip with \(l=1\) return on \(v_1,\ldots,v_h\) and
count \((0,D-1)\). For \(l\ge3,\ u_0\ge4\) prepend an artificial
primary at time two, return on \(v_1,\ldots,v_{h+1}\) and drop
the first pair. For \(l\ge3,\ u_0=2\) use the additional corner
at \(e=v_1\) and return on \(v_2,\ldots,v_{h+1}\). Each pays \(2h\).
For \(l=3,\ h\ge2\) one may also use the first drawing, replacing
the last ground contact by \((u_1,D-3)\).
\item For coupled and boosted let \(x\) be the second secondary
before \(u_0\). Both \(x\) and \(u_0-x\) are at least three.
Prepend the artificial primary \(x-1\), using plain for coupled
and the short-exit tip above for boosted with \(l=1,3\), with
\(h+1\) outgoing samples. Replace the first anchor pair by
\((x,u_0)\). The corner at time \(x\) touches this next anchor.
The counts are \(2h+1,2h+2\).
\item For extra, \(l=1\), use the tip return on \(v_1,\ldots,v_h\).
The corner at \(D-1\) touches both time zero and \(u_0\).
For \(l\ge3,\ u_0\ge4\) prepend time two, use the additional
corner at \(v_1\) and return on \(v_2,\ldots,v_{h+2}\), omitting
the first pair. For \(l=3,\ u_0=2\) use that corner without
prepending, return on \(v_2,\ldots,v_{h+1}\) and add
\((u_1,D-3)\). These all pay \(2h+1\).
\end{itemize}

\subsection{Finite paths with arbitrary spacers}\label{cu:app:elastic}
The remaining singles use lists of unit edges with marked vertices.
A prescribed gap has base length \(b\) and either is fixed or has
one adjustable edge. To add \(2s\) steps replace that edge \(p\to q\)
by two strands from its endpoints, joined at radius \(s\), traversing
the second backwards. At radius \(j\) add to the endpoint one of
\[
   (0,0,-j),\qquad T(j),\qquad
   T^-(j)=(-\ceil{j/2},\floor{j/2}),\qquad
   I(j)=\begin{cases}T^-(j)&j<s,\\T(j)&j=s.\end{cases}
\]
Planar displacements keep \(z\) fixed. Use equal vertical strands
on a horizontal edge, equal \(T\) or \(T^-\) on a vertical edge,
or \(I\) at the left and \(T\) at the right of an \(x\)-edge.
Each strand is simple by depth or \(y-x\). In the last case the
inner strand below the tip has smaller sum than the outer one.
The inner tip has larger \(y-x\) than any point of the outer
strand. The two tips always differ by the original unit step.

For distinct edges enclose the strands in boxes in
\((x+y,y-x,z)\). A stair at a root of sum \(b\) uses respectively
\([b,b+1],[b-1,b],[b-1,b+1]\) for its sum, fixed height and an
increasing difference. A vertical strand keeps both planar
coordinates fixed. Exclude the returning root by starting its
radius at one. Check separation on at least one axis, the region
bounds, and adjacency at fixed marks. All marks before the terminal
are H's and consecutive marks are at least two steps apart.
These checks suffice simultaneously for every even extension.
The following list specifies the selection of all 428 paths.

\begin{enumerate}
\item \emph{Extra, \(l\ge5,\ u_0=2\).} Mark time zero, the \(h\)
primaries, \(v_1,\ldots,v_{h+2}\), and \(D\). Choose the last
\(i\ge1\) with \(u_i-u_{i-1}=2\), fixing this gap. If none exists
use row zero and minimum internal primary gap four. At \(h=2\)
in this latter case use row two if \(v_2-v_1=2\) and otherwise
require that gap to be at least four. The switch to \(v_1\) has
minimum three. This gives \(3+3+\sum_{h=4}^{28}h=406\) paths
in \file{Extra/H*.lean}.
\item \emph{Boosted, \(l\ge5\).} Add \(x\) after time zero to the
preceding list of marks. When \(x=3\) split by \(u_0-x=3\) or
\(\ge5\). Otherwise split independently by \(v_1-u_{h-1}=3\)
or \(\ge5\) and \(l=5\) or \(\ge7\). This gives six rows at
each of three heights in \file{ElasticRows.lean}.
\item \emph{Octet.} Include the start, the two omitted primaries,
the endpoint and the following one-based secondary offsets after
the respective primaries. Read the first applicable line, with
\(a,b,c\) the three target counts. The digits give successive base
gaps, the sixth in the first line fixed. The data are in \file{OctetRows.lean}.
\[
\begin{array}{lcccr}
\toprule
\text{test}&\text{start}&\text{first}&\text{second}&\text{gaps}\\\midrule
 a,c\ge7,\ u_1-u_0=2&3,4,5,6&-&2,3,5&5222323245\\
 a,c\ge7&4,5&-&2,3,4,5&725432225\\
 c\ge6&3&3,5&2,3,4&535433225\\
 \text{otherwise}&3,4,5&3,4&2&522352535\\\bottomrule
\end{array}
\]
The \(i\)-th secondary is at least \(2i-1\) steps from its primary
and \(2(m-i)+1\) from the next if the count is \(m\).
The latter bound increases by two for a final nonunit gap.
These bounds give the displayed minima, including the two exceptions
with a target of size three.
\end{enumerate}
The independent checker \file{routes.py} derives the gaps, reads
only the edge lists and recounts all the required contacts. For
example, it never assumes that an artificial primary or a dummy
is hydrophobic.

\subsection{A double is a smaller strip}
Take \(h+2\) omitted primaries followed by \(h+4\) secondaries.
Drop the first primary. Reserve the last secondary if it is at
\(D-1\), otherwise drop the first secondary. Write the remaining
times in increasing order as \(u_0,\ldots,u_h,v_0,\ldots,v_{h+2}\),
so \(e=u_0\ge4\) and \(f=v_{h+2}\le D-3\).

It is useful to separate the two geometric tasks. In local coordinates the first and last selected times $e,f$ must land one step apart. Only after building that strip will we attach its two ends to the surrounding walk.

Draw the segment from \(e\) to \(f\) from \((0,0,0)\) to \((0,0,1)\). Put \(a=\ceil{h/2}, b=\floor{h/2}\).
Each lane has anchors \((i+o,i,z)\), indexed in spatial order from
zero. The four lanes in traversal order have the following data.
\[
\begin{array}{cccc}
 (o,z)&\text{number}&\text{times in traversal order}&\text{spatial order}\\\hline
 (0,0)&a&u_0,\ldots,u_{a-1}&\to\\
 (1,1)&b&u_{a+1},\ldots,u_h&\gets\\
 (1,0)&b&v_0,\ldots,v_{b-1}&\to\\
 (0,1)&a&v_{b+3},\ldots,v_{h+2}&\gets
\end{array}
\]
In increasing spatial order take the \(y\)-step first for \(o=0\)
and the \(x\)-step first for \(o=1\). Extend the second step by a
vertical excursion away from the other layer. The ranges of \(x-y\)
are \([-1,0]\) and \([1,2]\), and the layers separate by height.
All projections lie in \([0,b]\times[0,a-1]\).
For \(v_0-u_h=2r+1\) join the middle two lanes at \((1,0)\)
directly if \(r=0\). Otherwise step to \((1,-1,1)\), go down
\(r\), step to \((1,0,1-r)\) and go up \(r-1\). Neither the
negative \(y\) column nor the negative heights at \((1,0)\)
occur on the lanes.

\paragraph{Two outer turns.}
Use the samples with indices \(a-1,\ldots,a+1\) on \(u\) and
\(b-1,\ldots,b+3\) on \(v\). For odd \(h\) reverse both lists
separately. Denote their positive successive spacings by \(p,q\)
and \(r,s,t,w\). Use the following table in coordinates relative to
\((a-1,a-1,0)\). For odd \(h\), before translating, apply
\((x,y,z)\mapsto(y,x-1,1-z)\) and traverse each word backwards.

\begin{center}\small
\begin{tabular}{@{}rllccc@{}}
\toprule
 &from \((0,0,0)\)&from \((1,0,0)\)&base gaps&edges I&edges II\\ \midrule
1&\texttt{YXZy}&\texttt{XYZYxZyxzy}&22,2224&\(-2,0\)&\(-2,4,-5,7\)\\
2&\texttt{YXZy}&\texttt{XYZZxxzy}&22,2222&\(-2,0\)&\(-2,0,5,0\)\\
3&\texttt{YXZy}&\texttt{XYZyZYxxzy}&22,2422&\(-2,0\)&\(-2,6,8,0\)\\
4&\texttt{YXZXyx}&\texttt{XYYxZZyxzy}&24,2224&\(-2,5\)&\(-2,-4,0,7\)\\
5&\texttt{YXYZyy}&\texttt{XYZZxxzy}&24,2222&\(0,-3\)&\(-2,0,5,0\)\\
6&\texttt{YzXXyZZx}&\texttt{YXZYxyxy}&44,2222&\(-3,-5\)&\(0,4,-5,7\)\\
7&\texttt{YXXZyx}&\texttt{XzYYZZxyxy}&24,82&\(-2,5\)&\(7,9\)\\\bottomrule
\end{tabular}
\end{center}
Lowercase steps are negative. A signed edge number is one-based
within its word. Extend that edge by a vertical excursion in the
indicated direction to supply the excess over the base gap.
Zero fixes the gap. Use the first applicable choice in each line.
\[
\begin{array}{c|llll}
 q=2 &1\ (w\ge4)&2\ (s=2)&3\\
 q\ge4 &7\ (r+s+t\ge8)&4\ (w\ge4)&5\ (p=2)&6
\end{array}
\]
In row 7 combine the first three spacings of the second list.
Summing the unit steps gives ends \((1,0,1)\) and \((0,0,1)\).
All internal projections satisfy \(x,y\ge0,\ -1\le x-y\le2\)
and \(x\ge2\) or \(y\ge1\), so the turns miss the lane rectangle
after placement. To check simplicity, on each column give a vertex
incident to an adjustable edge the entire closed vertical ray in
its extension direction. Give each other vertex its singleton.
These sets are disjoint on each column by inspection of the seven
rows, also checked by \file{routes.py}. Reading the positions at
the base partial sums, starting at index 0 on each list, gives
the two adjacent pairs \((1,0),(1,1)\) except in row 6 where
they are \((1,1),(2,3)\). At least one index in each is interior
to its turn. Their time differences exceed one since \(b\ge2\).

The lanes have \(h\) columns numbered \(0,\ldots,h-1\) at
\((\ceil{i/2},\floor{i/2})\). Column \(2j\) carries
\(u_j,v_{h+2-j}\), and column \(2j+1\) carries \(u_{h-j},v_j\).
Each ordered pair of equal or consecutive columns gives a distinct
primary--secondary adjacency. These \(3h-2\) pairs and the two
turn pairs yield \(3h\) contacts, except for the possible covalent
pair \(u_h,v_0\).

\paragraph{Attachment and shift.}
Let \(\sigma\) be zero normally and one for a shift. For descent
interchange \(x,y\) in the small strip first. Place it by
\[
              (x,y,z)\longmapsto(-1-\sigma-y,2-\sigma+x,z-1).
\]
The difference of the new horizontal coordinates is at least
three in the order \(y'-x'\). Their sum is in \([-2\sigma,3-2\sigma]\)
on ascent and \([-1-2\sigma,2-2\sigma]\) on descent, as needed
before the maps of \cref{cu:sec:frame}.

Start with one step down. Move to column \((0,1)\), descend to
depth \(e/2-1\), cross to \((-1,1)\), climb to depth one and
step onto the strip. At its exit climb to height \((D-f-3)/2\),
step in positive \(x\), descend to height zero and finish through
\((0,1,0),(1,1,0)\). Only the first exit column reaches difference
three, and the original strip at \((0,0)\) has height at most one.
The approach and exit use disjoint heights where their projections
coincide. If \(u_h+1=v_0\), we necessarily reserved \(D-1\), since
otherwise the discarded secondary intervenes. Its contact with the
origin restores the missing pair. Thus both placements pay \(3h\).

\subsection{Circular blocks, including cuts}\label{cu:app:blocks}
We now prove the local claim used in \cref{cu:lem:cut}. Use indices
in pricing order. The owner of a slot is the rule that issued it.
Give the last marker of the row a separate owner. Each track is
a consecutive cyclic list in its row, since the selection takes an
arc of the merged order. Even a rule ending at the end of the row
has a real closing marker before the wrap. Thus a positive block
on track indices \([a,z]\), with one owner on \([a,z)\), uses
a substring starting at offset \(r\) of that rule. If \(r>0\)
then \(a=0\), and if the closing marker is missing then \(z=n-1\).
All elapsed times in the block are therefore differences of actual
dates in the pricing direction, even if the track itself wraps.

The main bonus is placed at offset \(h=0\) or 1. For \(h=1\)
there are no deletions. A surviving main bonus at \(a+i\) needs
\(r+i=h\), \(a+i>0\) and \(a+i+3<n\). If \(r>0\) this would
give \(i>0\) and \(r+i\ge2\). Hence \(r=0\). Also any right
truncation leaves at least \(h+3\) intervals. A separate direct
bonus is always on a last interval of length at least four, with
real endpoints and an H one step before the end. If only this
bonus survives, use basic intervals. These observations also
settle rule 120. They explain the three-slot margin at the right
of the cut.

\paragraph{Two ways to leave a boundary.}
One may draw basic intervals in reverse and reflect by
\((x,y,z)\mapsto(w-y,w-x,z)\) on a block of width \(w\).
This extends the second step instead of the first. It leaves the
starting sum immediately and satisfies the strict upper bound
in \eqref{cu:eq:slab} if the last gap is short (two steps).
At a free track end the upper bound may be attained early.
For 1 and 146 this pays the pair from time one to the second
marker. The first interval is long with an incoming H, and the
last interval is short unless the track ends early.

For 4, 121 and 144 the first gap \(D\) has an interior H at \(t\)
with \(t\ge3,\ D-t\ge5\), both odd. The second gap is short,
possibly by insertion. Cross from \((0,0)\) to \((0,1)\) at
depth \((t-1)/2\), returning to the surface at \(t\). This H
touches both real markers. Step to \((0,2)\), descend to depth
\((D-t-3)/2\), cross through \((1,2)\) to \((1,1)\) and ascend.
Take the two-step reset through the unused surface point \((1,2)\).
The disjoint columns and the positive second depth prove simplicity.

For 5, 6, 122 and 145 a long first gap \(g\) precedes the paid
gap. In that gap the first interior H has odd distances \(s,t\ge3\)
from the ends. Cross from \((0,0)\) to \((0,1)\) at depth \(g/2-1\),
ascend to depth one, step below marker one and rise. Follow
\(J_{\floor{s/2}}\) at indices \(s,s-1,\ldots,0\) translated by
\((1,0,0)\). Its end at \((1,2,0)\) touches both markers.
Cross to \((2,2)\) at depth \((t-1)/2\) and ascend. The two
underground parts use disjoint columns. The path can reach sum
four early, but the following short gap leaves it immediately.
Finish any unpaid suffix by basic intervals.

\paragraph{The two longer patterns.}
In 3 the paid gap is second, has code 3 or 13, and is followed
by at least one more gap even under clipping. If the first gap
is long use the preceding drawing through the first inner H.
For a short first gap reverse and reflect the drawing for 4 through
the \emph{second} inner H, which is at least five steps after
the start and three before the end of its gap. The reversed
drawing can touch its final sum early. Use reversed basic intervals
for the suffix. Its last gap is short unless the end is free.

For 2 the deleted marker gives \(D-t\ge5\) in the first edited
gap, with \(t\ge3\) the interior H of the initial code 2.
A short next gap admits the drawing for 4. For a long next gap
of length \(g\), keep that drawing through time \(t\), step to
\((0,2)\), cross to \((0,3)\) at depth \((D-t-5)/2\), return
to the surface and go via \((1,3),(1,2)\) to \((1,1)\).
Step down, move under \((1,2)\), cross to \((2,2)\) at depth
\(g/2-1\) and ascend. Thus the second visit to column \((1,2)\)
stays below ground. Again finish by reversed basic intervals.
If no suffix remains the long last gap implies a free end.

\paragraph{The fixed cases.}
The preceding drawings treat 12 tags. All other rules have
\(h=0\) and edited width two or three. Hence every remaining
positive main charge has the entire rule present. There are 49
rules of width two, 11 of width three and three (100, 148, 149)
with width depending on insertion. The electronic certificates
below give the paths. We give two examples before describing the other families.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick]
\foreach \j/\x/\y in {0/0/0,1/0/1.8,2/1.05/2.6,3/1.05/.8,4/3.55/.8,5/2.5/0,6/2.5/1.8,7/3.55/2.6,8/6.05/2.6}{
 \coordinate (p\j) at (\x,\y);
}
\draw[clay,densely dashed,line width=1.1pt] (p0)--(p3) (p0)--(p5)
 (p1)--(p6) (p2)--(p7) (p4)--(p7);
\draw[sea,line width=1.55pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7)--(p8);
\foreach \j in {0,...,8}{
 \node[draw=ink,fill=white,circle,inner sep=1pt,minimum size=5mm,font=\small] at (p\j) {\j};
}
\draw[ink,->] (-.95,-.4)--(-.27,-.09);
\node[anchor=east,ink,font=\small] at (-.85,-.42) {entrance};
\node[anchor=north,font=\small,ink] at (6.05,2.25) {last marker};
\end{tikzpicture}
\caption{Rule 123. Labels are time offsets from \(u\). The solid
walk visits all eight vertices of a cube. Its five unused edges
(dashed) are contacts. The sixth contact joins the original start
to the vertex labeled 1.}\label{cu:fig:cube}
\end{figure}

For 123 the first original gap has length \(u\), the other
four have code 1. Delete markers 1, 2 and 3. All times from \(u\)
to \(u+8\) carry H. Cross from \((0,0)\) to \((0,1)\) at depth
\(u/2\) and ascend to depth one at \(u\). Starting there use
\(Z\,Y\,\bar Z\,X\,\bar Y\,Z\,Y\,X\), as in \cref{cu:fig:cube}.
The earlier points of the entrance miss the cube. At offsets
6 and 8 we hit exactly the required diagonal pins. The only point
of sum four is the last. This proves the six contacts even at \(u=2\).

For 100, 101 and 161 write \(0,u,d,n'\) for the original marker
times. Delete \(u\), and denote by \(t,c\) the first two inner
H times between \(u\) and \(d\). Enter as in 123. Step to
\((-1,1,-1)\), extend the vertical step up there by the staircase
\(T\) of radius \((t-u-3)/2\) on both layers and step to
\((0,1,0)\) at \(t\). Step to \((0,2,0)\) and similarly extend
the downward step by radius \((c-t-2)/2\). From \((0,2,-1)\)
step to column \((1,2)\), cross to \((1,1)\) at depth
\((d-c-1)/2\) and ascend. Finish with a short reset and any
remaining basic interval. The two staircases have sums \(0,1\)
and \(2,3\), respectively. The exit uses positive \(x\).
The four contacts are \((0,t),(u,t),(u,c),(t,d)\).

\subsection{How to draw the other fixed patterns}\label{cu:app:fixed}
This section completes the instructions for all 75 tags. In the
two-gap drawings below let the original markers be \(0,u,d,n'\),
deleting \(u\), unless additional deletions are specified. An
\emph{arch} follows a horizontal edge with the necessary downward
extension. A \emph{stair} follows a vertical edge with the necessary
\(T\) extension. Both operations set their radius to half the excess
duration. An \emph{inset} H is the first inner H for codes
\(2,3,7,13,17\) and the second for \(5,15\). Either choice is at least
three steps from both ends. All instructions involving an offset
from a marker refer to the actual input time, even for a deleted marker.

\paragraph{Adjacent turns and bridges.}
For 109, 110, 140 and 148--151 take an inset \(t\) in the first
gap. Cross to \((0,1,0)\) by an arch ending at \(t\). Take an
arch through \((-1,1),(-1,2)\) on the ground from \(t+1\) to
\(u-1\), then step to \((0,2,0)\). Take the stair down there
ending at \(c\), the inset in the second gap if available, otherwise
\(u+1\). Use the same exit from \(c\) as for 100. The regions
have sums \(0,1\), then \(2,3\) on \(x\le0\), then \(x>0\).
The pairs \((0,t),(t,u),(t,d)\) always count. An inset at \(c\)
adds \((u,c)\) and an H at \(d+1\) adds \((u,d+1)\). At least
one is available, and both for the five-contact rules.

For 93 and 107 use the same first arch. If \(d-u\ge4\) use the
preceding path with \(c=u+1\). Otherwise step to \((0,2,0)\)
at \(t+1\) and reach \((1,2,-1)\) at \(u\) by a stair down then
a step east. Finish via \((1,1,-1),(1,1,0),(1,2,0),(2,2,0)\).
Equivalently take the downward step first and stretch the east
step as in 93. Both give \((0,t),(t,d),(u,d+1)\).

\paragraph{Returning through the first corner.}
For 116, 117, 124 and 125 enter as in 123 through time \(u\).
Step to \((1,1,-1)\) at \(d-1\), inserting an arch through
\((0,2),(1,2)\) at depth one if \(d-u>2\). Rise to the pin,
then visit \((0,1,0)\) at \(d+1\) and \((0,2,0)\) at \(n'-2\).
For \(n'-d>4\) insert an arch through \((-1,1),(-1,2)\) between
the last two sites. Finish via \((1,2,0)\). This return misses
the entrance by height or negative \(x\). Time \(d+1\) touches
both 0 and \(u\). The exit bits of the middle and last long gaps
add \((u,d-1)\) and \((d,n'-1)\) respectively when present.

For 90, 91 and 112--115 use the same pins and return along
\(J_{(n'-d-4)/2}\) backwards from \(d\) to \(n'-2\), then finish
as above. The entrance stays below ground except at its endpoints.
For 112--115 enter as for 123 through \(u\). Place the second
gap's inset \(t\) at \((0,2,-1)\) by an arch through
\((-1,1),(-1,2)\) from \(u+1\) to \(t-1\) at depth one.
Use an arch through \((1,2),(1,1)\) at depth one from \(t+1\)
to \(d-1\). For 90 and 91 instead go down two and cross by
an arch at depth two to \((0,1,-2)\) at the first gap's inset
\(t\). Use a stair up at \((-1,1)\) from \(t+1\) to \(u-1\).
Step to \((0,1,-1)\) and proceed as for 124 up to \(d\).
The contact between \(u,t\) augments the two corner contacts.
The middle outgoing pair is used in 114 and 115, the final one
in 90, 113 and 115.

\paragraph{Turning immediately after a deletion.}
In 98, 99, 102--105, 108 and 158 we have \(d=u+2\).
Enter as in 124 up to \(d+1\), then step to \((0,2,0)\).
If \(n'-d=4\) finish via \((1,2,0)\). Otherwise take a stair
down ending at \(t\), then an arch at depth one to \((1,2,-1)\)
by \(n'-2\), rise and finish. The stair uses \(x\le0\) and
depths zero and one. The arch leaves depth one or moves to \(x=1\).
Use \(t=d+3\) except for codes 5 and 15 after \(d\), and code
18 for 98, 99 and 158, where we take the second inner H.
Count \((0,d+1),(u,d+1)\) and any guaranteed pairs from
\((1,u),(u,t),(d,n'-1)\), requiring separation at least three
and using \(t\) only on a long enough exit. In 104 and 105
also delete the original marker at \(d+2\). Then \(d+3\) is
hydrophobic and \((d+2,n'-1)\) contributes as well.

\paragraph{Bends.}
For 126--133 write \(c,w\) for the first two inner H times after
\(u\). End the first interval at \(d\) by a ground return.
For 126, 127, 132 and 133 use one raised pair \(u,c\).
Count \((u,c),(0,d-1),(u,d-1)\), adding \((1,u)\) for 132 and
133. For 128--131 with \(u>2\) take outgoing times \(x,u\)
and returning times \(w,c\) in outward order. For 128 and 129
use \(x=t-1\) with first-gap inset \(t\), otherwise use 2.
If \(u=2\) use the additional corner construction on \(u,w\)
with corner \(c\). The two contacts of \(u\) with \(c,w\) are
supplemented by \((t,u)\) for 128 and 129. The first interval has
\(x\)-coordinate at most zero before \(d\), so append a basic
interval, adding \((d,n'-1)\) for odd tags.

\paragraph{Stretching the cube.}
For 155, 156, 159 and 160 the original times are
\(0,u,u+2,c,d,d+2\), keeping just \(0,d,d+2\).
Use \cref{cu:fig:cube}, reaching vertices 4 and 6 at \(c,d\).
Stretch edges \(3\to4\) and \(4\to5\) by arches.
At most one stretches since \(d=c+2\) or \(c=u+4\).
Count \((0,u+1),(u+1,d),(u+2,d+1),(c,d+1)\).
For 155 and 159 add \((u,d-1)\), for 156 and 160 add
\((u,u+3)\). The two richer tags 155 and 156 have both of
these pairs and one more, respectively \((u+3,c)\) and
\((c,d-1)\).

\paragraph{The remaining step words.}
The electronic table \file{paths.txt} uses uppercase positive
steps and lowercase negative steps. A prefix \texttt{!} makes
a downward arch, \texttt{+} and \texttt{-} use \(T,T^-\), and
\texttt{>} and \texttt{<} use the mixed pair in positive and
negative \(x\) order. Gaps are listed in traversal order.
Negative entries denote fixed lengths of the indicated magnitude,
positive entries minima with one adjustable edge each. Thus the
table and the sample choices here suffice without a path search.

For 88, 89, 136 and 137 take two secondary samples before \(u\)
and two after. Take the first two in each gap, except that 88
and 89 skip the first in the initial gap of code 15. Minimum
spacings through \(d\) are \(3,2,3,3,2,3\). Take the first fitting
\file{narrow} row. The nine rows cover these spacings, checked
by truncating even numbers at eight and odd numbers at nine.
All four samples touch \(u\). Append a basic interval as for bends.

For 92, 94--97, 152 and 154 use the identically numbered row.
Take the original gaps, splitting a literal 18 at the second
inner H. This gives two odd gaps of at least three. A \texttt{J}
is kept whole with minimum four. Count the original markers,
the H inside each 1, the two boundary H's of each \texttt{J}
or 18, and the point of subdivision. For instance 92 has
step word \texttt{zYZXz!YxZXX}. With third gap \(4+2s\), the
pairs of base vertices \((0,3),(2,5),(2,7),(3,8),(4,9)\)
remain contacts after adding \(2s\) to indices above 5.

For the final nine rules write \(0,u,v,d,n'\) for the original
times. In the table \(a\) is the first inner H before \(u\).
Use \(b\) for the next one in 8 and the first between \(u,v\)
in 138 and 139. Use \(c\) for the first between \(v,d\), or the
second in 118 and 119. Include all original markers and just
these indicated extra times when matching gaps, in increasing
order. In the two rows with \(u=2,v=4\) include only \(c\)
as an extra time. Take the first fitting path of the named family.
\begin{center}\small
\begin{tabular}{@{}llcl@{}}
\toprule
Tags&Family&First pin&Contacts through \(d\)\\\midrule
7&Across&\(u\)&\((a,v),(v,c)\)\\
143&Rich&\(u\)&\((0,u+1),(a,v),(v,c)\)\\
8&Spaced&\(v\)&\((a,u),(b,u),(u,c)\)\\
118,119&Twice&\(v\)&\((0,3),(2,5),(2,c)\)\\
134,135&Short&\(u\)&\((1,4),(4,c)\)\\
138,139&Trio&\(v\)&\((a,u),(u,b),(u,c)\)\\\bottomrule
\end{tabular}
\end{center}
Here \(d\) is the second pin. Tags 119, 135 and 139 add
\((d,n'-1)\). For Twice and Short split by \(d-c=3\) or
\(\ge5\), for Trio also by \(v-b=3\) or \(\ge5\), and for
Spaced by \(c-v=3\) or \(\ge5\). This accounts for all twelve
words. The program \file{paths.py} checks the pin positions,
contact counts and disjoint boxes for all these extensions.
The accompanying guide indexes each family by its Lean proof.
The declaration \file{completeTiles} in \file{PaperProof.lean}
assembles all 63 cases. Together with the boundary argument
this proves \eqref{cu:eq:draw}.

\clearpage
\section{The full row catalogue}\label{cu:app:catalogue}
This section specifies the input to both the tiling algorithm and
the six graph checks. Rows carry the numerical identifiers of their
proofs. The four prices in order are small low, small high, large
low and large high. A pattern is a sequence of sets of interval codes.
A number denotes itself. The star accepts every code. All other sets
are given below.
\begin{center}\small\renewcommand{\arraystretch}{1.222}
\begin{tabular}{@{}ll@{\qquad}ll@{\qquad}ll@{}}
\toprule
\texttt{Z}&\(\{0,9\}\) & \texttt{E}&\(\{2,3,5,13,15\}\) & \texttt{K}&\(\{5,8,15,18\}\)\\
\texttt{A}&\(\{3,13\}\) & \texttt{F}&\(\{7,17\}\) & \texttt{M}&\(\{4,5,8,15,18\}\)\\
\texttt{B}&\(\{2,3,13\}\) & \texttt{G}&\(\{2,7,17\}\) & \texttt{N}&\(\{6,7,8,17,18\}\)\\
\texttt{C}&\(\{5,15\}\) & \texttt{I}&\(\{2,3,5,7,13,15,17\}\) & \texttt{O}&\(\{2,3,4,5,6,7,8,13,15,17,18\}\)\\
\texttt{D}&\(\{4,5,15\}\) & \texttt{J}&\(\{8,18\}\) & \texttt{Q}&\(\{0,1,2,3,4,5,6,7,8,13,15,17,18\}\)\\
\bottomrule
\end{tabular}
\end{center}
In physical rules 1--8 the codes are literal, including the distinction
between 0 and 10. Here \texttt{S} is 0 or 1, \texttt{L} is any other interval
and \texttt{R} means zero or more \texttt{L}'s followed by one \texttt{S}.
In physical rules numbered 88 or above, replace 10 by 0 before matching.
In compressed rules use the codes as printed, so \texttt{Z} denotes
either a single empty or a block of at least two empties.

\paragraph{Extra rules for the graph only.}
The 67 physical rules with numbers above 8 occur verbatim in the
compressed dictionary. The 18 below complete it. They do not edit the
word directly. Their expansion into physical rules is proved in
\cref{cu:sec:expansion}.
\begin{center}\small\renewcommand{\arraystretch}{1.222}
\begin{tabular}{@{}rlrrrr@{}}
\toprule
ID & Pattern & \multicolumn{4}{c}{Prices}\\
\midrule
106 & \texttt{2 Z 2 Z} & 11 & 11 & 10 & 10\\
111 & \texttt{* A Z 1} & 48 & 48 & 48 & 48\\
141 & \texttt{A Z F 1} & 46 & 46 & 44 & 44\\
142 & \texttt{C Z F 1} & 48 & 48 & 48 & 48\\
147 & \texttt{D Z 1} & 24 & 24 & 24 & 24\\
153 & \texttt{A Z A *} & 35 & 35 & 34 & 34\\
157 & \texttt{2 Z 2 *} & 11 & 11 & 10 & 10\\
162 & \texttt{* A * 1} & 48 & 48 & 48 & 48\\
163 & \texttt{* A * * 1} & 48 & 48 & 48 & 48\\
164 & \texttt{* A * * * 1} & 48 & 48 & 48 & 48\\
165 & \texttt{M * 1} & 24 & 24 & 24 & 24\\
166 & \texttt{M * * 1} & 24 & 24 & 24 & 24\\
167 & \texttt{M * * * 1} & 24 & 24 & 24 & 24\\
168 & \texttt{M * * * * 1} & 24 & 24 & 24 & 24\\
169 & \texttt{2 * 1} & 11 & 11 & 10 & 10\\
170 & \texttt{2 * * 1} & 11 & 11 & 10 & 10\\
171 & \texttt{2 * * * 1} & 11 & 11 & 10 & 10\\
172 & \texttt{2 * * * * 1} & 11 & 11 & 10 & 10\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Reading the physical tables.}
The deletion list contains original zero-based marker offsets.
The entry \(a/b\) assigns \(b\) contacts to offset \(a\).
A plus sign in column \(d\) adds one contact at the last interval's
start. A plus in column \(u\) inserts a dummy two steps after that
start if the last gap exceeds two. A blank means no operation.
The route column identifies the corresponding drawing family in
the electronic appendix. The zero-price ordinary option is implicit.
\clearpage
\subsection*{Physical edits, part 1 of 2}
\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.226}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rllrrrrcccc@{}}
\toprule
ID & Pattern & Route & \multicolumn{4}{c}{Prices} & Delete & \(a/b\)& \(d\)& \(u\)\\
\midrule
1 & \texttt{D R} & lead & 24 & 24 & 24 & 24 &  & 0/1 &  & \\
2 & \texttt{2 * R} & join & 11 & 11 & 10 & 10 & 1 & 0/2 &  & \\
3 & \texttt{* A L R} & delay & 48 & 48 & 48 & 48 &  & 1/2 &  & \\
4 & \texttt{A S} & pad & 48 & 48 & 48 & 48 &  & 0/2 &  & \\
5 & \texttt{10 2 *} & pad & 11 & 11 & 10 & 10 &  & 1/2 &  & +\\
\addlinespace[3pt]
6 & \texttt{10 F 1} & pad & 48 & 48 & 48 & 48 &  & 1/2 &  & \\
7 & \texttt{2 0 2 *} & across & 11 & 11 & 10 & 10 & 2 & 0/2 &  & \\
8 & \texttt{A 10 A *} & spaced & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
88 & \texttt{15 A *} & offset & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
89 & \texttt{15 A N} & offset & 83 & 84 & 82 & 85 & 1 & 0/4 & + & \\
\addlinespace[3pt]
90 & \texttt{I Q J} & higher & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
91 & \texttt{I Q D} & higher & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
92 & \texttt{1 1 J 1} & five & 46 & 48 & 44 & 50 & 1,3 & 0/5 &  & \\
93 & \texttt{2 0 1} & bridge & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
94 & \texttt{1 18 1 1} & arches & 70 & 72 & 68 & 74 & 1,2 & 0/6 &  & \\
\addlinespace[3pt]
95 & \texttt{1 1 18 1} & arches & 70 & 72 & 68 & 74 & 1,3 & 0/6 &  & \\
96 & \texttt{J 1 J 1} & arches & 70 & 72 & 68 & 74 & 1,3 & 0/6 &  & \\
97 & \texttt{1 J 1 J} & arches & 70 & 72 & 68 & 74 & 1,2 & 0/6 &  & \\
98 & \texttt{* 1 K} & relaxed & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
99 & \texttt{* 1 18} & relaxed & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
\addlinespace[3pt]
100 & \texttt{* A *} & exchange & 24 & 24 & 24 & 24 & 1 & 0/4 &  & +\\
101 & \texttt{* A 1} & exchange & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
102 & \texttt{M 1 4} & direct3 & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
103 & \texttt{M 1 K} & direct3 & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
104 & \texttt{M 1 1 J} & direct4 & 70 & 72 & 68 & 74 & 1,3 & 0/6 &  & \\
\addlinespace[3pt]
105 & \texttt{1 1 1 J} & direct4 & 46 & 48 & 44 & 50 & 1,3 & 0/5 &  & \\
107 & \texttt{B 1 1} & before pair & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
108 & \texttt{1 1 C} & relaxed & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
109 & \texttt{A F 1} & pair & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
110 & \texttt{C F 1} & pair & 83 & 84 & 82 & 85 & 1 & 0/5 &  & \\
\addlinespace[3pt]
112 & \texttt{* E D} & hook & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
113 & \texttt{* E J} & hook & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
114 & \texttt{* F D} & hook & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
115 & \texttt{* F J} & hook & 83 & 84 & 82 & 85 & 1 & 0/5 &  & \\
116 & \texttt{* N D} & revisit & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
\addlinespace[3pt]
117 & \texttt{* N J} & revisit end & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
118 & \texttt{1 1 C *} & twice & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
119 & \texttt{1 1 C N} & twice & 59 & 60 & 58 & 61 & 1 & 0/3 & + & \\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\subsection*{Physical edits, part 2 of 2}
\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.291}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rllrrrrcccc@{}}
\toprule
ID & Pattern & Route & \multicolumn{4}{c}{Prices} & Delete & \(a/b\)& \(d\)& \(u\)\\
\midrule
120 & \texttt{N} & plain & 24 & 24 & 24 & 24 &  & 0/1 &  & \\
121 & \texttt{A *} & pad & 11 & 11 & 10 & 10 &  & 0/2 &  & +\\
122 & \texttt{O 2 *} & pad & 11 & 11 & 10 & 10 &  & 1/2 &  & +\\
123 & \texttt{* 1 1 1 1} & cube & 33 & 36 & 30 & 39 & 1,2,3 & 0/6 &  & \\
124 & \texttt{* * D} & ret & 11 & 12 & 10 & 13 & 1 & 0/2 &  & \\
\addlinespace[3pt]
125 & \texttt{* * J} & closed & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
126 & \texttt{* F *} & bend & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
127 & \texttt{* F N} & bend & 59 & 60 & 58 & 61 & 1 & 0/3 & + & \\
128 & \texttt{E A *} & bend & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
129 & \texttt{E A N} & bend & 59 & 60 & 58 & 61 & 1 & 0/3 & + & \\
\addlinespace[3pt]
130 & \texttt{* A *} & bend & 11 & 11 & 10 & 10 & 1 & 0/2 &  & \\
131 & \texttt{* A N} & bend & 35 & 36 & 34 & 37 & 1 & 0/2 & + & \\
132 & \texttt{M F *} & entry & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
133 & \texttt{M F N} & entry & 83 & 84 & 82 & 85 & 1 & 0/4 & + & \\
134 & \texttt{1 1 2 *} & short & 11 & 11 & 10 & 10 & 2 & 0/2 &  & \\
\addlinespace[3pt]
135 & \texttt{1 1 2 N} & short & 35 & 36 & 34 & 37 & 2 & 0/2 & + & \\
136 & \texttt{A A *} & narrow & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
137 & \texttt{A A N} & narrow & 83 & 84 & 82 & 85 & 1 & 0/4 & + & \\
138 & \texttt{2 2 2 *} & trio & 35 & 36 & 34 & 37 & 1 & 0/3 &  & \\
139 & \texttt{2 2 2 N} & trio & 59 & 60 & 58 & 61 & 1 & 0/3 & + & \\
\addlinespace[3pt]
140 & \texttt{2 F 1} & pair & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
143 & \texttt{2 1 2 *} & across & 35 & 36 & 34 & 37 & 2 & 0/3 &  & \\
144 & \texttt{A 1} & pad & 48 & 48 & 48 & 48 &  & 0/2 &  & \\
145 & \texttt{O G 1} & pad & 48 & 48 & 48 & 48 &  & 1/2 &  & \\
146 & \texttt{D 1} & lead & 24 & 24 & 24 & 24 &  & 0/1 &  & \\
\addlinespace[3pt]
148 & \texttt{I I *} & pair & 24 & 24 & 24 & 24 & 1 & 0/4 &  & +\\
149 & \texttt{I I M} & pair & 48 & 48 & 48 & 48 & 1 & 0/5 &  & +\\
150 & \texttt{I I 1} & pair & 83 & 84 & 82 & 85 & 1 & 0/5 &  & \\
151 & \texttt{I O 1} & pair & 59 & 60 & 58 & 61 & 1 & 0/4 &  & \\
152 & \texttt{J 1 1 J 1 1} & repeatTile & 105 & 108 & 102 & 111 & 2,3,4 & 0/9 &  & \\
\addlinespace[3pt]
154 & \texttt{* J 1 1 J 1} & shifted & 105 & 108 & 102 & 111 & 1,2,4 & 0/9 &  & \\
155 & \texttt{* 1 M 1 1} & early & 57 & 60 & 54 & 63 & 1,2,3 & 0/7 &  & \\
156 & \texttt{* 1 1 N 1} & late & 57 & 60 & 54 & 63 & 1,2,3 & 0/7 &  & \\
158 & \texttt{M 1 18} & direct5 & 83 & 84 & 82 & 85 & 1 & 0/5 &  & \\
159 & \texttt{* 1 0 1 1} & notch & 9 & 12 & 6 & 15 & 1,2,3 & 0/5 &  & \\
\addlinespace[3pt]
160 & \texttt{* 1 1 0 1} & notch & 9 & 12 & 6 & 15 & 1,2,3 & 0/5 &  & \\
161 & \texttt{* A 1} & exchange & 48 & 48 & 48 & 48 & 1 & 0/4 &  & \\
\bottomrule
\end{tabular*}
\end{center}

\clearpage\endgroup
\begingroup
\chapter{A 3/4-approximation on the FCC lattice}\label{ch:fc}
\newcommand{\fcc}{\Lambda}
\newcommand{\dir}{\mathcal D}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\rate}[1]{[\,#1\,]}
\newcommand{\gap}{\mathbf a}
\newcommand{\sco}{\operatorname{sc}}
\newcommand{\prc}{\mathcal P}
\newcommand{\gn}{\mathcal G}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\projectbase}{\hpGit/blob/\hpSnapshot/HP3D}
\newcommand{\proofbase}{\projectbase/Lean}
\newcommand{\src}[1]{\href{\proofbase/HP3D/#1.lean}{\mbox{\textsf{#1}}}}
\newcommand{\filelink}[2]{\href{\proofbase/#1}{#2}}
\newcommand{\guide}[1]{\par\smallskip\noindent{\small\raggedright\textcolor{sea}{\sffamily\bfseries Formal proof}\enspace #1\par}\smallskip}
\newcommand{\notehead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\section{Building an approximation algorithm from bridges}\label{fc:sec:algorithm}

Two words with the same number of hydrophobic residues can present quite
different folding problems. In $\HH^h$ we can fill the interior of a
three-dimensional box, losing contacts mainly at its surface. In
$(\HH\PP)^h$ each internal $\HH$ must leave room for two distinct polar
neighbors. Those neighbors also occupy space near other hydrophobic
residues. On the face-centered cubic lattice every edge lies in four
triangles, so even a single compulsory polar neighbor has consequences
beyond its own edge.

A useful way to compare the two examples is to ask how much of the
boundary of the hydrophobic set is forced by the word. We do this twice.
First we count incidences at the two ends of the polar runs. Then we
follow certain nearly extremal neighborhoods until they change shape.
This gives an upper bound against which several quite different
constructions can compete. The key to the running time is that the
algorithm need never decide \emph{which} construction wins.

\subsection{Model and result}
In Cartesian coordinates we use the lattice $\fcc$ of even-sum triples and the steps $\dir=\{d\in\ZZ^3:\|d\|^2=2\}$ of Table~\ref{tab:lattices}. For a fold $p$ we write $\sco_w(p)=S_w(p)$.

\begin{theorem}\label{fc:thm:main}
There exist a deterministic single-tape Turing machine with finitely
many states and a polynomial $p$ such that on every finite word $w$ the
machine halts within $p(|w|)$ steps and outputs a fold $x$ satisfying
\[
                  4\sco_w(x)\ \ge\ 3\opt(w).
\]
One bit encodes each input letter. Four bits encode each of the
$\max(n-1,0)$ output steps, with the first site at the origin if $n>0$.
\end{theorem}

The three-dimensional triangular lattice of Agarwala et al.~\cite{agarwala,conference}
is the FCC lattice in these coordinates. Their improved star construction
gives a ratio of $3/5$ for large hydrophobic populations
\cite[\S3.6]{conference}. Exact search for optimal FCC structures has
also been developed, for example by Mann, Will and Backofen~\cite{cpsp}.
Our concern is the worst-case guarantee for a linear chain, with no
auxiliary side chains and no restriction on the length of a polar run.
The polynomial in Theorem~\ref{fc:thm:main} can have an extremely large
degree. The proof is an existence argument for a uniform algorithm.

\subsection{Bridges and prices}

Use oblique coordinates by sending
\[
        (x,y,z)\longmapsto(x+y,y+z,x+z).
\]
The inverse has coordinates $(X+Z-Y,X+Y-Z,Y+Z-X)/2$. In the oblique
basis the allowed steps are $\pm e_i$ and $e_i-e_j$ for $i\ne j$.
In particular every coordinate changes by at most one in a step.
We call $z$ the height and $e_3$ the upward step.

Represent a piece of $n$ residues by $n$ steps from a virtual origin.
The occupied sites are the nonempty partial sums. The initial step
places the first residue and is discarded when reporting a full fold.
A \emph{bridge} is a simple piece whose occupied heights are strictly
positive and at most the final height. The empty piece is also a bridge.
Concatenation translates the second piece by the last displacement of the
first. The two sets of occupied heights are disjoint, and the first
step of the second piece supplies the joining bond. All internal
contacts survive. A \emph{run of steps} is a nonempty straight segment
in a single direction. Run budgets add under concatenation.

For $h>0$ hydrophobic residues remove the two terminal polar tails and
write the remaining word as
\[
      B(\gap)=\HH\PP^{a_1}\HH\PP^{a_2}\cdots\HH\PP^{a_h},
                 \qquad a_h=0.
\]
When we cut this list, the last gap of an individual block may be
nonzero. Define $g$ to be the number of positive entries, $\ell$ the
number at least two and $r$ the number of maximal positive runs.
For instance $(2,1,0,0,2,0)$ has $(h,g,\ell,r)=(6,3,2,2)$.
For \emph{every} list, including the empty one, put
\begin{equation}\label{fc:eq:price}
  \prc(\gap)=29380h+5876-2926g-4338r-4464\ell.
\end{equation}
The coefficients come from a single correction to the FCC ceiling. For a fold of the full trimmed core, put $D_*=\sum_x d_x$ as in~\eqref{eq:commonprice}. Substitution gives
\[
 \prc(\gap)-5876\,\sco=1469D_*+12g+69r-57\ell .
\]
Thus the entire upper bound amounts to the signed inequality of Lemma~\ref{fc:lem:signed}. We use the same price on pieces for bookkeeping. The upper bound is needed only for the full core.

For an integer
$k\ge0$ let $V_k(\gap)$ denote the maximum score of a bridge for
$B(\gap)$ with at most $(k+1)h$ runs of steps. Define
\[
             \gn_k(\gap)=23504 V_k(\gap)-3\prc(\gap).
\]
Thus nonnegative gain means achieving three quarters of the price.
We isolate the three assertions needed by the algorithm.

\begin{prop}[Few hydrophobic residues]\label{fc:prop:small}
For each fixed $H_0$ there is a bound $b$ such that every word with
fewer than $H_0$ hydrophobic residues has an optimum with at most $b$
runs of steps, including a virtual first step.
\end{prop}
\begin{prop}[Upper bound]\label{fc:prop:price}
For the whole list ending in zero, $5876\opt(w)\le\prc(\gap)$.
\end{prop}
\begin{prop}[Fixed blocks]\label{fc:prop:fixed}
There exist integers $k\ge0$ and $M>0$ such that $\gn_k(\gap)\ge0$
for every list of exactly $M$ nonnegative integers.
\end{prop}

The quantifier on gap lengths in Proposition~\ref{fc:prop:fixed} is
important. There are infinitely many lists at this one block size.
Section~\ref{fc:sec:routing} proves Proposition~\ref{fc:prop:small} by routing
outside disjoint cubes. Section~\ref{fc:sec:upper} proves
Proposition~\ref{fc:prop:price}. The rest of this chapter proves
Proposition~\ref{fc:prop:fixed}.

\subsection{One algorithm for all lengths}

At a cut the two positive runs meeting the cut may coalesce. Thus
$r(\gap\mathbf b)\ge r(\gap)+r(\mathbf b)-1$. All other counts
in~\eqref{fc:eq:price} are additive, giving
\[
  \prc(\gap)+\prc(\mathbf b)-\prc(\gap\mathbf b)\ge5876-4338=1538.
\]
By concatenation,
\begin{equation}\label{fc:eq:gain}
 \gn_k(\gap\mathbf b)\ge\gn_k(\gap)+\gn_k(\mathbf b)+4614.
\end{equation}
The same inequality holds for the gains of particular bridges if
the left side uses their concatenation. This constant gain at a cut
will pay for an arbitrary incomplete block.

\begin{proof}[Proof of Theorem~\ref{fc:thm:main} from the three propositions]
Fix $k,M$ as above and apply Proposition~\ref{fc:prop:small} with
$H_0=(20M+4)M$, increasing $b$ to at least one.
Use the following two searches.
\begin{enumerate}
\item If $h<H_0$, maximize the score of the whole word over simple
pieces with at most $b$ runs. Impose no height constraint. This search
attains the optimum.
\item Otherwise split $\gap$ from the left into $t=\floor{h/M}$ complete
blocks and $s=h-tM$ remaining entries. For each complete block take a
maximizing bridge with at most $(k+1)M$ runs. Concatenate them, use
upward steps on the remainder and restore both terminal polar tails
by upward steps before and after the resulting bridge.
\end{enumerate}
All joins in the second branch are between bridges. The score on the
remaining $s$ entries is nonnegative, so their gain is at least
$-88140s-17628$, also for $s=0$. Joining the $t$ full blocks to this
remainder and using~\eqref{fc:eq:gain} gives gain at least
\[
          4614t-88140s-17628\ge0
       \qquad(t\ge20M+4,\quad 0\le s<M).
\]
The tails preserve the score. Hence $4\cdot5876\sco_w(x)\ge3\prc(\gap)$
and Proposition~\ref{fc:prop:price} proves the desired comparison.

For a run budget $b'$ and a piece of length $m$, enumerate the
$(12(m+1))^{b'}$ lists of direction--length pairs with lengths
in $\{0,\ldots,m\}$. Zero lengths pad shorter descriptions. Reject
length mismatches, coincident occupied sites and, for bridges, height
violations. Rank an invalid candidate at zero and a valid one at
one plus its score. Keep the last maximum in a fixed order. There
is always a valid choice, including for the empty word.

There are at most $n$ complete blocks. The two budgets $b$ and
$(k+1)M$ are constants independent of $n$. A candidate uses polynomial
space and time even with unary counters. For example, recompute the
two partial sums for each index pair and test lattice differences
against the twelve directions. A fixed number of tapes suffices, and
the usual simulation by sweeps of a single tape costs polynomial
overhead. The first two output bits indicate vanishing of the first
and second Cartesian coordinates of a step. The last two are sign
bits of its nonzero coordinates in order. With a third tape symbol
for blank, even trailing zero bits are unambiguous. This proves the
stated machine bound.
\end{proof}

\guide{\src{Target}, \src{Paper}, \src{Blocks}, \src{Stack},
\src{Large}, \src{Reduction}, \src{Select}, \src{SearchTime}.
The formal time proof compiles the searches, including slicing and
output, and \src{FiniteControl} restricts the control states.}

\paragraph{What changes when a loop is redistributed?}
In panels B and C of Figure~\ref{fc:fig:walks} the same 18 H sites span 53 edges. Changing the sequence releases nine bonds. How much of the gain would one predict from the word alone? In~\eqref{eq:commonprice} the term $U$ depends only on the gap list. To compute $D_*$ we also need the placement.
\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{.85\linewidth}{@{\extracolsep{\fill}}lcrrr@{}}
\toprule
Fold & $(g,\ell,r)$ & Ceiling $U$ & Loss $D_*$ & $S=U-D_*/4$\\\midrule
B\quad One long gap & $(8,1,8)$ & $80\frac14$ & 145 & 44\\
C\quad Alternating & $(17,0,1)$ & $81\frac34$ & 115 & 53\\\bottomrule
\end{tabular*}
\end{center}
Here $U$ increases by only $3/2$. The other $30/4$ contacts come from reducing the loss. The boundary of the H set is unchanged, but its marked edges change. In B there are 16 marks and in C there are 34. Indeed $m=2g$ while the number of doubly marked sites, $b=2g-r-\ell$, goes from 7 to 33. Thus the loss changes by $-6\cdot18+3\cdot26=-30$, as the table predicts.
\clearpage
\subsection{Where the approximation comes from}

There is a useful distinction between the algorithm and the proof
of Proposition~\ref{fc:prop:fixed}. The algorithm enumerates short
descriptions of bridges. To prove it succeeds, we can exhibit
different bridges for different words, provided their descriptions
fit the same budget. For example, if every gap is empty, folding
a long H run back and forth through the interior of a thick slab
is effective. When almost every gap is positive, a thin slab with
a free outer face for every H is more useful. The difficulty lies
in words where both demands occur together.

Here is a way to navigate the longer part of the proof.
Section~\ref{fc:sec:limit} shows that any obstruction to a fixed block
size gives an obstruction in which many long rows have essentially
the same local statistics. This is where the order of quantifiers
changes. We can now study a \emph{single} limiting distribution
of patterns. Section~\ref{fc:sec:profile} lists the bounds we will
prove on this distribution. Three geometric ideas supply them.
\begin{itemize}
\item A gap of length zero gives its neighbor room to turn.
Sections~\ref{fc:sec:layers} and~\ref{fc:sec:sheet} first match such
gaps along a row, then look on adjacent rows for extra space.
Independent shifts turn the resulting counts into products of
pattern frequencies.
\item A long H run can go deep into a slab, provided it returns
to the surface at its other end. Section~\ref{fc:sec:runs} trades
the contacts inside the slab against the cost of those returns.
\item Short irregular pieces admit many possible shapes.
Section~\ref{fc:sec:strip} shows by a finite recurrence that we can
choose successive shapes to guarantee a prescribed total score.
\end{itemize}
Section~\ref{fc:sec:compare} proves that if the linear estimates
all fail, the products from the sheet necessarily give the required
score. It matters here that the frequencies for all constructions
come from one word. Optimizing the estimates over unrelated sets
of frequencies would lose precisely this information.

We distinguish finite checks by the heading \emph{Certificate}.
Each gives a precise assertion and a procedure for verifying it.
The text includes the smaller tables. The larger arrays are part of
the proof archive~\cite{formal}, linked at the point of use. They
enter the proof of the guarantee only. The two searches above
do not consult them.

\notehead{Reading the three folds in Figure~\ref{fc:fig:walks}}
Follow the dark backbone from residue 1. In A the successive
gaps contain one, two and three polar residues, yet each detour
returns to a neighbor of the H where it began. The four H sites
are the vertices of a unit tetrahedron, the same local configuration
we use to bound the score in Section~\ref{fc:sec:upper}.

B and C isolate the effect of the backbone. Both words have
the same composition and visit the same H sites in the same order.
In B the path leaves residue 11, takes five steps out, one across
and five back to reach residue 22. In C the corresponding two H
sites, now at positions 15 and 17, are joined through just one P.
Both paths earn this contact.
The difference in score comes entirely from the nine pairs that
are consecutive in B and separated in C.

The three walks are outputs of the companion Python solver.
It tries explicit constructions and can stop early when a score
bound suffices. The machine in Theorem~\ref{fc:thm:main} uses the
fixed-block search proved here. The examples illustrate the
geometry shared by the two approaches.

\begin{figure}[p]
\centering
\definecolor{goldbead}{HTML}{F4A62F}
\definecolor{contact}{HTML}{C83650}
\newcommand{\beadlabel}[3]{\node[text=white,inner sep=0pt,
  font=\sffamily\bfseries\small] at (#1,#2) {#3};}
\newcommand{\foldview}[3]{\begin{tikzpicture}[baseline=(fold.center)]
 \node[anchor=north west,inner sep=0pt,outer sep=0pt] (fold)
    at (0,0) {\includegraphics[width=#2]{figures/fold-#1.png}};
 \begin{scope}[x={(fold.north east)},y={(fold.south west)}]#3\end{scope}
 \end{tikzpicture}}
\newcommand{\foldtitle}[2]{\textcolor{sea}{\bfseries\sffamily #1}\enspace
   {\color{ink}\bfseries #2}\par\smallskip}
{\small\sffamily
\tikz[baseline=-.45ex]\shade[ball color=sea] (0,0) circle (4.6pt);~Hydrophobic (H)
\quad\tikz[baseline=-.45ex]\shade[ball color=goldbead] (0,0) circle (3.5pt);~Polar (P)
\quad\tikz[baseline=-.45ex]\draw[ink,line width=2.7pt] (0,0)--(.55,0);~Backbone
\quad\tikz[baseline=-.45ex]\draw[contact,dashed,line width=1.3pt] (0,0)--(.62,0);~Selected contact\par}
\medskip
\hbox to \linewidth{\hfil
\foldview{A}{.395\linewidth}{%
 \beadlabel{.32872}{.10633}{1}\beadlabel{.32352}{.51197}{3}
 \beadlabel{.59030}{.31517}{6}\beadlabel{.41490}{.30313}{10}}
\hfil
\begin{minipage}[c]{.462\linewidth}
\raggedright
\foldtitle{A}{Six contacts, four H residues}
$\mathsf{HPHPPHPPPH}$\par\smallskip
The four H residues at positions $1,3,6,10$
are pairwise neighbors. All six pairs score.
This is optimal, since four H residues give
only $\binom42=6$ possible pairs.
\end{minipage}\hfil}
\par\medskip
{\color{sea!35}\hrule}\medskip
\begin{minipage}{.975\linewidth}
\foldtitle{B}{Ten polar residues in one loop}
$(\mathsf{HHP})^3\,\mathsf{HH}\,\mathsf P^{10}\,(\mathsf{HHP})^4\,\mathsf{HH}$
\hfill $18$ H,\quad $17$ P,\quad $44$ contacts
\end{minipage}\par\smallskip
\noindent\hbox to \linewidth{\hspace{.052\linewidth}%
\foldview{B}{.890\linewidth}{%
 \beadlabel{.03204}{.27262}{1}\beadlabel{.28535}{.37341}{35}
 \beadlabel{.29450}{.54180}{11}\beadlabel{.36977}{.78177}{22}}\hfil}
\par\medskip
{\color{sea!35}\hrule}\medskip
\hbox to \linewidth{\hspace{.0177\linewidth}%
\foldview{C}{.4852\linewidth}{%
 \beadlabel{.12958}{.22764}{1}\beadlabel{.59427}{.31181}{35}
 \beadlabel{.61106}{.45241}{15}\beadlabel{.74913}{.65279}{17}}\hfil
\begin{minipage}[c]{.462\linewidth}
\raggedright
\foldtitle{C}{Alternating H and P}
$(\mathsf{HP})^{17}\mathsf H$\par
$18$ H,\quad $17$ P,\quad $53$ contacts\par\medskip
The chain visits the same H sites as in B,
in the same order. Each of the three levels
contains nine H--H edges. Each of the two
interfaces adds thirteen more.\par\smallskip
Of these $3\cdot9+2\cdot13=53$ edges, nine
are backbone bonds in B. In C each of those
pairs is separated by a P and now scores.
The dashed lines show these nine gains.
\end{minipage}\hfil}
\caption{Three self-avoiding FCC walks from the accompanying
\href{\projectbase/three_quarters.py}{Python solver}. Numbers are chain positions.
B and C use the six-site levels of Section~\ref{fc:sec:layers} and are shown
at the same scale and angle. The ten P residues in B run out on one
ray and back on the next, as in Figure~\ref{fc:fig:ladder}.}
\label{fc:fig:walks}
\end{figure}

\section{Prescribing the lengths of polar detours}\label{fc:sec:routing}

A bound on $h$ alone leaves infinitely many inputs. Even a single long
polar run could, in principle, require many turns to connect two densely
packed groups of hydrophobic residues. We show how to preserve every
contact of a given fold while giving its long connecting paths room
to turn around.

We work in the oblique integer grid. A cube has integer center and
integer radius in the maximum norm. Its rim consists of points on at
least two faces. All axial unit steps are available. Between parallel
axial rays separated by one unit along a different axis, one of the two
diagonals of each unit square is available as well.

\begin{lemma}[Exterior routing]\label{fc:lem:ext}
Fix finitely many disjoint cubes whose projections on each coordinate
axis are pairwise disjoint. There is a constant $K$ with the following
property. Pair any distinct boundary sites, using each at most once,
and prescribe a length at least $K$ for each pair. There are mutually
disjoint simple paths of exactly the prescribed lengths, each using
at most $K$ straight runs. Their only sites in the cubes are the given
endpoints.
\end{lemma}

\begin{proof}
Choose a larger cube of radius $B$ about zero containing the given
cubes with two units to spare. From each endpoint follow the outward
normal of one incident face up to the large cube. These segments
avoid all other small cubes. Segments from different cubes fix at
least one common coordinate axis at different values. At a point
strictly outside a single small cube along such a segment, the
coordinate of greatest absolute displacement from its center is
unique. It determines the chosen face, and the other two coordinates
recover the endpoint. Thus the segments are disjoint.

On each large face use a signed outward normal coordinate $t$ and
positive tangential coordinates $u,v$, in cyclic order. The exits
at $t=B$ have $|u|,|v|\le B-2$. Assign integers $k>B$ to the
possible exits on each face in increasing lexicographic order of
$(u,v)$. Choose $A$ greater than twice the largest integer assigned.
Travel out to $t=A-k$, increase $u$ to $k$, and continue outward
to $t=A$. At every point $t$ strictly dominates the absolute values
of the two other coordinates. Hence different faces cannot interfere.

For exits on the same face with different $v$ there is nothing to
check. For the same $v$ and $k_1<k_2$ we have $u_1<u_2$.
The second segment shifts first, while the first is still at $u_1$.
When the first shifts, the other is already at $k_2>k_1$.
This proves disjointness. Beyond radius $A$ each exit now has its
own plane $u=k$ on its face.

Assign a different integer radius $R>A$ to each pair. In each of
its two planes extend normally to $t=R$, then along increasing $v$
to $v=R$. The two resulting rim points can be joined along the
connected rim of the radius-$R$ cube. Take a simple rim path.
The interiors of the access paths have strictly dominant normal
coordinate. Thus they meet no rim, and different pairs are disjoint.

Reserve the first unit of the $v$-segment at one of the two ends.
From its two sites, two parallel free rays run along the outward
normal. They stay in the same plane, away from every rim. To replace
the unit by $2a+1$ steps go out $a$ steps, cross and return $a$ steps.
For $2a+2$ steps extend one side by one step and cross diagonally.
The sign of the normal determines which side can be extended.
These paths are simple and use at most three straight runs.
All preliminary access lengths and rim lengths have a common finite
bound, since we may assign the radii from a fixed finite list. Taking
$K$ larger than this bound plus three proves the assertion.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.63cm,y=.58cm,>=Stealth,font=\small]
\draw[->,gray] (-.5,0)--(7.4,0) node[right] {$u$};
\draw[->,gray] (0,-.4)--(0,5.25) node[left] {$t$};
\draw[gray,dashed] (0,4.55)--(7.1,4.55);
\draw[sea,very thick] (1,0)--(1,3.15)--(4.8,3.15)--(4.8,4.55);
\draw[sand,very thick] (2.6,0)--(2.6,1.65)--(6.3,1.65)--(6.3,4.55);
\foreach \x/\n in {1/1,2.6/2} \node[below] at (\x,0) {$u_\n$};
\foreach \x/\n in {4.8/1,6.3/2} \node[above] at (\x,4.55) {$k_\n$};
\node[left] at (0,0) {$B$};\node[left] at (0,4.55) {$A$};
\begin{scope}[xshift=6.5cm]
\foreach \x in {0,1.25,4.2,5.45}{
 \draw[dotted] (\x,-.05)--(\x,5.05);
 \foreach \y in {0,...,4}{\fill[ink] (\x,\y) circle(1.6pt);}}
\draw[sea,very thick] (0,0)--(0,3)--(1.25,3)--(1.25,0);
\draw[sand,very thick] (4.2,0)--(4.2,4)--(5.45,3)--(5.45,0);
\foreach \x in {0,4.2} \draw[gray,dashed] (\x,0)--++(1.25,0);
\node[below] at (.625,-.18) {7 steps};\node[below] at (4.825,-.18) {8 steps};
\end{scope}
\end{tikzpicture}
\caption{Routing on one face. The larger label shifts first (left).
A reserved unit step can absorb either parity of extra length (right).
The diagonal shown is legal for a positive outward normal.}
\label{fc:fig:ladder}
\end{figure}

\begin{lemma}[Separated intervals]\label{fc:lem:separated}
For every $m$ there is an integer $t(m)>1$ with the following
property. Mark at most $m$ indices of a simple walk, including both
ends. Suppose consecutive marked indices differ by one or by at least
$t(m)$. One can redraw the walk, preserving the indices and every
adjacency between marked sites, using at most $t(m)$ straight runs
per interval.
\end{lemma}
\begin{proof}
Tile the grid by cubes of radius $r=3m+1$, with centers congruent to
$(s,s,s)$ modulo $2r+1$. Each marked site forbids at most six residues
of $s$ if it is to lie strictly inside a cube. Since $2r+1>6m$, a
single shift works for all marked sites. Every neighbor of each marked
site belongs to its own cube. Translate the at most $m$ occupied
cubes rigidly to distinct slots in a fixed diagonal array with disjoint
coordinate projections. This preserves all required adjacencies.

Let $V=(2r+1)^3$ and take $t(m)=2V+K+1$, using
Lemma~\ref{fc:lem:ext} for the entire array. Keep every unit interval.
On each long interval follow the original walk inwards from either
end of the interval until its first visit to the boundary of that
end's tile. Each arm has length at most $V$, by injectivity, and no
step can skip the boundary. Translate both arms with their respective
tiles. Their tips are distinct internal sites of the interval, and the
remaining distance in steps exceeds $K$. Use the exterior routing
lemma simultaneously for all the pairs of tips. The translated pieces
are disjoint except at shared marked ends because they came from
disjoint original sites and the tile translations together are injective.
The exterior paths touch no other translated site. The arm lengths
and the bound on exterior runs give the required budget.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fc:prop:small}]
The empty and single-letter words are immediate. In an optimum mark
both ends and every hydrophobic residue. Start with $m=H_0+2$.
If an interval has length between $2$ and $t(m)-1$ steps, mark
all its internal sites and replace $m$ by $m+t(m)$. This operation
creates only unit intervals. It strictly decreases the number of
nonunit intervals, even when the new threshold increases. There are
at most $H_0+1$ operations. Taking a maximum over these finitely
many stages gives bounds on both the final number of marks and the
last threshold, depending only on $H_0$.

Apply Lemma~\ref{fc:lem:separated}. All original contacts survive at
their original indices. Optimality therefore survives too. Prepending
one virtual step costs at most one more run.
\end{proof}

\guide{\src{Ladder}, \src{Shell}, \src{Ramp}, \src{BoxNetwork},
\src{Tiling}, \src{Replace}, \src{Anchors}, \src{Turns}.}

\section{The price of a polar gap}\label{fc:sec:upper}

Delete the terminal polar tails of a competing fold. No contact is lost.
Color the sites occupied by $\HH$ black and all other sites white,
including unoccupied sites. Write $\delta$ for the number of
black--white edges of the lattice. The black sites span $6h-\delta/2$
edges, of which $h-1-g$ are covalent. Thus
\begin{equation}\label{fc:eq:boundary}
              \sco=5h+1+g-\delta/2.
\end{equation}
An upper bound on contacts amounts to a lower bound on the boundary.

\subsection{Six incidences and a local loss}

Use the crowns and site losses of Lemma~\ref{lem:crown}, marking the two backbone edges at the ends of each nonempty gap. In the trimmed word the $2g$ marks give $g-r$ doubly marked black sites and $g-\ell$ doubly marked white sites. With $D_*$ denoting total loss, equations~\eqref{eq:lossall} and~\eqref{eq:commonprice} give
\begin{equation}\label{fc:eq:loss}
 D_*=\sum_x d_x=2\delta-6g-3(r+\ell),\qquad
 \sco=5h+1-\tfrac12g-\tfrac34(r+\ell)-\tfrac14D_* .
\end{equation}
Ignoring $D_*$ already costs more for a long gap than for a single
polar residue. The following small further improvement is needed in
the final comparison.

\begin{lemma}\label{fc:lem:signed}
For every core fold, $57\ell\le1469D_*+69r+12g$.
\end{lemma}

We prove the lemma in two steps. We first convert a count along
lattice lines to a sum of local functions, then verify an inequality
for those functions.

\subsection{Following an ordered triangle}

Use Cartesian coordinates in this section. Order the three directions
of a triangle of the link as $\tau=(p,q,r')$. There are $48$ orders,
obtained by permuting
\[
   (\epsilon_1,\epsilon_2,0),\quad(\epsilon_1,0,\epsilon_3),\quad
   (0,\epsilon_2,\epsilon_3),\qquad \epsilon_i\in\{-1,1\}.
\]
A flag $(x,\tau)$ is \emph{kept} if $x$ is black and $O_x$ is one of
$\{p,q,r'\},C(p),C(q),C(r')$. Call it a start for $C(p)$ and a finish
for $C(q)$, meaning that a start has $O_x=C(p)$ and a finish has
$O_x=C(q)$. The forward direction is $d=q-p$. A start has a white
predecessor and a finish has a white successor. In each of the other
three cases for a kept flag the successor is black. These facts follow
by substituting the three displayed vectors. Interchanging $p,q$ gives a bijection
between starts and finishes when all orders are counted.

Here are the two local tests we need. For a proposed preceding
opposite set $U$ and step $e$, let
\[
 I(O,e,U)\iff -e\notin O,\quad e\notin U,\quad
       (u\in O\iff e+u\in U)\quad
       \text{for every }u,e+u\in\dir .
\]
This tests the colors visible from both ends of a black--black step.
At a black site count the following ordered triangles, separately.
\begin{itemize}
\item $K$ counts kept flags and $A$ counts starts.
\item $N$ counts triangles which are not kept here but for which
$I(O,d,U)$ holds for at least one of the four kept sets $U$.
\item $J$ counts a triangle once if either
\[
  O\ne C(p),\ I(O,q-r',C(p))\quad\text{or}\quad
  O\ne C(q),\ I(O,p-r',C(q)).
\]
We call this a stop record.
\end{itemize}

\begin{lemma}[Line count]\label{fc:lem:line}
Summing over black sites gives
\[
                   11\sum A\le\sum(K+9N+45J).
\]
\end{lemma}
\begin{proof}
For each fixed triangle the kept flags split into finite intervals
under translation by $d$. Each start is an initial point and each
finish is an end. Over all orders let $b$ count the ends that are
not finishes. The bijection between starts and finishes shows that
there are also $b$ initial points that are not starts. The successor
of each ordinary end is black and passes the $N$ test. Translation
is injective on flags, so $b\le\sum N$.

From each start retain up to eleven successive flags on its interval,
including the start. Their total number is at most $\sum K-b$.
Ending early at an ordinary end costs at most ten missing visits
per end. Consider instead a start at $x$ and a finish at $y=x+i(q-p)$
on the same interval, $1\le i<10$ (Figure~\ref{fc:fig:trails}). The trails from $x$ in direction
$q-r'$ and from $y$ in direction $p-r'$ would meet after $i$ steps.
Their starting crowns are distinct. Thus at least one trail first
loses its crown at step $t+1$, for some $0\le t<i$. That site $w$
is black since neither trail direction belongs to its corresponding
crown. Its incoming colors pass the stop test.

The pair consisting of $t$ and $(w,\tau)$ determines the flag at
$w-(t+1)(q-r')$. This is either the start $x$ or the point
$y-(t+1)(q-p)$ on the same interval. In particular it determines
the interval, even if both stop tests held. Each such pair can pay
only once, and it pays $10-i\le9-t$. The total per record is at
most $\sum_{t=0}^9(9-t)=45$. Adding the three bounds gives the
result.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=1.35cm,font=\small,>=Stealth]
\coordinate (X) at (0,0);
\coordinate (Y) at (4,0);
\coordinate (Z) at (2,{2*sqrt(3)});
\coordinate (W) at (2.5,{1.5*sqrt(3)});
\draw[ink,line width=1.15pt] (X)--(Y);
\draw[very thick,sea] (X)--(Z) node[midway,above,sloped] {$q-r'$};
\draw[very thick,sand] (Y)--(W) node[midway,above,sloped] {$p-r'$};
\draw[thick,sand,dashed] (W)--(Z);
\draw[->,gray,thick,densely dotted] (W)--(1,.04);
\foreach \i in {0,...,4}{\fill[ink] (\i,0) circle (2pt);}
\foreach \i in {1,2,3}{\fill[sea] ({.5*\i},{sqrt(3)*.5*\i}) circle (2pt);}
\foreach \i in {1,2}{\fill[sand] ({4-.5*\i},{sqrt(3)*.5*\i}) circle (2pt);}
\filldraw[draw=sand,fill=white,thick] (W) circle (2.8pt);
\filldraw[draw=sea,fill=white,thick] (Z) circle (2.8pt);
\node[left=3pt] at (X) {start $x$};
\node[right=3pt] at (Y) {finish $y$};
\node[above=4pt] at (Z) {$x+4(q-r')=y+4(p-r')$};
\node[right=4pt] at (W) {$w$};
\node[below=4pt] at (1,0) {$y-3(q-p)$};
\draw[->,ink] (2.3,-.19)--(3.4,-.19) node[midway,below] {$q-p$};
\end{tikzpicture}
\caption{A short kept interval, with $i=4$. If both trails kept
their respective crowns, the top site would have two different
opposite sets. Here the right trail first loses its crown at $w$,
where $t=2$. Subtracting $3(q-r')$ recovers a point of the original
interval (dotted arrow).}
\label{fc:fig:trails}
\end{figure}

\subsection{A finite inequality on stars and tetrahedra}

Put $m_x=\ind{M_x\ne\varnothing}$ and, at black sites, define
\[
      L_x=19|O_x|-63m_x-11A_x+K_x+9N_x+45J_x .
\]
Set $L_x=0$ at white sites. We give the complete small certificate
for the next step in Section~\ref{fc:app:fees}. It illustrates the
form of the larger computer-assisted arguments later in this chapter.

\begin{checklem}[Corner prices]\label{fc:cert:star}
For every marked configuration as above, $4\sum_x L_x\le2976D_*$.
\end{checklem}

\begin{proof}
A site belongs to eight unit tetrahedra, one per triangle of its link.
For a tetrahedron $T=\{x,y,a,b\}$ the companion along $xy$ is
$\{x,y,x+y-a,x+y-b\}$. Its two new vertices are exactly the other
two common neighbors of $x,y$. Give white and black the bits $0,1$
respectively, and write $m_{xy}$ for the mark bit of an edge.
Use three tables $B,C_0,E$ with unlisted entries zero. The following
instructions specify all keys, sorting records lexicographically
before concatenation.
\begin{enumerate}
\item At $x$ in $T$, the $C_0$ key consists of the color of $x$
and three sorted pairs, one per other vertex $y$. The pair is the
color of $y$ plus $2m_{xy}$, followed by the number of black vertices
among the two new vertices of the companion along $xy$.
\item A tetrahedron is balanced if it has two vertices of each color.
On a balanced tetrahedron take the $B$ key at $x$ to be its color,
the bit $\ind{d_x>0}$, then the two sorted triples for the incident
mixed edges $xy$. A triple gives the number of new companion vertices
of color opposite to $x$, the mark bit $m_{xy}$, and the number of
marks from $x$ to those two vertices. Set $B=0$ off balanced cells.
\item For an unmarked mixed edge with both cells balanced, at each
end record $\ind{d_x>0}$ and the two mark bits of the other mixed
edge there, first in the present cell and then in the companion.
Read $E$ on the black record followed by the white one. Subtract
the value with the two cells interchanged to give a transfer
$e(T,xy)$. In all other cases the transfer is zero.
\end{enumerate}
The sign convention makes the transfers cancel in pairs. The two tetrahedra at an edge read the same two records in reverse order. A local deficit in one cell can therefore be paid for by a surplus in its companion without changing the total.

Three finite tests on the table entries give
\begin{align}
 &\sum_{x\in T}C_0(T,x)\ge0,\qquad
   \sum_{x\in T}B(T,x)\ge\sum_{xy\subset T}e(T,xy),\label{fc:eq:cells}\\
 &4L_x+\sum_{T\ni x}\big(B(T,x)+C_0(T,x)\big)\le2976d_x.\label{fc:eq:stars}
\end{align}
For clarity, here are exhaustive loop bounds for reproducing the
tests. In the first, vary the four colors, all subsets of mixed edges of degree at most two
as marks and each of six companion black counts through $0,1,2$.
In the second, fix the two black corners. Give the four mixed edges
each a count at the black end and a mark bit. At the white end use
the complementary count in two and the same bit. For each corner
retain every possible ordered pair of incident triples with these
data and its loss bit, from the star enumeration below. Take their
Cartesian product. When the first count is one, the last field of a
triple is exactly the other mark bit in the balanced companion.
Thus all terms of~\eqref{fc:eq:cells} are specified.
For~\eqref{fc:eq:stars}, vary the central color and all subsets
$O\subseteq\dir$, $M\subseteq O$ with $|M|\le2$. Compute each
companion using the two remaining common neighbors in this star.
There are $4096+12\cdot2048+66\cdot1024=96256$ cases per color.
The tests use only integer sums and comparisons.

The transfers cancel in pairs across each edge. Monochromatic cells
have zero corner sums by the tables, and only finitely many cells
meet black. Summing~\eqref{fc:eq:cells} and~\eqref{fc:eq:stars} proves the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{fc:lem:signed} and Proposition~\ref{fc:prop:price}]
A run of $j$ positive gaps touches $j+1$ black sites and distinct
runs touch disjoint sets. Thus $\sum_{\rm black}m_x=g+r$.
Lemma~\ref{fc:lem:line} and Certificate~\ref{fc:cert:star} imply
$19\delta\le63(g+r)+744D_*$. Substitute $2\delta=D_*+6g+3(r+\ell)$
to get $57\ell\le1469D_*+69r+12g$. Using this in~\eqref{fc:eq:loss}
and multiplying by $4\cdot1469=5876$ gives~\eqref{fc:eq:price}.
\end{proof}

\guide{\src{Charged}, \src{Trio}, \src{Collision}, \src{UpperPrice},
\src{CTest}, \src{BTest}, \src{Cancel}, \src{StarTest}, \src{Halo}.
The compact table and equivalent packed kernel checks are described in
\filelink{K11.md}{the certificate notes}.}

\section{Why one block size suffices}\label{fc:sec:limit}

If a block resembles each of its children in a few statistics, one can
put the children in adjacent rows and shift the rows independently.
Local coincidence counts then become products of frequencies. This
is a useful device on a uniform word. The difficulty is that the input
can be highly nonuniform at every scale relevant to a particular
construction. The next lemma explains why a strictly positive surplus
on uniform blocks suffices.

\subsection{A descent by squared frequencies}

A test assigns a bit to each position of a finite gap list. It may
inspect the entire list. Fix a finite family of $d$ tests, mark each
position with their values, and pass the marks unchanged to all
subintervals. This convention matters, for instance, when a pair of
matched gaps straddles a cut. For an interval $I$ write $\rho_j(I)$
for the mean of its $j$th bit. Split an interval into $q$ equal children.
It is \emph{uniform} if
\[
                |\rho_j(I_i)-\rho_j(I)|<\epsilon
                      \qquad(1\le i\le q,\ 1\le j\le d).
\]
The gain on any interval is computed from its own gap list.

\begin{lemma}[Uniform blocks suffice]\label{fc:lem:energy}
Suppose there are tests as above, positive integers $q,b$, a fixed $k$
and $\epsilon>0$ such that every uniform interval with children of length
at least $b$ has $10\gn_k(I)\ge |I|$. Then
Proposition~\ref{fc:prop:fixed} holds.
\end{lemma}
\begin{proof}
On intervals of lengths $bq^j$ put
\[
 u(I)=10\gn_k(I)/|I|,\qquad
 W(I)=(d+1)u(I)-\sum_j\rho_j(I)^2.
\]
The average of the child values of $u$ is at most the parent value
by~\eqref{fc:eq:gain}. For each mark the corresponding means average
exactly. Expanding squares gives
\[
 \sum_{i=1}^q W(I_i)+
   \sum_{i=1}^q\sum_j(\rho_j(I_i)-\rho_j(I))^2\ \le\ qW(I).
\]
If $W(I)\le0$ at a nonleaf, $I$ cannot be uniform, since then
$W(I)\ge (d+1)-d=1$. Some child therefore has
$W(I_i)\le W(I)-\epsilon^2/q$. On the other hand, zero score
already gives $u\ge-10\cdot3(29380+5876)=-1057680$. Choose
$N$ with $N\epsilon^2/q>1057680(d+1)+d$. A nonpositive root at
length $M=bq^N$ would give an impossible leaf by descent. Every
unmarked list of that length admits the marks, so it has positive gain.
\end{proof}

\subsection{What a counterexample must look like}

Suppose henceforth that Proposition~\ref{fc:prop:fixed} fails. By
Lemma~\ref{fc:lem:energy}, for each integer $s\ge2$ and each finite set
of tests there is an interval of $h=2s^3m$ gaps, $m\ge s$, such that
\begin{enumerate}
\item the $2s^3$ successive pieces of length $m$ all agree with the
whole interval to within $1/s$ on each chosen test,
\item $10\gn_s<h$, with run budget $(s+1)h$.
\end{enumerate}
The ambient word and location of the interval are part of the sample.
In particular the order of quantifiers permits $m$ to depend on all
other choices.

Take a simultaneous limit, with $s$ tending to infinity and each fixed
finite set of tests eventually included. More explicitly, order the
pairs consisting of $s$ and a finite set by increase and inclusion,
choose one sample per pair and extend the filter of tails to an
ultrafilter. Every bounded real statistic then has a limit, since its
range has compact closure. All limits below use this same filter.
Only the proof uses this choice. Equivalently, one can extract
successive subsequences for a countable list of the tests and bounded
quantities actually used.

Write $\rate{E}$ for the limiting frequency of an event $E$ at a
uniform gap position. The limit is unchanged by shifting the observation
by any fixed number of positions, since the two sums differ only at
the ends. Let $G,R,L$ be the limiting values of $g/h,r/h,\ell/h$.
They are the rates of a positive gap, a start of positives, and a gap
of length at least two. Counting starts in the ambient word can change
the block count by at most one. Finally put
\[
 Q=\lim V_s/h,\qquad
 U=\frac{29380-2926G-4338R-4464L}{5876},\qquad
 A=\frac34 U+\frac1{100000}.
\]
The limit defining $Q$ exists since at most $6h$ pairs can be
adjacent. Dividing $10\gn_s<h$ by $h$ and taking the limit gives
\begin{equation}\label{fc:eq:strict}
               Q\le\tfrac34 U+\tfrac1{235040}< A .
\end{equation}
Any construction below with $O(h)$ straight runs has the required
budget eventually. A bounded loss per row is harmless when the
number of rows is $o(h)$. All such bounds must be independent of the
actual polar lengths.

\begin{lemma}[Shifted rows]\label{fc:lem:shift}
Let $w=s^2m$ and $t=sm$. A fixed test has frequency tending to its
rate, uniformly over windows of $t$ consecutive positions inside the
sample. For independent shifts uniform on $\{0,\ldots,t-1\}$ in
distinct rows, the probability of any fixed conjunction of tests,
one per row, tends to the product of their rates, provided all the
read windows remain inside the sample.
\end{lemma}
\begin{proof}
Round the start down to the preceding multiple of $m$ relative to
the sample. For a binary test the change in the count is at most
$m$, by cancellation of the overlap. The aligned window comprises
$s$ pieces, each within $1/s$ of the sample rate. Thus the total
error from the sample rate is at most $2/s$. Conditional on a fixed
choice of the observed positions, the shifts are independent.
Replacing $k$ factors in $[0,1]$ costs at most $2k/s$ in the product.
\end{proof}

Several observations on one row must first be combined into one
test. In particular one cannot multiply the frequencies of nearby
events on the same row. We will use two further consequences.
First, a bounded number of end rows or $O(t)$ positions at the ends
of rows of width $w$ have vanishing relative size. Second, for any
bounded quantity defined on the resulting array, changing the
root by a fixed displacement preserves its limiting mean whenever
the displacement has an inverse off these margins. This follows by
reindexing the sum. It applies even to a quantity whose definition
uses an entire row.

\guide{\src{Energy}, \src{Subdivision}, \src{Fixed}, \src{Ambient},
\src{Averages}, \src{Rolling}, \src{Transport}, \src{QueryMean}.
The signed inequality is derived in \src{LimitingScore}.}

\section{Reading both ends of a gap list}\label{fc:sec:profile}

A rate always counts per hydrophobic residue, even for a statistic
defined on entire runs. A bound $B$ furnished by a construction means
$Q\ge B$. We may take a maximum over these bounds, or a convex combination,
because the same optimum $V_s$ dominates every constructed bridge.

\subsection{Matching long gaps to zeros}
Replace each gap by $0,1,2$ according as its length is zero, one or
at least two. An adjacent $02$ or $20$ is eligible for matching.
On each maximal alternating path of zeros and twos match the first
two positions, the next two, and so on. Make this scan from both
directions in the ambient word. Each scan is maximum on each path.
A matched zero will supply a place for a long polar detour. The word
$202$ illustrates the importance of retaining both scans. The unused
long is on the right in one scan and on the left in the other.
A count of unused positions alone loses the information about its
neighbors.

For each position record both arrows toward its partners, measured
in the original order, using $-$ for no partner. For either kind
$0,2$, the ordered pair of arrows belongs to
\[
  (\leftarrow,\leftarrow),\ (\leftarrow,\rightarrow),\
  (-,\leftarrow),\ (-,-),\
  (\rightarrow,\leftarrow),\ (\rightarrow,-),\ (\rightarrow,\rightarrow).
\]
Indeed, a forward arrow pointing left implies that the position
was also matched in the backward scan, possibly to its right.
The reflected assertion holds for the other scan. Number these symbols
$0$ through $6$ for a zero and $8$ through $14$ for a two, with symbol
$7$ for an unpaired one. Consecutive symbols obey three rules.
\begin{enumerate}
\item In each scan a right arrow at the first site is equivalent
to a left arrow at the second.
\item Every such pair uses an eligible edge.
\item On every eligible edge the left site is used in the forward
scan and the right site in the backward scan.
\end{enumerate}
These give 43 transitions. On each transition $i\to j$ one checks
\[
 \ind{i\text{ a forward matched long}}-
 \ind{i\text{ a backward matched long}}=\phi(j)-\phi(i),
 \qquad \phi=\mathbf 1_{\{1,10,12\}} .
\]
Thus on any interval the two counts differ by at most one.
Write $v$ for their common limiting rate and $x=L-v$ for the rate
of unmatched longs. Matched zeros have rate $v$ too, by charging each
matched edge to its endpoints and ignoring at most two cut edges.
In a single scan let $M$ denote the event that a gap is positive or
a matched zero. Its rate is $\mu=G+v$. We use the constraints
\begin{equation}\label{fc:eq:range}
 x,v\ge0,\quad x+v\le G,\quad x+R\le G,\quad G+R\le1,\quad
 v\le2R,\quad G+v\le1.
\end{equation}
Indeed a forward unmatched long cannot be followed by zero. There
are $R$ positive ends per H. Each zero run uses at least one zero
and can furnish at most two matches, one at either end.

\subsection{The common circulation}
In the binary word of \emph{positive} gaps introduce the following
rates, counting overlapping occurrences. All displayed binary patterns
use this convention unless specified otherwise.
\[
\begin{array}{c|ccccccccc}
 \text{rate}&G&R&T&W&Y&D&d& Z&K\\ \hline
 \text{pattern}&1&01&111&1111&101&1001&0001&11011&11110
\end{array}
\]
Here $Y,D,d$ count completed zero runs of lengths one, two and at least
three, so $Y+D+d=R$. In the sequence of nonempty zero runs let $F$
count transitions from length at least two to length one. Then
$F\le\min(Y,R-Y)$. Put
\[
       a=2R+T-G,\quad b=G-R-2T+W,\quad c=T-W .
\]
These count positive runs of lengths one, two and at least three.
For instance a positive run of length $j$ contributes $(j-2)_+$
triples and $(j-3)_+$ quadruples. Truncating the two boundary runs
changes the identities by only $O(1)$.

Use each allowed seven-symbol string as an arc from its six-symbol
prefix to its six-symbol suffix. Attach one bit of memory to the
vertex, indicating whether the most recent completed zero run was
longer than one. On reading a positive start, set the bit according
to whether the last two preceding gaps were both zero. Otherwise
keep the bit. Read $F$ at a singleton completion with incoming bit
one. The limiting arc frequencies $p_e$ satisfy
\begin{equation}\label{fc:eq:flow}
       p_e\ge0,\qquad \sum_e p_e=1,\qquad
       \sum_e p_e\big(f(\mathrm{head}\ e)-f(\mathrm{tail}\ e)\big)=0
\end{equation}
for every vertex function $f$. The last sum telescopes before taking
limits. Each of the rates above is linear in this \emph{same}
circulation. Reversing a window reverses its symbols, exchanges the
scans and interchanges left and right arrows.

\subsection{The inequalities to be proved}\label{fc:sec:list}
Table~\ref{fc:tab:short} gives the first group of bounds, retaining the
indices of the formal data. For the other group use
\begin{equation}\label{fc:eq:returnline}
  B(p,\alpha,\rho,\nu,\beta,\eta)=
  \frac{p-\alpha(G+R)+\rho R-\nu(R-Y)+\beta F-\eta d}{100000}.
\end{equation}
The rows of Table~\ref{fc:tab:long} specify its coefficients. Denote
the bounds by $A_i$ and use $\star$ for the last row. The auxiliary
expression
\begin{equation}\label{fc:eq:32}
 A_{32}=\tfrac34\big(5-G/2-3(R+L)/4\big)+\tfrac{14}{5}(.051-x)
\end{equation}
will only split the final comparison into cases. We never require
$Q\ge A_{32}$.

\begin{table}[ht]
\centering
\caption{Fourteen lower bounds on $Q$. Each row gives a numerator
and its divisor.}\label{fc:tab:short}
\begin{tabular}{r l r l}
\toprule
$i$&Numerator&Divisor&Construction\\\midrule
1&$744-138G-145R$&200&strip\\
2&$720-75G-112R$&200&strip\\
3&$742-1570G+1340R+1530T$&200&strip\\
4&$543(1-G-R)+828R-15(R-Y)-208F$&128&skew rows\\
5&$720-75G-300(R-c)$&200&strip\\
6&$714-72G-112R+10T+75Z$&200&strip\\
7&$720-45G-280a-320b-405c$&200&strip\\
19&$720-45G-238R-167K$&200&strip\\
20&$720-75G-515a-72b-16c$&200&strip\\
33&$35+12G-9x$&12&layers\\
34&$149+50G-60x$&50&layers\\
35&$205+9G-157R$&60&strip\\
36&$49+6G-37R+28Y+19D$&15&strip\\
37&$311+41G-216R+161Y+106D$&96&strip\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering\small
\caption{The remaining 23 lower bounds on $Q$, in the units
of~\eqref{fc:eq:returnline}.}\label{fc:tab:long}
\begin{tabular}{r rrrrrr}
\toprule $i$&$p$&$\alpha$&$\rho$&$\nu$&$\beta$&$\eta$\\\midrule
$8$ & $443850$ & $413500$ & $200000$ & $0$ & $0$ & $0$\\
$9$ & $454319$ & $408300$ & $-32500$ & $0$ & $0$ & $0$\\
$10$ & $453677$ & $408500$ & $-18750$ & $0$ & $0$ & $0$\\
$11$ & $445770$ & $413500$ & $162000$ & $0$ & $0$ & $0$\\
$12$ & $464303$ & $410460$ & $-7150$ & $800000$ & $11590$ & $0$\\
$13$ & $461291$ & $409840$ & $-13230$ & $540000$ & $29180$ & $0$\\
$14$ & $456404$ & $410470$ & $-27970$ & $94190$ & $72230$ & $0$\\
$15$ & $455045$ & $409010$ & $-33520$ & $28480$ & $84910$ & $0$\\
$16$ & $454289$ & $407880$ & $-34470$ & $0$ & $83750$ & $0$\\
$17$ & $454279$ & $407820$ & $-34570$ & $0$ & $83940$ & $0$\\
$18$ & $456718$ & $410680$ & $-25580$ & $118960$ & $69930$ & $0$\\
$21$ & $463553$ & $404480$ & $-8280$ & $336590$ & $13220$ & $534320$\\
$22$ & $460402$ & $408210$ & $-16330$ & $226420$ & $34410$ & $274020$\\
$23$ & $464283$ & $398890$ & $-6040$ & $363120$ & $6300$ & $729270$\\
$24$ & $466081$ & $384940$ & $-4650$ & $375510$ & $0$ & $1406860$\\
$25$ & $465820$ & $375000$ & $-5210$ & $364440$ & $0$ & $1800000$\\
$26$ & $453687$ & $412310$ & $-34230$ & $-19900$ & $81770$ & $-141300$\\
$27$ & $453019$ & $412260$ & $-29360$ & $-18220$ & $62910$ & $-188070$\\
$28$ & $464126$ & $404190$ & $-6830$ & $354680$ & $10350$ & $578720$\\
$29$ & $465356$ & $399990$ & $-3750$ & $392390$ & $0$ & $779200$\\
$30$ & $456380$ & $403110$ & $79360$ & $225990$ & $0$ & $508020$\\
$31$ & $443712$ & $413130$ & $158750$ & $-72620$ & $0$ & $-76830$\\
$\star$ & $443707$ & $414674$ & $207191$ & $0$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

In addition we obtain a nonlinear bound $\mathcal S(p)$ by counting
contacts in a two-sided sheet. The following two propositions assemble
the rest of the proof.

\begin{prop}[Constructions]\label{fc:prop:physical}
For the limit of Section~\ref{fc:sec:limit},
\[
 Q\ \ge\ \max\big\{\, A_i\ (i\in\mathcal I),\
          \tfrac72+G-9x(G+v),\ \mathcal S(p)\,\big\},
 \qquad \mathcal I=(\{1,\ldots,37\}\setminus\{32\})\cup\{\star\}.
\]
\end{prop}
\pagebreak
\begin{prop}[Comparison]\label{fc:prop:comparison}
On the circulation of such a limit, if every $A_i$, $i\in\mathcal I$,
and $\tfrac72+G-9x(G+v)$ are strictly below $A$, then
$\mathcal S(p)\ge A$.
\end{prop}
Together they contradict~\eqref{fc:eq:strict}. The two propositions
separate a question about placing residues in space from a question
about functions of a finite circulation.

\guide{\src{Coupled}, \src{ScanPrices}, \src{History}, \src{GroupCounts},
\src{CoreBand}, \src{LowMatch}, \src{CompactGoal}.}

\section{Layers with movable ends}\label{fc:sec:layers}

For a set $S$ of credited H sites put $e(S)$ equal to the number of
its unordered edges and $V(S)=2e(S)$. We may credit any subset of
the H sites of an actual placement. At most $h-g$ edges join consecutive
H's, so
\begin{equation}\label{fc:eq:credit}
                  \sco\ \ge\ e(S)-h+g .
\end{equation}
In what follows we can start a walk on its lowest level and end on
its highest. A virtual upward step puts it strictly above height zero.
The final polar tail can always go straight up. Occasionally we describe
a piece including the first H of the next piece. The two copies at the
join are one residue. Their containing regions must intersect only there.

\subsection{Reserving space for polar gaps}
A row consists of consecutive sites in the $x$ direction at ordinate
$y\in\{0,1\}$ and level $z$. Set $u=2y-1$. To the step between $X$
and $X+1$ assign the ray
\[
            (X+1-y,y+ju,z),\qquad j=1,2,\ldots .
\]
Its tip touches both H sites. We call this ray a \emph{slot}.
A single P occupies just the tip. A gap of length $m\ge2$ uses its
own slot and one of the adjacent slots. In either case one can order
the two tips so each is adjacent to its respective H endpoint.
For $m=2a$ take $a$ sites out and $a$ back with a unit crossover.
For $m=2a+1$ extend one of the arms by one, choosing the available
diagonal. Entry and exit included, this takes at most five straight runs.

At the first or last step one can use the extra slot beyond that end.
At an interior step borrow the slot of a matched zero. The partner
lies on the same row. No tip belongs to two detours, since loans have
distinct owners who require no detour themselves. The ray labels
determine disjoint sets even across levels and faces.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.83cm,y=.54cm]
\foreach \x in {0,...,5}{
 \fill[ink] (\x,0) circle (2.6pt);
 \node[above,font=\small] at (\x,.14) {$\x$};
}
\draw[very thick,ink] (1,0)--(2,0) (3,0)--(4,0);
\draw[sea,very thick] (0,0)--(0,-2)--(1,-2)--(1,0)
 (2,0)--(2,-3)--(3,-4)--(3,0)
 (4,0)--(5,-1)--(5,0);
\foreach \x/\n in {0/2,1/2,2/3,3/4,5/1}{
 \foreach \j in {1,...,\n}{\fill[white] (\x,-\j) circle (2.1pt);
 \draw[sea,thick] (\x,-\j) circle (2.1pt);}
}
\node[below,align=center,font=\small] at (.5,-2.25) {end slot};
\node[right,sand,font=\small] at (3.13,-2.3) {own};
\node[left,sand,font=\small] at (1.95,-3.55) {loan};
\begin{scope}[shift={(8,-3)}]
\foreach \x in {0,...,3} {\fill[ink] (\x,0) circle (2.6pt);}
\foreach \x in {-1,...,3} {\fill[ink] (\x,2) circle (2.6pt);}
\draw[very thick,sea,-Stealth] (0,0)--(3,0)--(3,2)--(-1,2)--(-1.65,2);
\draw[very thick,sea,-Stealth] (-.65,0)--(0,0);
\node[above,font=\small] at (1,2.25) {face 1};
\node[below,font=\small] at (1,0) {face 0};
\end{scope}
\end{tikzpicture}
\caption{Left, one row on face 0 with gaps $4,0,7,0,1$. The seven
polar sites use the slot of the preceding zero and their own slot.
The diagonal is $e_1-e_2$. Right, shape 4 in phase zero, drawn
without detours. The two left ends can move independently of the
right turn.}\label{fc:fig:slots}
\end{figure}

Stack two rows per level. Traverse one to the right and the other
to the left. Start on face zero in phase zero and on face one in
phase one, alternating phases on successive levels. At a right turn
the endpoint on face one has abscissa equal to that on face zero or
one less. A pair of rays extending right, one from each endpoint,
serves the turn. For one P take the tip touching both endpoints.
The same construction with rays extending left serves the join to
the next level when the new abscissa is unchanged or one less.
Indeed the two endpoints differ by $e_i$ or $e_i-e_1$ for $i=2,3$,
so the same diagonal argument applies. These rays stay at $y=0,1$,
beyond their respective row ends. Each row has just one end on each
side. This proves disjointness for the entire stack.

\pagebreak
\subsection{Choosing the shape of a level}

Two aligned rows of three always work. They have nine internal edges
and thirteen edges to the next identical level, giving
$Q\ge22/6-1+G$. To improve this, allow eight shapes. Mark the forward
unmatched longs by ones, all other gaps by zeros. In a layer of $k$
sites read $k$ bits, including the outgoing gap and putting the earliest
gap in the low bit. The mask $m_p$ in the table marks precisely the
interior steps on the two rows in phase $p$. A shape is allowed if
the bitwise intersection with the mask is empty.
\[
\begin{array}{c|cc|rr|rr}
 j& y=0&y=1&k_j&E_j&m_0&m_1\\\hline
0 &[0,2]&[0,2]&6&9&0&0\\
1 &[0,2]&[-1,2]&7&11&16&2\\
2 &[0,3]&[0,2]&7&11&2&16\\
3 &[0,3]&[0,3]&8&13&34&34\\
4 &[0,3]&[-1,3]&9&15&98&70\\
5 &[0,4]&[1,3]&8&12&6&48\\
6 &[0,4]&[0,3]&9&15&70&98\\
7 &[0,4]&[0,4]&10&17&198&198
\end{array}
\]
Here $E_j$ counts internal edges. Let $X_{pij}$ be the larger crossing
count for the two allowed left joins from shape $i$ to $j$ entering
phase $p$. For each new $(x,y)$ look below at $(x,y),(x+1,y),(x,y+1)$.
One can choose each shift independently, translating all later levels
with it.

\begin{checklem}[Shape prices]\label{fc:cert:layers}
For either $(A',B',C')=(47,9,12)$ or $(199,60,50)$ there are integer
prices $0\le P_{pi}\le511$ depending on the low $22-k_i$ bits of
the unread word $m$. For every $(p,i,m)$ there is an allowed $j$
such that, with $k=k_j$ and $d_k$ the number of ones among the next
$k$ bits,
\[
 A'k+P_{1-p,j}(\floor{m/2^k})
 \le P_{pi}(m)+C'(E_j+X_{pij})+B'd_k .
\]
\end{checklem}
\begin{proof}
The witnesses are the two price tables linked below. Here is the exact
check, which also specifies the required part of each input. Write
$m=x+1024z$, $0\le x<1024$, $0\le z<4096$. The destination needs
only the shifted $22$ bits. For each low word pack all $4096$ cases
as digits in base $8192$. An eligible choice gives the digit
\[
 P_{\rm source}+(511-P_{\rm destination})+
           3585+C'(E_j+X_{pij})+B'd_k-A'k .
\]
The contribution $3585+C'(E_j+X_{pij})+B'd_k-A'k$ lies in $[0,6285]$,
so there is no carry. The high bit is set exactly when the desired
inequality holds. Give an ineligible choice digit zero. The bitwise
union over the eight choices has every high bit set for each phase,
predecessor and low word. This checks $2\cdot8\cdot2^{22}$ cases per
table. The proof of the digit test includes the change of index
between the two price tables at a shift.
\end{proof}

Choose a winning layer while at least ten sites remain. Append a
straight bridge for the rest and pad the bit list by zeros for lookahead.
Interior loans cannot cross any of the cuts. Summing the inequalities
cancels the prices except for a loss of at most $511$. Charge $9A'$
for the tail and $42C'$ for a fictitious first crossing. By
\eqref{fc:eq:credit}, if $d'$ bits were set, the best score $S$ within
five runs per site satisfies
\[
  C'S\ge(A'-C')h+C'g-B'd'-(511+9A'+42C').
\]
In the limit $d'/h\to x$, proving $A_{33}$ and $A_{34}$.

\guide{\src{Placed}, \src{Ports}, \src{LanePair}, \src{Stations},
\src{Loans}, \src{Row}, \src{Deck}, \src{Slab}, \src{Menu}, \src{Cross},
\src{Layers0}, \src{Layers1}, \src{Rates}, \src{Borrow0}, \src{Borrow1},
\src{Movable}, \src{LayerOffers}.}

\section{A sheet with transverse detours}\label{fc:sec:sheet}

An infinite slab $y=0,1$ gives each site six neighbors on its own
face and three on the other. It would give $9/2-1+G$ contacts per H
if the gaps could all be routed outside it. Each unmatched long needs
a second ray. There is often a free ray on the next level. When that
fails we can still route two gaps together, sacrificing at most one
H site. The point of this section is to bound the \emph{joint} cost
of these sacrifices. We first give the construction yielding the
simple product bound in Proposition~\ref{fc:prop:physical}. We then keep
track of the contacts that it discards.

\subsection{Sliding the rows}
Use $s$ levels, two rows per level, in the order of
Section~\ref{fc:sec:layers}. Number the $2s$ rows from zero in chain
order. Choose independent offsets $\delta_k$ uniform in $[0,t)$
on the integers. The H at abscissa $X$ in row $k$ is given index
\[
 kw+\delta_k+
 \begin{cases}
 X&\text{if increasing},\\
 w-1-X&\text{if decreasing}.
 \end{cases}
\]
These formulas have room for motion at the ends. At a right turn
split $2w-2+\delta_{k+1}-\delta_k$ as equally as possible between
the two right abscissas, giving the larger to face zero. At a left
join split $\delta_k-\delta_{k+1}$, giving the larger to the old
level. The indices increase by one across every join. Fix the two
outer abscissas by indices $0$ and $h-1$. All rows contain
$[t,w-t-1]$ once $w\ge2t+6$. All end lanes stay outside this common
interval. Discarding $O(t+1)$ columns per row and a bounded number
of whole levels in a count costs $O(st+w)=o(h)$.

For planning repairs, read both rows of each odd level in reverse,
using the backward matching there. This makes the direction of repair
on each face independent of height. Reverse those paths back for
assembly. With $u=2y-1$, index a gap by its \emph{destination}
station $(X,y,z)$. Its starting station has abscissa $X+u$. Write
$a$ for advancement by one gap and $d$ for the transverse move
to the row at height $z-u$. In coordinates $(-uX,-uz)$ these are
the two positive unit translations. The three tips
\[
 A_0=(X,y+u,z),\qquad C_0=(X,y+u,z-u),\qquad
 B_0=(X+u,y+u,z-u)
\]
are the home tip, the target tip at $d$, and the preceding tip
at $j=da^{-1}$. All rays extend in direction $u e_2$.

Use sans serif letters locally for the tests in one scan.
Let $\mathsf D$ mean unmatched long, $\mathsf M$ reserved as in
Section~\ref{fc:sec:profile}. Supply every $\mathsf D$ with
$A_0,C_0$ when $d$ exists and is unreserved in the receiving scan
and the column is interior. No two visitors coincide since $d$ is
injective, and a home user requires a reservation. Long gaps with
a horizontal match still use that match. At a cut give a long end
gap an exterior spare when needed.

When the request fails, pair it with the next gap and advance two
positions. A $\mathsf D$ is always followed by a positive gap in
the scan. If both are long, run the intervening string, \emph{including}
the middle H, on the two home rays. If the second is single, end the
first ladder with the middle H on the second tip, then put the P of
the single at the vacated station. These use only resources of the
pair and cost a bounded number of runs. Consume the partner even if
it would itself have requested a spare. At the last step the exterior
spare avoids any need for a partner. The surviving stations and the
turns form one simple path by the disjointness proof of
Section~\ref{fc:sec:layers}.

In the common interior a skipped station requires $\mathsf D$ here
and $\mathsf M$ at $d$. Thus by Lemma~\ref{fc:lem:shift} its probability
is at most $x\mu+o(1)$, uniformly in the column. Every missing station
costs at most nine edges. Taking expectations in~\eqref{fc:eq:credit}
and using that $V_s$ dominates every choice gives
\begin{equation}\label{fc:eq:simple}
              Q\ \ge\ \tfrac72+G-9x(G+v).
\end{equation}

\guide{\src{SlideIndex}, \src{SlideSeal}, \src{Lineup}, \src{ElbowRow},
\src{Booking}, \src{Retrace}, \src{ScanFrame}, \src{Alternating},
\src{Trial}, \src{SlidePairs}.}

\subsection{The cost of adjacent losses}\label{fc:sec:debit}
Use ordered edge units until the end of the section. For a rectangular
reference set of stations $S$, deletions $D'$, retained stations
$K'=S\setminus D'$ and credited exterior H sites $E'$, we have
\begin{equation}\label{fc:eq:holes}
 V(K'\cup E')\ge V(S)-18|D'|+V(D')+V(E')+2e(E',K').
\end{equation}
Here $e(E',K')$ counts edges across the two sets. This follows by
summing degrees in $S$ over $D'$ and correcting for edges counted
twice. One can use just the common rectangle for $S$, charging all
of its margin as deletions.

When a pair has a single partner, the H moved to $(X-u,y+u,z)$
touches the retained next station and $q=(X-u,y,z+u)$. If $q$ is
deleted, take instead the old edge from the deleted station to $q$
in $V(D')$. No reverse claim on this edge is possible since $u$ is
fixed on the face. Thus every such pair recovers four units. Between
two deleted stations keep the residual capacity
\[
 \ind{\text{old sites touch}}+
 \ind{\text{both moved H's credited and touching}}-
 \ind{\text{old edge spent on either refund}} .
\]
This is nonnegative. A vertical edge to $d$ has at least one unit,
two if both moved. A diagonal to $j$ pays if the source moved or the
target did not move. Indeed only the target can spend that edge,
and if both moved their new sites are adjacent. Each of the three
opposite-face directions pays one. They go to $(1-y)$ with
$(X,z)$ unchanged, or $X$ changed by $u$, or $z$ changed by $u$.

Let $b,b'$ be the current and next bits of $\mathsf D$ facing
$\mathsf M$, and $\sigma$ the bit that the next gap is single.
Let $p,q'$ mark pair starts at the preceding and current positions.
We will also allow cancellations $c$ of blocked requests when $p=0$.
Then $q'=b(1-c)(1-p)$, $c\le b$, $cp=0$, $\sigma b'=0$. The useful
identity is
\begin{equation}\label{fc:eq:rebate}
 (18-4\sigma)q'+9pb+(9+5\sigma)c+J
                 =18b-4b\sigma-9bb'+9q'b' .
\end{equation}
Here $J=0$ except at $b=1,b'=0$. There it is $9(1-\sigma)$ on
cancellation, $9-4\sigma$ if consumed by the previous pair, and zero
otherwise. Substitution in the three cases proves the identity.
The two terms $9pb,9q'b'$ cancel in the row sum, up to the ends.

Write $v_i(P)$ for the rate of a test in scan $i$, $w_i(P)=v_{1-i}(P)$,
and $\langle\cdot\rangle$ for the average over $i=0,1$. Juxtaposition
of consecutive tests in a word such as $\mathsf{DD}$ means that the
second is applied one step later. Denote the single-successor test
by $\mathsf S$. The mean provision on the right of~\eqref{fc:eq:rebate}
is therefore the average of
\[
 P_i=18v_i(\mathsf D)w_i(\mathsf M)
 -4v_i(\mathsf D\cap\mathsf S)w_i(\mathsf M)
 -9v_i(\mathsf{DD})w_i(\mathsf{MM}).
\]
In particular the pair discount does not assume independence along
a row.

\subsection{Four ways to keep a station}
Let $\mathsf F$ be the first $\mathsf D$ in a run of them. Subscripts
$1,L$ distinguish single and long successors. Let $\mathsf T$ be
a single with unreserved predecessor, $\mathsf B=\mathsf M\setminus
\mathsf T$ and $\mathsf Y$ a positive gap outside $\mathsf F,\mathsf T$.
Every $\mathsf D$ has a $\mathsf Y$ successor. Separate each ray into
its tip and the ray above the tip. The following changes are made
together.
\begin{enumerate}
\item \emph{Bypass.} An $\mathsf F$ facing $\mathsf T$ uses the
preceding base $B_0$, the part above $C_0$ and its own ray. Use
$B_0,A_0$ as first and last P. For the remaining P's use the ladder
on the tips one step above $C_0,A_0$. With two P's join directly,
with three use the elevated common neighbor.
\item \emph{Lift.} An $\mathsf F$ facing two unreserved columns
at $j,d$ uses $B_0,C_0$ instead of $A_0,C_0$. An $\mathsf F$ one
level upstream may now take its vacated column.
\item \emph{Release.} A matched long with unreserved target and
successor outside $\mathsf D$ changes to a transverse spare. An
$\mathsf F$ may now use the released zero. The owner was either the
preceding or the following gap, uniquely.
\item \emph{Vacancy.} In three successive rows with
$\mathsf F_1,\mathsf F_L,\mathsf Y$ in the same column, the middle
row has a two-long pair leaving its central station empty. Route
the first long on the original pair of rays, ending back at its
station. The P of the single can visit the empty station en route
to the next H.
\end{enumerate}
The first three rules precede greedy pairing. The last is a replacement
after pairing. Its single partner could never start a pair, so it
has exactly the effect of a cancellation in~\eqref{fc:eq:rebate}.
The horizontal owner changes its spare even if this will yield no
useful release. The same convention applies to lifts.

Here is why the adjacent-column choices do not create a second
conflict. At a first miss there is no preceding miss to compete for
$B_0$. A matched predecessor changing its spare is excluded by the
successor condition. At a fresh single the predecessor cannot consume
the single, and the upper ray is free. A lifted miss is never a
partner. Its own ray is entirely free. A released zero has no
other owner. A vacated central station is used by neither half of a
two-long repair, and determines the unique visiting single. Keep these
rules a fixed number of steps away from the margins and require all
their guards there. At the boundary simply withhold the extra grants.
The formal construction assigns to each job its initial station, its
exterior resources and any internal station used. The last station
belongs to the next job. Pairwise uniqueness of these assignments
proves simplicity by concatenation.

\guide{\src{SecondEdge}, \src{EdgeFund}, \src{Diagonal}, \src{Rebates},
\src{Solo}, \src{Duo}, \src{PatchSheet}, \src{LiftRule}, \src{ReleaseRule},
\src{Vacate}, \src{Cancellations}, \src{BaseLedger}.}

\subsection{Which edges can be spent together?}
The following accounting gives the first part of the sheet polynomial
explicitly. It illustrates the two main hazards of the calculation.
An edge may disappear when we improve the placement of an endpoint,
and an attempted repair may already have been consumed by a previous
one.

Call a position a candidate if it is $\mathsf F$ facing $\mathsf B$.
Unless canceled by lift, release or vacancy it is deleted, because
no previous repair can consume it. Temporarily count all candidates.
On vertical and diagonal pairs of first misses, respectively, claim
the following triples, in order of rows. The last factor is the test
at the target of the second position.
\[
\begin{array}{c|cc}
d&(\mathsf F,\mathsf F,\mathsf B)&
    (\mathsf F_1,\mathsf F_1,\mathsf B)\\
j&(\mathsf F_1,\mathsf F,\mathsf B)&
    (\mathsf F_L,\mathsf F_L,\mathsf B)
\end{array}
\]
Give two ordered units per occurrence. The vertical source faces
a blocked first miss, so only vacancy could cancel the source, and
then only the first claim is possible. In the diagonal case the
aligned target is the $\mathsf Y$ successor of the second position,
so the source survives. The diagonal test is exactly sufficient for
the edge credit in Section~\ref{fc:sec:debit}. Across faces count one
unit from each candidate to each opposite candidate. If
$r_i=v_i(\mathsf F)w_i(\mathsf B)$ this contributes $r_i(2r_i+r_{1-i})$.

For a cancellation on three rows with tests $a_0,b_0,c_0$, write
$p_0=v_i(a_0)w_i(b_0)v_i(c_0)$ and $q_0$ for the same product with
$a_0$ intersected with $\mathsf S$. The four triples are
\[
\begin{array}{c|ccc}
 &a_0&b_0&c_0\\\hline
\text{lift}&\mathsf F&\mathsf F&\text{preceding and current free}\\
\text{release left}&\mathsf F&\text{zero assigned left}&\text{free at owner}\\
\text{release right}&\mathsf F&\text{zero assigned right, owner followed by no }\mathsf D&
 \text{free at owner}\\
\text{vacancy}&\mathsf F_1&\mathsf F_L&\mathsf Y
\end{array}
\]
For the left owner the zero itself excludes a following miss.
By~\eqref{fc:eq:rebate} give $9p_0+5q_0$ and subtract
\[
 2\big((2p_0+q_0)w_i(\mathsf F)+
 p_0(2v_i(\mathsf F)w_i(\mathsf M)+w_i(\mathsf F)v_i(\mathsf M))\big)
\]
and a further $2p_0$ for vacancy. Indeed an incoming vertical or
diagonal edge needs a first miss upstream, a second vertical credit
also needs a single successor here, and an opposite candidate needs
at least a first miss facing a reservation. These are upper bounds
on the disappearing claims, even if both ends disappear. Bypass
precedes the definition of a candidate, so its entire
$9v_i(\mathsf F)w_i(\mathsf T)+5v_i(\mathsf F_1)w_i(\mathsf T)$
is available. Subtract $P_i$ from the total. Each product here
uses distinct rows and follows from Lemma~\ref{fc:lem:shift}.

\notehead{Edges with a later miss}
Write $\mathsf L$ for a noninitial miss, $\mathsf I$ for one
followed by a miss, and $\mathsf K$ for a first miss followed by a
miss. In this paragraph $\mathsf I\subseteq\mathsf L$. Use only
deleted pairs with an endpoint outside $\mathsf F$. On the same
face require that the source is initial, has a miss successor or
faces $\mathsf L$, and for a diagonal require a long successor at
its destination. Across a change of both face and height require
that each end is initial or faces $\mathsf T$. These restrictions
reserve at most one unit per orientation and will bound the cost
of later changes.

For a source $\mathsf I$ count one ordered unit when the next two
rows show either $(\mathsf I,\mathsf{MM}\cup\mathsf T)$ or
$(\mathsf K,\mathsf Y)$. The source or its successor is deleted
since it faces a miss. In the next row the center or both its
neighbors are deleted. A fresh target there forces the center by
the unreserved predecessor. Thus a vertical or diagonal edge
is available from the source or its successor, with the required
long successor in the diagonal case. Summing over the two possible
origins and translating costs a factor two, absorbed by the two
orientations. For an $\mathsf F$ source count two units if it faces
a third or later miss facing $\mathsf M$, or a second miss facing
$\mathsf T$. The source is deleted and the next row supplies the
center or the preceding deletion. These two classes of sources
are disjoint.

Across faces form three disjoint tests on a position and its target,
\[
 A'=(\mathsf L,\mathsf T),\quad
 B'=(\mathsf I,\mathsf{MM}\setminus\mathsf T),\quad
 C'=(\mathsf F,\mathsf Y).
\]
The first and last force a deletion. The middle forces the center
or both neighbors to be deleted. At equal height count every ordered
combination except $(C',C')$, giving one unit unless the source
has $B'$, when we give half. If deleted, it can use the aligned or
tilted neighbor across the face. Otherwise transfer the half to the
successor. That successor cannot claim a full unit because it is
noninitial with a reserved preceding target. Thus at most two halves
arrive at a site. At unequal height take just $(A',A'),(A',C')$ and
$(C',A')$. This completes the count on the reference placement.
The nonlocal quantity $J$ remains unused.

\guide{\src{OrderedDebits}, \src{NetPrice}, \src{EdgePrice},
\src{FoundationPrice}, \src{RunPairs}, \src{HalfClaim}, \src{FullClaim},
\src{SideCarry}, \src{SidePrice}.}

\subsection{Restoring sites and using the end of a run}
Define the load of a deleted station to be the sum of the reserved
edge credits incident to it, counting the two forward and two backward
directions on the same face and all three opposite directions. Only
a vertical edge between two initial single-partner repairs can carry
two units. For \emph{any} set $P$ of restorations the lost ordered
credits have mean at most
\[
                 2\EE[\ind{P}\,\mathrm{load}].
\]
This follows by reversing each incoming direction in the sum.
It requires no locality assumption on $P$. Filter the deletion set
and the moved sites by the same restorations. All credits on surviving
pairs remain valid, while a restored station saves $14$ or $18$
according as the partner is single or long.

Here are the next additions, all in ordered units.
\begin{enumerate}
\item A noninitial last miss with a single partner can use a lifted
target, a donated zero or the vacancy test. A last miss with a
matched long partner can use the first two. Apply the earlier
changes also to these noninitial ends. They do not alter any later
pair since the successor is outside $\mathsf D$. At a deleted such
site neither outgoing same-face direction nor the height-changing
opposite direction is charged and the two incoming charges are
at most one each. The load is at most four. Thus $14-8$ or $18-8$
is available. At an undeleted site the balance $J$ alone supplies
five or nine, including an initial canceled long end. Give the
smaller amounts five and nine throughout.
\item Also give nine when a miss with a miss successor faces a
reserved zero with free successor and the previous owner can
donate. This owner must be to the left. The following request
succeeds, so the two pairing phases agree from then on. The zero
and its predecessor are outside $\mathsf D$, giving the same load
bound. For exactly two misses facing two $\mathsf Y$ positions
the second was consumed, cannot receive either restoration and
can spend five from $J$.
\item \emph{Exchange.} Require a single at the target, with any
preceding miss there facing a free slot. Use either the middle of
three misses with next target free, or a miss followed by a matched
long with no miss immediately upstream. At an actual deletion the
single starts its own job, and the long partner has a horizontal
or transverse spare. Send the single into the empty station and
the middle H of the pair to $C_0$, using $A_0,C_0$ for the first
long and the partner's spare for the second. The extra H touches
both stations of the single. Different exchanges have distinct
tips. Neither the partner nor an upstream vacancy needs the new
sites. Give four units. At a consumed end $J=9$ covers both
this and the possible earlier five.
\end{enumerate}

There are more ways to recognize a consumed end. In a run of three
misses facing a run beginning with two misses, a lift at the first
forces the second to start a pair if the next two targets are reserved.
In an exact run of four facing four reservations with both outside
targets in $\mathsf Y$, the first and third start pairs. Each
specified end has five units to spare. More generally start a
streak of two or four blocked requests at a known deletion. Its
last request is consumed. Require the last target safe
($\mathsf Y$), no blocked successor, and exclude the ends already
paid. A preceding grant, bypass or lift can fix the phase at the
start. These tests are taken at the \emph{right} end to check
that no two qualifying streaks spend the same five units.

\guide{\src{BondCaps}, \src{Restoration}, \src{TerminalLoad},
\src{EndPayment}, \src{ZeroPrice}, \src{SwapLegal}, \src{ExchangeMasks},
\src{RunTradePrice}, \src{IsolatedSound}, \src{EvenExclusions}, \src{EvenSound}.}

\subsection{The finite sheet calculation}\label{fc:sec:sheetcert}
Two last changes move polar sites along a row or to its other
neighboring level. We specify the finite data by their numbered
tables in the proof archive. In particular the displayed examples
of tests above can be used without having to guess which of several
overlapping discounts takes priority.

\begin{checklem}[Sheet table]\label{fc:cert:sheet}
Use the Boolean expressions of \src{WindowBook}, with the column
identifications of \src{ColumnPolynomial}. For a mask $k$ in
orientation $i$ give its rate the column number
\[
 \kappa(i,k)=
 \begin{cases}24+286i+k&k<286,\\
 596+92i+k-286&k\ge286.\end{cases}
\]
Let $z_{\kappa(i,k)}$ be the expectation of that test on a
seven-symbol arc of~\eqref{fc:eq:flow}, read in orientation $i$.
Let $\mathcal T$ be the signed list in \src{SheetTable}. Then
\begin{equation}\label{fc:eq:sheet}
        Q\ge\mathcal S(p)=\tfrac72+G+
              \tfrac18\sum_{(c,I)\in\mathcal T}c\prod_{j\in I}z_j .
\end{equation}
Repeated factors are retained.
\end{checklem}

\begin{proof}
We give the verification procedure, including how it handles runs
longer than a test window.

\notehead{Passing a slot}
On a sequence of consecutive requests one can pass the preceding
transverse base to the next job by replacing an ordinary ladder
by a shifted ladder as in bypass. A lift can begin such a sequence.
At its end a transverse route may give up its home column. A
two-gap job can then split, returning its middle H to the slab
and resuming its partner as a single or a transverse long. The
table in \src{RelayTable} checks nine roles. For each new station,
base or upper ray it specifies the old owner and the allowed recipient.
Verify that the required token is in the owner's stock, that it has
only one destination and that the two roles of a split agree. A
finite chain of these permissions gives the desired slot by induction
from the start of the chain. All permitted intermediate passes can
be made, even if a final job declines the slot. This proves
simultaneous availability.

The retained passes have lengths $2,3,4$. The tests in
\src{TransferPatterns} require the last deletion to be initial or
the end of a triple with its phase forced. The latter case occurs
only at length four. The shifted version in \src{ShiftPatterns}
has a single at the target and forces a noninitial deletion. In
this version suppress any exchange at the split. The incident
load calculation improves because among consecutive possible
incoming deletions at most one is present. The same holds across
the two equal-height opposite edges. With both outgoing neighbors
absent the load is at most four, at most three at a noninitial
source, further reduced for each tested empty neighboring row.
After the earlier payments these tests give five units for an
ordinary pass, and six plus twice the number of tested absences
for a shifted one, leaving two more in reserve in the latter case.

\notehead{The other side}
For a remaining pair try the two rays one level opposite $d$.
Route the first long on its own and the translated ray, moving
the middle H to the translated successor tip. From there return
on the second ladder to the successor's ordinary entrance. If a
single occupied the second translated base, move its P into the
vacated station. The tests on this near row require the first slot
free and the second free or single. On the next, far row the
clearance test at $j$ excludes a long here, a miss next, and a
single preceded by two misses. Use two such tests for a fixed
start and three when either member could be the start. The far
tests exclude transfers into those slots, including the end of a
pass, which requires two consecutive misses. Translating an
extra ray back gives an original resource of the pair, proving
uniqueness. Three retained neighbors of the new tip pay six units.
Remove its old tip from the moved-site account first. Replacing
an old single-partner refund or foregoing an exchange costs four.
The vertical and diagonal credits that could use the old tip
require initial single-partner repairs and are excluded by the
remaining guards.

The $66$ alternatives of \src{SideRules} have fields for source,
target, whether the start is fixed, an optional third-row guard
and a payment. Their groups have sizes $37,21,8$. Check the
$7\cdot60\cdot32=13440$ source, target and guard summaries for
uniqueness and the implications just given. The two extra rows
are checked separately. If a consumed partner asks for $x'$,
move $\min(3,x')$ of the request to the pair start. Translation
preserves its mean. The combined request at the start fits the
net six units or the two reserved units of a shifted pass.
Only a consumed long end can ask for more than three. Its nine
remaining units cover the earlier five and the excess.

\notehead{Expansion}
For every finite sheet use only jobs with all the permissions
on the actual rows. The physical argument above gives one legal
walk, with a bounded number of straight runs per gap. The payment
tests imply the permissions away from a fixed margin. The omitted
margin has vanishing density. In the mean all shifts of a single
test are equivalent. Combine tests on the same row before applying
Lemma~\ref{fc:lem:shift}, using at most the five relative levels
$0,1,2,-1,-2$. Every resulting one-row expression fits a
seven-symbol window, with possibly different anchors. For example,
the charge $-18v_i(\mathsf D)w_i(\mathsf M)+
4v_i(\mathsf D\cap\mathsf S)w_i(\mathsf M)$ gives the two
coefficients $-28,-8$ after separating a long successor and
converting the parity mean of ordered units to eighths of a contact.
In scan zero these terms have column lists $(24,311)$ and $(28,311)$.

The signed expansion has the following sizes, counting both
scan orders.
\[
\begin{array}{lr}
\text{Through exchanges and the three- and four-run tests}&116\\
\text{Isolated pairs and further even streaks}&18+26\\
\text{Ordinary and shifted passes}&6+48\\
\text{Side changes}&132\\\hline
\text{Total}&346
\end{array}
\]
Sort the factors of each term, then sort the terms. Equality with
$\mathcal T$ is a finite integer comparison. The entries use $161$
masks in each orientation and have degree at most five. This
establishes~\eqref{fc:eq:sheet}.
\end{proof}

\guide{\src{UpgradeBudget}, \src{RelayLegal}, \src{RelayVerified},
\src{SideEdges}, \src{FarQuiet}, \src{SideExclusions}, \src{SideCheck},
\src{SideTotal}, \src{SideRatesFull}, \src{WindowFixed},
\src{SheetPolynomial}, \src{ListedPolynomial}, \src{ColumnPolynomial}.
The \filelink{PAYMENTS.md}{payment notes} index the individual local
proofs, including their boundary conditions.}

\begin{example}[A periodic gap list]\label{fc:ex:period}
The following calculation illustrates the size of the corrections.
Evaluate the two sheet bounds on the periodic list
\[
                         1,\ 2,\ 0,\ 2,\ 1,\ 0,\ 0 .
\]
The rates are $G=4/7$, $R=L=2/7$. In the middle triple $202$
the forward scan uses the first two gaps and the backward scan
uses the last two. This gives $v=x=1/7$ and $\mu=5/7$.
The simple estimate~\eqref{fc:eq:simple} is $309/98$, about $3.153$.
It falls short of the target $A$, about $3.216$.

The symbol numbers of Section~\ref{fc:sec:profile} are
$7,13,1,10,7,3,3$. For each of their seven rotations find the
corresponding row of \texttt{windows.csv}. Give each column listed
in that row a contribution of $1/7$ to its rate. For example the
two scans each have one miss and five reservations, so
$z_{24}=z_{310}=1/7$ and $z_{25}=z_{311}=5/7$. Neither miss has
a long successor. Thus the negative quadratic terms sum to
$-7(1/7)(5/7)=-5/7$. The positive quadratic terms that survive are
the pairs $(29,317),(30,317)$ and their reversals. Each factor
is $1/7$, so these add $2(18+10)/(8\cdot49)=1/7$. Grouping the
remaining terms in Section~\ref{fc:app:sheet} by degree gives
\[
 \mathcal S=\tfrac72+\tfrac47
 \underbrace{-\tfrac47}_{2}
 +\underbrace{\tfrac{33}{343}}_{3}
 +\underbrace{\tfrac{3}{343}}_{4}
 +\underbrace{\tfrac{9}{16807}}_{5}
 =\tfrac{121195}{33614}\simeq3.605 .
\]
In this example the single-partner refunds and the positive
quadratic terms alone already suffice.
\end{example}

\section{Folding hydrophobic runs into columns}\label{fc:sec:runs}

In a long uninterrupted H run we can use the third dimension of
the lattice more fully. The cost is that the run must come back
to the surface to start the next polar excursion. We shall see
that the same statistic which measures how well a run fits a slab
also measures how much room it leaves for the shorter runs.

\subsection{Averages without a bound on the longest run}
Temporarily put one more H after the last gap of a block.
The $g+1$ maximal H runs have lengths summing to $h+1$. Reading
a zero increases the current length. A positive gap closes the run
and resets the length to one. This accounts for all runs, including
the sentinel. A cut changes the count of runs satisfying any fixed
predicate on their lengths by at most two at the affected ends.
After ignoring singleton runs, the count of streaks of runs of size
two can change by at most three, since the initial memory is reset
at the first nonsingleton. These conventions give the following
rates per H.
\[
\begin{array}{c|ccccc}
 &\text{all}&m\ge2&m\ge3&m\ge4&
 \text{streaks of twos after ignoring ones}\\\hline
 &G&R&\tau=R-Y&d&F
\end{array}
\]
Hereafter $m$ in a run formula denotes the length of that run.
Define $\mathcal H(f)$ to be the limit of $h^{-1}\sum_{m\ge3} f(m)$
over the \emph{actual runs}, with multiplicity. We use functions
of at most linear growth. Subtracting one for each run and another
for each nonsingleton gives
\begin{equation}\label{fc:eq:excess}
               \mathcal H(m-2)=1-G-R .
\end{equation}
This identity would be lost if we first took the limits of individual
length frequencies. Even a single run can carry a positive fraction
of the mass.

\pagebreak
\begin{lemma}[Changing from residues to columns]\label{fc:lem:columns}
Suppose each run emits a block of columns and a bounded number of
bits per column. Suppose the width and the counts in each bit track
are bounded functions of run size or differ by a bounded amount
from a fixed multiple of run size, with bounded discrepancy on
cutting a run. Assume the bounded remainders have finite range.
Then long input intervals have uniform width and bit counts per H.
If the width rate $\chi'$ is positive, long column windows have
bit densities given by the corresponding rates divided by $\chi'$,
provided cutting at a column changes the comparison counts by $O(1)$.
Here one may take input windows at least $t$ long and column
windows a sufficiently large constant times $t$ long.
\end{lemma}
\begin{proof}
A bounded finite-range remainder is a linear combination of finitely
many run predicates. Use~\eqref{fc:eq:excess} for the linear part.
Rounding the two ends to aligned pieces as in Lemma~\ref{fc:lem:shift}
costs $O(t/s)$ positions. This proves the first assertion, uniformly
in the endpoints. For each end of a column interval take the first
input prefix reaching that width. The overshoot is bounded by the
one-step change in width, even if prefix widths can decrease.
Cutting at those two prefixes thus gives the prescribed width and
bit counts up to $O(1)$. The intervening input has length at least
the column width divided by a constant, less $O(1)$. Divide its
two estimates, using $\chi'>0$.
\end{proof}

In each use below the comparisons at a partial run are particularly
simple. All but a bounded number of columns have the standard
occupancy of the construction. Width differs from a multiple
of length by a bounded amount. The same proof gives a one-sided
estimate when the count in a subrow is bounded below by a signed
sum of run functions up to a constant.

\notehead{Assembling the two faces}
We give details of the limiting layout common to these constructions.
Partition the two halves into $s$ intervals of $w$ gaps each,
leaving room for the actual middle join and final tail. In a local
frame on each half the columns point out in the $y$ direction,
and a row runs along $x$. Alternate traversal and allow independent
translations along the row. Reflect one half by central inversion
and place the two inner faces at $y=0,1$. Read the first half from
the split outward and reverse it back at the end.

Fix a small $\delta>0$ and reserve $P=O(\delta w)$ gaps at each end
of each interval. The trimmed length $M=w-2P$ gives width
$M\chi'+o(w)$ uniformly. Shifts through $O(t)$ positions and width
discrepancies therefore fit between two common exterior rails.
First choose the constant in $P$ large enough for the end connections,
then let $s$ grow, so that $s+t=o(P)$. To connect consecutive rows,
walk horizontally from each end to the common rail and adjust to
the same outward level there. Use two outward parallel rays from
the neighboring rows for all remaining steps, with a diagonal for
the odd case. The required length is supplied by the reserved gaps,
each contributing at least one step. The two end spaces of a row
are disjoint. Interior excursions onto another row are permitted
only over free internal columns. For variable depth use one extra
column and at most twenty steps for the adjustment, putting any
surplus into a ladder. The central join uses the two inner levels
beyond the left rail. At the far end of each half, go beyond the
rail by two more columns and descend in local $z$ past every row.
The inversion makes the two final descents give the lowest and
highest endpoints. Thus all the omitted flanks, with their actual
letters, can be included in a bridge. The skew variant below uses
diagonal rails.

A strip of $O(t)$ exposed columns might contain a long intervening
word. To bound \emph{its} loss, note that an input interval emitting
$u$ columns has length at most $t+2(u+O(1))/\chi'$ by the first
part of Lemma~\ref{fc:lem:columns}. Apply this to the prefix ending
at the last unusable join on the left and the corresponding suffix
on the right. The unserved demand is $O(t+\delta w)$ per row.
Thus discarding all margins and a fixed number of end rows costs
$O(sP+w+\delta sw)$ in total. A bounded number of runs per H
and per join fits the budget. In each bound below first let $s$
tend to infinity, then let $\delta$ tend to zero. A zero width
rate gives zero income for any construction whose payment is
bounded above by a constant times its width.

\guide{\src{RunSizes}, \src{RunStreaks}, \src{RunRates}, \src{RegularPrices},
\src{DepthWindow}, \src{SixService}, \src{SixTurn}, \src{SixMeet},
\src{SixChoose}, \src{DepthAdapter}, \src{DepthHalf}.}

\subsection{Alternating the short end on a skew row}
Ignore singletons and use two levels on each face. In one band the
footprint at index $X$ is
$(\ceil{X/2},y,z-\floor{X/2})$. Indices one or two apart are
neighbors at the same $y$. A run of two takes two columns of height
one, a longer even run takes full columns of height two, and an
odd run of size at least three has one shortened end column.
Alternate the preferred short end at every retained run, even a
run of two. Try both initial choices. Descend and ascend successive
pairs. For an odd number of columns the last three, after reversal
if necessary, can have a short first column. Descend to its base
and follow $00,20,10,11,21$, writing column then level. This
uses the distance-two edge. Exposed ends differ by at most one
level, so an outward ladder after equalizing the levels joins them.
Unused singletons travel on these connectors.

For a row write $N,B$ for width and the number of missing outer
sites, $J_i,T_i$ for pairs of holes at distances one and two
in phase $i$. Write $H_0$ for covalent H pairs, $R_0,t_0,F_0$ for
the counts corresponding to $R,\tau,F$. Then
$H_0+R_0=2N-B$ and $2J_i\le B+T_i$ by summing
$ab+bc\le b+ac$ on three consecutive hole bits with zero padding.
We claim
\[
       577B\le386R_0+15t_0+208F_0+192(J_0+J_1+1).
\]
Let $(a,b)$ indicate that the preceding retained run has at least
one, respectively two, holes, with $(0,0)$ initially. Let $(c,d')$
be the next such pair. The two phases together add $ac+bd'+2d'$
adjacent pairs. Substituting the nine ordered pairs of types
from $\{(0,0),(1,0),(1,1)\}$ gives
\[
 577(c+d')+192(1-c)\le386+15(1-d')+208(1-b)d'
       +192(ac+bd'+2d'+1-a).
\]
Sum and telescope. Choosing the larger $J$ with its $T$, substitution
gives
\[
 \frac{543H_0+285R_0-15t_0-208F_0}{128}+H_0
 \le \tfrac{21}2N-9B+J+T+\tfrac B4-\tfrac N{64}+\tfrac32.
\]

Indeed a complete four-level prism has degrees $9,12,12,9$, or
$21/2$ unordered edges per two-level column up to the rim. Removing
each hole costs at most nine, with $J+T$ added back on its own
band. Successive bands start two diagonals apart, partitioning the
board in coordinates $(x,x+z)$. From an odd $X$ the next band gives
two neighbors at $X+1,X+3$. Thus there is one such edge per column
up to end effects. With common hole fraction $p$, shifts recover at
least $p^2$ per column, and $p^2\ge p/4-1/64$. This pays the last
two extensive terms in the displayed inequality. For the end
connections choose the lower or upper diagonal on the same rail
by taking index $2x$ or $2x-1$. Depart on the other diagonal.
A march of distance-two steps and at most one unit step reaches
the rail, with surplus length absorbed on the first two columns.
The final descent needs $O(w_{\rm board}+s)$ steps since the board
is tilted. Reserve a fixed number of whole end intervals for it
(eight per half suffice). Dividing by $h$ gives $A_4$ since
$H_0/h$ summed over rows tends to $1-G$.

\guide{\src{SkewPhases}, \src{SkewInvoice}, \src{SkewAcross},
\src{SkewDelete}, \src{SkewJoint}, \src{SkewTriple}, \src{SkewStack},
\src{SkewMeet}.}

\subsection{Straight rows of variable depth}\label{fc:sec:variable}
Now fix one of the following keys $\kappa=(k,l,p,s_0,s_1)$ for the
whole construction. Here $k$ is the usual depth on each face.
\[
\begin{array}{rrrrr@{\qquad}rrrrr@{\qquad}rrrrr}
 4&7&3&2&0&11&14&9&4&4&18&56&10&0&0\\
 5&14&3&8&3&12&21&5&4&4&19&26&26&0&0\\
 7&14&3&6&6&17&1&37&0&0&20&28&32&0&0\\
 10&9&9&4&4&17&56&2&0&0&20&29&32&0&0
\end{array}
\]
Read the three groups downwards. For each $m\ge3$ we may omit
the run for zero. Try both neighboring even widths bracketing
$m/k$, and also its floor and ceiling when odd. For width $n\ge2$
choose $q=0$ or $\min(n,(nk-m)_+)$ and put
\[
 e=(nk-m-q)_+,\quad a=\min((m-nk)_+,2\floor{(n-2)/2}),\quad
 c=\ind{nk-q-e+a<m}.
\]
Reject if $e+\ind{q>0}>k$ or $e>0$ and $n=3$. Make the last $q$
columns one shorter at the top, add a level to columns $1$ through
$a$ (numbering from zero) and add $c$ to the last. Remove the
lowest $\ceil{e/2},\floor{e/2}$ sites from the penultimate and
last columns. These operations leave $d'=nk+a+c-q-e$ sites.

The path descends one column and ascends the next. A bottom step
is horizontal or descends one, as required in the positive $x$
direction. With an odd width finish with three columns. Descend
the first, enter the second at its base, step to the third and
diagonally back up to the second, repeating until the last level
or two. If only the second has an extra level, rise before taking
a descending diagonal. This works since the middle depth exceeds
the last by at most one. With bottom holes reserve the last pair
separately, using the triple earlier if needed. Between runs join
on the exposed rays, including all unused letters. For a drop by
two, use two rays with bases one level apart and a final downward
step on the right. The connector ends with a positive gap, so all
covalent H pairs on it can be included and then canceled in the
score.

\notehead{Counting on and between rows}
For two successive column intervals $[l_0,h_0),[l_1,h_1)$
let $D(s,t)=(s-t)_++(s-t-1)_+$. Counting overlaps at offsets
zero and minus one and adding the vertical edges in the first
column gives at least
\[
 3(h_0-l_0)-2-D(h_0,h_1)-D(l_0,l_1)+2(l_0-l_1).
\]
The last term telescopes. For a bound on the two charges at a
run end replace the next column by $[0,k-1)$. This can only
increase either charge. The bottom differences sum to
$e-\ind{e\ge2}$, and the top differences cost at most
$\ind{a>0}+\ind{q<n}+2c$ by inspecting the ends of the rises and
cuts. Subtract $d'-1$ covalent pairs to obtain the in-row amount
\[
 I=2d'+1-2n-e+\ind{e\ge2}-\ind{a>0}-\ind{q<n}-2c .
\]
The fictitious end costs at most $2(k+1)$ once per row.

Write $p_i$ for the common occupied fraction at level $i$ on
one face. Rows are parsed in the order giving increasing $x$
in local coordinates. The rule depends only on run size, so
the two faces have the same limiting fractions. Independent
shifts on both give the following transverse amount per column.
\[
 \Phi=2\sum_{i=0}^{k}p_i^2+
         \sum_{i=0}^{k-1}p_i p_{i+1}+\tfrac32p_0^2 .
\]
There are two equal-level directions to the next row, one that
changes level, and three central directions shared between the
faces. Put $u_i=1-p_i$ for $i<k$, $q'=u_{k-1}$ and $h'=p_k$.
Expansion about full depth $k$ gives the linear part
\[
 3k+\tfrac12+h'-5q'-6\sum_{i<k-1}u_i-2u_0 .
\]
The remainder is at least
$2(q'-h'/4)^2+15(h')^2/8+2u_0^2+3u_1^2$.
Indeed $u_0\ge u_1$, and the other discarded products are
nonnegative. Apply the tangent inequality $z^2\ge 2tz-t^2$
to the four squares with $t=l/128,p/128,s_0/128,s_1/128$,
respectively. Let
\[
 H'=a+c,\quad U_0=\min(2,e),\quad U_1=\min(2,(e-2)_+),\quad
 D_0=16l^2+15p^2+16s_0^2+24s_1^2 .
\]
The resulting price for this run, including its share of the
transverse bound, is
\begin{align*}
 &I+(3k+\tfrac12)n+H'-5q-6e-2U_0\\
 &\qquad+\frac{1024l(4q-H')+3840pH'+4096s_0U_0+6144s_1U_1-D_0 n}{131072}.
\end{align*}
All ratios used in the tangent refer to totals divided by total
width. Thus the price is additive after taking the tangent, and
we may choose its maximum $\mathcal V_{\kappa}(m)$, including zero, separately
for every run. The full key distinguishes choices at equal depth.
To check the use of Lemma~\ref{fc:lem:columns}, widths differ from
$m/k$ by at most two on active runs. Omission is impossible for
$m\ge1024$ by the estimate below. Each level differs from standard
occupancy at no more than $41$ positions per run. This proves
$Q\ge\mathcal H(\mathcal V_{\kappa})$ for each of the twelve keys.

\guide{\src{DepthPrice}, \src{DepthReach}, \src{DepthRails},
\src{DepthAssembly}, \src{DepthOverlap}, \src{DepthDrops}, \src{DepthDue},
\src{DepthTangent}, \src{DepthJoint}, \src{DepthEarns}.}

\subsection{A six-level slab with room for short runs}
In a second straight-row construction retain all runs of length
at least three, with
\[
       n=\max(2,\ceil{m/3}),\qquad b=\ind{m=3},\qquad q=3n-m-b .
\]
Each face uses levels $0,1,2$. Remove the outer site of $q$ end
columns, called cuts. For a three-site run remove one more site.
Prefer removing level one at an end facing a cut on the adjacent
run, and call this removal a mark. Give disjoint successive pairs
of runs priority at their common join. If the preferred end fails,
try the other. If neither works remove the bottom left site.
The two outside ends of a row are never marked. This makes all
neighboring endpoint levels differ by at most one and the descending
pair and triple traversals above apply. Internal columns are full.
A single cut is placed at the left end in the local frame.
Figure~\ref{fc:fig:slab} shows how the same length-three run changes
shape according to its neighbors.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.92cm,y=.8cm,font=\small]
\foreach \y in {0,1,2}{
  \node[left=6pt] at (0,\y) {$\y$};
  \draw[gray!50,dotted] (0,\y)--(11,\y);}
\foreach \x in {1.5,3.5,5.5,7.5,9.5}
   \draw[gray,densely dashed] (\x,-.33)--(\x,2.41);
\foreach \x/\m in {.5/3,2.5/3,4.5/6,6.5/3,8.5/6,10.5/5}
   \node[above] at (\x,2.48) {$m=\m$};
\draw[sea,very thick] (0,1)--(0,0)--(1,0)
    (2,0)--(3,0)--(3,1) (4,2)--(4,0)--(5,0)--(5,2)
    (6,1)--(7,0)--(7,1) (8,2)--(8,0)--(9,0)--(9,2)
    (10,1)--(10,0)--(11,0)--(11,2);
\foreach \x/\y in {0/1,1/0,2/0,3/1,4/2,5/2,6/1,7/1,8/2,9/2,10/1,11/2}
  {\foreach \i in {0,1,2}{\ifnum\i>\y\relax\else
  \ifnum\numexpr 3*\x+\i\relax=18\relax\else
  \fill[ink] (\x,\i) circle (2.5pt);\fi\fi}}
\foreach \x in {0,1,2,3,6,7,10}
  \draw[sand,thick] (\x,2) ++(-.09,-.10)--++(.18,.20) ++(-.18,0)--++(.18,-.20);
\foreach \x in {1,2} \draw[sand,thick] (\x,1) circle (3.3pt);
\draw[sand,thick] (6,0) ++(-.115,-.13) rectangle ++(.23,.26);
\draw[ink,decorate,decoration={brace,mirror,amplitude=3pt}] (0,-.39)--(3,-.39)
    node[midway,below=5pt]{preferred pair};
\draw[ink,decorate,decoration={brace,mirror,amplitude=3pt}] (6,-.39)--(7,-.39)
    node[midway,below=5pt]{no facing cut};
\end{tikzpicture}
\caption{One face of a six-level slab. Dots and solid lines give
the retained H runs and their bonds. Crosses are cuts at level two.
The first pair of runs permits two adjacent marks (circles).
The fourth run faces two full columns and loses a bottom site
(square). The polar connections are omitted.}
\label{fc:fig:slab}
\end{figure}

Write $N,K,B,C,M'$ for the total columns, retained runs, three-site
runs, cuts and marks on a row. The number of adjacent cut pairs
is at least $C-K+\#\{m=3,4\}-O(1)$. Indeed there is an internal
pair at lengths three and four, and across joins $a+b\le1+ab$
for facing cut bits. We also have
\[
           M'\ge B-K+C/2-O(1),\qquad
           J_{M'}\ge B-K/2-O(1),
\]
where $J_{M'}$ counts adjacent marks. For the first, every
unmarked three-site run needs two facing noncuts except at the
ends, and there are only $2K-C$ noncuts. For the second, in a
preferred pair with $j$ three-site runs there are at least $j-1$
adjacent mark pairs. These bounds hold on subrows, allowing one
incomplete pair per end. Each mark touches two cuts, at its own
column and the preceding column, by the placement rule.

The full slab has degrees $9,12,12,12,12,9$. Thus the unordered
edge count per face-column is $33/2$ up to the rim. Deduct
$9C+12B$ for the missing sites and $3N-C-B-K$ for retained
covalent edges. Add back the adjacent cut pairs, twice the marks
and the adjacent mark pairs. Between consecutive rows the same
five transverse directions as before give a further
$2u^2+uv+2v^2$ per column for cut and mark frequencies $u,v$.
The bound for marks can be signed. Apply a tangent at nonnegative
$(x',y')$ first, then substitute the lower bounds since the
linear coefficients are nonnegative. The resulting price per run is
\begin{align}
 W_{x',y'}(m)={}&(13.5-2(x')^2-2(y')^2-x'y')n+
                  (4x'+y'-7)q-11b+\ind{m\le4}\notag\\
                &+(2+x'+4y')(b-1+q/2)+b-1/2 .\label{fc:eq:six}
\end{align}
This counts no contacts of the short runs on the connecting paths.
We next use their presence.

\guide{\src{TileTriple}, \src{SixShape}, \src{SixMarks}, \src{SixRefunds},
\src{SixTangent}, \src{SixFive}, \src{SixRebate}, \src{SixEmbed},
\src{SixMoney}, \src{SixLedger}.}

\subsection{Returning short runs to the surface}
For this construction write $\chi=\mathcal H(n)$,
$C_*=\mathcal H(\min(n,3))$ and $\lambda=1-C_*/\chi$.
In the deficient limit $\chi>0$. Indeed~\eqref{fc:eq:strict},
$A_{33}\le Q$ and~\eqref{fc:eq:range} imply $1-G-R>1/14$
by linear elimination, and $3\chi\ge1-G-R$. A column is free
if internal to a retained run. There are $(n-3)_+$ starts of
two consecutive free columns and $(n-4)_+$ starts of three.
Thus the probabilities on a shifted row of finding a pair or
a specified triple have limiting lower bounds
\begin{equation}\label{fc:eq:lambda}
              \lambda,\qquad (4\lambda-1)_+/3 .
\end{equation}
For the second use $3(n-4)_+\ge4(n-3)_+-n$.
This is the reason for keeping track of $C_*$.

Consider a join between retained runs on columns $0,1$ of row
$Z=0$ in local coordinates $(X,Y,Z)$. There are $k$ intervening
H runs, each of length one or two. Put $H_2=1$ if at least one
has length two. On either side count consecutive rows free on the
pair of columns, stopping at the first failure. Cap the backward
count $i$ at eight and the forward count $j$ at six. Let $x,y$
be triple indicators on the nearest backward and forward rows.
Use columns $0,1,2$ except that the forward test uses $-1,0,1$
for $k<4$.

For $k=0$ use an outward ladder with no payment. For $k>0$
choose a short direction before the shifts are revealed. It pays
zero on a failed pair test and $\min(k,2)$ on success without
$H_2$. With $H_2$ it pays $3+x$ backward and
$2+\ind{k<4}y$ forward on success. For $k\ge4$ take the largest
of that payment and the applicable entries below. Write
$u=\floor{(k-5)_+/2}$ and $v'=\floor{(k-3)/2}$.
\[
\begin{array}{l|l|l|l}
\text{construction}&\text{condition}&\text{payment}&\text{rows visited off source}\\\hline
\text{pair}&i\ge2&4+x&-1,-2\\
\text{front}&j\ge4&6+y&1,2\\
\text{nested pair}&k\ge7,\ i=8&4+x+u&-1,\ldots,-4\\
\text{deep front}&k\ge7,\ j=6&6+y+u&1,\ldots,4\\
\text{lower tube}&k\ge13,\ i\ge2&v'&-1,-2\\
\text{central tube}&k\ge13,\ i\ge1,\ j\ge3&v'&-1,1\\
\text{upper tube}&k\ge13,\ j\ge4&v'&1,2
\end{array}
\]

\notehead{Short joins}
If a shallow endpoint at level zero has an H two steps in,
use the forward side. Rise to level two and fit the intervening
string across the two rays. A descending diagonal handles the
shortest shelf with two shallow endpoints. The H at level two
touches the forward donors. Otherwise the backward heads
$(0,3,-1),(1,3,-1)$ are reachable. With HH use them consecutively,
counting the three or four donor edges only. With isolated H's
put the first H and the following bead on the heads, using
ladders on the two flanks. A lone H with room only before it
can take the right head for one. If both flanks are tight, rise
to level three on the left and descend diagonally to level two
on the right for a forward credit. The exact length cases are
given in \src{ShortDirection}, \src{ShortShelf}, \src{ShortBack}
and \src{ShortPayment}. The short forward route needs no space
off the source row.

\notehead{Two returns}
With four intervening runs there are at least five positive gaps.
Choose H's after two and three such gaps. They are at least four
steps from their respective ends and at least two steps apart.
Place them at $(0,3,\pm1),(1,3,\pm1)$ with common sign. Approach
from level two for the negative direction or level three for
the positive one. The flanks use ladders at their respective
$X$. The middle uses the next row outward, with the single-bead
cases at $(1,3,-2)$ or $(0,3,2)$. The two H's are adjacent.
For example each forward H at $(X,3,1)$ touches
\[
              (X,2,1),\quad(X+1,2,1),\quad(X,2,2).
\]
Only the last column $X+1=2$ needs the extra test. There are
three guaranteed donor edges backward and five forward, giving
the first two entries including the selected pair.

\begin{lemma}[Six-line tube]\label{fc:lem:tube}
In the tube $X\in\{0,1\}$, $Z\in\{-2,-1,0\}$, $Y\ge1$,
join the two first-level sites on a common extreme rail, with
one on each $X$ plane. For any prescribed positive number of steps
and $k$ designated bead positions mutually at least two indices
apart, one can obtain at least $\floor{(k-3)_+/2}$ edges among
the designated sites using at most $12+10\floor{(k-3)_+/2}$
straight segments.
\end{lemma}
\begin{proof}
Use a ladder for $k<5$. Otherwise take the largest odd prefix of
the designated positions and group them in triples with index
sets $(1,2,3),(3,4,5),\ldots$. Each gap $a,b$ of a triple counts
the intervening positions and is positive. The unused positions
before the first and after the last selected position form the
two flanks. Extend them straight up the two different $X$ planes.
Build an arm on each plane, reading backwards on the second.
For $a\le b$ start at $(Y,Z)$ on an extreme rail, put
$\epsilon=\ind{Z=0}$ and the middle bead at $(Y+\epsilon,-1)$.
These two sites touch. Take a ladder of $a+1$ steps between them.
Every intermediate height $r$ satisfies $2r\le2Y+\epsilon+a+1$
by counting steps from both ends, hence $r\le Y+a$. Cross to
the opposite extreme rail and rise for the remaining $b$ steps.
For the other order reflect centrally and reverse.
The rise in either case is $\max(a,b)+\epsilon$. When $\epsilon=1$
only the two endpoints occupy the bottom and top levels of
this triple, respectively. Indeed the near ladder leaves its
initial level immediately and stays below the top, and the far
rail reaches the top only at its end. Reflection preserves this
property. The extreme rail alternates, so at each shared level
one of the two triples uses just their common endpoint. This
proves simplicity of each arm. Each triple earns one edge.

Omit one triple for the join. Advance the left arm until the next
left tip would reach or pass the corresponding right suffix tip.
The previous comparison gives the opposite inequality. Thus the
two exposed tips have height difference $\Delta\le
\max(a,b)+\ind{Z_{\rm low}=0}$ for the omitted gaps. The available
$a+b+2$ steps leave at least two after equalizing heights. If the
rails agree, use a ladder after raising the lower tip. For different
rails write $c=a+b+2-\Delta$. There are three possibilities.
\begin{itemize}
\item If $c\ge4$, equalize the heights at $Y$. From rail zero
move diagonally to $(-1,Y+1)$ in $(Z,Y)$ coordinates. Cross to
the other plane by a ladder of $c-3$ steps on the middle rail.
Step to rail $-2$ and descend one.
\item If $c=3$, then $\Delta>0$. Stop raising the lower tip one
level early. Rise one, take two steps in $Z$ at the upper level,
then change $X$ to finish.
\item If $c=2$, then the bound on $\Delta$ forces $\Delta\ge2$
and $Z_{\rm low}=0$. Use the preceding route with the first rise
of its final four steps and the first change of $Z$ combined
into the diagonal $(0,1,-1)$.
\end{itemize}
All intermediate sites on each plane lie strictly above the old
tip on that plane.
If an initial straight flank already exceeds the entire opposing
arm, omit the nearest triple at that end, retaining just the first
bead on the longer side. Its flank supplies the difference and
the omitted gaps supply at least four steps. These tests are
symmetric under reversal. The closure needs at most ten segments,
the two flanks at most two, and each retained triple at most ten.
\end{proof}

For the three direct tubes translate $(Y,Z)$ by $(2,0),(3,1),(2,2)$,
respectively. For the two longer paired routes insert the tube
between the selected heads, with translations $(3,-2),(2,4)$.
Use one representative per intervening H run. The ascents can
consume representatives, but each such H has a donor contact
on its corresponding neighboring row. This covers its loss in
the tube formula. The paired version has already selected two
runs, explaining $k-5$ in place of $k-3$. All internal edges
so claimed join separated H's. The actual covalent pairs in an
omitted stretch can separately be included in the geometric
count to offset their subtraction. The whole join has at most
$30+10k$ straight segments.

\notehead{Why the joins can be used simultaneously}
A source blocks both of its columns. Suppose two sources share
an abscissa and have row separation $d'>0$. Let $f$ be the forward
reach of the earlier one and $b$ the backward reach of the later
one. Write $j,i$ for their respective numbers of tested free
rows in those directions. Then $f\le j<d'$ and $b\le i<d'$.
If $f=0$ we are done. If $f>0$ and $b\le2$, the table gives
$f+b\le f+2\le j$. If $b>2$, it gives $f+b\le4+b\le i$.
In all cases the footprints are disjoint.
On a common row distinct joins have disjoint column pairs.
Above other rows the paths stay strictly beyond full free columns.
Repeated use of an H as a donor is harmless since the new neighbors
are distinct.

\guide{\src{ReturnTable}, \src{ReturnSeparation}, \src{ReturnPlaced},
\src{TubeTriple}, \src{TubeArm}, \src{TubePlan}, \src{TubeClose},
\src{TubeWhole}, \src{TubePicks}, \src{LongPaths}, \src{ReturnPhysical}.}

\subsection{From a random return to a guaranteed price}
Fix a lower bound $l/1000$ on $\lambda$. At the nearest row
use the three outcomes failure, pair only and triple with respective
integer weights
\[
          3000-3l,\qquad 3l-b_0,\qquad b_0=(4l-1000)_+ .
\]
On later rows combine the two successes. These are independent
trials after conditioning on the shift of the source. For
continuation values $x\le y\le z$ the expectation with pair and
triple probabilities $a,b$ is $x+a(y-x)+b(z-y)$. The table is
monotone in all success indicators and bounded by $4k$. Thus
a deficit of at most $\delta$ in both probabilities loses at most
$4k\delta$ at one row and $56k\delta$ on all fourteen. This
controls the sum even when a join contains many short runs.

\begin{checklem}[Return payments]\label{fc:cert:returns}
For each of the 43 triples $(l,r,w')$ in \src{RunQuotes}, at the
trial probabilities above the mean maximum payment is at least
$(rk+w'H_2)/10^6$ for every $k$ and either short direction.
\end{checklem}
\begin{proof}
Compute the expectation by stopping each side at its first failure,
multiplying by $3000$ for each unused row. The denominator is
$3000^{14}$. Compare integers for $k=1,\ldots,18$, both directions
and both bits, giving $3096$ tests. The empty join has no request.
For $k\ge17$ increasing $k$ by two increases the maximum by at
least one on
\[
        i\ge2\quad\text{or}\quad(i\ge1,\ j\ge3)
                     \quad\text{or}\quad j\ge4 .
\]
Indeed the direct tube then matches every constant option and
all available longer options increase by one. Elsewhere the maximum
cannot decrease. With $a=l/1000$ the union has probability
$a^2+2a^4(1-a)$, checked to be at least $2r/10^6$ in each of
the 43 cases. This proves the assertion by two-step induction.
\end{proof}

The total intervening run rate is $G-\tau$ and the rate of joins
with $H_2=1$ is $F$, up to the end errors already bounded.
Taking the expectation of the \emph{sum} of the return and transverse
credits provides one assignment attaining at least this sum of
expectations. Consequently for $x',y'\ge0$ we have
\begin{equation}\label{fc:eq:bid}
 Q\ge\mathcal H(W_{x',y'})+\frac{r(G-\tau)+w'F}{10^6}
                      \qquad(\lambda\ge l/1000).
\end{equation}

\guide{\src{ReturnMean}, \src{ReturnPrices}, \src{ReturnLoss},
\src{ReturnCredit}, \src{SixStreak}, \src{SixFace}, \src{SixFunded},
\src{SixFinite}, \src{SixEarns}.}

\subsection{Twenty-three comparisons on the same run lengths}
The next section gives two more prices, $A_1$ and
\begin{equation}\label{fc:eq:plain}
  A_2+\mathcal H(f_0)/200,\qquad
  f_0(m)=\max_{(a,b)} a(m-b)_+ ,
\end{equation}
where $(a,b)$ ranges over $(84,144),(104,152),(114,160),
(124,167),(129,174),(134,190)$. We may compare them with
$A_4$, the twelve prices of Section~\ref{fc:sec:variable} and
the six-level prices~\eqref{fc:eq:bid}. It is essential to retain
the dependence of \emph{all} of them on the same list of lengths.

\begin{checklem}[Run comparison]\label{fc:cert:run}
These prices imply $Q\ge A_i$ for every row of Table~\ref{fc:tab:long}.
\end{checklem}
\begin{proof}
For each proposed price $f$ the data of \src{RunQuotes} cover
$0\le\lambda\le1$ by 27 closed intervals $[l/1000,u/1000]$.
A record gives positive weights $w_i$ on a nonempty list of
available prices $B_i$ and five nonnegative integers $\gamma_j$.
Put $a=l/1000,b=u/1000$ locally. The test is
\begin{equation}\label{fc:eq:runcheck}
 \sum_i w_i(B_i-f)\ge\gamma\cdot
 \big((1-a)\chi-C_*,\ C_*-(1-b)\chi,\ G-R,\ Y-F,\ \tau-F\big).
\end{equation}
For example the first record for $A_8$ covers $[0,.300]$ and
uses, in order, $A_4,A_1$, the keys of depths four and five,
and~\eqref{fc:eq:bid} with $(x',y')=(9,2)/64$ and no return payments.
Its weights are
\[
 (4139796065,\ 1489633971,\ 607469442,\ 188137554,\ 3574962968)
\]
and $\gamma=(0,13351114617,0,6727168605,0)$.
All entries on the right of~\eqref{fc:eq:runcheck} before weighting
are nonnegative on the chosen interval. Thus the check suffices.

Replace one by $G+R+\mathcal H(m-2)$. The difference of the two
sides is linear in $G,R,F$ and a sum of functions of individual
runs. Test the three external generators $(1,0,0),(0,1,0),(0,1,1)$
with weights $G,R-F,F$, and every length $m\ge3$ separately.
To make this finite, lower the variable-depth prices for $m\ge1024$.
For the key in Section~\ref{fc:sec:variable} put
\[
 c_0=(10k-3)65536-D_0,\quad d_0=\floor{c_0/k},\quad
 b_0=393216+3840p-1024l .
\]
For all twelve keys $0\le b_0\le d_0$ and $d_0\ge131072$.
With $n=\floor{m/k}\ge50$ the entire remainder $r=m-kn\le19$
fits as rises even at odd width. The available price in units of
$1/131072$ is at least
\[
 c_0n+b_0r-131072\ \ge\
 d_0(m+1-k)+b_0(k-1)-131072 .
\]
Use the right side. Now all fields have constant three-step
increments beyond 1023. In particular $f_0=134(m-190)$ there,
and $n$ in the six-level formula increases by one with the
same number of cuts.

Thus each record requires only $3+1021+3+1=1028$ signs, including
the three residue classes starting at $1024,1025,1026$ and one
common increment. All $621$ records pass, a total of $638388$
signs. The check uses the common denominator $2048000000$ and a
further factor $1000$ for the interval endpoints. To evaluate
many signed lanes at once, bound the absolute value by $2^k-1$
using the triangle inequality and add a marker $2^k$ to each lane
in base $2^{k+1}$. The high bit is the desired sign test and no
carry is possible. The kernel checks the cached columns against
their definitions. Summing over the actual runs and taking limits
proves~\eqref{fc:eq:runcheck}. Since each $B_i\le Q$, this gives $f\le Q$.
\end{proof}

\guide{\src{RunComparison}, \src{DepthTail}, \src{RunField},
\src{WideLinear}, \src{RunCurrency}, \src{RunBids}, \src{RunBands},
\src{RunQuotes}, \src{RunLayouts}.}

\section{Strips built from a finite collection of rows}\label{fc:sec:strip}

This section proves $A_1,A_2,A_3,A_5,A_6,A_7,A_{19},A_{20}$
and $A_{35},A_{36},A_{37}$, including the correction~\eqref{fc:eq:plain}.
There are two quite different finiteness issues. A single row must
accept arbitrary polar lengths. Then some sequence of rows must
pay for every binary string of positive-gap flags. We give the
geometric and word arguments separately.

\subsection{A price that can be cut anywhere}
The core of the strip is the six sites at $x=0,1,2$ and
$y=0,1$ in each level. A section on one side fills the three
$y=0$ sites at each of $n$ successive levels and has further H
sites $A$ in $y\le0$ on those levels. Let $W$ be the full core
on those levels padded by one more level at each end. Its ordered
payment is defined by
\begin{equation}\label{fc:eq:stripprice}
              M=22n+V(A)+2e(A,W).
\end{equation}
One section joined above another inherits both payments, since
the padded cores are contained in the new padded core. Add twice
the links between the two extra sets. A restored set $C$ of
additional H sites can earn $u$ more unordered units if
$2u\le V(C)+2e(C,A\cup W)$. At a cut it can simply be incorporated
in $A$. Each restored site must belong to the physical walk
and avoid all the other credited sets.

\begin{lemma}[Folding a paid list]\label{fc:lem:paid}
Suppose a contiguous substring of the gap word is divided into
nonempty pieces with positive heights at most six and ordered
payments at most $D$. On any nonempty consecutive sublist suppose
one can place a side starting and ending at $x=y=0$, on its
prescribed levels, within $-65\le x\le65$, $y\le0$, using a prefix
of the sublist and at most $D$ segments per piece on average.
Its payment must cover the sum on the sublist less $D$. If $v$
is the original sum, then for a sufficiently large fixed run
budget parameter,
\begin{equation}\label{fc:eq:stripphysical}
                v+2g\le 2V_k+2h+2226+212D .
\end{equation}
\end{lemma}
\begin{proof}
For at most 212 pieces the last term suffices. Otherwise leave
66 pieces on the left, 67 on the right, and split the remaining
height near its midpoint, with overshoot at most five. Skip the
next five pieces. Both sides are nonempty since the middle had
at least 80 pieces, and their heights $n,m$ differ by at most
40. The left side ends at height zero. Start the right side at
zero and invert it by $p\mapsto(2,1,0)-p$. This fills the other
half of the core. The middle has at least five steps. For $b\ge5$
steps rise one, take a ladder of $b-4$ steps between $(0,0,1)$
and $(0,1,1)$ going upward, move two in $x$ and descend.
Any unused ends of the side words join the adjacent unused intervals.

To bound the actual volume, include the full core from
$-\max(n,m)$ through 1. Its volume is at least
$44(\max(n,m)+2)-26$ by the nine internal and thirteen crossing
edges. Deleting $6(\max(n,m)+2)-3(n+m)$ fictitious sites costs at
most 24 each. Thus $M_1+M_2\le V(S)+226+50|n-m|$ for the actual
credited set $S$. This pays every use of a fictitious core at once.

Extend both lower ends down one, then out horizontally to the
left and right respectively. They have different $y$. With 66
gaps each, reserving the last outgoing gap, they attain the two
extreme $x$ coordinates. Exchange $x,z$ to get a bridge. There
are at most thirteen extra segments. The two cuts and the discarded
pieces lose at most $140D$. Apply~\eqref{fc:eq:credit} and enlarge
this to $212D$ to include the short case.
\end{proof}

\guide{\src{StripSpine}, \src{StripVolume}, \src{StripCrown},
\src{StripArms}, \src{StripTurn}, \src{StripCut}, \src{StripValue}.}

\subsection{Checking one row at every polar length}
A move draws an oriented row or a section of several levels, then
connects to the next section one level above. Its entrance and exit
are at opposite ends. The left coordinate is zero, the right
coordinate two or three. Reversing the phase switches ends.
A move consumes a string of flags for its interior and a nonempty
string for the exit. A single arc between retained H sites can
consume several original gaps. The required number of steps is the
sum of $1+a_i$ over those gaps. For instance, flags $00$ can be
represented by one two-step arc with the intervening H at its
sole interior site.

\begin{checklem}[Geometric row library]\label{fc:cert:rows}
The $1490$ entries of \src{StripLibrary} realize the declared
patterns at any height, with disjoint interiors, the stated
ordinary and restored H sets, and their two exterior end slots
clear. The additional $94$ entries in \src{StripStacks} have
the corresponding property for direct H steps.
\end{checklem}
\begin{proof}
Here are the tests specifying this finite calculation.
\begin{enumerate}
\item Encode a site by
\[
             x+16+33\min(12,-y)+429z
\]
for $-16\le x\le16$, $y\le0$, $z\ge0$ relative to the bottom
of the section. A bit at depth twelve reserves the entire
remaining ray. To certify arbitrary lengths between two interior
entrances, start with parallel rays with an allowed diagonal,
checking depths zero through twelve. Prepend a fresh site adjacent
to both entrances. For length one use its direct edge, otherwise
prepend one step and use the previous result. A two-site corner
can be prepended if the first site also has the shortcut to the
old entrance. Handle lengths one and two separately. Reversal
allows either leg to change. Remove the required bits before
checking the rest of the script. Thus a script of at most sixty
instructions uses at most $123$ straight segments by induction.
\item An arc allows a subset of direct, one internal site, or
arbitrarily many internal sites starting with two. In the last
case check the two incident steps and the long route just proved.
Union the masks of the alternatives. Prepend arcs checking that
the endpoint agrees and that the rest of the mask is disjoint
from the suffix. Check also a separate mask for all retained
H sites, coverage of the near core, and clearance at the two
end slots. This verifies each path for a Cartesian product of
allowed lengths. For a type permitting both single and longer
positive gaps, the library may give two paths instead. Splitting
these alternatives recursively must cover the entire advertised
product.
\item A twelve-bit digit per arc contains three permission bits
and three three-bit payments, for a single restored site or a
restoration at the first or last interior site. For each positive
payment supply that many distinct retained neighbors. As a fallback,
credit all covalent H bonds of any multi-step arc. Indeed each
has an interior endpoint, and simplicity distinguishes these
edges from one another and from retained-to-retained payments.
A direct step has no such extra credit.
\item To count ordinary contacts, translate the extras by $(0,-1,1)$
for the padded core and use the six increasing index differences
\[
                    1,\ 33,\ 34,\ 428,\ 429,\ 462 .
\]
For each direction mask out wraparound positions, shift the second
set back by the difference, intersect with the first and count
bits. Clearing the lowest set bit decreases the count by one.
A capped count is a lower bound. The six differences represent
six different allowed steps, so no unordered pair is repeated
within one set. For two disjoint sets test both orders. With
eleven per level this gives~\eqref{fc:eq:stripprice} in unordered
units. Denote this amount by $P_i$ for row $i$. Apply the same
test to successive extra sets for the crossing payment $v_{ij}$.
\end{enumerate}
The data comprise $467$ long routes, $1340$ arcs and $30354$
patterns with $52442$ physical witnesses, including $926$ restored
positions with additional claims. The first $723$ rows of each
phase consist of $113$ ordinary shapes and $610$ further shapes.
There are also $44$ crossing entries. The dense library checks
$47$ direct paths in both orientations by the same site tests.
\end{proof}

At a join use the horizontal slots leading out to $x=-64$ or
$64$, then turn along negative $y$. At equal abscissas take the
direct edge for one step or the common outside neighbor for two.
Otherwise advance both ends one along the slot and recurse with
two fewer steps. At its end use the parallel ladder. At the right
end a change from three below to two above allows a direct edge.
For longer lengths use $(3,0,1)$ just before the upper site, in
relative coordinates. A change from two to three needs at least
two steps and uses $(3,0,0)$ just after the lower site. These
choices also determine the restored-site payments by inspecting
the first and last interior sites. A join needs at most $134$
segments independent of polar lengths.

Every section has at most $47$ arcs. Each arc needs at most $125$
segments including its incident steps. Consecutive moves therefore
give a pair starting and ending at the left in at most
$2(47\cdot125+134)=12018$ segments. Discard at most one move at
either end to pair them in this order. Any consecutive sublist
can still use its rows and interior joins, forfeiting the payment
on the last outgoing join. Uniform bounds on payments therefore
give exactly the hypotheses of Lemma~\ref{fc:lem:paid}.

\guide{\src{StripTravel}, \src{StripPixels}, \src{StripLanes},
\src{StripArcs}, \src{StripTrack}, \src{StripTerms}, \src{StripCatalog},
\src{StripStencil}, \src{StripMeter}, \src{StripJoin},
\src{StripSection}, \src{StripDuo}, \src{StripTrain}.}

\subsection{Three prices from six possible starting positions}
Let $f$ be a binary word of length $h$ with $g$ ones. We write
$N_f(u)$ for the number of occurrences of $u$, including overlaps.
Use $P$ for total unordered payment. By Lemma~\ref{fc:lem:paid} a
construction giving $480P-1760h\ge B(f)-O(1)$ will give
\[
               480 V_k\ge1280h+480g+B(f)-O(1).
\]
For $A_{35}$ take $B(f)=360h-408g-1256N_f(01)$. For the other
two bounds use the sum of
\[
                 \max(0,288z-1184,275z-1080)
\]
over zero runs of length $z$ completed by a one, charging $288z$
on the last unfinished run. Both functions satisfy
$B(uv)\le B(u)+B(v)$. The first can only lose a negative
boundary term. For the second a completed charge increases by
at most 288 per additional zero. To see why it suffices, for
$(a,b)=(288,1184)$ or $(275,1080)$ it dominates
\[
 a(h-g)-bN_f(01)+(b-a)N_f(101)+(b-2a)N_f(1001).
\]
Indeed the two refunds cancel the negative charge at lengths one
and two, and any missing initial refund only weakens the expression.
Add back $1280h+480g$ and divide by $480h$. The three resulting
rates are exactly $A_{35},A_{36},A_{37}$.

Place a frontier after a three-bit overlap. A class consists of a
phase and an offset $0,1,2$ into this overlap. A stopping prefix
$v$ beyond the frontier must supply a permutation $\pi$ of these
six classes. For each class $a$ it supplies a sequence of rows
starting at its offset and ending at $|v|$ plus the offset of
$\pi(a)$, with the specified phases. Test all eight possible
overlaps. Only crossings internal to that sequence are required.
The last exit must allow any successor with the stated entrance.
Require that the sum of $480P-1760\,\mathrm{length}$ for these six
paths be at least $6B(v)$. The offsets cancel in the sum.

\begin{checklem}[Stopping prefixes]
For the first charge the tree in \src{RefinedProof} has $14812$
stops of depth at most $92$. For the second the tree in
\src{StripSixProof} has $827$ stops of depth at most $36$.
Both have the required permutations and payments.
\end{checklem}
\begin{proof}
At an internal vertex verify both bit children. At a leaf check
the six start and end indices, exact lengths and phase changes,
the allowed masks for the specified flags, and the crossing into
the next row or the final unrestricted entrance. Check distinct
output classes and the integer sum above. The first dictionary
uses $5392$ distinct instructions, the second $380$. The respective
numbers of row uses are $599202$ and $16418$.
\end{proof}

Start with six empty paths if the remaining length is less than
96 or 40 respectively, losing only a constant. Otherwise use a
stopping prefix, take the last three bits before the new frontier
as overlap and apply induction to the suffix. Prepend the six paths
to the six continuations. Each continuation occurs once, so the
mean gain covers $B(f)$ up to the same constant by subadditivity.
Choose a path attaining at least the mean. The first overlap and
the removal of incomplete end pairs cost only a constant. This
proves the three prices.

\guide{\src{StripSixCost}, \src{StripSixClasses}, \src{StripSixStep},
\src{RefinedCost}, \src{RefinedRoute}, \src{RefinedTree}, \src{RefinedGoal}.}

\subsection{Eight prices from continuation inequalities}
For the eight remaining estimates put $N_i(f)$ equal to the
numerator of the corresponding row in Table~\ref{fc:tab:short}
with constants multiplied by $h$ and frequencies replaced by
counts. For $i=1,2$ we may count positive ends instead of starts
at cost $O(1)$. The target before the extra correction in
\eqref{fc:eq:plain} is
\[
          200P\ \ge\ 200(h-g)+N_i(f)-O(1).
\]
The right side before the error is a sum of local charges. Write
$x,y,z,a,b$ for the next five bits and $[u]$ for the indicator
that $u$ begins here, padding the right end by zeros. Each charge
has the form $d+200+\theta(y-x)$ with the following values.
\[
\begin{array}{r|l|r}
 i&d&\theta\\\hline
 1&744-338x-145[10]&0\\
 2&720-275x-112[10]&0\\
 3&742-1770x+1340[10]+1530[111]&1340\\
 5&720-275x-300[10]+300([111]-[1111])&-300\\
 6&714-272x-112[10]+10[111]+75[11011]&-112\\
 7&720-285x-240[10]-45[111]+85[1111]&-240\\
 19&720-245x-238[10]-167[11110]&-238\\
 20&720+168x-958[10]-387[111]-56[1111]&-958
\end{array}
\]
These formulas follow by expanding $a,b,c$ of Section~\ref{fc:sec:profile}
in the run counts, with the letters $a,b$ there distinct from the
fourth and fifth bits here. The shift term uses
$[01]-[10]=y-x$. For the basic charge at $i=2$ a run of zeros
costs $920$ per zero with a discount $112$ per nonempty run.
The possible initial or final convention changes only a constant.

\notehead{A signed induction}
A request $(u,i,r)$ after reading a prefix asserts that a chain
covers that prefix except for its suffix $u$. It can be followed
by row $i$, and its payment times 200 plus the starting credit
covers all charges so far with the specified credit left.
Different requests can have different witnesses. On reading $x$
of charge $c$ one may wait, changing suffix $u$ to $ux$ and
decreasing credit by $c$. Or one may supply a compatible move
covering $ux$, with payment $P'$, leaving suffix empty and
increasing credit by $200P'-c$. It suffices that \emph{each}
request in each child can be funded from some parent request.

More formally, suppose a nonempty prefix of charge $z$ transfers
an entry table to a table of suffix credits. For every permitted
next row and credit $(j,r')$ in the latter there is a compatible
prefix chain of payment $w$ starting with an allowed $(i,s)$ in
the former, with $z+r'\le200w+s$. Prepending this chain to a
suffix solution gives the required bound, even if the prefix
choice depends on the first row of the suffix. These transfers
compose, since the intermediate credit cancels. It is enough to
prove a uniform upper bound on entry credits, a bounded loss for
short words, and a transfer after a positive, bounded number of
bits on each branch back to some permitted entry. Induction on
the remaining length then involves a single error at the end.

\notehead{What the local arithmetic checks}
For an ordinary row $i$ with $k_i$ sites put $m_i=P_i-k_i$.
Interpret a raw integer $r$ at pending suffix $u$ as physical credit
\[
                r-200(m_i+|u|)-\theta x.
\]
A waiting step needs only $s+d\le r$ for a child raw demand $s$.
For a move with entrance label $i$, final crossing $v$ to label
$j$, and payment before that crossing at least
$m_i+|u|+1+D'$, the comparison is
\begin{equation}\label{fc:eq:fund}
                  s+d\le r+200(m_j+D'+v).
\end{equation}
This follows by inserting the two conversions in the physical
credit inequality. In particular the fifth bit, when used, must
be included in the charge for \emph{that child} before taking a
maximum of the two demands.

The third price needs only ordinary rows and one exit bit. The
others also allow the following changes, checked before applying
\eqref{fc:eq:fund}.
\begin{itemize}
\item An actual row may represent one label at the entrance and
another at the exit. Its extra set must contain the entrance
mask and, after the height adjustment, the needed exit mask.
Translation adds $429$ per level to both indices of a link, so
the label crossing count survives. The $44$ crossing paths are
tested on both interfaces.
\item A compressed zero is a single zero. A compressed one may
stand for any nonempty block except a single zero, since the
total step count is at least two. If $c'$ expands to $f'$ the
additional bond credit $v'$ satisfies
\[
       |f'|+\#1(c')\le |c'|+\#1(f')+v'.
\]
For a block of several bits all its covalent H bonds are paid
by its interior. Thus a single exit allows
$D'=\#1(c')-\#1(f')$. A cut mask specifies the blocks in the
history. One doubled interior arc can use the larger of its
ordinary and restored-site credit, less one for the extra bit.
A doubled exit can use the ordinary credit less one.
\end{itemize}

\begin{checklem}[Continuation tables]\label{fc:cert:strip}
All eight local charges have the bounded transfers above. For the
second price the unpaired chain on each word of length at least
28 can be taken to read the full word, with at most 27 interior
flags per move, bounded exit length and only ordinary exit credit.
\end{checklem}
\begin{proof}
The files named below give the integer data and checking proofs.
Each record carries four upcoming bits, enough recent history to
test the proposed rows, two child references, and offers of the
form~\eqref{fc:eq:fund}. The new bit gives the child window. Check
that retained history agrees on each reference. Shift pending
requests one age backward, and check every fresh request by
a legal offer. At a common label and age only the largest demand
matters. For example the seven extended tables keep 350 labels
at each of 28 ages. A field $w$ at age $a$ supports $r$ if
$w\ge524288$ and $r+786432\le w+1200a$. Adding $d+1200$ before
the maximum on each branch and lowering the age by one effects
precisely the waiting test. Check the reserved high bit of each
21-bit field to prevent overflow. Immediate offers are checked
by~\eqref{fc:eq:fund} with the same displacement removed.

References within a block are to earlier computed records or
supplied inputs. References between blocks are strictly backward.
The exported summaries must dominate the computed active requests
and have the same frame. Induction in block order therefore proves
all their transfer assertions with some finite depth bound.
Block zero contains entry tables, usable initially as stopping
points only \emph{after} a bit has been consumed. For each root
check additionally that it covers a genuine two-child step from
a positive block. This prevents an immediate restart with no
progress. Check all initial windows, empty pending suffixes and
a bare row at each restart. A bare row consumes any two interior
flags and a nonempty final exit with payment eleven. Short tails
can be absorbed by extending the last exit or using the bare row.
The largest of the finitely many depth and exit bounds suffices
for all restarts. This proves the signed induction above with
uniform constants.

The arithmetic proof is divided into $113974$ successive block
links, checking $58352992$ instructions. In particular the third
estimate uses $1082$ links and $553948$ instructions. The assembly
checks the end indices of every interval and discharges every
backward reference. The count of instructions measures the size
of this proof, independent of the length of a word to be folded.
\end{proof}

\guide{\src{StripLocal}, \src{StripBalancePay}, \src{StripRestart},
\src{StripBurstStep}, \src{StripBurstPaid}, \src{StripFlexPrice},
\src{StripFlexStretch}, \src{StripFlexOffer}, \src{StripFlexRun},
\src{StripFlexBank}, \src{StripFlexRoots}, \src{StripFlexCertified}.
The seven assemblies are \src{StripFlex1Paid}, \src{StripFlex2Paid},
\src{StripFlex5Paid}, \src{StripFlex6Paid}, \src{StripFlex7Paid},
\src{StripFlex19Paid} and \src{StripFlex20Paid}.}

\subsection{Putting back long strings of zeros}
The remaining correction in~\eqref{fc:eq:plain} can be large even on
a single run. We make room for it by first shortening that run
and then inserting an even stack of dense rows on a join.

For a run of $z\ge144$ zeros, use the $116$ recipes in
\src{StripRecipes}. A recipe consists of an even, nonzero number
of dense rows, with total size $n$ and total unordered payment
$w$ including only internal crossings. On each interval $[a,b]$
check
\[
               n+29\le a,\qquad
               920n+720+f_0(b+1)\le200w .
\]
The intervals cover $144$ through $664$. Each recipe ending
at or beyond $569$ includes row 42. This row has size 48,
payment 133 and crossing 120 with itself. Inserting two copies
beside it increases $n$ by 96 and $w$ by 506. The increment
$200\cdot506-920\cdot96=12880$ exceeds $134\cdot96=12864$,
an upper bound on the increase of $f_0$. Induction from $z-96$
therefore covers every $z>664$.

To see why the old crossing payment need not be lost, write $A,B$
for original neighbors and $S,T$ for arbitrary first and last
dense rows. The checked interface inequality is
\[
                 v_{AB}\le v_{AS}+v_{TB}.
\]
For each interlevel direction a fixed destination mask assigns
each old link to its destination if marked, otherwise to its
source. In either class the assigned endpoint determines the
link. The test in \src{StripSplitMasks} bounds these two totals
against dense shapes 2 and 6, and every dense shape contains
one of the two masks. This proves the inequality by monotonicity.

At a zero on an exit $f\,0\,g$ replace the exit by $f\,00$,
the stack with its intervening exits, and a last exit $0\,g$.
The first join can widen since it has at least two steps.
The even number of rows preserves the original side. The ordinary
exit payments gain at least one, and the previous crossing is
covered as above. In the count of flags this inserts $n+1$
zeros, and the payment increases by at least $w+1$. The precise
numerical implication is
\[
 920(n+1)+f_0(z+1)\le200(w+1).
\]
Shorten each such run by $n+1$ zeros, leaving at least 28.
Its discount for being nonempty is unchanged. Every 28 consecutive
positions of the complete chain include an exit, since each
interior has length at most 27. Thus one can choose the insertion
sites \emph{after} solving the shorter word. Several insertions
on one exit are possible by passing its destination payment on
to the last stack. The original exit length is bounded, hence so
is the payment per individual move after insertion, independently
of the number of dense rows. This yields~\eqref{fc:eq:plain}.

\guide{\src{StripStackPrice}, \src{StripStackTail}, \src{StripInterfaces},
\src{StripGate}, \src{StripInflate}, \src{StripRecover}, \src{StripStock},
\src{StripPlainReduction}.}

\begin{proof}[Proof of Proposition~\ref{fc:prop:physical}]
The paired strip argument, divided by $h$, gives the eleven stated
estimates and~\eqref{fc:eq:plain}. They complete the inputs to
Certificate~\ref{fc:cert:run}, giving Table~\ref{fc:tab:long}. The skew
estimate, the two moving-layer estimates,~\eqref{fc:eq:simple} and
Certificate~\ref{fc:cert:sheet} give all remaining entries.
\end{proof}

\section{Comparing the FCC constructions on a circulation}\label{fc:sec:compare}

We now prove Proposition~\ref{fc:prop:comparison}. The inputs are
a unit circulation, the affine shortfalls of Section~\ref{fc:sec:list}
and the strict failure of~\eqref{fc:eq:simple} to reach $A$. The desired
inequality is $\mathcal S(p)-A\ge0$. There is a genuine difficulty
here. A linear inequality on a circulation can be checked on cycles.
A product of rates on a mixture of cycles need not be a mixture
of the corresponding products. All the nonlinear comparisons below
are on real flows, including mixtures.

\subsection{A smaller graph with the same observables}
Use the history graph of Section~\ref{fc:sec:profile}. Each column
is the mean of a function on its arcs. We can slide different
tests by different fixed amounts, since adding a vertex difference
does not change an arc mean. Here is the precise compression check.

\begin{checklem}[Projection]\label{fc:cert:projection}
The circulation has an image on a graph of $784$ vertices and
$2621$ arcs with the same affine inputs and the same value of
every variable in~\eqref{fc:eq:sheet}.
\end{checklem}
\begin{proof}
Before adding the history bit use the list of $10267$ seven-symbol
windows. Filter it by each possible successive symbol satisfying
the transition rules. No legal terminal filter is empty. For each
test and proposed shift $d$ check that keeping the first $7-d$
symbols and completing by the prescribed function of the last
one preserves the test. Now use the \emph{last} $7-d$ symbols
with the same completion. The result is the original test $d$
steps ahead, with the same mean. This check applies separately
to the two orientations and to alternative names for the same test.

For each window select one of $1872$ arcs. The table
\src{ProjectionData} uses a common sequence of 41 copying and
permutation stages. Evaluate it on the all-ones vector for the
range check and on each output column for equality to the slid
test. Check the concatenated list of prefixes and suffixes,
$20534$ ends in all. For each possible six-symbol word all the
associated ends must receive the same vertex number. Thus summing
the old weights over the fibers of this map preserves balance.
Reinsert both values of the history bit. The edge update of that
bit and the indicator of a completed singleton after a longer
zero run are checked with the common columns.

On the resulting $3744$ arcs assign vertex ranks from zero
through six. On each arc the rank increases strictly or stays
equal with the compact encoding followed by decoding equal to
the original arc. Its mean increase is zero by balance, so the
strict arcs carry no mass. Push forward the rest. The same
vertex test proves balance on the compact graph, and decoding
preserves each mean. No converse lifting assertion is needed.
\end{proof}

Keep $p$ for the compact circulation and write $z_i$ for its
column means, with $z_0=1$, $(z_1,z_2,z_3,z_4)=(x,G,R,v)$.
A prime on a numbered scan column means the corresponding column
of the other scan, adding 286 below the second block of
\eqref{fc:eq:sheet} and 92 in the last block.

\guide{\src{HistoryCover}, \src{SlideCover}, \src{ProjectionTests},
\src{ProjectionBalance}, \src{ProjectionCommon}, \src{LiftedStats},
\src{TrimCheck}, \src{CompactFlow}, \src{CompactGoal}.}

\subsection{Three elementary certificate rules}\label{fc:sec:rules}
We give the rules used below so that a check of a numerical table
has a precise mathematical meaning. The tables are finite lists of
integers after clearing positive denominators. All decimal endpoints
in the comparison are exact.

\begin{lemma}[Linear and cubic certificates]\label{fc:lem:cubic}
The following operations give lower bounds on the stated domain.
\begin{enumerate}
\item To prove $L(z)\ge0$ for a linear form, write $z=\sum_e p_e z(e)$.
Find a potential $f$ with
\[
             L(z(e))+f(\mathrm{tail}\ e)-f(\mathrm{head}\ e)\ge0
                       \quad\text{on every arc}.
\]
One may first subtract nonnegative multiples of known nonnegative
linear forms on the domain.
\item If $q_i$ are nonnegative coordinates and
$D_{ij}(z)\ge A_{ij}(q)$ for $i\le j$, then for
$\Delta(q,D)=\sum_{i\le j}q_iq_jD_{ij}$ we have
$\Delta(q,D)\ge\Delta(q,A)$.
\item For a homogeneous cubic in nonnegative coordinates one
may subtract nonnegative multiples of $L_1L_2L_3$ or $L_1 B^2$,
where each $L_i$ is nonnegative on the domain and $B$ is arbitrary.
If every remaining monomial coefficient is nonnegative, the
original cubic is nonnegative.
\end{enumerate}
\end{lemma}
\begin{proof}
Multiply the arc inequalities by $p_e$ and sum. The potential
terms cancel by~\eqref{fc:eq:flow}. The remaining claims follow by
multiplication by nonnegative factors and addition.
\end{proof}

Constants are homogenized by the unit mass or a known linear
expression equal to one. To check a product of three linear forms
on coordinates $q$, at each ordered triple of indices add the
six permutations of the three factors, with multiplicities even
for repeated indices. The sum against $q_iq_jq_k$ is six times
the original cubic. Thus testing the resulting entries suffices.
The signed digit test of Certificate~\ref{fc:cert:run} permits a
whole row or tensor of such inequalities to be checked at once.
For an identity test both signs. The magnitude estimate is checked
before interpreting any packed integer as a list of coefficients.

\notehead{How the tables use these rules}
After bounding products of degree four and five, the common form is
\begin{equation}\label{fc:eq:recipe}
 \mathcal S-A\ \ge\ C(q)+\Delta(q,D(z))
 \ \ge\ C(q)+\Delta(q,A(q))\ \ge\ 0 .
\end{equation}
Here $C$ is cubic, $D$ is linear in the original observations and
each entry of $A(q)$ is linear in the chosen coordinates. The
first step uses the sheet expansion, linear count inequalities
and tangents $T(t,u)=2tu-t^2\le u^2$. The second uses one potential
per unordered coordinate pair. The third is a coefficient test
after the indicated subtractions. The exact check of the first
step includes the signs of the factors multiplying tangents.
In particular the lower tangent of a square need not be positive.

\subsection{The first cut by the matched rate}\label{fc:sec:high}
Write
\[
 B_0=\tfrac72+G-A,\quad \mu=G+v,\quad t=\mu-R,\quad
 B=1-\mu,\quad e=B-R,\quad \mathfrak d=9x\mu-B_0 .
\]
We must recover the positive deficit $\mathfrak d$. In the two scans put
\[
        n=z_{29},\quad u=z_{61},\qquad
        m=z_{315},\quad w=z_{347}.
\]
The first of each pair counts starts of unmatched-long runs.
The second counts such runs followed by a matched long. In
particular $0\le u\le n\le x$ and $0\le w\le m\le x$.
The two scans need not give the same number of these runs.
Count identities used below include
\[
 z_{26}=x-n,\quad z_{312}=x-m,\quad
 z_{28}=x-n+u,\quad z_{314}=x-m+w .
\]
They follow by counting consecutive misses and the two possible
successors at a run end. The four quadratic losses in
\eqref{fc:eq:sheet} total
\[
 \tfrac72(z_{24}z_{311}+z_{25}z_{310})
       +z_{28}z_{311}+z_{25}z_{314}
             \le (9x-n+u-m+w)\mu .
\]

There are 30 other negative terms. Each can be grouped with a
positive cubic and contains at least one further factor $n$ or
$m$. Both are at most $1/2$ because two starts cannot be consecutive.
For instance, with $M=z_{29}z_{33}z_{315}$ one group in eighths
of contacts is
\[
      M(18-4z_{315}z_{25}-8z_{29}z_{311}-8z_{315})\ \ge\ 8M .
\]
The 14 groups use 14 positive terms once each. Sorting and comparing
the lists as multisets leaves $312$ nonnegative contributions
including the remainders. When $x\le.146$ use $.146$ in place
of $1/2$ on the extra factors.

\begin{checklem}[Large matched rate]\label{fc:cert:large}
If $A_1,A_2<A$ and $v\ge.140$, then $\mathcal S\ge A$.
\end{checklem}
\begin{proof}
Elimination with $A_2<A$ and~\eqref{fc:eq:range} gives
$x+v<.271$, hence the stronger grouping applies.
Define
\[
 F(n,u,m,w)=\tfrac94(x-n)(t+Bw)+\tfrac12t(nm+uw)
                     +(em+Bw)(3.06n+u).
\]
The 24 terms selected in \src{CompactTwentyFour} give
\begin{equation}\label{fc:eq:24}
 \mathcal S-A\ge-\mathfrak d+\mu(n-u+m-w)+F(n,u,m,w)+F(m,w,n,u).
\end{equation}
For clarity, the first pair of terms uses
$z'_{27}\ge t$, $z_{41}\ge B$, $z'_{64}+z'_{27}-t\ge w$,
so $z'_{27}+z_{41}z'_{64}\ge t+Bw$.
For the second use $z_{32}\ge t\ge0$, $z_{42}\ge u$ and its
reverse. For the third first lower the multiplier by
\[
       (7540n+4708z_{30}+5000z_{60}+9000u)/4000
                           \ge3.06n+u
\]
using $z_{30}+z_{60}+u\ge n$. Then use
$z_{33}m+z_{41}z'_{39}\ge em+Bw$. All these linear comparisons
are verified by the first rule of Lemma~\ref{fc:lem:cubic}.

The right side of~\eqref{fc:eq:24} is affine separately on each
triangle $0\le u\le n\le x$. For $x>0$ the barycentric weights
at $(0,0),(x,0),(x,x)$ are $(x-n,n-u,u)/x$. Apply this twice.
Numbering the vertices in this order, symmetry leaves six unordered
pairs. Pairs $(1,1),(1,2)$ are bounded below by $(1,3)$ using $Bx\le t$ and $9Bx/4\le\mu$. The first
follows from $x+R\le G$. The second follows from $G\ge x+v$,
$v\ge.14$ and $x+v<.271$. For the four pairs $(2,2),(1,3),(2,3),(3,3)$,
\src{CompactFourPrices} gives the coefficient identities using
nonnegative products of at most three of
\[
 x,\ G-x-v,\ 2R-v,\ 1-G-R,\ G-R-x,\ 1-G-v,\
 A-A_1,\ A-A_2,\ v-.14 .
\]
The inequality for the vertex pair $(1,3)$ also suffices for $x=0$.
\end{proof}

\guide{\src{CompactHalves}, \src{CompactReduction}, \src{CompactRunLoss},
\src{CompactReprice}, \src{CompactClearance}, \src{CompactScanBound},
\src{CompactCorners}, \src{CompactCubicGoal}, \src{WideSymmetric}.}

\subsection{The case split and the intermediate comparisons}
Assume henceforth $v<.140$. The following bounds specify the domain
used in the certificates.
\begin{align}
 x+v&<.271,\qquad .000076+.777(x+v)<B_0<9x\mu,\notag\\
 .157417+.1493(x+v)&<G,\qquad G+.46v<.612 .\label{fc:eq:domain}
\end{align}
For the first inequality use $A_2<A$. For the second use
$A_\star<A$ and $G\le1$, and then the strict product shortfall.
For the lower endpoint on $G$ eliminate $F,Y$ with
$F\le Y,R-Y$ from the shortfalls of $A_4,A_\star$. For the
upper endpoint eliminate $x,R$ from $A_{33},A_{36},A_{37}<A$.
For reference the resulting stronger inequality is
\[
 1087796875G+502200000v+365246875Y+242468750D<664680689.
\]
All these steps are rational linear combinations, given in
\src{CoreBand}, \src{LowMatch} and \src{CompactResidual}.

We split on~\eqref{fc:eq:32}. If $A_{32}<A$, then $x\ge.049$ by
\eqref{fc:eq:range}. The shortfalls of $A_4,A_8,A_{32}$ imply
\[
   2793707483675000G>460858228065371+418829443200000v,
\]
so $.164<G<.612$. Call this the ordinary case. In the other
case the bounds are
\begin{equation}\label{fc:eq:exc}
         .000085<x<.052,\qquad G+.11v+.61R<.244 .
\end{equation}
For the upper bound eliminate the long rate using $A_2<A\le A_{32}$.
From~\eqref{fc:eq:domain} one has $9\mu>.777$. In the inequality
$.000076+.777v<x(9\mu-.777)$ substitute the putative upper
bound $.000085$ and use $B_0<9(.000085)\mu$ to exclude it.
Substitution of $.052$ in the positive-coefficient term
$x(9\mu-.57)$ in the product comparison gives the width
bound. The argument is valid when $A_{32}=A$.

\begin{checklem}[Intermediate regions]\label{fc:cert:regions}
Under the hypotheses of Proposition~\ref{fc:prop:comparison},
$\mathcal S\ge A$ in every row of the following table.
The endpoints in the last column are successive cuts in $G$.
\[
\begin{array}{c|l|l}
 v&\text{case}&\text{endpoints or restriction}\\\hline
{[.125,.140]}&\text{both}&\text{all}\\
{[.050,.125]}&A_{32}\ge A&\text{all}\\
{[.100,.125]}&\text{ordinary}&.164,.270,.400,.612\\
{[.075,.100]}&\text{ordinary}&.164,.270,.400,.612\\
{[.050,.075]}&\text{ordinary}&.164,.270,.350,.400,.612\\
{[0,.050]}&A_{32}\ge A&G\ge.204\\
{[0,.050]}&A_{32}\ge A&.157,.173,.204\\
{[0,.050]}&\text{ordinary}&.190,.195,.205,.230,.240,.250,\\
&&.270,.300,.315,.325\\
{[0,.050]}&\text{ordinary}&[.187,.190],\ [ .325,.335]
\end{array}
\]
\end{checklem}

\begin{proof}
We detail how the listed finite comparisons are obtained. The
linked files give the rational witnesses for the longer polynomial
identities. Every interval includes both endpoints.

\notehead{Merging positive groups}
A matched zero can merge two positive groups. In each scan the
loss in the number of group starts is
$S=z_{27}+R-\mu$ or its reverse $S'$. Arc potentials give
$0\le S,S'\le v$, $n\le2m$, $m\le2n$ and
$J=\max(|n-m|,u+w-v)\le\min(S,S')$.
For the first row order the scans so that $n\ge m$,
keep 43 contributions from the regrouped sheet, and apply the
lower estimate in \src{CompactMergeProducts} and
\src{CompactMergeScan}. The additional products account for
the clearance at group ends, singles and a common square.
The change of variables in \src{CompactMergeCoords} starts with
$1-G-R,R-v/2,G-x-v,v-1/8,x-n,n-m$ and splits the remaining
run counts into nonnegative parts. The 25 products in the
resulting cubic use twelve variables. The 240 deductions in
\src{CompactMergeData} leave all $12^3$ ordered coefficients
nonnegative. This is the third rule of Lemma~\ref{fc:lem:cubic}.

For the second row use~\eqref{fc:eq:24}, valid since $x<.052$.
The apparently bad corner $n=0,m=x$ violates $m\le2n$ unless
$x=0$. Subtract $17/25$ times the nonnegative quantity
$P=3x^2-4x(n+m)+6nm$ from the credit. Indeed
\[
    3P=(3x-2(n+m))^2+2(2n-m)(2m-n).
\]
This preserves separate affinity, so the same triangle interpolation
applies. The corner certificates now include the slack $A_{32}-A$.
They are checked in \src{CompactAdjustedGoal} and its imports.

\notehead{Increasing the number of retained products}
For the next three rows, the starting signed lists have
$123,237,239$ terms, respectively. In each list the check against
$\mathcal T$ discards only positive terms. The lists successively
retain more side returns, paired-run payments and the payments
for exact runs of four. The lower polynomials in
\src{CompactSlotLower}, \src{CompactPairedLower} and
\src{CompactFourLower} use the actual $\mu$ in positive terms,
bound the corresponding negative products using the enclosing
interval, and apply tangents to repeated nonnegative factors.
For example a lower bound for a product of two free-position
frequencies is first multiplied by a nonnegative lower bound
on its other factors. Only then is the square replaced by a
possibly negative tangent.

For the first of these families the twelve coordinates require
$78$ upper-triangular supports. Both assignments of the scans
are checked in each interval, giving $468$ potential inequalities
on the whole graph. The second family uses $18$ coordinates,
hence $171$ supports per interval. The third uses $171$ on the
first interval and $210$ on each of the other three, where the
two actual start counts are kept. For each support test the
linear residual on every arc, after removing a nonnegative
combination of the available slacks. Multiply by the corresponding
coordinate pair. After summing, the terms still involving the
flow cancel identically, and the pure cubic passes the coefficient
test in~\eqref{fc:eq:recipe}. The assemblies in
\src{CompactSlotGoal}, \src{CompactPairedGoal} and
\src{CompactFourGoal} identify these polynomials with the lower
estimates on exactly the stated intervals.

\notehead{Finishing the exceptional case}
For $G\ge.204$ and $v\le.05$,~\eqref{fc:eq:exc} gives
$1-\mu-R\ge2/3$ and $9(\mu-R)/4\ge\mu+2x$. Thus
\[
 F(n,u,m,w)\ge(\mu+2x)(x-n)+2mn+3xw/2 .
\]
Using $u,w\le v$, $3x/2\le\mu$ and
\[
 2x(2x-n-m)+4nm-\tfrac{23}8x^2
  =\tfrac89(n+m-\tfrac98x)^2+\tfrac49(2n-m)(2m-n)
\]
gives total credit at least $2\mu(x-v)+23x^2/8+3xv$ in
\eqref{fc:eq:24}. To compare to $\mathfrak d$, in $(7x+2v)\mu-3xv$
bound the portion multiplying $G-.204$ by $.464(G-.204)$
and $(4x+2v)v$ by $.308v$. Use $x^2\ge T(.051,x)$.
The remaining linear inequality uses $G\ge.204$, $v\le2R$
and $A_9<A\le A_{32}$, as verified in \src{CompactClearMargin}.

\notehead{Twenty coordinates}
For the remaining exceptional intervals and the nine central
intervals put $I=z_{42}$, $j=z_{52}$, $d_3=z_{71}$.
Here $j,d_3$ count runs of misses reaching lengths two and
three, and $I$ counts initial misses followed by a long.
The coordinates, all nonnegative by the count tests, are
\[
 \begin{gathered}
  1-G-R,\quad R-v/2,\quad G-x-v,\quad v,\\
  n-I,\quad I-j,\quad u+j-I,\quad j-d_3,\quad d_3,\quad
  x-n-j-d_3,\quad S,\\
  \text{the seven corresponding entries in the reverse scan},
                         \qquad z_{31},\quad z_{317}.
 \end{gathered}
\]
In particular $I-j$ counts isolated misses followed by a matched
long. The exceptional checks use $A-A_\star$, $A_{32}-A$ and
$x\ge0$ in place of the ordinary shortfall and lower bound
on $x$. In both cases \src{CompactClearGoal} and the lower
estimate of its imports use all $132$ side products. There are
$210$ supports on each interval. The two final intervals use
the shorter version of the six-length bound derived below, with
the same twenty-coordinate support calculation. Each residual
has $20^3$ ordered cubic entries. The finite checks for these
families are assembled in \src{CompactNarrowGoal},
\src{CompactMiddleGoal} and \src{CompactSidesGoal}.
\end{proof}

\guide{\src{CompactMergeGoal}, \src{CompactSlotRows},
\src{CompactPairedRows}, \src{CompactFourRows}, \src{CompactClearGoal},
\src{CompactNarrowFrame}, \src{CompactMiddleFrame},
\src{CompactSlabsACert}, \src{CompactSidesACert}.}

\subsection{Keeping the two scans consistent}\label{fc:sec:patterns}

It remains to handle $v<.050$ in the ordinary case, with $G$ in
one of the following intervals. We use the archive's letters
so the subscripts of the tables can be read directly.
\[
\begin{array}{c|cc|rrrrrr}
 &l&b&\theta&\tau_0&t_0&s_0&y_0&\rho\\\hline
 A&.164&.187&.725&.120&.125&.100&.130&.140\\
 C&.325&.350&.540&.235&.200&.150&.185&.250\\
 D&.350&.400&.540&.260&.200&.150&.210&.250\\
 E&.400&.470&.380&.310&.200&.150&.260&.250\\
 F&.470&.550&.380&.380&.200&.150&.330&.250\\
 G&.550&.612&.380&.460&.200&.150&.410&.250
\end{array}
\]
The overlap of C with the earlier central intervals is intentional.
The six parameters after the endpoints select the tangents of
\src{CompactSixPlans}.

\notehead{Using six run lengths}
Let $N_i$ count runs of unmatched longs reaching length $i$
in one direction, per H. These are columns
$29,52,71,187,199,203$ for $i=1,\ldots,6$. Use primes in the
other direction. Put $e_i=N_i-N_{i+1}$ for $i<6$. The remaining
excess is $x-\sum_{i=1}^6 N_i$. This last count retains even
the mass of a constant cycle. Splitting the two counts for
runs reaching length three and excess beyond three in the preceding
twenty coordinates now gives 26 coordinates.

The calculation in \src{CompactSixLower} uses $342$ terms of
the sheet table, omitting four positive terms. It gives a lower
bound of the form
\begin{align}
 \mathcal S-A\ \ge\ &
 B_0-(9x-n+u-m+w)\mu \notag\\
 &+(.38(\mu-R)-.0722)(n^2+nm+m^2)+P_++P_- .\label{fc:eq:outer}
\end{align}
Here $P_\pm$ are the two evaluations of the one-direction
expression \texttt{Six.side} in that file with the indicated
parameters. More precisely, for the plan $P$ of the given row,
use arguments $(P,\mathrm{true},z,0,286,92)$ and
$(P,\mathrm{true},z,286,0,0)$. The last three entries are offsets
in the two numbering ranges of Certificate~\ref{fc:cert:sheet}. Each adds the basic run and end terms, a joint lower
bound for side returns, the length-four payment, and the
additional payments for even runs and shifted slots. For example,
the length-four payment in the first direction is
$5z_{44}z'_{69}/4$. The short version on the two boundary
intervals of Certificate~\ref{fc:cert:regions} lowers the second
factor to $z'_{73}$. The residual square in the common term
comes from a tangent. All ingredients are of degree at most
three after the indicated reductions.

The reduction of the shifted terms illustrates a sign issue
in~\eqref{fc:eq:outer}. For $r=2,3,4$ put $i=598+6(r-2)$,
$(g_r,u_r)=(z_i,z_{i+1})$, $(a_r,b_r)=(z'_{i+2},z'_{i+3})$.
Then $u_r=N_{r+1}$ and $g_r=e_r-\lambda_r$ counts exact
$r$-runs ending before a single. The misses of this test end
before a matched long. There are at most $u+j-I$ such runs
of length at least two, so $\sum_r\lambda_r\le u+j-I$.
Also $a_r\le a_2$ by containment of the required free intervals.
The multiplier of each $g_ra_r+u_rb_r$ is
\[
      \tfrac32 z'_{i+4}+\tfrac12 z'_{i+5}
            +\tfrac12 z'_{i+4}(z_{597}+z'_{596}).
\]
Use $z'_{i+4}=z'_{596}=1-x$, $z_{597}=1-x-n$ and
$z'_{i+5}\ge1-2x-m$. The multiplier is bounded below by
$W=3-9x/2-(n+m)/2+T(\rho,x)>0$ since $x\le.271$
and $\rho\le.25$. Thus the retained payment is at least
\[
         W\left(\sum_{r=2}^4(e_r a_r+N_{r+1}b_r)-(u+j-I)a_2\right).
\]
Taking the common lower bound \emph{before} subtracting the
missing occurrences is crucial. Afterwards the coefficient of
$a_2$ can be negative.

\notehead{The common variables and the differences}
Let $m_i=(N_i+N'_i)/2$, $M=R-(S+S')/2$. The ten numbers
\begin{equation}\label{fc:eq:mass}
 \frac1b\left(
 b-G,\ M,\ G-x-M-m_1,\
 \big((i+1)(m_i-m_{i+1})\big)_{i=1}^5,\
 7m_6,\ x-\sum_{i=1}^6m_i
 \right)
\end{equation}
are denoted by $p_0,\ldots,p_9$ locally, distinct from the arc
weights $p_e$. They sum to one by cancellation. The third entry
is nonnegative by the two directional inequalities counting
space for a positive group and for each miss run. All remaining
signs follow from the endpoints and the run counts.

Take the following 15 deviations and seven available counts,
in the indicated order.
\begin{align*}
 \delta={}&\big(v,S,S',u,w,I-j,I'-j',\,
        \mu-z_{27}-z_{31},\,\mu-z'_{27}-z'_{31},\,
                         (N_i-N'_i)_{i=1}^6\big),\\
 J={}&2\left((m_i-m_{i+1})_{i=1}^5,\ m_6,\
                         x-\sum_{i=1}^6m_i\right).
\end{align*}
Every one of the 26 counts is recovered linearly from these
variables and~\eqref{fc:eq:mass}. For instance recover the two
$N_i$ by adding and subtracting half the difference, and
$R$ by adding $(S+S')/2$ to $M$. Treating the deviations as
independent could allow more changes of a given run length than
there are runs of that length.

\begin{lemma}[Simultaneous decomposition]\label{fc:lem:cone}
There are 67 fixed pairs $(r,J_r)$ of rational vectors, of
dimensions 15 and 7, with $(r)_0=1$, $J_r\ge0$, such that
every compact circulation has weights $\alpha_r\ge0$ with
\[
        \sum_r\alpha_r=v,\qquad \sum_r\alpha_r r=\delta,\qquad
        \sum_r\alpha_r J_r\le J
\]
componentwise. The integer vectors defining the pairs are given
in \src{CompactScanData} and tabulated in Section~\ref{fc:app:directions}.
\end{lemma}
\begin{proof}
Use the 67 unnormalized integer vectors and seven more unit
vectors in the last seven entries. Denote them by $R_j$. For an
arc let $w_e$ be the 22 linear quantities defining $(\delta,J)$
on that arc. The witness maps the graph to 32 states and 93
edges preserving incidence and these quantities. At each state
$u$ it gives a nonempty finite list $V(u)$ of integer vectors.
For each edge $u\to t$ and $a\in V(u)$ check an update
\[
            a+w_e=b'+\sum_{j\in I}R_j,\qquad b'\in V(t),
\]
allowing repeated indices. There are 368 vectors, 1005 updates
and 192 distinct sums. The checks in \src{CompactScanReplay}
include the map of all $2621$ arcs.

If a linear function $f$ is nonnegative on every $R_j$, give
$u$ the potential $\min_{a\in V(u)}f(a)$. The update at a
minimizer proves the arc inequality of Lemma~\ref{fc:lem:cubic}.
Thus $f(d)\ge0$ for $d=(\delta,J)$. To see explicitly that one
set of coefficients works for all entries, put
$m(z)=z_0+\sum_{i=15}^{21}z_i$. Then $m(R_j)\ge1$ for each $j$.
Set $L=|m(d)|+1$.
The image of $[0,L]^{74}$ under linear combination with the
$R_j$ is compact and convex. Were $d$ outside, strict separation
would give $g(d)<u_0<g(y)$ throughout this image. Taking $y=0$
gives $u_0<0$, and $y=LR_j$ shows that $f=Lg-u_0m$ is nonnegative
on all generators. But $f(d)<u_0(L-m(d))<0$, a contradiction.
Discard the seven slack directions, normalize each of the other
vectors by its positive first entry, and multiply its coefficient
by the same entry. This proves the three assertions, including
when $v=0$.
\end{proof}

\guide{\src{CompactSixData}, \src{CompactSixRecovery},
\src{CompactSixShift}, \src{CompactSixEven}, \src{CompactSixLower},
\src{CompactSixPlans}, \src{CompactScanProject}, \src{CompactScanCone},
\src{CompactScanMass}, \src{CompactScanSimplex}, \src{CompactScanRecover}.}

\subsection{Reducing the last comparison to signed matrices}
For each of the six intervals expand the right side of
\eqref{fc:eq:outer} in the ten common coordinates and the deviations.
Write $p$ for the ten-vector in~\eqref{fc:eq:mass} for the rest of
this section. We obtain
\begin{equation}\label{fc:eq:expand}
       C+\Delta(p^+,D)+\sum_{i=0}^9p_i L_i\cdot\delta
                                +\delta^{\mathsf T}H\delta .
\end{equation}
Here $C$ is a cubic in the common coordinates, $D,L,H$ have
entries linear in the flow columns, and $p^+=p$ except in band A.
There append $10(u+w)$ and transfer the common mean of columns
3 and 4 of $L$ to this coordinate in $D$. This change leaves the
expression unchanged.

There is a convenient way to verify such large expansions without
storing a $780^3$ array. After homogenizing by $z_0$, take the
difference of the two expressions as a sum of products of three
linear forms. In each product at least two forms are supported
on a fixed set $S$ of 25 columns. For $i,j\in S$ sum the six
permutations, taking the coefficients at $i,j$ in the first
two factors and retaining the third as a linear form $R_{ij}$,
with the signed weight of the product. Add over all products.
With $y_i=z_i$ on $S$ and $3z_i$ off $S$,
\[
          \sum_{i,j\in S}z_i z_j R_{ij}(y)
              =6\,(\text{difference of the two cubics}).
\]
A monomial supported inside occurs six times. One with a variable
outside occurs twice, since that variable must be last, and is
tripled. Thus equality follows from $625$ linear identities.
For instance, the A table has 167 terms on the physical side and
checks every packed difference at digit width 234. This test
is done before imposing any further restriction on $v$.

\begin{lemma}[Combining linear prices]\label{fc:lem:cap}
Suppose that for one coordinate pair we have a linear form $c$
and nonnegative prices $\gamma$ on the seven available counts,
with
\[
  A_{ij}\le D'_{ij}+c\cdot\delta-\gamma\cdot J,\qquad
  c\cdot r-\gamma\cdot J_r\le K_{r,ij}\quad\text{for each }r .
\]
Then $A_{ij}\le D'_{ij}+\sum_r\alpha_r K_{r,ij}$.
\end{lemma}
\begin{proof}
Weight the second family with the $\alpha_r$ of Lemma~\ref{fc:lem:cone}.
Its left side sums to at least $c\cdot\delta-\gamma\cdot J$.
\end{proof}

Our aim is to replace the variable part of~\eqref{fc:eq:expand}
by $\Delta(q,A)$ for suitable nonnegative $q$ and a matrix $A$
linear in $q$. By Lemma~\ref{fc:lem:cap} it suffices to pay
$\Delta(q,D')+\sum_r\alpha_r\Delta(q,K_r)$ from that variable
part. The first inequality of the lemma is checked by potentials
and shortfalls. The second is a rational test per pattern.
After this replacement, the polynomial $C+\Delta(q,A)$ is
checked by Lemma~\ref{fc:lem:cubic}.

\subsubsection*{Few matches, \texorpdfstring{$v\le1/200$}{v at most 1/200}}
Here the size of $v$ itself controls the quadratic part.
For the first 15 entries of the normalized vectors only, we
have $2r_3=r_{39}+r_{45}$ in zero-based indexing. Replace the
weight of vector 3 by half that weight on each of the other two.
There are now 66 weights $\beta_r$ of sum $v$ representing $\delta$.
This step will be used with $\gamma=0$ only. It need not preserve
any of the seven available counts.

Lift each direction separately to 21 nonnegative coordinates,
splitting the last six differences into positive and negative
parts. Let $J_0$ be the map restoring the signs. Find a matrix
$B$ entrywise at most $J_0^{\mathsf T}(H+H^{\mathsf T})J_0/2$.
For each lifted direction $\widehat r$ check $g_r\le0$ with
$g_r\le\widehat r^{\mathsf T}B\widehat s$ for all $s$. Therefore,
for $\eta=1/200$,
\[
       \delta^{\mathsf T}H\delta\ge
       \sum_{r,s}\beta_r\beta_s g_r
                   \ge\sum_r\beta_r\eta g_r .
\]
The second inequality uses the sign of $g_r$. For the linear
part verify
$\sum_{j=0}^9p_j b_{rij}\le L_i\cdot r$
on each pattern by arc potentials. Multiply by $p_i\beta_r$ and
sum. Since the ten entries of $p$ sum to one, the two bounds
together supply the triangular table $K_r$ obtained by combining
opposite off-diagonal entries of $b_{rij}+\eta g_r$, keeping
diagonal entries once, and extending by zero on the optional
eleventh coordinate. Apply Lemma~\ref{fc:lem:cap} with $q=p^+$,
$D'=D$ and the 66 weights. This proves sufficiency of the tests
for this range.

\subsubsection*{More matches, \texorpdfstring{$1/200\le v\le1/20$}{v between 1/200 and 1/20}}
Use all 67 directions, including the one dropped above. Put
\[
    U_0=(u+w)/2,\qquad B_1=(S+S')/2,\qquad
    I_0=(I-j+I'-j')/2 .
\]
Here $0\le I_0\le U_0\le v$ and $0\le B_1\le v$.
These are the mean followed count, the mean group loss and the
isolated part of the followed count. Use a linear map $T$ on
the deviations giving either
\[
 a=T\delta=(U_0,v-U_0,B_1)
        \qquad\text{or}\qquad
 a=T\delta=(U_0-I_0,v-U_0,B_1,I_0).
\]
The former is used in A and G, the latter in C through F.
Give the corresponding extra coordinates the values
$20(a_j-l_j)$, where $l_j$ is the lower endpoint if that axis
is split, and zero otherwise. Append these to $p$ to give $q$.
They are nonnegative. Recovering the constants $l_j$ by
$\sum p_i=1$ makes this an exact linear change on the domain.

For each pattern choose a vector $b_r$ such that for every
unordered pair, including the diagonal,
\[
     (Ts)\cdot b_r+(Tr)\cdot b_s
                   \le r^{\mathsf T}Hs+s^{\mathsf T}Hr .
\]
Multiply by $\alpha_r\alpha_s$, sum over both orders and divide
by two. This gives $\sum_r\alpha_r a\cdot b_r\le
\delta^{\mathsf T}H\delta$. For each axis use a fixed direction
$d_j$ from \src{CompactPatternAverages}. Split
$r=\sum_j(Tr)_j d_j+r^*$. Verify individual inequalities
$e_{ri}\le L_i\cdot r^*$ for every pattern and every $i<10$.
Then
\[
    \sum_{i<10}p_i L_i\cdot\delta\ \ge\
    \sum_{i<10}p_i\left(\sum_j a_j L_i\cdot d_j+
                                    \sum_r\alpha_r e_{ri}\right).
\]
In the shifted coordinates the tables are checked by two
identities,
\begin{align*}
 \Delta(q,D')&=\Delta(p^+,D)+\sum_{i<10}p_i\sum_j a_j L_i\cdot d_j,\\
 \Delta(q,K_r)&=\sum_{i<10}p_i(e_{ri}+a\cdot b_r).
\end{align*}
This supplies exactly the variable part needed for
Lemma~\ref{fc:lem:cap}, now with all seven constraints.

\guide{\src{CompactPolarSlice}, \src{CompactPolarTest},
\src{CompactScanVertex}, \src{CompactScanQuadratic}, \src{CompactScanSmall},
\src{CompactScanTrade}, \src{CompactPatternPair}, \src{CompactPatternResidual},
\src{CompactPatternPrices}, \src{CompactPatternBound}.}

\begin{checklem}[Outer intervals]\label{fc:cert:outer}
On each of A, C, D, E, F, G in the ordinary case the tests
above hold for $0\le v\le.05$.
\end{checklem}
\begin{proof}
In each interval the comparison uses the coefficients linked by
the corresponding \textsf{CompactVertex} and \textsf{CompactFull}
assemblies below. We give the checks in their order of dependence.
\begin{enumerate}
\item Verify the two orientations of~\eqref{fc:eq:outer} using the
plan parameters, the mask identities, and the arc inequalities
for the slot and run bounds. Check the identity with
\eqref{fc:eq:expand} by the linear rows above.
\item For the smaller range test the signed matrix lower bounds,
the $10\cdot66$ individual inequalities per interval and the
upper-triangular supports. For the latter there are 66 pairs
in A and 55 elsewhere. Each linear comparison subtracts a
nonnegative multiple of a graph inequality and nonnegative
multiples of the available slacks, checking that all coefficients
left over on the original columns are nonnegative.
The six residual cubics use $72,50,75,91,106,116$ deductions,
respectively. Their $11^3+5\cdot10^3$ ordered entries are
nonnegative.
\item For the larger range use two closed subintervals for
$U_0$ in A, meeting at $.015$, and for $B_1$ in D, meeting
at $.015$. The other four intervals need no subdivision.
For each of the six common parts check $67\cdot68/2=2278$
pattern pairs and $670$ individual inequalities. For each of
the eight final tables check Lemma~\ref{fc:lem:cap} for every pair
of its 13 or 14 coordinates. There are 798 such pairs in total.
Check the sign of every capacity multiplier separately. Thus
the larger range requires
\[
 (6\cdot2948+798)\cdot2621=48451806
\]
arc inequalities, $798\cdot67=53466$ rational pattern tests
and $798\cdot7=5586$ signs. Apply the coefficient test to the
eight residual cubics. All these tests hold with positive
integer scales. The checks of the identities include restoring
the shift of the split axis, adding the transpose only off the
diagonal, and clearing the match count of each pattern.
\end{enumerate}
The conclusions are non-strict inequalities on the closed intervals.
Thus the shared endpoints require no limit argument.
\end{proof}

\guide{\src{CompactVertexAComplete}, \src{CompactVertexCComplete},
\src{CompactVertexDComplete}, \src{CompactVertexEComplete},
\src{CompactVertexFComplete}, \src{CompactVertexGComplete},
\src{CompactScanBands}, \src{CompactScanGoal},
\src{CompactFullAComplete}, \src{CompactFullCComplete},
\src{CompactFullDComplete}, \src{CompactFullEComplete},
\src{CompactFullFComplete}, \src{CompactFullGComplete},
\src{CompactScanThroughG}.}

\begin{proof}[Proof of Proposition~\ref{fc:prop:comparison}]
Apply Certificate~\ref{fc:cert:projection}. Certificate~\ref{fc:cert:large}
covers $v\ge.14$. Under~\eqref{fc:eq:domain},
Certificate~\ref{fc:cert:regions} covers all $v\ge.05$ left over,
all exceptional cases, and $.187\le G\le.335$ in the ordinary
case. The remaining values of $G$ lie in the six intervals of
Certificate~\ref{fc:cert:outer}. This proves the proposition.
\end{proof}

\begin{proof}[Completion of the fixed-block argument]
If Proposition~\ref{fc:prop:fixed} failed, Section~\ref{fc:sec:limit}
would give a limit with $Q<A$. Proposition~\ref{fc:prop:physical}
makes all the requisite construction prices strictly less than
$A$. Proposition~\ref{fc:prop:comparison} now gives
$A\le\mathcal S(p)\le Q$, a contradiction. Thus the constants
$k,M$ in the algorithm of Section~\ref{fc:sec:algorithm} exist.
The exact treatment of small H counts and the gain at block
joins then prove Theorem~\ref{fc:thm:main} for every finite word.
\end{proof}

\section{Verification and reproducibility}\label{fc:sec:verify}
The public archive~\cite{formal} fixes the statement, the certificates and the checker proofs at one revision. In the PDF,
names following \textsf{Formal proof} link directly to source
files at that revision. The file \src{ThreeQuarters} gives the
unconditional result in four forms. In particular
\texttt{HP3D.three\_quarters\_optimum} compares the output with
the attained maximum and \texttt{HP3D.three\_quarters\_machine}
has the quantifier order of Theorem~\ref{fc:thm:main}. The equivalence
in \src{Paper} includes the geometry, translation to the origin,
the bit conventions and the finite control. The proof of the
machine bound includes finding a winning candidate and writing
its steps.

\subsection{What is checked}
Each certificate in this chapter is a finite mathematical assertion.
Its data are part of the proof, with the largest lists supplied
electronically. A search for good prices or good paths can be
heuristic. For a local path the checker proves simplicity, length,
sites and counts. For a potential it checks every arc, and for a
polynomial it checks the coefficient identities and signs. A separate
proof in each case lifts the finite check to the claimed infinite
family. For example, no search bound on polar length enters the
long-route induction, and no sampling of real circulation weights
enters the sign argument.

The following guide identifies the main inclusions in the proof.
A reader interested in the algorithm can first read Sections
\ref{fc:sec:algorithm}--\ref{fc:sec:limit}, then use the two propositions
of Section~\ref{fc:sec:profile} to follow the remaining implications.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.36\linewidth}X@{}}
\toprule
Claim&Entry points in the formal proof\\\midrule
Machine and approximation ratio&
\src{ThreeQuarters}, \src{Paper}, \src{Target},
\filelink{FccHP/Optimum.lean}{\textsf{FccHP.Optimum}}\\
Few H's and fixed searches&
\src{Turns}, \src{SearchTime}, \src{Reduction}\\
Upper price and uniform intervals&
\src{Halo}, \src{Fixed}, \src{LimitingScore}\\
Layer and sheet payments&
\src{LayerOffers}, \src{SideRatesFull}, \src{ColumnPolynomial}\\
Long-run payments&
\src{RunLayouts}, \src{SixEarns}, \src{DepthEarns}\\
Strip proofs&
\src{RefinedGoal}, \src{StripBurstPaid}, \src{StripFlexAfter1}\\
Comparison and final assembly&
\src{CompactResidual}, \src{CompactScanThroughG},
\src{StripFlexAfter1}\\
Audit and exact file counts&
\filelink{Audit.lean}{\textsf{Audit}},
\filelink{VERIFIED.md}{verification record}\\
\bottomrule
\end{tabularx}
\end{center}

\clearpage
\subsection{Replaying the proof}
In the public repository~\cite{formal} run \texttt{python3 restore.py fcc} to unpack the large proof modules. With \texttt{elan} and Lean 4.36.0, run the following in \texttt{HP3D/Lean}.
\begin{verbatim}
export LEAN_NUM_THREADS=2
lake exe cache get
lake build
lake env lean -j2 Audit.lean
\end{verbatim}
The cache supplies mathlib build products. The proof data are in the source tree. The command \texttt{lake build HP3D.Paper} suffices to inspect the statement and its equivalent forms. The numerical proof requires the full build, which can resume in the same directory.

The audit covers 24,053 local modules and 541,661 local declarations. From the machine theorem it reaches all 113,974 strip links, the initial and restart proofs, the geometry and the time bound. The only axioms reported are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. No axiom asserts correctness of an external program. The proof establishes existence of the constants in Section~\ref{fc:sec:algorithm}. Finding small ones for practical folding remains open.

\subsection{Inspecting the numerical data}
Sections~\ref{fc:app:fees}--\ref{fc:app:directions} give the corner prices, the sheet polynomial up to scan exchange and the simultaneous pattern directions. In \texttt{windows.csv} the first seven fields give the symbol numbers of Section~\ref{fc:sec:profile}. The last lists the true sheet columns in both scan orientations. The extra history bit affects $F$ and does not enter these columns. Sum the weights of the rows containing $j$ to recover $z_j$ without constructing the quotient graph.

For Example~\ref{fc:ex:period}, run \texttt{python3 example.py} in the FCC manuscript supplement. It reads \texttt{polynomial.tex}, expands both orientations and evaluates each degree in exact fractions. No formal development is needed for this example.

From the full \texttt{HP3D} checkout the following independent calculations reproduce the data in the table.
\begin{verbatim}
export PYTHONPATH=.
python3 Lean/tools/check_k11.py
python3 Lean/tools/check_side.py
python3 Lean/tools/check_depth.py
python3 Lean/tools/check_strip_rows.py
python3 Lean/tools/check_compact_scan.py
\end{verbatim}
The first program uses distances in the link to count flags. The manuscript's \texttt{check.py} evaluates the incoming tests of Section~\ref{fc:sec:upper} directly on all 4,096 opposite sets, before choosing marks.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Program in \texttt{Lean/tools}&Scope of the independent calculation\\\midrule
\filelink{tools/check_k11.py}{\texttt{check\_k11}}&
Stars and both types of tetrahedron sum in~\eqref{fc:eq:cells}.\\
\filelink{tools/check_side.py}{\texttt{check\_side}}&
The 346 sheet terms and their tests on all 10267 windows.\\
\filelink{tools/check_depth.py}{\texttt{check\_depth}}&
Run prices at finite lengths and the eventual increments used in 621 comparisons.\\
\filelink{tools/check_strip_rows.py}{\texttt{check\_strip\_rows}}&
The 52442 path witnesses and the payments at row joins.\\
\filelink{tools/check_compact_scan.py}{\texttt{check\_compact\_scan}}&
Projection of the 2621 arcs and the 1005 updates in Lemma~\ref{fc:lem:cone}.\\
\bottomrule
\end{tabularx}
\end{center}
These comparisons help detect transcription errors. The Lean proof
can be built without any of these replays. In particular, checking a
library of individual rows addresses the geometry of a move. Coverage
of arbitrary words still requires the induction and all the links
of Certificate~\ref{fc:cert:strip}.

\clearpage
\section{The boundary certificate}\label{fc:app:fees}
The following signed integers are the nonzero entries used in
Certificate~\ref{fc:cert:star}. The letter selects the table ($C$ denotes
$C_0$). Leading zeros are significant. The ordering of records in each key
is specified immediately before~\eqref{fc:eq:cells}.
The separate \filelink{tools/check_k11.py}{integer verifier} checks the
same data on all $192\,512$ colored stars, $69\,884$ balanced arrangements
and $112\,266$ general arrangements with at most two marks per corner.

\begin{center}\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.064}
\begin{tabular}{*{4}{>{\ttfamily}lr}}
\toprule
\multicolumn{1}{l}{Key}&Fee&\multicolumn{1}{l}{Key}&Fee&
\multicolumn{1}{l}{Key}&Fee&\multicolumn{1}{l}{Key}&Fee\\
\midrule
B00000010& 80 & B10100211& -470 & C0001111& 96 & C1001120& 96\\
B00000211& -32 & B10101201& -582 & C0001131& 31 & C1001121& 114\\
B00100211& -904 & B10201201& -1576 & C0001212& 96 & C1001122& 114\\
B00101201& 936 & B11000100& 1022 & C0001230& 114 & C1001220& 96\\
B01000000& 1576 & B11000101& 948 & C0001231& 96 & C1001221& 65\\
B01000010& 80 & B11000200& 1326 & C0001232& 96 & C1001222& 96\\
B01000100& 2423 & B11000201& 1326 & C0003030& 132 & C1010102& 32\\
B01000101& 1496 & B11000202& 1326 & C0010110& 48 & C1010111& 114\\
B01000200& 2902 & B11000211& -342 & C0010112& -32 & C1010202& 64\\
B01000201& 2902 & B11010010& 2748 & C0010130& 64 & C1010211& 18\\
B01000202& 2902 & B11010100& 978 & C0010131& 48 & C1010221& 16\\
B01010010& 2812 & B11010101& 978 & C0010132& 64 & C1011020& 96\\
B01010100& 1368 & B11010110& 1956 & C0010210& 16 & C1011121& 114\\
B01010101& 1368 & B11010200& 2266 & C0010230& 32 & C1011122& 114\\
B01010110& 1826 & B11010201& 2266 & C0010231& 16 & C1020202& 96\\
B01010200& 2390 & B11010210& 1876 & C0010232& 32 & C1020221& 16\\
B01010201& 2390 & B11100100& 12 & C0011212& 114 & C1021120& -114\\
B01010210& 1450 & B11100101& 74 & C0011230& 114 & C1021121& 18\\
B01100100& 972 & B11100110& 92 & C0013030& 114 & C1021122& 18\\
B01100101& 531 & B11100111& 92 & C0020231& 16 & C1021220& 96\\
B01100110& 830 & B11100200& 316 & C0021212& 114 & C1022021& -16\\
B01100111& 830 & B11100201& 316 & C0021230& 114 & C1101022& 16\\
B01100200& 1451 & B11100202& 316 & C0023030& 114 & C1101122& 16\\
B01100201& 1451 & B11101110& 80 & C0101032& -16 & C1101222& 16\\
B01100202& 1451 & B11101200& 378 & C0101132& -16 & C1111122& 16\\
B01100211& -904 & B11101201& 378 & C0103032& -16 & C1111222& 16\\
B01101200& 1010 & B11110110& 1576 & C0103132& -16 & C1112121& 114\\
B01101201& 1010 & B11110200& 458 & C0103232& -32 & C1112122& 114\\
B01110110& 840 & B11110201& 458 & C0111132& -16 & C1112222& 114\\
B01110200& 868 & B11110210& 1496 & C0113132& -16 & C1121222& 16\\
B01110201& 868 & B11111200& 458 & C1000010& 192 & C1122020& 192\\
B01110210& 464 & B11210210& 1416 & C1000011& 200 & C1122021& 96\\
B01111200& 868 & C0000031& 16 & C1000102& 16 & C1122022& 96\\
B01200210& 44 & C0000110& 16 & C1000110& 96 & E001001& -972\\
B01200211& 44 & C0000130& 32 & C1000111& 210 & E001100& -457\\
B01201210& 44 & C0000131& 16 & C1000202& 16 & E001101& -898\\
B01210210& 88 & C0000132& 32 & C1000211& 114 & E001110& 470\\
B10000010& -44 & C0000231& 16 & C1000212& 96 & E100001& -74\\
B10000110& -420 & C0001011& 96 & C1001020& 96 & E101001& -12\\
B10000210& -1100 & C0001012& 10 & C1001021& 96 & & \\
B10000211& -1406 & C0001030& -96 & C1001022& 96 & & \\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{The signed sheet polynomial}\label{fc:app:sheet}
Each entry $(c,I)$ denotes $c\prod_{i\in I}z_i$ in
\eqref{fc:eq:sheet}. Add a second copy with the two scans exchanged,
except on the two starred entries, which are invariant and occur
only once. The exchange pairs the ranges $24$--$309$ and
$310$--$595$ in order, and likewise $596$--$687$ and $688$--$779$.
Use all factors, including repeats. The complete sum is divided by
eight. Read each column from the top down.
\begin{center}\small
\renewcommand{\arraystretch}{1.439}\setlength{\tabcolsep}{5pt}
\begin{tabular}{rl@{\qquad}rl@{\qquad}rl}
\toprule
$c$ & $I$ & $c$ & $I$ & $c$ & $I$\\\midrule
$-28$ & 24,311 & $12$ & 25,123,127,407,438 & $4$ & 29,53,317,329\\
$-4$ & 25,29,33,315,315 & $12$ & 25,123,127,407,439 & $12$ & 29,120,408,412,460\\
$-4$ & 25,29,41,315,325 & $12$ & 25,123,127,407,440 & $6$ & 29,121,409,411,460\\
$-4$ & 25,29,41,315,326 & $4$ & 25,123,128,407,442 & $12$ & 29,121,409,413,460\\
$-8$ & 25,29,315,315,319 & $4$ & 25,123,128,407,443 & $4$ & 29,316,318\\
\addlinespace[3pt]
$4$ & 25,29,340 & $4$ & 25,123,129,407,449 & $10$ & 29,316,319\\
$-4$ & 25,30,43,315,328 & $4$ & 25,123,129,407,450 & $18$ & 29,317\\
$-8$ & 25,39,315,315,327 & $4$ & 25,123,129,407,451 & $10$ & 29,319,346\\
$-8$ & 25,40,315,315,327 & $10$ & 25,198,492 & $18$ & 29,319,347\\
$-8$ & 25,42,315,316,329 & $10$ & 25,199,493 & $4$ & 30,32,316\\
\addlinespace[3pt]
$10$ & 25,70,361 & $-8$ & 25,314 & $10$ & 30,41,325\\
$10$ & 25,71,364 & $18$ & 26,41,350 & $10$ & 30,41,326\\
$6$ & 25,122,124,406,421 & $18$ & 26,313 & $24$ & 30,43,328\\
$12$ & 25,122,126,406,434 & $-8$ & 29,29,315,319 & $10$ & 30,317\\
$12$ & 25,122,126,406,435 & $-4$ & 29,29,316,319 & $2$ & 31,31,339,339\\
\addlinespace[3pt]
$12$ & 25,122,126,406,436 & $4$ & 29,29,318,318 & $4^{*}$ & 31,53,317,339\\
$4$ & 25,122,128,406,445 & $4$ & 29,31,329,339 & $3$ & 31,57,337,339\\
$4$ & 25,122,128,406,446 & $4$ & 29,31,341 & $4$ & 31,121,409,465\\
$4$ & 25,122,128,406,447 & $4$ & 29,32,315 & $4$ & 32,42,328\\
$12$ & 25,123,124,407,418 & $4^{*}$ & 29,32,315,318 & $10$ & 33,36,338\\
\addlinespace[3pt]
$6$ & 25,123,124,407,419 & $18$ & 29,33,315 & $10$ & 33,186,482\\
$6$ & 25,123,125,407,424 & $-8$ & 29,39,315,327 & $10$ & 33,187,483\\
$12$ & 25,123,125,407,425 & $-4$ & 29,39,316,327 & $10$ & 33,202,498\\
$6$ & 25,123,125,407,426 & $-8$ & 29,40,315,327 & $10$ & 33,203,499\\
$12$ & 25,123,125,407,427 & $-4$ & 29,40,316,327 & $10$ & 34,351\\
\addlinespace[3pt]
$6$ & 25,123,125,407,428 & $18$ & 29,41,325 & $10$ & 39,327,346\\
$12$ & 25,123,126,407,430 & $18$ & 29,41,326 & $18$ & 39,327,347\\
$12$ & 25,123,126,407,431 & $-12$ & 29,42,316,329 & $10$ & 40,327,346\\
$12$ & 25,123,126,407,432 & $3$ & 29,51,329,343 & $18$ & 40,327,347\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\noindent\textbf{Signed sheet polynomial, continued.}
Column numbers refer to \src{WindowBook} through the numbering
of Certificate~\ref{fc:cert:sheet}. The accompanying \texttt{windows.csv}
gives the true columns for each legal seven-symbol string in the
original orientation, before sliding or projection.
\begin{center}\small
\renewcommand{\arraystretch}{1.531}\setlength{\tabcolsep}{5pt}
\begin{tabular}{rl@{\qquad}rl@{\qquad}rl}
\toprule
$c$ & $I$ & $c$ & $I$ & $c$ & $I$\\\midrule
$4$ & 41,51,122,406,458 & $10$ & 71,86,365 & $10$ & 199,491\\
$8$ & 41,51,349 & $10$ & 71,363 & $10$ & 200,494\\
$8$ & 41,61,353,354 & $10$ & 72,86,368 & $10$ & 201,495\\
$12$ & 41,122,126,406,453 & $10$ & 72,366 & $10$ & 202,496\\
$4$ & 41,122,128,406,453 & $10$ & 73,86,371 & $10$ & 203,497\\
\addlinespace[3pt]
$4$ & 41,122,128,406,455 & $10$ & 73,369 & $4$ & 596,600,602,690\\
$4$ & 41,122,179,353,406 & $10$ & 87,89,374 & $4$ & 596,601,602,691\\
$6$ & 41,123,125,407,453 & $10$ & 90,92,377 & $4$ & 596,606,608,696\\
$6$ & 41,123,125,407,454 & $10$ & 93,95,380 & $4$ & 596,607,608,697\\
$12$ & 41,123,125,407,458 & $6$ & 120,134,408,410 & $4$ & 596,612,614,702\\
\addlinespace[3pt]
$12$ & 41,123,126,407,454 & $12$ & 120,147,408,412 & $4$ & 596,613,614,703\\
$12$ & 41,123,127,407,453 & $4$ & 120,158,408,414 & $4$ & 597,598,692,694\\
$12$ & 41,123,127,407,454 & $4$ & 120,170,408,414,462 & $4$ & 597,599,693,694\\
$4$ & 41,123,128,407,454 & $4$ & 120,171,408,414,461 & $4$ & 597,604,698,700\\
$4$ & 41,123,129,407,452 & $4$ & 120,181,408,465 & $4$ & 597,605,699,700\\
\addlinespace[3pt]
$4$ & 41,123,129,407,453 & $12$ & 121,130,409,410 & $4$ & 597,610,704,706\\
$4$ & 41,123,129,407,454 & $6$ & 121,131,409,410 & $4$ & 597,611,705,706\\
$4$ & 41,123,129,407,455 & $12$ & 121,136,409,411 & $12$ & 598,692,694\\
$4$ & 41,123,178,353,407 & $6$ & 121,137,409,411 & $4$ & 598,692,695\\
$10$ & 42,329,346 & $12$ & 121,143,409,412 & $12$ & 599,693,694\\
\addlinespace[3pt]
$2$ & 43,51,338 & $12$ & 121,151,409,413 & $4$ & 599,693,695\\
$10$ & 44,355 & $4$ & 121,155,409,414 & $12$ & 604,698,700\\
$1$ & 51,51,343,343 & $4$ & 121,162,409,415 & $4$ & 604,698,701\\
$2$ & 51,56,337 & $4$ & 121,170,409,415,462 & $12$ & 605,699,700\\
$4$ & 51,122,406,459 & $4$ & 121,171,409,415,463 & $4$ & 605,699,701\\
\addlinespace[3pt]
$4$ & 51,123,407,466 & $12$ & 121,173,409,411 & $12$ & 610,704,706\\
$8$ & 51,348 & $4$ & 121,181,409,464 & $4$ & 610,704,707\\
$8$ & 61,352,354 & $10$ & 186,480 & $12$ & 611,705,706\\
$10$ & 70,86,362 & $10$ & 187,481 & $4$ & 611,705,707\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{The 67 scan directions}\label{fc:app:directions}
In each row divide all 22 entries by the positive first entry
to obtain $(r,J_r)$ of Lemma~\ref{fc:lem:cone}. The first block
contains the match rate and eight directional quantities, the
second the six signed differences, and the third the seven
required counts. Positions are numbered from zero. Dots are zeros.
The seven unit vectors for unused counts are omitted.
\begin{center}\small
\setlength{\tabcolsep}{4.3pt}\renewcommand{\arraystretch}{1.281}
\begin{tabular}{r@{\quad}*{9}{r}@{\qquad}*{6}{r}@{\qquad}*{7}{r}}
\toprule
 &\multicolumn{9}{c}{Common and directional}&
 \multicolumn{6}{c}{Differences}&\multicolumn{7}{c}{Required counts}\\
\midrule
\textcolor{sea}{0} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{1} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{2} & 1 & 1 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{3} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{4} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{5} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{6} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{7} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{8} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{9} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{10} & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{11} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{12} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{13} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{14} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{15} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{16} & 2 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{17} & 2 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{18} & 2 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{19} & 2 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{20} & 2 & 1 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{21} & 2 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{22} & 2 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{23} & 2 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{24} & 2 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{25} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{26} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{27} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{28} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{29} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{30} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1\\
\textcolor{sea}{31} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{32} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\noindent\textbf{Scan directions, continued.}
The six signed differences are in the order of thresholds one
through six. The last entry is the excess after six. Each displayed
integer is a five-bit digit less sixteen in \src{CompactScanData},
with the first coordinate in the least significant digit.
\begin{center}\small
\setlength{\tabcolsep}{4.3pt}\renewcommand{\arraystretch}{1.334}
\begin{tabular}{r@{\quad}*{9}{r}@{\qquad}*{6}{r}@{\qquad}*{7}{r}}
\toprule
 &\multicolumn{9}{c}{Common and directional}&
 \multicolumn{6}{c}{Differences}&\multicolumn{7}{c}{Required counts}\\
\midrule
\textcolor{sea}{33} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{34} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{35} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{36} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1\\
\textcolor{sea}{37} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{38} & 1 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{39} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{40} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{41} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{42} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1\\
\textcolor{sea}{43} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{44} & 1 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{45} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{46} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{47} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{48} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & 2 & 1\\
\textcolor{sea}{49} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{50} & 1 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{51} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{52} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{53} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{54} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 2 & 1\\
\textcolor{sea}{55} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{56} & 1 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\addlinespace[3pt]
\textcolor{sea}{57} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{58} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{59} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 2 & 1 & \textcolor{gray}{$\cdot$}\\
\textcolor{sea}{60} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 3 & 1\\
\textcolor{sea}{61} & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1\\
\textcolor{sea}{62} & 1 & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1\\
\addlinespace[3pt]
\textcolor{sea}{63} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 2 & 1\\
\textcolor{sea}{64} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & \textcolor{gray}{$\cdot$} & 2 & 1\\
\textcolor{sea}{65} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 1 & 2 & 1\\
\textcolor{sea}{66} & 1 & 1 & 1 & 1 & 1 & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & $-1$ & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & \textcolor{gray}{$\cdot$} & 1 & 3 & 1\\
\bottomrule
\end{tabular}
\end{center}

\clearpage\endgroup
\endgroup
\bookmark[level=part,dest=chapter.7]{APX-completeness proofs and inapproximability}
\addtocontents{toc}{\protect\tocgroup{APX-completeness proofs and inapproximability}}
\chapter{APX-completeness on all four lattices}\label{ch:hard}
The previous four chapters give membership in APX. We now reverse the direction of the argument. Given a fold, we want to recover information about an instance whose decisions have been encoded in the chain. A certificate that a particular layout works in the yes case will account for only half of the proof.

Imagine being able to ask whether a candidate solution has value at least $v$. Several such questions at geometrically spaced values suffice to locate a good answer. Two difficulties arise. We are allowed to produce only one HP word, and we must return an actual solution of the original problem. The word will contain copies of all the questions at decreasing weights. An assignment tester applied to an encoding of the candidate protects the bits we will have to read back. The useful invariant is the number of local failures that a score deficit can buy.

\begin{center}
\small\renewcommand{\arraystretch}{1.23}
\begin{tabularx}{\linewidth}{@{}l X l@{}}
\toprule
Geometry & Information read from an arbitrary fold & Details\\\midrule
Square & A nearly filled strip selects disjoint triples. & \apxref{sq}{} \quad p.~\pageref{app:sq}\\
Triangular & Transit times under displaced disks test clauses. & \apxref{tri}{} \quad p.~\pageref{app:tri}\\
Simple cubic & Four neighbors of a return path share a schedule. & \apxref{cu}{} \quad p.~\pageref{app:cu}\\
FCC & Paired turns across two interfaces compare names. & \apxref{fcc}{} \quad p.~\pageref{app:fcc}\\
\bottomrule
\end{tabularx}
\end{center}

\section{A PTAS-reduction from any problem in APX}\label{sec:threshold}
We use binary encodings of NPO problems. Instances have a polynomial-time domain test, feasible witnesses have polynomially bounded length, and feasibility and a nonnegative integer value in binary are polynomial-time computable. Every instance has a feasible witness. An APX problem has a deterministic polynomial-time algorithm of some constant factor. A factor $\alpha\ge1$ means that every competing value is at most $\alpha$ times the returned value for maximization. For minimization the returned value must be at most $\alpha$ times every competing value. These inequalities include zero. For the folding target, a factor $1+\beta$ means $(1+\beta)S\ge\OPT$. In the convention of Chapter~\ref{sec:intro} this is the fraction $\rho=1/(1+\beta)$.

We use the scheme-preserving reduction of~\cite{ct,compendium}. For each rational $\alpha>1$ we produce one target instance and convert any feasible target solution to a feasible source solution. A target factor $1+\beta>1$ must imply a source factor $\alpha$. Both maps are deterministic and polynomial for fixed $\alpha$. The tolerance $\beta$ depends only on the problem and $\alpha$. We also give a computable strictly increasing bijection of the rational factors with computable inverse.

\subsection{Testing a candidate}
Fix a source algorithm with integer factor $A\ge2$ and let its solution have value $V$. If $\alpha\ge A$ or $V=0$, output the fixed word $\mathtt{PHPPHP}$. Its H letters are isolated and both ends are P, as required in the planar cases. The decoder ignores the fold and returns the source algorithm's solution. When $V=0$ the factor inequality guarantees optimality. In the remaining cases take $t$ least with $\alpha^t>A$. For $0\le i<t$ make a circuit testing feasibility together with
\[
 \text{value}\ge V\alpha^i\quad\text{for maximization},\qquad
 \text{value}\le V/\alpha^i\quad\text{for minimization}.
\]
A length field and padding allow witnesses of varying lengths. These tests use exact integer comparisons after clearing denominators. To obtain circuits, unroll the polynomially bounded machine computation, retaining the tape and head state at each time and padding halted computations. The number of gates and the time to list them are polynomial.

Exactly a prefix $0,\ldots,k$ of the tests is feasible. Index zero works by construction, and the unprinted test $t$ would fail by the factor bound. Any witness at $k$ has the required quality by failure at $k+1$. The reduction must work without finding $k$.

For example, take $A=2$, $V=100$ and $\alpha=5/4$ in a maximization problem. The four integer thresholds are
\[
             100,\qquad 125,\qquad 157,\qquad 196.
\]
If the optimum is 150, the last feasible index is 1. Recovering any witness of value at least 125 suffices. Requiring the decoder to meet all four thresholds would be impossible, and allowing it to choose just the easiest would give no improvement. The weights below protect the last feasible test even in the presence of the infeasible ones.

\subsection{A common loss estimate}
For a circuit we shall construct a finite system with a positive integer size $n$ and a number of \emph{misses} between zero and $n$. A solution need not have zero misses. Copies have disjoint names and misses add. Each satisfiable circuit has a zero-miss solution. From any solution with at most $\kappa n$ misses on such a circuit we can recover a witness, for a fixed rational $\kappa>0$. The decoder terminates on all inputs. We can always test its answer.

\begin{lemma}[Weighting]\label{lem:weights}
Suppose that for every fixed number $t$ of levels and all sufficiently large powers of two $r$ we can encode a union of such systems of total size $N\ge2^{2r}$ in one word. Suppose that whenever a solution with at most $yN$ misses exists, every fold of factor at most $1+\beta$ decodes to solutions with misses $d_i$ on levels of sizes $N_i$ satisfying
\begin{equation}\label{eq:modulus}
 d_i\ \le\ \tfrac14\kappa N_i+
       C_t N r^{60}(2^{-r}+y+\beta)^{1/16}.
\end{equation}
The bound need only hold when $2^{-r}+y+\beta\le1$. Assume effective constants and polynomial time at fixed $r,t$. Then the target is APX-hard.
\end{lemma}
\begin{proof}
Put $E_0=0$ and
\[
 E_{i+1}=16(E_i+64)\quad(0\le i<t),\qquad w_i=r^{-E_i}\quad(0\le i\le t).
\]
Write $n_i$ for the size of one system at level $i$. Choose
$Z=2^{2r}r^{E_t}\prod_{i<t}n_i$ and make $Zw_i/n_i$ disjoint copies at that level. The counts are integers. Thus $N_i=Zw_i$ and $Z\le N\le2Z$. With zero misses through $k$ and arbitrary solutions later, we may take $y=2w_{k+1}$, since each successive weight is at most half its predecessor. This also bounds the empty tail.

Choose $r$ so large that $2^{-r}\le w_t$ and $2 C_t 4^{1/16}r^{-4}<\kappa/2$. Take $\beta\le2^{-r}$. The second term of~\eqref{eq:modulus} divided by $N_k$ is at most
\[
  2 C_t 4^{1/16}r^{60+E_k-E_{k+1}/16}
   =2 C_t 4^{1/16}r^{-4}<\kappa/2 .
\]
The choice of exponent is the key point. Taking a sixteenth root of $w_{k+1}$ leaves $w_k r^{-64}$. Even after the factor $r^{60}$ the error is small compared with $w_k$. Here $4w_{k+1}\le1$. Hence $d_k<\kappa N_k$ and one copy at $k$ must decode successfully. Try every copy on every level, verify the witnesses and keep the best feasible solution together with the original baseline. This works for every fold meeting the guarantee. It always returns a feasible answer. The potentially enormous exponents and the number of factors in the product for $Z$ are constant for fixed $\alpha$.
\end{proof}

\diagram{levels}{Four threshold tests with two feasible levels. The encoder prints all four. The tail can be charged in full to level 1, even after the sixteenth-root loss. Symbolic widths are shown on a compressed scale. The decoder tries every copy.}

\paragraph{One accuracy map.} Write $\alpha-1$ for the source tolerance and $\beta$ for the target tolerance. At each source tolerance $2^{-j}$, $j\ge0$, choose a strictly increasing sequence of powers $r_j$ large enough for every test count needed at tolerances at least $2^{-j-1}$ and below $A-1$. This is a finite list. Associate target tolerance $2^{-r_j-1}$ to $2^{-j}$. Interpolate linearly on each dyadic interval and use $r_j$ on $[2^{-j-1},2^{-j}]$. On $[1,A-1]$ when nondegenerate interpolate to $2^{-r_0}$, using $r_0$. Continue from $A-1$ with slope one. These choices only shrink the allowed error where the reduction is needed. Adding one to both tolerances gives the asserted bijection. Locating the interval by enumeration works in either direction.

\section{From witnesses to clauses, matchings and triangles}\label{sec:source}
The triangular construction reads truth values. The square construction selects a matching. The spatial constructions assemble graph triangles. The following conversions let us use each geometry at its natural level. All losses here are constant factors.

\begin{lemma}\label{lem:source}
There are deterministic polynomial-time constructions of the following three systems from a verification circuit, with the recovery property of Section~\ref{sec:threshold} for a common $\kappa>0$.
\begin{enumerate}
\item A list of $f\ge1$ clauses, each on three distinct variables, with absolute occurrence bound $D$. Misses count failed clauses.
\item A balanced three-dimensional matching instance, with $q=6f$ elements per part and $m=21f$ triples. A matching of size $q-a$ has $a$ misses.
\item A simple tripartite graph of maximum degree at most $36$ with $g$ edges of each of the types $AB,BC,AC$. A packing of $g-j$ edge-disjoint triangles has $j$ misses.
\end{enumerate}
The respective sizes are $f,q,g$. There is also a fixed $\xi>0$ such that the distinction between zero misses and at least a $\xi$ fraction of misses is NP-hard for each family.
\end{lemma}

\begin{proof}
\prooflead{Protecting the witness}
A small fraction of wrong bits in a witness may invalidate it. To protect $\ell\ge1$ bits, take the least power $Q$ of two at least $8\ell$. Regard the bits as the coefficients of a polynomial $F$ over $\mathbb F_Q$ of degree below $\ell$. Evaluate it everywhere. Replace each value by all $Q$ binary inner products of its coordinate vector with binary vectors of dimension $\log_2 Q$. A field representation can be found by trial division on monic polynomials of logarithmic degree.

Distinct inner words have distance $Q/2$. With at most $Q^2/64$ bit errors, nearest inner decoding makes at most $Q/16$ symbol errors. Put $e=Q/8$ and solve
\[
  N(z)=E(z)y_z\quad(z\in\mathbb F_Q),\qquad
  \deg N<\ell+e,\quad E\text{ monic of degree }e
\]
for the decoded symbols $y_z$. A locator vanishing at all errors, padded to degree $e$, and $N=EF$ give a solution. In every solution $N-EF$ has more roots than its degree, so division recovers $F$. Check the coefficients and the original circuit. All operations take polynomial time.

Make a circuit accepting exactly the encodings of accepting witnesses, using decoding and re-encoding. Apply Dinur's assignment tester~\cite[Definition 2.2 and Corollary 9.3]{dinur}. Each accepting input extends to a satisfying assignment. For a satisfiable circuit the fraction of violated tests bounds below a fixed positive constant times the relative distance of the designated input from the accepting inputs. Thus a sufficiently small fraction of violations permits exact witness recovery. This use of proximity is what a decision gap alone would not supply.

\prooflead{Clauses with bounded occurrences}
Represent each auxiliary symbol by a constant number of bits with a surjective interpretation. Forbid every rejecting tuple of a test by a clause. Split long clauses with fresh private bits using
\[
 (a_1\lor a_2\lor z_1),\quad
 (\neg z_i\lor a_{i+2}\lor z_{i+1})\ (1\le i\le k-4),\quad
 (\neg z_{k-3}\lor a_{k-1}\lor a_k).
\]
All false literals propagate a contradiction. Otherwise let $z_i$ mean that the first $i+1$ literals are false. Pad short clauses by repetition, replace an empty false clause by two contradictory units and add a tautology per test. Start with a nonempty tester. A violated test forces one failed clause in its own list of bounded size.

Make one Boolean copy per occurrence, including repetitions. On the copies of each variable take a deterministic bounded-degree expander with edge expansion at least $h_0>0$~\cite[Lemma 2.1]{dinur}. Drop loops, keep multiplicity, and skip singletons. On each edge impose equality by two implications. Express each binary clause $a\lor b$ as the two clauses $a\lor b\lor z$, $a\lor b\lor\neg z$ with a private variable. All clauses now use three distinct variables. Each failed equality costs at least one failure. With $u$ failures, majority rounding changes at most $u/h_0$ occurrence bits by expansion of the minority sets. Each change threatens one original clause. Thus the violation fraction for the original tests is at most $C(1+1/h_0)u/f$, where $C$ bounds the final number of clauses per original test in aggregate. The occurrence bound $D$ is absolute. This proves the first assertion by taking the allowed fraction sufficiently small.

\prooflead{Matching}
For each literal position $i$ put $x_i,y_i$ in the first two parts and $z_i^+,z_i^-$ in the third. Cycle each variable's occurrences and denote the successor by $i'$. Include
\[
 (x_i,y_i,z_i^-),\qquad (x_i,y_{i'},z_i^+).
\]
Each clause gets three additional private first/second pairs. Its special pair can use any of the three tokens whose signs satisfy the corresponding literals. Each other pair can use any of the six tokens. This gives the stated sizes and maximum element degree six. Choose the first option throughout a true variable and the second throughout a false one. A satisfying assignment leaves the right free tokens to complete all clause pairs.

Conversely, if all $x_i$ of a variable are covered then a successor choice forces the next choice also to be a successor. Read this uniform bit, resolving incomplete variables arbitrarily. With $a$ misses at most $a$ variables are incomplete and at most $a$ special pairs uncovered. All other clauses avoiding incomplete variables are true. There are at most $(D+1)a$ failures.

\prooflead{Packing triangles}
Use a punctured triangular torus, following the approach of Holyer~\cite{holyer} and the gluing construction discussed in~\cite{exchange}. On pairs modulo 18 take steps $\pm(1,0),\pm(0,1),\pm(1,-1)$ and color by $i+2j\bmod 3$. All triangles are translates of the two faces
\[
 U=\{(0,0),(1,0),(0,1)\},\qquad V=\{(1,0),(0,1),(1,1)\},
\]
since the neighbors of a vertex induce a six-cycle. At each of $(0,0),(6,0),(12,0)$ take the translate of $2U$ and remove the three edges joining its side midpoints to one another. Each hole removes three $U$ faces and one $V$ face, leaving an induced six-cycle whose edges belong only to surviving $V$ faces. Each cycle has two edges of each color pair. The other edges each belong to one face of each kind. Across these latter edges the surviving faces are connected. Indeed a path on the torus with the three open disks removed may avoid vertices and cross edges transversely.

Make one torus per matching triple. Each of its holes represents the corresponding element in part order. Identify all copies of an element's boundary by translation, keeping each edge just once. Different holes of one torus have no edge between them. A triangle containing a nonboundary vertex must be in that vertex's torus since every edge between two boundary neighbors is already there. The shared boundaries alone contain no triangle. Hence each triangle has a unique torus. The degree is at most $6\cdot6$ and
\[
 g=(18^2-9)m+6q\le1896q .
\]
Indeed every torus loses three edges per color pair to deletions and contributes six per pair to the boundaries before identification. The $3q$ shared boundaries contribute two per pair each.

Choose all $V$ faces for selected triples, all $U$ faces otherwise. A perfect matching partitions the edges. Conversely an intact torus, with every internal edge covered, must choose one entire class by connectedness and the exactly-one condition on adjacent faces. If $j$ triangles are missing, at most $3j$ tori can be damaged. The intact $V$ tori give a matching. Every missed element touches a damaged torus or has an uncovered boundary. Thus $a\le9j+3j$. This gives a fixed loss factor and a common rational recovery radius $\kappa$ by successive composition.

Finally start instead with the fixed-alphabet, bounded-arity constraint gap in Dinur's PCP theorem~\cite[Theorem 1.2]{dinur}. Perfect satisfaction extends through all three conversions. The reverse estimates multiply unsatisfied fractions by only fixed factors, so a sufficiently small positive rational $\xi$ works for all three no cases. This last argument uses no witness correction.
\end{proof}

\section{Planar reductions using enclosed area}\label{sec:planar}
Both planar constructions use a closed curve made of subarcs of the walk and a small number of contacts. The unscored portion trapped inside needs a distinct site for each letter. The boundary length gives an upper bound on the possible area. We choose the lengths so close to equality that a large, approximately prescribed region must be reserved in every sufficiently good fold. Planarity serves a second purpose. After closing the backbone through the exterior, contacts drawn on either side cannot have interleaved endpoints. This restricts which parts of the word can have formed the boundary.

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\subsection{The square lattice reduction from three-dimensional matching}\label{sec:square}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
Write $v$ for the largest matching in a list of $m\ge q$ triples on three parts of size $q$. The square construction has an integer ceiling $U\le2\cdot10^{10}m$ and satisfies
\begin{equation}\label{eq:square}
 U-\OPT\le5400(q-v),\qquad
 q-|\text{decoded matching}|\le40000(U-S)+2\cdot10^8 .
\end{equation}
The offset on the right is paid once for the entire union.

\prooflead{Why a matching appears}
Each triple has a frame with three recesses, one for each element. Each element has just one movable token. The remaining objects are $m-q$ long covers. A cover occupies the usable part of a frame. An uncovered frame can receive three tokens. If all the objects are accommodated with no waste, the uncovered frames select a perfect matching.

The difficulty is preventing convenient exchanges, such as putting a short token into a wider recess. The recess for label $t$ has width $120+4t$ above two squares of radius $30+t$. A token of label $s$ has width $120+4s-4\lambda$ and end radius $13-s/2-\lambda$. Horizontal fit bounds $s-t$ from above. In a strip of height 100 the terminal squares of radius 44 confine the frame's center line between heights 44 and 56, up to small errors. Fitting the token vertically therefore bounds $t-s$ from above. Both errors are smaller than the spacing $100\lambda$. This works on either side of a frame. \apxref{sq}{.1} gives the exact tolerances. If $d$ pieces disappear and the strip has excess length $E$ over the combined frame lengths, at least $q-150d-3(E+1)$ disjoint triples can be read off.

\diagram{wells}{Two legal uses of the same frame. A token trades width for height as its label increases. The dividers prevent movement between wells. A cover spans both dividers. Label offsets and clearances are exaggerated.}

\prooflead{Deriving the strip}
The chain has 21 successive arms in two parity classes. All H sites are internal, and an H can score at most twice. Put $U$ equal to twice the number of minority H sites. Then $s=U-S$ counts missing contact incidences at these sites. In the plane the contact paths form a forest. At high score, most paths meeting one minority arm must pass through all ten minority arms. The two noncrossing orders together with the exterior joins force the paths to run straight across the arms in a common order. This is the source of the five-row groups used for the two boundaries and the moving inventory.

The ranks on different rows still have to agree. Four spacers encode the signed values $j,-j,j^2,-j^2$ for each block number $j$. A long interior walk enclosed by its neighbors forces the available perimeter to be large enough. Applying the inequalities to both signs forces the three block numbers $i,o,c$ to satisfy
\[
 4i=3o+c,\qquad 4i^2=3o^2+c^2.
\]
Thus $3(o-i)^2+(c-i)^2=0$. A retained group now encloses four nearly filled squares about one origin. Separation of the four occupied quadrants prevents a turn inside a retained piece. A much larger square forces two boundary paths to enclose a common strip.

If $s$ is large the empty matching already suffices. Otherwise the column and confinement arguments of \apxref{sq}{.2} and~\ref{route:sq.3} give $d\le224s+10^6$ and $E=4000$. The packing bound gives the right side of~\eqref{eq:square}. In the other direction choose the $v$ matching frames and any $q-v$ others. At most $3(q-v)$ tokens need the wrong label. Five parallel lanes visit the objects in word order, passing below later visits and above earlier visits. Length corrections on the approaches allow a wrong token to occupy its assigned rectangle while sacrificing at most 1800 contacts. All the paths, including the joins, are spelled on the original word in \apxref{sq}{.4}. This gives the left side of~\eqref{eq:square}. All spacings isolate the H letters. Even the long exterior tails have polynomial length.

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\subsection{The triangular lattice reduction from bounded-occurrence SAT}\label{sec:tri}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
For a formula with $f$ clauses, use $t$ disjoint levels and a fixed positive integer label period $p$. Let $f_i$ be the number of clauses on level $i$. The word has $h$ isolated H letters in $b$ alternating blocks and a ceiling $U=2h-b/2\le C_U f$. For an assignment with $u$ failures and a fold of score $S$, respectively, the two guarantees are
\begin{equation}\label{eq:tri}
 U-\OPT\le C_{\rm rel}u,\qquad
 u_i^{\rm dec}\le 200D(U-S)+6000D f_i/p .
\end{equation}
Here a single decoded assignment works for all $i$. Both constants on the construction side can depend on $t,p$. It is important that the last term scales with the size of its own level.

\prooflead{Why the ceiling has a half-block correction}
Retain both P ends. Each H is incident to two marks and each of the $h-b$ single P gaps contributes another doubly marked site. There are $h$ H runs and $2h$ marks. The triangular row of Lemma~\ref{lem:crown} gives
\[
 U=2h+h-2h+\tfrac12(2h-b)=2h-b/2 .
\]
The issue for decoding is what a small loss forces about the shapes of the H components.

Split every alternating block whenever a single P joins H sites of different contact components. For a component with $n$ vertices, $e$ edges and $a$ remaining pieces, put $d=2n-a/2-e$. The distinct exterior neighbors required by the backbone give $d\ge a/2-3$. In the remaining potentially tight cases all H vertices are on the outer face, giving $e\le2n-3$ for $n\ge2$, hence $d\ge3-a/2$. Equality requires exactly six pieces. If $J$ splits were made then $U-S=\sum d+J/2$. Positive losses are half-integral or larger. After discarding split components and positive losses, all but $22(U-S)$ blocks remain in whole groups of six. The shape analysis in \apxref{tri}{.2} gives cyclic sizes $(1,1,x,1,1,y)$ with $|x-y|\le1$. Distinct odd sizes greater than one can therefore mark pairs that must have equal labels.

\prooflead{A clause as a transit constraint}
The marked contacts attach disks to one side of a large nearly regular hexagon. A variable disk can move horizontally. Round its displacement to a bit once, for all its occurrences. A row threaded under these disks carries smaller test disks at specific times. Delay is elapsed time minus forward displacement, with a common choice of origin. It cannot decrease since each step advances by at most one.

In normalized units the three literal tests are centered at delay values $a=0,2,4$. When the literal is false, an entry delay at least $a-0.08$ forces exit delay above $a+0.08$. After each of the first two literals, 23 private tests advance this bound in steps of $0.08$ to $a+1.92$, the next entry bound. A row with three false literals would exceed $4.08$. Its prescribed length forbids that much delay. The chosen true literal permits the row to spend its time where the obstruction is absent. When none is true we can release one small disk, losing only its local contacts.

\diagram{delay}{Propagation of a lower bound on delay in a working clause row. Each rising segment represents 23 smaller tests. The third false literal crosses the forbidden bound. The drawing shows time constraints, not a physical trajectory.}

The perimeter estimates and the two openings in the large hexagon are proved in \apxref{tri}{.3}--\ref{route:tri.5}. The movable disks, delay tests and exact simultaneous routes are given in \apxref{tri}{.6}--\ref{route:tri.8}. The remaining issue is that a repeated label might find another partner. On each level contract successive periods of the local labels on the two noncrossing pages. The simple graph of interacting periods is planar. On a fixed page, two distinct residues connecting the same two periods would interleave. Thus only $O(f_i/p)$ disks at that level can be lost to such substitutions. The longer boundary lists are protected by synchronization strings~\cite{sync}. A damaged variable is charged only to its occurrences. This gives~\eqref{eq:tri} with the displayed constants in \apxref{tri}{.9}.

\section{Spatial reductions using coded comparisons}\label{sec:code}
The graph of Lemma~\ref{lem:source} has $g$ edges of each type and degree at most $\Delta=36$. A strand for each edge carries the names of its endpoints. Each name is a sequence of $P$ packets of $w$ bits. At each bit use six possible events. The two outer edges provide events and the central edge requires them according to
\begin{equation}\label{eq:slots}
\begin{array}{c|l}
 AB&A_a,\ B_b\\
 BC&B_{1-b'},\ C_c\\
 AC&A_{a'},\ B_0,\ B_1,\ C_{c'} .
\end{array}
\end{equation}
The first two rows partition the third precisely when $a=a'$, $b=b'$ and $c=c'$. In particular the complement in the middle column enforces equality. We will force the same partners to take part throughout a packet. A single comparison is then enough, provided equality identifies the name and the absolute packet number. A fixed-length packet clearly cannot do this for arbitrary names everywhere.

\begin{lemma}[Local identification]\label{lem:local}
Let $r$ be a sufficiently large power of two, $w=r^4$, and let $B$ be bounded by a fixed polynomial in $r$. Suppose each endpoint packet has a lattice site as reference, at most two references use a site, and the references of any $l$ consecutive packets in a stream have diameter at most $Bl$ in maximum norm. For $B\ge1$ there is a deterministic code with $P\ge2^{2r}$, polynomial in $g$ for fixed $r$, with the following property for every such placement. One may flag at most $648\Delta\,2^{-r}gP$ endpoint packets, after which equal unflagged packets at distance at most $B$ have the same original vertex and absolute index.
\end{lemma}
\begin{proof}
Use the binary-exponent construction of Guruswami, Umans and Vadhan~\cite{guv}. We include the estimates since locality must hold simultaneously over all comparisons made by the fold.

\prooflead{One expansion} Treat a $u$-bit input as the coefficients of $f$ of degree less than $u$ over $\mathbb F_q$. For an irreducible $E$ of degree $u$ send one symbol for each port $y\in\mathbb F_q$,
\[
 \Gamma(f,y)=(y,f_0(y),\ldots,f_{k-1}(y)),\qquad f_j=f^{2^j}\bmod E .
\]
On $a\le2^k$ distinct inputs at least $a(q-k(u-1))$ output symbols are distinct. Otherwise interpolate a nonzero polynomial in $Y,Z_0,\ldots,Z_{k-1}$ vanishing on all outputs, using the first $a$ squarefree monomials in the $Z$'s in binary mask order, with coefficient polynomials in $Y$ of degree below $q-k(u-1)$. There are more unknowns than equations. On each input, substituting $Z_j=f_j(Y)$ gives degree below $q$ and vanishing everywhere, hence the zero polynomial. Divide the coefficients by their greatest common power of $E$ and reduce modulo $E$. Now put $Z_j=Z^{2^j}$. The result is nonzero because distinct masks give distinct powers. It has degree at most $a-1$ and $a$ distinct roots in the extension field, a contradiction. Consequently at most $2ak(u-1)$ positions collide with another input-port pair, by charging a multiplicity $l\ge2$ to $2(l-1)$.

\prooflead{Recursive addresses}
Put $u_0=r^4$, $u_i=u_{i-1}^2$. Choose the least $H\ge1$ for which $u_H$ bits suffice to label the nonisolated vertices. At level $i>0$ put
\[
 r_i=u_i^{1/8},\qquad q_i=2^{2r_i},\qquad k_i=20r_i .
\]
Here $r_1=r$, $r_{i+1}=r_i^2$. Expand a level-$i$ symbol using $u_i,q_i,k_i$. Each child occupies $2r_i(20r_i+1)\le u_{i-1}$ bits with injective padding. The fractional loss of distinct symbols is at most $20r_i^9/2^{2r_i}\le2^{-r_i}$. Output the leaves in port order. Each node covers $L_i=\prod_{j=1}^i q_j\le2^{3r_i}$ consecutive packets, with $L_0=1$ and $P=L_H$. Except at fixed base sizes $u_H=O(\log^2(g+2))$, so $P$ is polynomial.

The field sizes and extension degrees permit successive quadratic extensions. In characteristic two find a trace-one element $c$ by scanning a binary basis. The trace polynomial over a field of size $2^j$ is $\sum_{i<j}X^{2^i}$, nonzero of degree below the field size. Thus the binary linear trace is onto. The polynomial $X^2+X+c$ has no root. At the last extension the new generator lies outside the index-two subfield, hence outside every proper intermediate field since the degree is a power of two. Its minimal polynomial gives $E$ by linear algebra. Tower arithmetic takes polynomial time in bit dimension by the constant branching and logarithmic depth of multiplication.

\prooflead{Deleting collisions after placement}
Represent a node by its first descendant's reference. Put $S_0=B$ and $S_i=2^{5r_i}$ for $i>0$. Descend from the roots maintaining that equal unflagged symbols within $4S_i$ have identical vertex and port address. Flagging removes a whole subtree. For each cube of side $S_i$ in a half-open tiling, list the unflagged parents there and in its 26 neighbors. The list has at most $2(3S_i)^3\le2^{k_i}$ entries. By its diameter and the induction hypothesis, each distinct symbol occurs at most $\Delta$ times. Apply the preceding expansion bound to the distinct symbols, flagging all copies of children in collisions of different symbol-port pairs. Use the same initial parent set for every list.

Equal surviving children within $4S_{i-1}$ have parents within
$4S_{i-1}+2BL_i\le S_i$ for sufficiently large $r$. They occur together on a list. Hence their parent symbols and their ports agree. This proves the induction, and the address at a leaf specifies its absolute index.

Each parent occurs on 27 lists. Counting descendants, the loss at this step is at most $54\Delta\,2^{-r_i}$ times the total $6gP$ endpoint packets. Sum using $\sum_i2^{-r_i}\le2\cdot2^{-r}$. Only occupied cubes and their neighbors need be considered.
\end{proof}

\prooflead{From packets to a packing}
At a fixed absolute index, every group passing the three comparisons on unflagged packets represents a graph triangle. When no packet is used twice, the triangles are edge-disjoint. Taking the largest packing over the $P$ indices loses at most the average number of missing groups. This is why one needs an absolute index as well as a name. A comparison at the wrong time could otherwise use the same graph edge twice.

\section{The simple cubic reduction using four leaves}\label{sec:cu}
Take $K=4+6w$, $m=KP$ and let $h$ count H letters. The score shortfall counted at H sites is $d=4h-2S$. Every H has two backbone neighbors, so $d\ge0$. A packing missing $j$ triangles gives a fold, and any fold gives a packing missing a fraction $\theta$, with
\begin{equation}\label{eq:cubic}
 \begin{aligned}
 4h-2\OPT &\le C(m\sqrt g+jm+g),\\
 \theta &\le C K^6(d+g)/(gP)+648\Delta\,2^{-r}.
 \end{aligned}
\end{equation}
Here and below $C$ can increase by an absolute factor between formulas.

\prooflead{Encoding the events}
A strand has triple runs HHH separated by varying numbers of dimers HH, with exactly three P letters between successive H runs. A packet lists the dimer counts $0,0,2,0$ followed by $6w$ twos. An $AB$ or $BC$ strand changes an active two to four according to~\eqref{eq:slots}. An $AC$ strand cuts the list at its required events. Between cuts it traverses the interval forward, backward and forward, using a one at each reversal. This defines the word before any triangles have been selected.

In a realizing fold each triangle occupies five lanes in a cross. The return path runs in the center. The two forward passes use two leaves and the $AB,BC$ strands use the others. At an event the active outer path changes leaves through the center and the two ends of the return path reverse on opposite faces of the switch. The explicit turns and the three additional idle lanes per tile are in \apxref{cu}{.2}--\ref{route:cu.3}. A nearly square patch of tiles has $O(\sqrt g)$ boundary. The missing triangles, boundary and caps give the three terms of the first line of~\eqref{eq:cubic}.

\prooflead{Why the cross is forced}
Away from endpoints and H sites with positive shortfall, any square corner of three H sites has its fourth site H. Otherwise that site would have to be a backbone P of two H sites, impossible with the chosen spacings. Interchanging perpendicular steps shows that the local H components are boxes. The exposed directions at the ends of runs restrict them to slabs of thickness two or three. The three P steps out of a face are forced straight. \apxref{cu}{.4} then classifies the possible dimer traversals and excludes false crossings at the intended reversals.

Color a triple by the checkerboard color of its two terminals. Choose the coloring so that return triples are white and the two forward passes and data triples black. A white return triple can neighbor at most four black triples transversely. Every black triple in a clean region neighbors a return triple, by following a forward pass to its reflection or a data path to its next event. Globally there are exactly $g(m+1)$ return triples and $4g(m+1)$ black triples. Thus every excess incidence at a black triple can be charged to an uncovered triple. This converts local coverage into uniqueness without assuming that all crosses have the intended orientation.

Outside the resulting exceptional neighborhoods each return keeps its four leaves. The same two data paths persist throughout the packet. The consecutive zero gates and the asymmetric following gates fix the phase and direction. Thus~\eqref{eq:slots} holds bit by bit. A packet cannot be reused since its initial leaf belongs to a unique center. The two successive neighborhoods of radius $O(K)$ in \apxref{cu}{.5}--\ref{route:cu.7} discard at most $CK^6(d+g)$ center packets. The remaining comparisons have $B=2000K$ in Lemma~\ref{lem:local}. Deleting flagged packets and averaging proves~\eqref{eq:cubic}.

\diagram{lanes}{Two physical realizations of the same comparison. In the cubic cross, the return occupies the central site. In FCC a donor lends two of its three positions to the center for two short excursions. Colors identify strands at one cross section.}

If $g\ge2^{2r}$, $j/g\le y$ and the fold has factor $1+\beta$, then $d\le4h-2\OPT+4h\beta$. Using $h=O(gm)$, $P\ge 2^{2r}$ and $K=O(r^4)$ gives
\begin{equation}\label{eq:cuweighted}
 \theta\le C r^{28}(2^{-r}+y+\beta).
\end{equation}
The exponent comes from the two volume estimates and the length of one packet.

\section{The FCC reduction using turns at an interface}\label{sec:fcc}
A cubic slab argument based on checkerboard colors cannot apply to FCC, which contains triangles. Instead consider the interface of the H set with its complement. Vacant sites and P sites have the same color in this accounting. A mark distinguishes each HP bond of the backbone.

\subsection{An incidence identity}
Let $h$ count H sites, $a$ the H runs, $m$ the marks, and $b$ the sites incident to two marks. Set
\[
 U=5h+a-\tfrac32m+\tfrac34 b .
\]
Use the local losses $d_v$ of Lemma~\ref{lem:crown}, with \emph{all} marks retained, even at the ends of the chain. If $\delta$ counts black--white edges, the identity reads
\begin{equation}\label{eq:inc}
 S=6h-\delta/2-(h-a),\qquad
 \sum_v d_v=2\delta-6m+3b=4(U-S).
\end{equation}
This identity controls arbitrary folds, including those with unused sites touching H.

\subsection{What the marks convey}
For one packet set
\[
 q=216w,\quad b_0=5000+10q,\quad w_i=b_0+i\ (0\le i<q),
 \quad M=2(b_0+q),\quad F=10^8 q M,\quad n_0=qP .
\]
Read subscripts cyclically. A forward visit of type $i$ is
\[
 (\PP\HH)^{w_{i-1}}\,\HH\,(\HH\PP)^{w_i}.
\]
Its middle H is the middle of HHH. Consecutive visits make a PP bond. Its two alternating pieces have lengths $2w_{i-1}$ and $2w_i$ in letters. Their unordered pair identifies the type even if the visit is reversed. The edge strands use the even types. Idle strands use the odd types.

In regions of zero incidence loss the possible interfaces are severely restricted. A mixed tetrahedron cannot have two sites of each color in a good neighborhood. The remaining mixed configurations give boundary sites with one, three or five opposite neighbors. A bend propagates in a straight row. In a neighborhood where these rows have common axes, long alternating pieces between HHH and PP cannot cross a bend. Counting disjoint initial portions of the pieces limits the number of rows that can contain middle H sites. Between successive such rows there are just enough sites on the two faces for the shortest possible traversals, up to a controlled exceptional set.

Precisely, put $d=4(U-S)+s_0$, where $s_0=O(gM)$ exceptional letters cover the visits at strand ends. For integers $R\ge10^{12}F$, $T\ge100R$, the number of exceptional middles is at most
\begin{equation}\label{eq:middle}
 C\big(M^4 h/R+R^4 h/T+T^3d\big).
\end{equation}
At each remaining middle one can use signed coordinates $s=x+y,t=x-y,z$. The rows run along $t$. If the middle occurs at height $z_i$, the two alternating lengths are exactly $2(z_i-z_{i-1})$ and $2(z_{i+1}-z_i)$. The distinction of the lengths makes both faces compulsory. \apxref{fcc}{.1}--\ref{route:fcc.3} prove these assertions. The three losses in~\eqref{eq:middle} allow for excess length, poorly aligned neighborhoods and proximity to a defective site.

Adjacent slabs can be offset. It is necessary to show that a reversal did not instead pass into a different slab. The normal joins and the designated arms on which reversals are permitted fix the relative order, including the offset case. The exact stack and this converse are in \apxref{fcc}{.4}--\ref{route:fcc.5}.

\subsection{From seven positions to three graph edges}
In the realized section the outer strands occupy three positions each and the central strand one. A donor closes a pair of positions at the cut where a borrower opens a pair. At the next sections the borrower makes two short excursions. An excursion of one unit occupies three consecutive positions because the return must touch a different pass at each end. Collapsing such triples and following the order of the remaining paths through the cuts proves that the longer excursions are contiguous too. The order of whole blocks persists. This argument in \apxref{fcc}{.6} controls a neighborhood of one packet and needs no prescribed outer boundary.

An $AC$ packet must borrow at one $A$ and one $C$ test of every bit. Its two persistent neighbors must therefore be an $AB$ and a $BC$ packet. Together they can donate exactly four times, precisely the demand. They must give all four donations to this center, proving~\eqref{eq:slots} and ruling out sharing with any other such center.

For an explicit decoder start at the $A$ and $C$ borrowing turns of the first bit. The marked step from H to P gives the outward direction, and the PP step the axial direction. In signed coordinates they are $(1,1,0)$ and $(1,-1,0)$. For a borrowing pair at $(s,z)$ with axial coordinates $t,t+2$, look for donor closing pairs at
\[
 \begin{array}{ll}
 (s+2,z) &\text{with the same two axial coordinates},\\
 (s+1,z\pm1) &\text{with coordinates }t+1\text{ and either }t-1\text{ or }t+3.
 \end{array}
\]
These are the P coordinates. In a clean neighborhood only one opposing marker row is possible. The gap between through paths contains one pair in the aligned case. In the offset case the middle position identifies the opposing turn. Skip ambiguous or impossible lookups and require the three absolute indices to agree and the graph edges to make a triangle.

Discard for analysis references within $2F$ of an exception in~\eqref{eq:middle} or an original bad site or seed. Each exception costs at most $(4F+1)^3$ center references. On the remaining neighborhoods the preceding arguments apply. For Lemma~\ref{lem:local} use the first visited middle as reference for both endpoints and take $B=2F$. A packet contains at most $3q/2$ visits of length at most $2M+1$ with no internal spacers. Thus the diameter requirement holds. After deletion of the coding flags the good candidates are mutually edge-disjoint at each index. The decoder can simply delete every candidate sharing an edge there. Each spurious candidate spoils at most three good ones. Taking the largest packing over all indices gives a missing fraction
\begin{equation}\label{eq:decodeFCC}
 \theta\le C\left[\frac{F^3}{gP}
   \left(\frac{M^4 h}R+\frac{R^4 h}T+T^3d\right)+2^{-r}\right].
\end{equation}
The decoder uses neither $R$ nor $T$.

\subsection{Balancing the two scales}
A packing missing $j$ triangles can be realized in a rectangular patch of seven-lane groups. Including the idle paths and connecting the ends in the given word order, \apxref{fcc}{.7} proves
\[
 4(U-\OPT)\le C\big((j+\sqrt g)n_0 M+gM\big),
 \qquad h=O(gn_0 M).
\]
A fold of factor $1+\beta$ has $\OPT-S\le6h\beta$. Using $g,P\ge2^{2r}$, $j/g\le y$, $F=O(r^8)$, $q,M=O(r^4)$ in~\eqref{eq:decodeFCC} yields
\begin{equation}\label{eq:balance}
 \theta\le C r^{60}\big(R^{-1}+R^4/T+T^3 x\big),
 \qquad x=2^{-r}+y+\beta .
\end{equation}
For example $F^3 M^4 qM=O(r^{48})$. For $0<x\le1$ choose $R=\lceil x^{-1/16}\rceil$ and $T=R^5$. When admissible the three terms are bounded by $x^{1/16},x^{1/16},2^{15}x^{1/16}$, respectively. If $R<10^{12}F$ or $R^4<100$, then $x^{1/16}$ is at least a positive constant times $r^{-8}$. The trivial bound $\theta\le1$ suffices in that case. Thus for the same input and decoder, in all cases,
\begin{equation}\label{eq:fccweighted}
 \theta\le C r^{60}x^{1/16}.
\end{equation}
This is the origin of the exponent in Lemma~\ref{lem:weights}. The choice of analysis scales may depend on the unknown last feasible threshold.

\section{Proofs of APX-completeness and the fixed gaps}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For each level of Section~\ref{sec:threshold} use Lemma~\ref{lem:source}. Disjoint names ensure that any decoded assignment, matching or edge packing restricts to the original copies. In particular triangles cannot mix components. The geometric construction acts on the entire union once. We never add scores of separately folded words.

On the square lattice the total size is $N=q$, with $m=7q/2$. If a matching misses at most $yq$ triples, then by~\eqref{eq:square} the total decoded misses are at most
\[
 40000\big(5400yq+2\cdot10^{10}m\beta\big)+2\cdot10^8 .
\]
Divide by $N$ and use $N\ge2^{2r}$. On the triangular lattice take $N=f$ and fix $p\ge24000D/\kappa$ before choosing $r$. By~\eqref{eq:tri},
\[
 u_i^{\rm dec}\le 200D(C_{\rm rel}y+C_U\beta)f+\kappa f_i/4 .
\]
Thus both planar estimates imply~\eqref{eq:modulus} since $x\le x^{1/16}$ for $0\le x\le1$. On the spatial lattices $N=g$ and the total missed fraction is bounded by~\eqref{eq:cuweighted} or~\eqref{eq:fccweighted}. One may charge all these misses to any one level. Lemma~\ref{lem:weights} proves hardness, and Proposition~\ref{prop:approx} proves membership.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Use the gap of Lemma~\ref{lem:source} at one level. Disjoint repetition preserves the fraction $\xi$. On the square lattice repeat until $2\cdot10^8\le\xi q/2$. A yes instance attains $U$. In a no instance~\eqref{eq:square} gives $U-S\ge\xi q/80000$. Since $U=O(q)$ this is a fixed relative gap. On the triangular lattice take $p\ge12000D/\xi$. A yes instance again attains $U$, while~\eqref{eq:tri} implies $U-S\ge\xi f/(400D)$ in a no instance.

For the spatial cases use a sufficiently large fixed power $r$ of two and repeat until $g\ge2^{2r}$. Put $U=2h$ in the cubic case and use the ceiling in~\eqref{eq:inc} in FCC. In both constructions $U$ is bounded above and below by positive constants times $h$. In FCC this follows from $m\le2h$ and $b\le m$. Also $h\ge gm$ in the cubic notation and $h\ge g n_0 M$ in FCC, since even the $7g$ idle strands each have $n_0/2$ visits of at least $M/2$ H letters.

In a yes instance the realization estimates give $(U-\OPT)/h\le C 2^{-r}$. In any fold put $z=(U-S)/h$. Substituting $d=2hz$ into~\eqref{eq:cubic}, or $d=4hz+O(gM)$ into~\eqref{eq:decodeFCC} and balancing as before, gives the common bound
\[
 \theta\le C r^{60}(2^{-r}+z)^{1/16}
\]
for $2^{-r}+z\le1$. This estimate uses only the observed score. Take $\lambda=2^{-r/2}$. Choose $r$ so large that $C2^{-r}\le\lambda$ and $Cr^{60}(2^{-r}+2\lambda)^{1/16}<\xi$. Then $B=U-\lambda h$ is positive. In a yes instance $\OPT\ge B$. In a no instance every fold has $S<U-2\lambda h=B-\lambda h$. Since $B=O(h)$ this gives a constant relative gap. All thresholds are rational and may be compared by clearing denominators.
\end{proof}

\subsection{What distinguishes the four constructions}
On the two planar lattices the key resource is the space available to a long polar subwalk. The square lattice permits a label to be read from two dimensions of a recess. On the triangular lattice a single displacement can be read many times through a timing constraint. The noncrossing order limits the damage from a wrong pairing. In space an analogous role is played by finite capacity. Four leaves per return, or four donations per bit, force a partner to stay through a comparison. The local code then limits the damage from changing partners between comparisons.

A difference remains at the optimum itself. The planar yes constructions attain their stated ceilings. The spatial constructions pay for a finite boundary, whose contribution is negligible after repetition. A gap exactly at a comparably simple sharp ceiling in space would require additional control of this boundary.

\clearpage
\chapter{Explicit inapproximability thresholds}\label{sec:numbers}
\begin{corollary}[Numerical gaps]\label{cor:numbers}
Theorem~\ref{thm:gap} holds with the following parameters and a strict bound in the no case, $\OPT<(1-\eta)B$. Unless $\mathrm P=\mathrm{NP}$, no polynomial-time algorithm always returns a fold scoring at least $(1-\eta)\OPT$ on the indicated lattice.
\end{corollary}
\begin{center}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrl@{}}
\toprule
Lattice & Yes threshold $B$ & Gap $\eta$ & Ceiling $U$ used here\\\midrule
Square & $U$ & $2\cdot10^{-12}$ & Twice the minority-parity H count\\
Triangular & $U$ & $10^{-11}$ & $2h-b/2$ of Section~\ref{sec:tri}\\
Simple cubic & $U-2\cdot10^{-22}h$ & $10^{-22}$ & $2h$\\
FCC & $U-6\cdot10^{-87}h$ & $10^{-87}$ & $5h+a-3m/2+3b/4$ of Section~\ref{sec:fcc}\\\bottomrule
\end{tabular*}
\end{center}
Here $h$ counts H letters. On the triangular lattice $b$ counts alternating blocks. In FCC $a$ counts H runs, $m$ counts HP bonds and $b$ counts sites incident to two such bonds. These bounds quantify one reduction. They leave open the best approximation ratios. We specialize the constructions to one decision threshold. The parameter changes in this chapter apply only to this corollary.

\paragraph{Proof guide.}
Start with Section~\ref{num:source} in all four cases. For the square lattice continue to Section~\ref{num:square} and for the triangular lattice to Sections~\ref{num:tritime}--\ref{num:triwall}. The planar yes instances attain $U$ and the no instances force a deficit greater than $\eta U$. Both spatial proofs also use the code in Section~\ref{num:code}, followed by Section~\ref{num:cubic} for simple cubic and Sections~\ref{num:fcc}--\ref{num:axial} for FCC. There a yes instance may lose $\lambda h$ to the boundary, but every fold of a no instance must lose more than $2\lambda h$.

We keep binary implications for the triangular construction. The other three constructions put consistency directly into a matching. In space, a smaller graph and shorter code packets reduce the number of H letters needed per comparison. In FCC we also count errors on a whole clean interval at once.

\section{A numerical source gap with perfect completeness}\label{num:source}
Start afresh at a single level. H{\aa}stad's theorem~\cite[Theorem 6.5]{hastad} with $\epsilon=1/200$ gives hardness of distinguishing satisfiable three-literal formulas from those for which every assignment misses at least $3/25$ of the clauses. Repeat each clause $2^{20}$ times and let $s$ be the resulting number. For a variable with $d>0$ occurrences make $n^2$ copies, $n=\lceil\sqrt d\rceil$, one per occurrence with the rest unused in these clauses. We have $n^2\le(1025/1024)^2d$.

Use the degree-eight expander of~\cite[Construction 8.1 and Theorem 8.2]{hlw}. On pairs modulo $n$ its four outgoing maps add $2y$ or $2y+1$ to $x$, or $2x$ or $2x+1$ to $y$. Keep a single binary clause $x_i\Rightarrow x_j$ per nonloop arc, retaining multiplicity. Each copy occurs at most nine times. Write $v$ for the number of copies and $f$ for the total number of clauses. The two horizontal maps together have $2n$ loops. Indeed $2y=0,-1$ have two solutions in total for either parity of $n$. Count vertical loops similarly. Since $n\ge1024$,
\[
 3s\le v\le3(1025/1024)^2s,\qquad s+(4-4/1024)v\le f\le s+4v .
\]
Thus $12s<f<13.1s$ and $4v\le f$. The sum of the directed adjacency matrix and its transpose has second eigenvalue at most $5\sqrt2$. For a minority set of size $a$, apply the Laplacian to its centered indicator. At least $(8-5\sqrt2)a(1-a/n^2)$ arcs cross the cut in either direction combined. Exactly half go out, by balance. Thus for $a>0$ the number of failed implications is at least $(8-5\sqrt2)a/4>23a/100>2a/9$, whichever bit is in the minority. Rounding to majority spoils at most $a$ original occurrences. Each failed implication costs a clause of its own. Consequently $u$ failed clauses before rounding give at most $9u/2$ original failures. Hence in the no case
\[
 u/f\ge (3/25)(2/9)/13.1>1/500 .
\]
Every yes instance remains satisfiable. Take $s\ge2^{45}$ and meet later size requirements by disjoint repetition.

\prooflead{Direct matching for the other three lattices}
Keep the grids but replace all the implications by shared tokens. Include loops. There is one third-part token per directed arc, with parallel arcs distinct. At each copy make a cycle with four positions for the four maps, and one more if it carries an original occurrence. At position $i$ give $x_i$ the two choices $y_i$ (true) and $y_{i+1}$ (false), cyclically. At a map position use the outgoing token for true and the incoming token for false. Both are well defined since each map is a permutation. At an occurrence use the literal tokens of Lemma~\ref{lem:source}.

For each original clause give the special pair the three satisfying tokens. Give a second pair both tokens at positions 1 and 2 and a third both tokens at 2 and 3. Uniform bits for each original variable consume every arc token once, including loops. Use a true literal at the special pair and the free tokens of the other positions in order at the remaining pairs. This proves completeness. Maximum degree is four, and the part size and triple count are
\[
 q=4v+6s,\qquad m=8v+17s .
\]

With $a$ misses, a cycle with all its first-part positions covered is uniform. Else round to the majority among its occupied map positions, breaking ties arbitrarily. For $d$ uncovered positions at most $2d$ map positions are missing or disagree. Indeed for $d=1$ three occupied map positions have at most one dissent, or four have at most two. For $d\ge2$ there are only four. Each true-to-false arc needs such a fault since both ends would use its token. A fault pays for at most one arc, the one prescribed by the rounded bit. At most $a$ clauses fail before rounding to the original variables. Each needs an uncovered special pair or an incomplete cycle, disjoint first-part costs since a copy carries at most one occurrence. The cut bound gives at most $200a/23$ minority copies. Hence
\[
 3s/25\le a+200a/23,\qquad a>s/81 .
\]

\prooflead{A smaller torus for space}
Use the torus construction of Lemma~\ref{lem:source} with coordinates modulo six, holes at $00,22,44$, writing $ij$ for $(i,j)$. The rim at zero is $00,10,20,11,02,01$ in order, with the three midpoint edges removed. Direct subtraction shows the three rims are disjoint with no edges between them. Thus the same identification by part gives every triangle a unique torus. Degree is at most 24. Each torus contributes 27 internal edges per color pair. Each of the $3q$ shared rims adds two per pair. So
\[
 g=27m+6q<1219s .
\]
Index the two face classes by $U_{ij}$ with corners $ij,(i+1,j),(i,j+1)$ and $V_{ij}$ with the two plus signs replaced by minus signs. All $V$ survive except $11,33,55$. The surviving $U$ indices in order are
\[
\begin{array}{*{9}{c}}
02&03&04&05&11&12&13&14&15\\
20&21&24&25&30&31&33&34&35\\
40&41&42&43&50&51&52&53&55
\end{array}
\]
Across its three internal edges $U_{ij}$ meets $V$ at indices $(i+1,j),(i,j+1),(i+1,j+1)$ in that order. The six rim edges at zero meet the $V$ faces indexed by $01,02,10,12,20,21$, one each. The other rims are translates. As before, all $V$ faces on selected tori and all $U$ elsewhere give a partition from a perfect matching.

For the converse select a torus when it covers at least four edges on \emph{each} rim. This gives a matching since two sets of four intersect. On an unselected torus with $p$ packed rim edges and $e$ uncovered internal edges we claim $p\le3e$. Give a $V$ face value one if packed and a $U$ face value one if unpacked, zero otherwise. Then $x_U-x_V$ on each internal edge is the indicator of noncoverage.

Here is a certificate. Translate three uncovered edges on a common rim to the first rim and record their $V$ indices. The symmetries swapping coordinates and sending $(x,y)$ to $(2-x-y,y)$ preserve the holes and induce the swap and $(i,j)\mapsto(3-i-j,j)$ on $V$. The following representatives have orbit sizes $6,6,6,2$, accounting for all 20 choices.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Missing & \multicolumn{3}{c}{Edge weights in the three rows of the $U$ list}\\\midrule
\ttfamily 010210 & \ttfamily 576666546666564749 & \ttfamily 655657665664667666 & \ttfamily 658385856393957655\\
\ttfamily 010220 & \ttfamily 576666666676665645 & \ttfamily 756557596664666767 & \ttfamily 667375764593957655\\
\ttfamily 011012 & \ttfamily 947566645976665649 & \ttfamily 666757665666667666 & \ttfamily 657575756485657555\\
\ttfamily 011220 & \ttfamily 857566665976665645 & \ttfamily 666757586666666767 & \ttfamily 667575664585667555\\
\bottomrule
\end{tabular}
\end{center}
For each $U$ read two digits $a,b$ as the three weights $a-6,b-6,12-a-b$. Each is at most three and the sum is zero. Adding at each $V$ in the specified incidence order gives $-1$ at every rim face other than the three designated faces, and zero off the rims. The three exceptions have $x_V=0$. Thus summing the weighted differences gives $p\le3e$. Negative weights cause no problem since each difference is nonnegative.

Each missed element has six rim edges covered only by unselected tori or left uncovered. With $I,B'$ the total uncovered internal and rim edges, $I+B'=3j$ for packing deficit $j$. Thus
\[
 6a\le3I+B'\le9j,\qquad j/g>6\cdot10^{-6}.
\]

\section{Short guards in the square lattice reduction}\label{num:square}
In \apxref{sq}{.2} use $t=40m-15q=260v+590s<1372s$ mobile groups, spacing 3 and $M=3(39+33t)$ ranks. Take spacing $s$ on both rails, so $A=171s$. Put $G=2\lceil5M/2\rceil$ and $N=G+M$. Then $135630s\le M\le135945s$ and
\[
 U=2(10G+4A+2M)<14200000s.
\]
Use these values throughout, including in the scales, exterior joins and tails. The drawing of \apxref{sq}{.4} still attains $U$ for a perfect matching. The guards extend straight, the two rails use identical spacings at least three, and the ordinary steps cost at most $Nd$ per row.

Suppose $\Delta=U-S\le2\cdot10^{-12}U$. Then $672\Delta<s$. Write $T=2A+M$. We first show that the full columns bracket every program despite the short guards.

\prooflead{Extreme arms suffice} Of the $G+T+\Delta$ contact paths in \apxref{sq}{.3}, at least $G-\Delta_i$ visit B arm $i$ at degree two, where $\sum\Delta_i=\Delta$. Any three B arms occur with degree two on a common path since $G>2T+3\Delta$. Take the two extreme B arms and any third one. The order comparison puts the third between them in the forest on arms. The path there is unique, so every contact path with degree-two visits to the two extremes visits all ten in order. There are at least $H=G-T-2\Delta$ such paths.

The nine internal A arms occur in increasing order. Therefore the first lies in rows $0,2,4$ and the last in $16,18,20$. Both have length at most $G+A$. The bracketing argument of \apxref{sq}{.3} loses at most $G+A-H+2$ terminal bends per end. Since $H>2(G+A-H+2)$ a straight path survives, forcing adjacent rows on alternating pages.

\prooflead{Counting bends again} Use the two B arms in rows 1 and 3. Let $\ell,\ell'$ count their sites below degree two. For the first let $a,b$ count bends toward the common and outer A rows, respectively, and use primes for the second. The outer rows have $G,G+A$ ranks, so $b\le\ell+a$ and $b'\le\ell'+a'+A$. The second B occupies at least $G-2\ell'-A$ common ranks by degree-two visits. Each inward bend of the first needs a common-row rank unavailable to the second, so $a\le2\ell'+A$. This costs at most $\ell+4\ell'+2A$ bends at the first extreme. The other extreme, on the upper rail, has the same bound without $2A$ by equal row sizes. Thus per row at most
\[
 N-H+2A+10\Delta<G/2
\]
ranks miss the full straight columns. Both end guards are reached on every row. On each rail the original loss $672\Delta/s<1$ retains every group.

\prooflead{The mobile list} Now both outer rows have the same length $n'$ as the common row. Use the same notation for these two B arms. On the common row the occupied sets have sizes $n'-\ell+a-b$ and $n'-\ell'+a'-b'$. At most $a+a'$ sites of their intersection touch bends, since each inward bend has an exclusive neighbor. Taking all straight columns thus omits at most
\[
 f_0\le\ell+\ell'+b+b'\le4(\ell+\ell')\le4\Delta
\]
ranks per row, using $a\le2\ell'$, $b\le\ell+a$ and the reversed inequalities.

Set $g'=3$. Between consecutive straight columns a row traversing $h$ spacers skips $h-1$ ranks. For each group on one inner row take the range of intervals from the first numbered spacer of the preceding block through the last of the following block, inclusive. Require fewer than $g'$ skips \emph{on each} of the inner, corresponding outer and central rows over that range.

The endpoint spacers differ by $36g'$ and the starts are $33g'$ apart. An interval meeting $k\ge3$ ranges skips at least $(33(k-1)-36)g'\ge kg'$ ranks on the inner row. Remove all incident groups for at most $f_0/g'$ rejections. Other intervals count at most twice, so violations cost at most another $6f_0/g'$ on this side. Both sides together lose at most $14f_0/g'$ groups.

To see that the test suffices, consider the four inner numbers of either bounding block. They fall in distinct intervals, since two in one interval would require $g'$ skips. Their range has at most $3g'+1$ intervals, hence spacer-index span strictly less than $4g'$ on every row under consideration. Each interval has at most one mark per row. In units of $g'$ the movements and outer activations are at offsets $0,19,21,23,29,31$ modulo 33 from a block start, with end links at least ten units from the nearest block movement. Thus this span has at most one central movement and two nonnumbered outer exceptions, counting links. One inner number therefore forces both boundary numbers by the perimeter argument of \apxref{sq}{.3}. Their $8g'$ clearance excludes exceptions throughout this span. All four numbers match and the signed width equations give the same block on all three rows.

Measure from the first synchronized number. For each later mark on its row the spacer-index difference equals the interval-ordinal difference plus between zero and $g'-1$ skips. Count the unused spacers after the starting number, the skips in intervening intervals and the spacers before the mark in its own interval. Distinct multiples of $g'$ thus cannot meet or reverse across the three rows. The activation perimeter test in \apxref{sq}{.3} applies on both sides, with the same central numbered spacers. The area and trimming conclusions follow. Including the end discards, at most $(56/3)\Delta+10^6$ pieces are lost.

Let $d_F,d_T,d_C$ count the deleted frames, tokens and covers, and $x,y$ the free tokens and covers of \apxref{sq}{.1}. At most $q-d_F+d_C+y$ surviving frames lack covers, with at least $3q-d_T-x$ tokens in them. Counting frames with three tokens bounds the matching deficit by
\[
 a\le d_T+2d_C-2d_F+x+2y .
\]
Only lost frames increase the bound on total width outside the trimmed frame intervals, at most $4001+689d_F$. Shrink each free square by $\rho$ in radius. The interiors are disjoint, in height at most 101. The five token radii exceed $12.999,10.999,11.999,10.999,12.999$ respectively, and cover radii exceed $8.499$. Thus $2800x+8400y\le101(4001+689d_F)$, giving $x+2y\le145+25d_F$. It follows that
\[
 a\le23((56/3)\Delta+10^6)+145<s/81 ,
\]
a contradiction.

\section{Transit times in the triangular lattice reduction}\label{num:tritime}
A longer admissible delay interval in \apxref{tri}{.7} lets us use a single advancing column between consecutive literals. In its notation, assume $0\le h-l\le0.88$ and retain \eqref{local:B.7.1}. The same high point of the small disk has relative first coordinate in $[-0.987,-0.013]$. Its relative second coordinate is strictly above $-1+\epsilon$ and at most
\[
 -1+4\epsilon+0.88+4c<-0.11 .
\]
Both coordinates and their difference have absolute value less than $1-\epsilon$. Thus the high point lies in the open large ball, giving the same delay implication.

For $k=2,3$ use phases $p_j=1.32(j-1)$ and budget $B=p_k$. In increasing variable order use offsets $p_j-0.25$ for positive and $p_j+0.25$ for negative literals. At a false literal take $[l,h]=p_j+[-0.22,0.22]$. Indeed $\gamma\le1/2$ for a false positive literal and $\gamma>1/2$ for a false negative one. The two expressions in \eqref{local:B.7.1} lie in $[-0.971,-0.029]$. In each gap put a private advancing column with offset $p_j+1.15$ on this row. Use the unchanged short row with offset $-0.01$ to force $\gamma>0.98$. On $p_j+[0.22,1.10]$ the expressions now lie in $[-0.951,-0.05]$. The right endpoint is $p_{j+1}-0.22$. Keep both auxiliaries around every tested column. Starting with delay at least $-4\epsilon$, an all-false row would finish with delay above $B+0.22$, impossible.

For a satisfying assignment take $p$ to be the phase of any true literal in the row. Its test has clearance $0.25$ from its nominal obstruction. For all other literals the separation $1.32$ gives at least $0.07$ clearance. At an advancing column $1.15+p_j-p$ misses $[0,1]$ by at least $0.15$. The short row retains clearance $0.01$. Thus the forward layout attains $U$. All offsets lie on the $M/100$ grid. In \apxref{tri}{.8} both approach additions $pM+200p b_i$ and $(B-p)M+200(B-p)b_i$ are even and below $5M$. The cancellation with the change in cell index $-100p$ is exact, so the word is independent of the choices. To spell it one may simply use the fixed times evaluated at $p=0$.

There are $f+s$ advancing columns, $N=3(v+f+s)\le4f$ columns in total and $q=2f+s$ ordinary rows before adding a dummy row if necessary. Hence $q\ge47$ and $J_0<10^5(q+1)$ as required for the timing estimates. Take $k=8\lceil f/8000\rceil$ triples per guard bank and $b_0=\lceil f/1000\rceil$ anchors at each floor end. Thus $22k\le0.044f$ and $2(N+q+2b_0)\le13f$, with $q$ now including the possible dummy.

\prooflead{Synchronization} We give a variant of \apxref{tri}{.2}. Call a word good if adjacent nonempty intervals of combined length $l$ have longest common subsequence strictly shorter than $l/3$. Over $Q=96$ letters the number $G_n$ of good words satisfies $G_0=1$ and $G_n\ge(7/8)QG_{n-1}$.

Indeed a bad extension has $b\ge1$ matched pairs across a split, spanning $s'\le3b$ letters and ending at the new letter. Trim to the first and last matched letters. Choosing the $2b$ positions determines the pairs in order. This gives at most $\binom{s'-2}{2b-2}G_{n-s'}Q^{s'-b}$ extensions. Sum over $s'$ and divide by $QG_{n-1}$. By induction the excluded fraction is at most
\[
 \sum_{b\ge1}\binom{3b-1}{2b-1}Q^{-b}(8/7)^{3b}
 \le \frac23\frac{\alpha}{1-\alpha}<1/8,\qquad
 \alpha=\frac{27}{4Q}(8/7)^3 .
\]
Here $\binom{3b}{2b}\le(27/4)^b$ follows by expanding $(1+2)^{3b}$.

For length $n\ge1$ put $b=3\lceil\log_2(2n)\rceil$ and $h=3b$. Greedily choose good blocks of length $h$ with pairwise longest common subsequence shorter than $b$. A chosen block excludes at most $\binom hb^2 Q^{h-b}$ candidates. As a fraction of $G_h$ this is at most $((27/4)^2(8/7)^3/Q)^b<2^{-b/3}$. Even $n$ choices are possible by enumeration in polynomial time. Concatenate, tagging each letter with its block index modulo six, and truncate.

Only the split block can contribute within-block pairs. Its portions satisfy the required bound by goodness. If there is a cross-block match then $l\ge5h$. In order of matching, each change of block pair consumes at least two block boundaries in total since the two indices agree modulo six and neither decreases. There are at most $l/h+1$ boundaries, so at most $l/(2h)+3/2$ distinct cross-block pairs. Including the split block the match has size strictly below
\[
 h/3+(l/(2h)+3/2)h/3\le l/3 .
\]

For an increasing partial self-matching with $L$ omissions per side, at most $3L$ indices fail to match correctly. In a gap of $l$ indices between fixed points, including end gaps, split matched pairs into runs by the sign of the index difference. Opposite successive runs have disjoint spans by monotonicity in both lists. In one run put the smaller index first. Starting at $(i,j)$ take all successive pairs whose first index is below $j$, then repeat. This group's pairs cross the split just before $j$. Its span ends at its last second index. The next group starts at or beyond $j$ and its first second index exceeds the preceding span. Thus spans two groups apart are disjoint. Total span is at most $2l$ and the number matched in a nonempty gap is less than $2l/3$. Summing gives the claim.
\section{Protecting disks on the triangular lattice}\label{num:triwall}
For a given fold set $\Delta=U-S$. We sharpen the last count in \apxref{tri}{.9} by using the positions of the surviving wall contacts to limit unintended disk pairings.

\prooflead{Omissions} In \apxref{tri}{.2} let $E$ be the number of split gaps. A component of positive loss $D$ contains at most $14D$ pieces. A component with $D=0$ has at most two nonsingleton pieces, even if touched by a split. Indeed equality still forces six pieces, a triangulated polygon and occupation of every exterior neighbor by a P covalently joined to the component. A split P bonds to just one H here. The six-site triangle has only singletons. In the two-row shape the private exterior sites force the corners to be singletons within the component, and consecutive noncorners on either row must share their exterior P. This proves the assertion for pieces.

Count at most $E$ original markers that split. At most $2E$ discarded zero-loss components can each lose two further intact markers. If $L$ markers on the wall side and $J$ local disk markers are omitted, the disjoint lists therefore satisfy
\[
 L+J\le14\sum D+5E\le14\Delta .
\]
Assume $44000\Delta<f$. Then $\Delta<k/44$, so the frame closes. Apply the synchronization bound to the two wall lists as in \apxref{tri}{.5}. If $a_X$ counts bad column anchors and $a_T$ bad turn anchors, then
\[
 a_X+a_T\le3L\le42\Delta<b_0 .
\]
Both floor groups therefore retain a correctly indexed link. As in \apxref{tri}{.9} use the specific anchor adjacent to an ordinary row when checking that row.

\prooflead{Small disks} Use disjoint quartets of labels for each test position in a row (at most five) and each row parity. Put aside a row $i$ if one of the turns $i-2,i-1,i,i+1$ has a bad anchor, ignoring nonexistent turns. This puts aside at most $4a_T$ rows and includes all rows with a failed endpoint. A marker on a remaining row can link outside the row only to one at least two rows away. Such a link interleaves the two intervening turn links nearest this row, since both have their other endpoints outside the insert. One turn is on the right and the other on the left. Their links are on opposite pages by the interleavings with the two frame edges in \apxref{tri}{.5}. Thus neither page allows the link. Within a row only the intended partners have equal labels.

\prooflead{Large disks} Assign separate quartets by column index modulo six. Charge the six markers preceding $G$ in \apxref{tri}{.6} to the column's own anchor and the two following $G$ to the next column's anchor, using turn 0 after the final column. Call a marker pinned when that anchor is good.

In registered units put $x_j=100j+1$. Use the horizontal interval from $x_j$ to $x_{j+1}$ on the roof, ending instead at $x_N+229$ for the last column. Every pinned marker is within 240 of this interval. Indeed the first six are reached from the first endpoint's anchor by the short approach and short joins. For the other two walk backwards from the far endpoint's anchor. The horizontal run costs at most 100, or 229 to turn 0 since $Z/M=100(N+2)$. The remaining boundary walk costs at most six plus the short legs. By \apxref{tri}{.6} and \ref{route:tri.8} the registration error, socket shifts, vertical leads and short parts together cost less than one, using $100T_0<M$ and $10^6(E+E_*+1)<T_0$. The bound $229+6+1<240$ only uses the walk from the contacted anchor and holds even for a damaged disk. The intervals for distinct columns of equal residue are separated by at least $500>2\cdot240+1$. Thus pinned markers cannot link between columns.

At most $2a_X+a_T$ columns contain an unpinned marker, with at most $8a_X+2a_T$ such markers altogether. In any fully pinned column retaining all eight markers, a wrong link requires at least two external links by parity, since each internal pair is prescribed. Both need unpinned partners. Thus at most another $4a_X+a_T$ columns fail. The first count also covers every failed column anchor.

\prooflead{Decoding and ceiling} Each failed variable column or its auxiliary costs at most four false clauses by choosing the bit satisfying its more frequent literal. A private column or a row costs at most one. Allow four more per omitted disk marker. Applying \apxref{tri}{.9} to the remaining objects gives
\[
 u\le4(6a_X+2a_T)+4a_T+4J\le24(a_X+a_T)+4J\le1008\Delta .
\]
Allocate labels to guards, then disks, then walls. The largest disk label is $88+40+24=152$, the largest wall label $152+2\cdot6\cdot96=1304$. Use this upper bound in the metric scales. There are $4f+3s$ small tests and $N$ large disks, at most $8.25f$ disks in all. With $c(i)=4i+6$ we have
\[
 U/f\le0.044c(88)+66c(152)+13c(1304)<120000 .
\]
If $\Delta\le10^{-11}U$, then $44000\Delta<f$ as required and $u<f/500$, impossible.
\section{A short final expansion for the spatial code}\label{num:code}
For either spatial lattice take $g\ge10^{3000}$. In Lemma~\ref{lem:local} take $r=64$ and the least sufficient depth $H\ge2$. Keep the expansions at levels $i\ge2$. At level one the inputs have $u_1=64^8=2^{48}$ bits. Give each input $d=2^{96}$ ordered outputs of $w=736$ bits each. We require that for every set of $a\le2^{582}$ distinct inputs, at most $\epsilon ad$ outputs repeat an earlier output in the list of all $ad$ positions, where $\epsilon=2^{-46}$. This includes repetitions between ports of the same input.

To prove existence draw all entries independently and uniformly. For a fixed nonempty set expose the positions in order. The conditional probability of a repeat is at most $ad/2^w$. By choosing the repeat positions, the probability of at least $\epsilon ad$ repeats is bounded by
\[
 \binom{ad}{\epsilon ad}(ad/2^w)^{\epsilon ad}
 \le \big(4ad/(\epsilon 2^w)\big)^{\epsilon ad}
 \le 2^{-10\epsilon ad}.
\]
There are at most $2^{2^{48}a}$ such sets of size $a$. Since $10\epsilon d-2^{48}>1$, the sum of the resulting bounds over all positive $a$ is less than one. Enumerate tables and test all required subsets until one passes. This deterministic finite search is independent of $g$. Its cost makes the construction impractical, but it is a constant in the polynomial time bound. No computation of the table is needed for the proof.

Take $S_1=2^{192}$, so a parent list has size at most $54S_1^3\le2^{582}$. Both locality parameters ($2000K$ or $2F$ below) are at most $2^{84}$. For $i\ge2$ put $s=r_i\ge4096$. We have $20s^9\le2^s$ and $2s(20s+1)\le s^4$, as holds already at 64 with $2^s/s^9$ increasing thereafter. Also $54\cdot2^{15s}\le2^{20s}$, $S_{i-1}\le2^{2s}$ and $L_i\le2^{3s}$ even with the new fanout at level one. Thus
\[
 4S_0+2Bd\le2^{192},\qquad
 4S_{i-1}+2BL_i\le2^{5s}\quad(i\ge2).
\]
Here $B$ denotes the locality parameter. The packet count satisfies $P\ge2^{8192+96}>10^{2400}$.

In a list at level one at most twice as many positions as repeats belong to collisions. After flagging, equal nearby leaves have the same parent symbol and port, so no additional port bits are needed. Counting the 27 lists, at most 36 copies and $6gP$ endpoint packets as in Lemma~\ref{lem:local}, the total number flagged divided by $gP$ is at most
\[
 324\cdot36\epsilon+648\cdot36\cdot2^{-4096}<\zeta=2\cdot10^{-10}.
\]
For the decision gap it suffices to count surviving groups in the proof, even when their locations are unknown to the algorithm.

\section{Checking slabs on the simple cubic lattice}\label{num:cubic}
Keep \apxref{cu}{.1} with $K=4+6w=4420$, $m=KP$ and $\lambda=2\cdot10^{-22}$. An idle strand has $KP+1$ triples and $(12w+2)P$ dimers, and each data strand adds $4wP$ dimers to these counts. Supply has $3(KP+1)$ triples. For its dimers, triple the nonevent sum $(4w+2)P$, use $8wP$ at events and add two per interval, $2(4wP+1)$. Thus
\[
 h/g=28+(336w+128)P\le56KP.
\]
Also $h\ge gm$. With perfect packing \apxref{cu}{.3} gives $(U-\OPT)/h\le 10^7(g^{-1/2}+1/m)/2<\lambda$. Suppose $\Delta=U-S\le2\lambda h$. Put $b=2\Delta+36g$, bounding the seeds. Then $b/(gP)\le8\cdot56K\cdot10^{-22}+36/P$.

\prooflead{Locality} About each triple middle use the union of three boxes, one for each possible normal axis, of axial radius 8192 and transverse radii 96. A seed spoils at most
\[
 V=3(2\cdot8192+1)(2\cdot96+1)^2
\]
such sites. We justify these dimensions for the coverage and persistence arguments of \apxref{cu}{.4}--\ref{route:cu.5}, also on a neighboring lane.

A clean radius-20 box determines the initial normal. Apply the slab rule afresh at each successive run. The three P sites cross normally by the straight-join argument, so each new slab has the same normal, even before the gate width is known. A dimer shifts transversely by at most one, a triple by zero. These are bounds for exploring a passage in either direction. Comparing two neighboring lanes only uses the common local faces, renewed at every step. For a gate the first passage uses at most four dimers and 26 steps between triple middles. Reversing this inspection from an inner dimer reaches both bounding word triples within the same limits.

Number the six slots from zero. On supply the last event is at 4 or 5, the first at 0 or 1. Even with the four header gates the distance is at most seven. Within a bit it is smaller. The extreme intervals also fit in eight levels. On either data strand twelve levels suffice to reach the next event or an end, since the two slots are in $\{0,1\},\{2,3\}$ or in $\{2,3\},\{4,5\}$.

Here are the branches of the inspection, keeping track of displacement along any one search path.
\begin{itemize}
\item A one requires its entire supply interval, including both exterior twos. The three traversals and bounding gates use fewer than $300\cdot8$ steps. Within this window all zeros and twos are straight by parity and the two ones each shift by at most one. This proves the paired-reflection implication and supplies a width witness on the neighboring lane even if the original passage reflects. If both ones cross, the neighboring lane at the first crossing must itself use a one. Inspect just its own interval with the same bounds. This is the second and last window in the width-one contradiction. Meeting an extreme interval in either search reveals an end seed.
\item A four crossing at width four would require a straight four on the adjacent lane, contradicting parity. At width two the four gives the stated pivot. To check persistence from an outer lateral pair, go to the inner site and trace its dimer to its word triples. It is confined by the already located triple slabs. Hence it is on a four, and following it across the gate finds the second inner pair and the far outer pair. Checking either outer one uses the preceding two-window test. The argument also works starting at a pivot.
\item To check coverage, follow a forward supply pass to its reflection or follow data to its first event. Before that gate all passages are straight. Propagate the neighboring white return back along the same levels. These checks at successive levels are separate inspections based within one lane of the path. Their transverse excursions do not accumulate.
\end{itemize}
For clarity, beyond the two windows, allow twelve level steps out and twelve back, each at most 30, and eight more for the inspected gate and its neighbors. At the gate one needs the incident passage, a comparison on the adjacent lane, the inner-dimer trace and the outer-pair checks on either side. These use fewer than eight passages, each crossing at most five slab gaps. Even allowing 1000 additional axial steps for moving across local faces and taking radius-20 boxes gives $2\cdot300\cdot8+32\cdot30+1000<8192$. Transversely the eight passages cost at most $8\cdot4$, the windows at most four, and a further 32 covers the initial neighboring leaf, comparisons on adjacent lanes, end sites and local face offsets. Including the slab margin gives $32+4+32+20<96$. These bounds apply to each prefix, so each invocation of the slab rule is justified before proceeding.

\prooflead{Which returns to mark} In the incidence graph of \apxref{cu}{.5} let $Z$ count uncovered black triples and $X$ sum the excesses of positive degrees over one. There are four black triples per center in total, so $\sum_{\rm centers}(4-\deg)=Z-X$. At most $Z-X$ centers lack four leaves and at most $2X$ touch a multiply covered leaf, since $k\le2(k-1)$ for $k\ge2$. Mark these centers, at most $2Z\le2Vb$, and every return whose union of three boxes contains a seed, at most $Vb$ more. Positions are the middle H sites.

For a supply packet require unmarked returns in every interval meeting its closed range of levels. This suffices for \apxref{cu}{.6}. The same three boxes centered at the return suffice for the checks on its neighboring lanes, since the transverse allowance already includes the initial step. In particular we can follow any forward supply pass on a leaf to its own reflection, even before knowing its strand. Both forward passes of the given interval neighbor its return throughout, by the two reflections and the straight gates between them. Across an interval boundary the shared forward lane crosses straight. Persistence of the white center across the gate was proved \emph{before} uniqueness in \apxref{cu}{.5}. At the new level this center is adjacent to the shared leaf, which belongs uniquely to the new return. This identifies the two centers across the gate.

No other supply pass can occupy a remaining leaf, since its own return would have to be the same triple. Each data pivot is an adjacent center, hence this one, and persists on the far side. The inner dimers at a pivot force outer reflections on both sides by \apxref{cu}{.5}. They use this return on each side and so are the given supply turns. Conversely those turns force a pivot, and two pivots cannot use the same site. Thus the two data paths have exactly the required event partition. The full $K$-gate phase test and injectivity by ownership of the first data leaf apply unchanged.

A return belongs to just one interval. Since it has at most eight levels and $8<K$, it meets at most three packets even counting shared endpoints. Allowing also four end packets per strand, coding flags and averaging give
\[
 \theta\le\zeta+4/P+9V(8\cdot56K\cdot10^{-22}+36/P)<6\cdot10^{-6}.
\]
This contradicts the graph gap. Since $B=U-\lambda h\le2h$, $\lambda h\ge10^{-22}B$.

\section{A short clock for the FCC reduction}\label{num:fcc}\label{sec:packetclock}
Use $q=216w=158976$, $M=10144$, $N=qP$ and $F=10^8qM<2\cdot10^{17}$. In \apxref{fcc}{.6} keep the entire sequence of visits and excursions but use just 37 different widths. For $0\le i<q$ set
\[
 w_i=5000+(i\bmod 36)+36\,{\bf 1}_{i=0}
\]
and repeat cyclically. The width 5036 distinguishes the start of a packet. Consecutive widths are distinct even at the wrap, and $10^4\le2w_i\le M$. The forward construction in \apxref{fcc}{.4} permits arbitrary spacings of at least three. The same widths occur in every slab and the lane switches are unchanged. Thus \apxref{fcc}{.7} gives
\[
 gNM\le h\le50gNM,\qquad \#\{\text{seeds}\}\le100gM .
\]
For the lower bound use the $7g$ idle strands with $N/2$ visits of at least $M/2$ H letters each. For the upper bounds use $10g$ strands with at most $3N/2$ visits, each of at most $2M+1$ letters. Seeding the two extreme visits per strand suffices.

For a perfect packing, put $D=\lceil\sqrt g\rceil$. Of the $D$ by $7D$ lane pairs, at most $74D$ are within the side margins of \apxref{fcc}{.7} (five in $u$, two in $v$). Each of at most $2D$ omitted tiles affects at most $7\cdot11\cdot5$ pairs. The ends affect at most eight visits per lane pair. Thus $1000DN+56D^2$ visits suffice to cover all H sites that can contribute, directly or through a neighbor. Charge at most $13\cdot15$ per H since $d_v\le15$ in~\eqref{eq:inc}. With $D\le2\sqrt g$ we obtain
\[
 4(U-\OPT)\le 10^8(\sqrt g\,N M+gM).
\]
In particular $(U-\OPT)/h<\lambda=6\cdot10^{-87}$.

\prooflead{Recovering the phase} We prove the needed variant of \apxref{fcc}{.5}--\ref{route:fcc.6} in a patch where the axes agree and every relevant visit has the two minimum traversals of \apxref{fcc}{.3}. The next two sections bound losses to those conditions.

First read the width minus 5000 modulo 36. The two incident residues in physical order are $i-1,i$ or $i,i-1$ modulo 36. Thus every axial position on the row has the same type modulo 36 and orientation. Consecutive markers share an interval residue. A normal join uses two different residues, while a reversal repeats the same arm. The designation rule depends only on the type modulo six. Accordingly parts 1 and 2 of \apxref{fcc}{.5} apply to residues. In particular the two candidate destinations $i+2,i-2$ at an orientation change are neither equal nor consecutive modulo 36, and the undesignated-neighbor argument still excludes such a change. Every other marker has odd type and crosses normally. The neighboring compulsory crossing gives equal slab orientations and hence a reversal must turn in its own row.

It remains to check the \emph{actual} widths across that pair of slabs. Take the PP rows of successive compulsory odd-type crossings on the lower slab. They are two marker spacings apart. Their upper partners are also two spacings apart since the distance changes by at most two and each spacing lies in $[5000,5500]$. At the first PP the two marker types agree modulo 36, by the normal join and the one-marker shift on each side. The two intervening interval residues therefore agree in order. At most one can be zero. A discrepancy in the special width would change the sum by 36, impossible. Both widths agree exactly and both endpoint offsets are equal. These pairs of spacings cover every intervening marker, even with no through bonds there. This proves the displacement and height correspondence of part 3 of \apxref{fcc}{.5}.

A test occupies 36 label positions. Thus the same physical section identifies the unit \emph{within} a test, which suffices for the order argument of \apxref{fcc}{.6}. In units 0 through 3 the only long excursion spans those four units and in units 4 and 5 it spans those two. All other traversals are single or one-unit triples. The collapse proof and persistence of neighboring blocks use only these possibilities and the throughs, independently of which test in the packet is being read.

Take the section at the very first even type of the center packet. This is equivalent to the section at the second type of that unit since no turns occur within a unit. Every block on that section has width 5036 on its plus arm, since the geometric widths are common along the row. Thus each such occurrence is at type zero of its own packet. This includes all three passes if an excursion starts here. No excursion straddles a test boundary. At the boundary the outgoing through of the old block goes to the incoming through of the new block, even for two abutting excursions. Following the ordered blocks from this section for $6w$ tests therefore reads one entire packet on each neighboring strand, in the same relative phase. The donation count and injectivity of part 5 now apply, and the code supplies the absolute packet indices. This uses the original locality margin $F$. The offset comparison above needs only two spacings at a time and the packet start is already in the inspected channel.

\section{Excluding long flat FCC interfaces}\label{num:flat}
Suppose $\Delta=U-S\le2\lambda h$. Counting the bad sites in~\eqref{eq:inc} and the seeds gives
\[
 d=4\Delta+\#\{\text{seeds}\}\le (48\cdot10^{-87}+100/(qP))h<50\cdot10^{-87}h .
\]
Use four-coordinate balls $B_r$ as in \apxref{fcc}{.2}. The key point is that a long constant slope would require too many alternating pieces to fit on its two planes.

\prooflead{Flat patch lemma} In a ball $B_{100M}$ free of exceptions there cannot be a full flat front through its center. Translate, permute and if needed negate the four coordinates so the center is black, the plane $q_i=0$ black and $q_i=1$ white. Inside the ball with a few steps of margin, $q_i=-1$ is black and $q_i=2$ white, by exclusion of antipodal opposite neighbors at the front. Thus all mixed edges incident with the front stay on its two planes.

The central site has a mark. Follow its piece to the H end and then the adjacent HHH middle $x$, within $M$ steps. Being interior, $x$ must be on $q_i=-1$. A site of this layer has at most three white neighbors, all on layer $-2$. By \apxref{fcc}{.1} it has zero, one or three. In $B_{5M}(x)$ all sites having just one white neighbor use the \emph{same} direction $e_j-e_i$. Indeed that pair propagates along the row with $q_i,q_j$ fixed by the first propagation step of \apxref{fcc}{.1}. Two choices of $j$ would give rows meeting within $B_{10M}(x)$, since three coordinates prescribe the fourth. The segments to the intersection stay inside that ball, forcing incompatible unique neighbors. If there is no such site choose any $j\ne i$.

Write $k,l$ for the other indices. From an interior site $y$ on layer $-1$ take the step to $y'=y+e_k-e_j$ within this patch. The neighbor $y+e_k-e_i$ is black by interiority of $y$. This excludes three whites at $y'$ and also excludes one, since it lies in precisely the direction $e_j-e_i$ from $y'$. The same works with $l$. Induction gives a square of interior HHH middles
\[
 x+a(e_k-e_j)+b(e_l-e_j),\qquad 0\le a,b<M .
\]
The $(M-2)^2$ inner middles have only middles as neighbors in that layer. Their $2(M-2)^2$ covalent H ends are distinct. At most $M^2$ are on layer $-2$, by the relative $k,l$ coordinates in $[0,M-1]$. Thus more than $M^2/2$ lie on layer 0. Their disjoint pieces stay on the front in $B_{4M}(x)$. They require over $10^4M^2/2$ sites, exceeding the two planes' capacity $2(8M+1)^2$. This argument uses only the propagation of individual bend rows, before any alignment.

\prooflead{Alignment} Put $A=10^6M$, $T=10^4MA$, $C=6\cdot10^6$. In the interior of an extended chart of \apxref{fcc}{.2}, a run of $1000M$ identical increments contains a forbidden flat patch. When testing $[-T,T]$, center on a black site of the middle row with one free coordinate equal to zero. This is within $B_T$ of the bend. In $B_{100M}$ about that site the parameter $n=q_i+q_j$ changes by at most $200M$. One of $q_i,q_j$ stays fixed along the black sheet and the translated white sheet fills the adjacent plane. Hence every $T$ successive increments in the test region contain at least $4A$ of each kind.

\prooflead{Counting whole packets} Use all H sites of a center packet as witnesses. Each visit has at least $M/2$ H letters since $w_{i-1}+w_i+1\ge 10001$, and there are at least $q/2$ visits. The witnesses of different packets are disjoint and all lie within Cartesian distance $5qM$ of their first middle, the reference. If the witnesses of every packet lost to a given cause lie in the union of $x$ boxes of at most $V$ sites each, the fraction of center packets lost is therefore at most
\[
 4xV/(qMgP)\le200Vx/h .
\]
Different visits in the same packet may use different boxes.

\prooflead{Local alignment} Discard references within four-coordinate distance $2CT$ of an exception. Including the witnesses costs a box of side at most $2(2CT+10qM)+1\le5CT$ per exception, since three coordinates determine the fourth. In total this loses at most
\[
 D_*=200(5CT)^3\,50\cdot10^{-87}
\]
of the center packets. We use the deterministic chart arguments of \apxref{fcc}{.2}--\ref{route:fcc.3} directly, with the following margins in place of their global exceptional-set estimates.

Test every HHH middle within Cartesian distance $2F$ of a remaining reference. It lies within four-coordinate distance $4F$. By the near-bend proof of \apxref{fcc}{.3} choose a bend within $10^5M$. For every boundary point in $B_A$ around that bend we have a chart of radius $101T$, since
\[
 4F+10^5M+A+10^5(101T)+2<2CT .
\]
The chart of the bend is rich by flat exclusion. As $T\ge100A$, the intersection argument of \apxref{fcc}{.2} with $R=A$ aligns all these charts.

In the resulting signed coordinates centered at this middle use the local slab argument of \apxref{fcc}{.3} on $|z|,|t|\le A/200=5000M$. The heights start within constant distance and change by one per row, so this slab with its neighboring sites lies in the aligned region. The capacity tests there need $10M$ axial positions and at most $M$ steps for pieces. Every face site leads to a middle within $M$ steps, so neighboring markers are at most $2M+1$ rows apart. In the required strips and neighboring rows the height difference is two, or four on an isolated marker row.

\prooflead{Agreement between inspections} Two tested middles within Cartesian distance $10^4M$ have the same unordered axis pair. Indeed the first bend lies in both aligned regions since $2\cdot10^5M+2\cdot10^4M<A$, and its central edge determines the pair. Consequently one signed coordinate system works on each connected component obtained by joining such middles. Fix it once on the component. The black runs on each $s$ line are fixed by the colors. A continued run on the next row is unique since each height moves by one and distinct runs are separated by at least two whites. Thus restrictions to the same slab agree wherever continued from a common run.

Here is why this local agreement suffices once the length tests below pass. The individual comparisons in \apxref{fcc}{.5} use a $1000M$ neighborhood, covered by the local slab margins. Every programmed site there has a middle within $M+2$ steps. Consecutive visits, inspections of neighboring strips, and steps along a section all stay in one component. In particular the section argument of \apxref{fcc}{.6} starts on the center packet and locates an excursion's passes by following at most $36(2M+1)$ letters. For a cut comparison one follows the two arms to the cut, inspects the intervening axial sites in order and follows their throughs or excursions, each within the stated $500M$ margin. Even a long axial interval is traversed by steps of two. Transport across successive cuts repeats these operations. They therefore never require comparing axes in disconnected components. The sign choice making the common slope positive is preserved along a slab and across the compulsory crossings by \apxref{fcc}{.5}, which also propagates the clock orientation. The initial simultaneous reversal of $s,z$ in \apxref{fcc}{.6} can be made once. All these operations stay within $F$ by the per-unit bound there, leaving the margin to $2F$ for the tested middles. This explains why the alignment radius need not grow with packet length.

\section{Counting failures along FCC coordinate lines}\label{num:axial}
We count middles failing the two minimum traversals required in Section~\ref{sec:packetclock}. The key saving is to charge a whole interval to the first exception at its end. The number of failures allowed on an interval is independent of its length.

Use absolute signed Cartesian coordinates with $s=x+y,t=x-y,z$. Group tested middles by one of 48 signed permutations and by their fixed $(s_0,z_0)$. Reverse $z$ if necessary to have positive common slope as in \apxref{fcc}{.3}. For this line block an integer $t$ when an exception at that coordinate satisfies
\[
 |s-s_0|\le100M,\qquad |z-z_0|\le100M .
\]
Use the maximal consecutive intervals of unblocked integers, including both parities. Each tested middle lies deeper than $100M$ from any blocked coordinate, by the initial discard and $4F+1000M<2CT$.

\prooflead{Continuation} Start at one tested middle in an interval. At this marker both faces bend, the top at a maximum and the bottom at a minimum. Propagate the two bend rows along $t$ in both directions by \apxref{fcc}{.1}, keeping a margin of $2M$ at finite ends. An infinite end would give infinitely many black sites, impossible. Apply the next-row construction on each face for $10M$ rows in either direction, losing one unit of axial margin per step. Each intermediate line has a common color fixed by overlap with the starting patch. Both profiles persist within $|s-s_0|\le10M+10$. The neighboring sites used in the induction also fit in the unblocked tube.

At height difference two there is no intervening site. At difference four the midway site must be black, since otherwise a boundary H would have antipodal white neighbors. Its neighbors in the same row are black by this argument and the boundary colors. In the adjacent rows the heights change inward by one, so both possible neighboring heights are black too. The midway row consists entirely of HHH middles. Thus no new interface enters the strips. Every tested middle on this line in the interval sees the very same black run and its unique continuation, even if its initial chart was obtained separately. In particular both continuations have to use the same two black endpoints at the central row. The height steps and separation of distinct runs then fix their endpoints on each successive row.

Trim $30M$ integer coordinates at each end. This retains all tested middles. On both adjacent markers, the mandatory-end proof of \apxref{fcc}{.3} applies throughout the trimmed segment and its enlargement by $M+2$ positions on either side. Indeed the axial induction used only $12M$ of the margin, and the enlargement, neighboring positions and complete alternating pieces use less than $5M$ more. Transversely the bounding markers are within $2M+1$ rows, with $10M$ rows available on either side. The bend test excluding a four-site piece and the two mandatory rows therefore hold throughout these enlargements.

\prooflead{One charge per interval} Take all $J$ axial positions of the middle row in the trimmed segment, spaced by two. For $J<10M$ count them all. Otherwise apply the strip count in part 5 of \apxref{fcc}{.3} to each incident strip. At most two middle incidences on each enlarged bounding marker segment are nonmandatory, since the $J'-1$ intermediate positions on each of its two mandatory rows need an incident middle among its $J'$ positions. Hence at most four paths from the P ends fail to span on each face. The total excess above minimum length on that face is at most $2(j-i)(M+6)\le M(M+6)$ for bounding markers $i<j$, since one spanning path already gives $2(j-i)\le M$. At most $2(M+2)$ additional H ends fall outside the segment. Allowing two edge positions per face and two nonmandatory incidences gives at most
\[
 2\big(4+M(M+6)+2(M+2)+2\big)+2<4M^2
\]
failures. Two minimum pieces on the same face have equal lengths and cannot belong to one visit.

Allow $10M^2$ failures per interval in either case. Charge the interval once to an exception blocking the next coordinate at its right end. Each exception has at most $(200M+1)^2$ choices of line per orientation and just one immediately preceding interval per line. Thus the number of failing middles, counting even separate orientations, satisfies
\[
 E\le48(200M+1)^2\,10M^2 d .
\]

\prooflead{Conclusion} Discard references within Cartesian distance $2F$ of any failure. Including their witnesses costs a box of side $2(2F+5qM)+1\le5F$. The fraction lost is at most
\[
 L_*=200(5F)^3\,48(200M+1)^2\,10M^2\,50\cdot10^{-87}.
\]
The two loss estimates give $D_*<2.95\cdot10^{-7}$ and $L_*<1.07\cdot10^{-6}$. The surviving packets admit the modified clock argument of Section~\ref{sec:packetclock} throughout the inspections just described. Even allowing three additional losses per rejection as in Section~\ref{sec:fcc},
\[
 \theta\le4(\zeta+D_*+L_*)<6\cdot10^{-6}.
\]
This contradicts the graph gap. Since $B=U-\lambda h\le6h$, $\lambda h\ge10^{-87}B$.

The arithmetic checks clear fractional ceilings by doubling all triangular counts and scores and quadrupling the FCC ones. The inequalities are homogeneous in these inputs.

Repetition counts, minimum code depths and palettes are fixed constants. The reductions are polynomial despite the enormous minimum sizes in space.

\prooflead{Using the gaps} For each lattice a yes instance has $\OPT\ge B$, so a guarantee of $(1-\eta)\OPT$ yields a score at least $(1-\eta)B$. In a no instance every fold scores strictly less. Comparing integers after clearing the fixed denominators decides the promise problem in polynomial time. This proves Corollary~\ref{cor:numbers}. \hfill$\square$

\section{What the score tells us}\label{sec:perspective}
Why could the square grid realize only two contacts in the opening word? The same site was needed twice, once to complete a square of H adjacencies and once to carry an intervening P. On the triangular lattice the edge count alone was sharp for this word. For longer words the question of available P sites returns at the scale of a whole component, in Lemma~\ref{lem:outer}.

The distinction between dimensions is clearest for a long polar run. In space we can send a bounded number of paths to separate regions and spend the excess length there. This makes Proposition~\ref{prop:truncate} possible. In the plane a path can be forced to stay inside a closed contour. Its length then imposes a condition on the enclosed area. The planar reductions exploit precisely the obstruction that the spatial routing argument avoids.

Can a planar walk with $K$ distinguished contacts always be redrawn at the same length and with the same contact times using a number of straight runs bounded in terms of $K$ alone? A positive answer would give a planar analogue of Proposition~\ref{prop:truncate} by enumeration. For that conclusion even preserving \emph{some} $K$ contacts on the same word would suffice.

A second question concerns equality. In the plane the intended drawing can attain the upper bound exactly. In space the proofs allow a boundary loss. Can a reduction in space recognize a yes instance at a sharp geometric ceiling and still decode from every fold within a fixed fraction of it? Lemma~\ref{lem:crown} points to a difficulty. Counting defects alone leaves open whether they occur at the outer boundary or at the positions carrying the comparisons.

The triangular and simple cubic lattices both have degree six. To explain why the opening word scores five contacts on one and three on the other we had to ask which sites could share neighbors. The same question, applied to long paths and entire interfaces, underlies both the algorithms and the reductions.

\appendix
\bookmark[level=part,dest=appendix.A]{Geometric proofs of APX-hardness}
\addtocontents{toc}{\protect\tocnext{Geometric proofs of APX-hardness}{14.83pt}}
\clearpage
\chapter{The square lattice reduction}\label{app:sq}

Read \eqref{eq:square} in two directions. For a matching missing $x$ triples, Sections~\ref{detail:A.1}, \ref{detail:A.2} and~\ref{detail:A.4} give the pieces, the word and a routing losing at most $5400x$ contacts. For a fold missing $s$ contacts, the empty matching suffices if $s\ge M/672$, with $M$ defined in Section~\ref{detail:A.2}. Otherwise Sections~\ref{detail:A.2}--\ref{detail:A.3} recover a strip. Its missing pieces $d$ and excess width $E$ cost at most
\[
 150d+3(E+1)\le 150(224s+10^6)+3(4001)<40000s+2\cdot10^8
\]
triples by~\eqref{local:A.1.1}, with one fixed allowance for the whole strip.

\section{The inventory and its stability}\label{detail:A.1}\label{route:sq.1}
We first study freely permutable straight pieces of at most 30 squares each. Only the order within a piece is fixed. The enclosing strip will be forced by contacts in the chain.

\proofstep{Inventory}

Start with three sets of size $q\ge1$ and a list of $m\ge q$ triples, one element from each set. Number the $3q$ elements separately by distinct integers $j=1,\dots,3q$. Use
\[
\tau=10^{-12}(m+1)^{-6},\qquad \lambda=\tau/100,\qquad
   t_j=j\tau,\qquad \rho=\lambda/10^5 .
\]
All labels satisfy $0<t_j<10^{-6}$. A piece is a list of squares of radii (half side lengths) $r_1,\ldots,r_l$. In ideal position their centers are on one horizontal or vertical line, advancing by $r_i+r_{i+1}$ in one fixed signed cardinal direction. The \textbf{span} is the whole axial projection of length $2\sum r_i$.

\begin{itemize}
\item One frame per triple. In triple order, write $u,v,w$ for the three values $t_j$. Its radii are
\[
44,\ 30+u,\ 30+u,\ 38,\ 30+v,\ 30+v,\ 38,\ 30+w,\ 30+w,\ 44.
\]
\end{itemize}
Call the two end squares the terminals, the two squares of radius 38 the dividers, and each pair of radius $30+t$ a well. Use these names also for their horizontal spans. The frame length is $688+4(u+v+w)$. The distance between the inner edges of the terminals is $512+4(u+v+w)$.
\begin{itemize}
\item One token per \textbf{element}, regardless of the number of triples containing it. With $t=t_j$ its radii are
\[
a,\ b,\ c,\ b,\ a,\qquad
         a=13-t/2-\lambda,\quad b=11+23t/2,\quad c=12-20t.
\]
\end{itemize}
Width is $120+4t-4\lambda$, height $26-t-2\lambda$. The largest radius is $a$.
\begin{itemize}
\item $m-q$ identical covers, each with 30 radii of $8.5$. Width is 510, height 17.
\end{itemize}
We allow all translations, quarter turns and reversals. Let $F$ denote the sum of the frame lengths.

\proofstep{Stability theorem}

Use a strip of width $F+E$, height 100, $E\ge0$. Discard any $d$ pieces from the inventory. Suppose the rest have ideal positions as above with the following relaxations.

\begin{enumerate}
\item Each ideal square lies within the strip expanded by $\rho$ on all sides.
\item For any squares on \textbf{different} pieces, the maximum-norm distance of the ideal centers is at least the sum of their radii minus $\rho$.
\end{enumerate}
Then in polynomial time we can extract a matching of size at least
\[
q-150d-3(E+1).                       \tag{A.1.1}\label{local:A.1.1}
\]
We do not need to know how missing pieces were folded. They may be entirely absent. In the other direction a perfect matching gives a packing with positive inverse-polynomial margins, specified below.

\proofstep{A useful overlap calculation}

Every piece is horizontal. Even the shortest token exceeds the strip height plus $2\rho$. Put $\eta=\lambda/10$. Consider two sublists of consecutive squares on different pieces. If their spans overlap in length at least $\eta$, there is an abscissa in the overlap farther than $\rho$ from every square endpoint of either sublist. Indeed there are at most 62 endpoints counting the two lists with their internal tangencies once, and $124\rho<\eta$. The two squares at this abscissa have horizontal separation less than the radius sum minus $\rho$. Hence the two center lines differ vertically by at least the sum of these two radii minus $\rho$. In particular this holds with the minimum radius of each sublist. The observation also applies to three sublists with a common interval of length $\eta$, with $186\rho<\eta$.

\proofstep{Where tokens and covers can go}

The center of a frame is at height between $44-\rho$ and $56+\rho$. Consequently two frame spans have overlap less than $\eta$ by the overlap calculation with minimum radii 30. Trim each frame span by $\eta$ at both ends to get disjoint intervals.

A token or cover cannot overlap a terminal in length $\eta$. Even the smallest piece has minimum radius $8.5$, so the vertical separation would have to be at least $52.5-\rho$ while it can be at most $56-8.5+2\rho$. Call a token or cover free if it meets none of the trimmed frame intervals. Every other such piece is inside one particular frame span, between the terminals up to $\eta$ at either end. Indeed it cannot come from outside through a terminal to the trimmed interval, and its length exceeds a terminal width. A token cannot overlap a divider in length $\eta$ either. The separation needed is at least $38+11-\rho$ and the available separation at most $56-11+2\rho$.

Thus a token in a frame is confined to one well of parameter $t$ with at most $\eta$ overhang at either end. For token label $s$ the width inequality gives
\[
120+4s-4\lambda\le120+4t+2\eta .
\]
One of its radius-$a(s)$ end squares overlaps the well by more than $\eta$. The necessary separation and strip heights give
\[
30+t+a(s)-\rho\le 56-a(s)+2\rho,
             \qquad t-s\le2\lambda+3\rho .
\]
Since the labels are spaced by $\tau$, these inequalities force \textbf{$s=t$}. They apply equally above and below the frame. In particular each well holds at most one token because there is only one token of its label.

Try changing a token by one label step $\tau=100\lambda$. Both tests require nonnegative margins.
\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lcc@{}}
\toprule
Label $s$ & Horizontal $4(t-s)+4\lambda+2\eta$ & Vertical $s-t+2\lambda+3\rho$\\\midrule
$t+\tau$ & $-396\lambda+2\eta$ & $102\lambda+3\rho$\\
$t$ & $4\lambda+2\eta$ & $2\lambda+3\rho$\\
$t-\tau$ & $404\lambda+2\eta$ & $-98\lambda+3\rho$\\
\bottomrule
\end{tabular}
\end{center}
Even the nearest wrong label fails by much more than the tolerance $\rho$.

A cover in a frame spans the dividers and all but at most three units of any well. Two covers there would overlap on a divider, where the three squares would require total height $76+17+17>100+5\rho$. More precisely, take a common abscissa as above and add the two separation inequalities in vertical order and the two boundary inequalities. Likewise a cover cannot coexist with a token there. Use a common abscissa in the well and a largest end square of the token, which has width greater than 25. The required height is at least $60+17+25>100+5\rho$. These arguments permit independent flips of every piece.

\proofstep{Counting free pieces}

The complement of the trimmed frame intervals in the expanded strip has total horizontal length at most
\[
E+2\rho+689d+2m\eta.
\]
For each free piece trim each individual square projection by $\rho$ on both sides. The total length remaining per piece exceeds 119. At each abscissa the multiplicity of these trimmed projections is at most six, since their centers would otherwise be vertically separated by at least $17-\rho$ for seven pieces of radius at least $8.5$. Thus the number $f$ of free tokens and covers satisfies
\[
119 f\le 6(E+2\rho+689d+2m\eta),
                   \qquad f\le E+1+40d .
\]
There are at most $q+d+f$ retained frames without a cover, since at least $m-q-d-f$ covers are in distinct frames. There are at least $3q-d-f$ tokens in those uncovered frames. Each such frame has at most three tokens. At least $3q-d-f-2(q+d+f)=q-3(d+f)$ frames therefore have all three. Their triples are disjoint by uniqueness of the tokens. This proves \eqref{local:A.1.1} with room in the constant.

\proofstep{Packing from a perfect matching}

Put the frames in their listed order facing east with center lines at height $44+\lambda/4$. Leave a gap $\lambda$ between successive frames. Give a selected frame its three tokens centered horizontally in the appropriate wells, with the bottom of each bounding rectangle $\lambda/2$ above the top of its well. Each token has horizontal clearance $2\lambda$ on both sides and ceiling clearance $5\lambda/4$. Give every other frame a cover centered horizontally between the terminals, with the bottom of its rectangle at height $82.5$. This leaves more than $0.49$ above the dividers and $0.5$ below the ceiling. Each end clears the terminals by at least one. The strip length needed is $F+(m-1)\lambda$.

The order of the tokens at these positions is determined by the matching. It is not specified by the input. All token and cover bounding rectangles have disjoint horizontal projections, and each can be approached from above through a vertical strip wider than its box by at least $2\lambda$. The frames can be traversed consecutively on their own center line.

\proofstep{A length identity for changing a token}

In a five-arm implementation the long inner spacers have a leading term proportional to the sum of squared radii. The particular coefficients give
\[
2a^2+2b^2+c^2
         =2(13-\lambda)^2+2\cdot11^2+12^2+2\lambda t+665t^2 .
\]
The linear terms independent of $\lambda$ cancel. Thus any two labels have squared-radius sums differing by at most $10^4 m^2\tau^2$. The widths may differ by order $m\tau$. This distinction is useful when allowing a failed token to borrow a different slot at the cost of its own H contacts. It does not by itself supply the required routing.

\section{The binary word and the two rails}\label{detail:A.2}\label{route:sq.2}
\proofstep{Parameters and score}

Use an instance of Appendix~\ref{detail:A.1} with $m\ge q\ge1$. Let $F$ be its total frame length. For the family of explicit words below, let $D$ be twice the number of H's on the B arms. This is the ceiling $U$ of~\eqref{eq:square}. Then $D\le 2\cdot10^{10}m$. Every unrestricted fold of score $D-s$ yields in polynomial time a matching of size at least
\[
q-40000s-2\cdot10^8 .                         \tag{A.2.1}\label{local:A.2.1}
\]
The constant offset can be amortized over copies. This is a lower bound on the matching recovered from a fold. It makes no assumption that the degree bound can be attained.

\proofstep{Word}

Concatenate the even rows $0,2,\ldots,20$ (the A arms) followed by the odd rows $19,17,\ldots,1$ (the B arms). A ranks increase in word order and B ranks increase in reverse word order. A distance of $l$ between two H's means $l-1$ P's. The three five-row lists are

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lll}\toprule
Rows & Center row & Contents\\
\midrule
4--8 & 6 & lower boundary\\
10--14 & 12 & movable pieces\\
16--20 & 18 & upper boundary\\
\bottomrule\end{tabular}\end{center}
We call the two boundary lists rails. Each list has the following program between two guard runs. Index the local H ranks starting at one. Spacer $i$ runs from rank $i$ to rank $i+1$. For $j=0,\ldots,t'$ put a block at local spacer $(10+33j)g'$ with a movement at that index and $19g'$ later, and four numbered marks at offsets $8g',9g',10g',11g'$. Between the blocks use the $14g'$ ranks of an F group with its four activations at $2g',4g'$ on both sides. Here $t'$ is the number of groups on the list under consideration. This gives $g'(39+33t')$ local ranks per row. All unspecified spacers have ordinary length $d$. Each group begins immediately after the second movement of its preceding block. Its first central H is the origin. Group spacer indices are relative to the first rank of the group. Every movement has the same length on its five rows.

The mobile program has $t=40m-15q$ groups, one per square in Appendix~\ref{detail:A.1}. Take the frames in input order, the tokens in element order and then the covers. All pieces have their specified internal order. Use $g=3$ and write $M=3(39+33t)$. On \textbf{each} rail use four groups and $g'=M$, so its length in ranks is $A=171M$. All rows also have $G/2$ guards on either end, at ordinary spacing $d=118$, where $G=1000A$. Thus the maximum row count is $N=G+A$, and the total number of B sites is $10G+2(2A+M)$. This gives the claimed upper bound on $D$ by $M\le4077m$.

Use the scales
\[
\begin{split}
   w&=10000Nd(t+1)^2,\quad h=w+4,\quad B_0=10^{40}(m+1)^{20},\\
   &Z\text{ a multiple of }B_0,\qquad Z\ge100B_0^2w .
 \end{split}
\]
The parameters $\tau,\lambda,\rho$ are those of Appendix~\ref{detail:A.1}. All radii times $Z$ are even integers. At an activation of radius $r$ use $z=rZ$, so the inner and outer lengths are $z^2+d+2h+2$ and $4(z+1)+2h-d$. Here the inner rows are adjacent to the central one and the outer rows are two away. At block $j$ the four successive widths are
\[
V=w/4+10Nd\,u,\qquad u=j+1,-(j+1),(j+1)^2,-(j+1)^2 .
\]
At each width the five distances in row order are $(3V,V^2-V,V,V^2-V,3V)$. All four sum to $w$ on the central row. A block of nominal length $c$ has two movements of length $cZ/2+2w$ each. For two consecutive F groups in the same mobile piece set $c$ equal to the sum of their radii. Between distinct mobile pieces, and before and after the mobile list, the two movement lengths can instead be \textbf{any even integers at least four}, unequal if desired. The four numbered marks remain in every block. Choose polynomially bounded $Z$ and lengths for a polynomial construction.

\proofstep{The boundary and bridges}

Set $Q=F+4000$. Use radii 25 on the lower rail and 75 on the upper. The five block lengths $c$ on each rail in order are
\[
300,\quad 400,\quad F+2200,\quad 400,\quad 300 .
\]
Put $S=400Z$ plus the central intra-program length on one rail, and $P=S/Z$. Thus $P$ differs from $Q$ by only the movement and numbered margins and ordinary steps. Define
\[
H_1=25Z+1000w,\quad H_2=125Z+5000w,\quad H_0=50Z+3000w .
\]
Each link between a guard run and program end has length $200Z+H_i$ on rail $i=1,2$ and $1200Z+H_0$ on the mobile list. The six rows without programs have single guard-to-guard distances as follows.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ll}\toprule
Row & Distance\\
\midrule
0 & $3S$\\
1 & $S^2$\\
2 and 3 & $S$\\
9 & $S+2(50Z+2000w)+2(25Z)$\\
15 & $S+2(50Z+4000w)+2(75Z)$\\
\bottomrule\end{tabular}\end{center}
For the exterior joins let $X=(G/2-1)d$, let $E$ be the sum of all intra-arm lengths plus $20N$, and set $R=2(E+1)^2$. For $0\le i\le18$ the join from the right end of $i$ to the left end of $i+2$ (reversed for odd $i$) has length $S+2X+6(R+20-i)+40-2i-2$. The join between rows 20 and 19 has length $2R+1$ and both P tails have length $(E+1+\sum J_i)^2+1$. This specifies one binary word with free ends.

\proofstep{Recovering columns and pieces}

If $s\ge M/672$, return the empty matching, since $M\ge 2475m$. Otherwise the arguments below apply.

Put $T=2A+M$. The difference of A and B counts is $G+T$. There are $G+T+s$ contact paths including isolates by Appendix~\ref{detail:A.3}. On each B arm with deficit $s_j$ at least $G-s_j$ paths have a degree-two visit, all on distinct paths for that arm. Thus at least
\[
G-9T-10s\ge G-37A
\]
paths visit all ten B arms at degree two. The proof of Appendix~\ref{detail:A.3} now applies. Terminal bends lose at most $38A+2$ paths at each end. Straight continuations force the complete incidence path with only adjacent rows sharing contacts. More than $880A$ full columns bracket all programs in common rank order, in the sense that the first and last are in the two guard runs on every row. Indeed the maximum row count is $1001A$ and the guard runs have $500A$ ranks each.

Separately on every five-row list use the two-B argument of Appendix~\ref{detail:A.3}. With $s'$ the deficit of those two arms at most $6s'$ ranks per row are omitted from a common ordered list of five-site columns. This extraction includes the two bracketing columns restricted to the five rows, since they have straight visits on both B arms. The four-width argument of Appendix~\ref{detail:A.3} and the $10g'$ end clearances of Appendix~\ref{detail:A.3} discard at most $672s'/g'$ groups on that list. In particular \textbf{all eight rail anchors survive}. At most $672s/g$ mobile pieces have any group discarded. The proof uses no assumption on the lengths of the two movements between pieces. The guard links count as extra movements with the required separation from the end blocks.

For all retained F groups the activated polygons have disjoint interiors, including between lists and with the wall on rows 0--2. The area, trim and corner arguments of Appendix~\ref{detail:A.3} apply at precision $1/B_0$. In common $Z$ units, each full group of radius $r$ has four guaranteed signed squares with both coordinates of magnitudes between $2r/B_0$ and $r(1-5/B_0)$ about its central origin. The full-to-full argument of Appendix~\ref{detail:A.3} permits unequal radii. In particular the maximum-norm separation of any two distinct full origins of radii $r,r'$ is at least $(r+r')(1-5/B_0)$. Each intact mobile piece has a single signed cardinal direction and the successive F displacements differ by at most $21\cdot44/B_0$ from the ideal steps in that direction. The first-hit proof uses radii at least one, which holds here.

These extractions are effective. Follow the observed contact components, use the straight visits on the two B arms to select the local columns, and compare the indices and skip budgets in Appendix~\ref{detail:A.3}. With all groups of a piece present, the main direction can also be read from the first two origins.

\textbf{Trapping.} Between the first and last full columns join the two central rail subwalks by the contact segments on rows 6 through 18. This is a simple polygon. By the exposed-end argument of Appendix~\ref{detail:A.3} the portions of rows 7 through 17 between these columns lie inside, apart from their endpoints. In particular every mobile group origin and all the recovered mobile squares are inside. To see this last detail, the bracketing columns occur among the local columns, and their ranks are far inside the guard runs. The local activation intervals lie between these columns on their inner rows, and hence also on their boundary rows. The resulting polygons are bounded by interior subwalks and internal contact segments. The interiors cannot leave the rail polygon.

\proofstep{Confinement to a height-100 strip}

Use $Z$ units, with $e=\rho/10^4$ and $\eta=e/10^4$. All direct timing errors below, including guard offsets, are smaller than $\eta$. Indeed $Q<5000(m+1)$, $0\le P-Q\le(25w+Nd)/Z$, and $(10^5w+100Nd)/Z<\eta$. Also $10^6/B_0<\eta$. For the large square on rows 0--2, the missed area and perimeter excess estimates in Appendix~\ref{detail:A.3} hold at precision $\eta$. For example
\[
\big(P+(2Nd+2)/Z\big)^2-P^2+1/Z^2<\eta^2/100
\]
by the displayed bounds. The four-corner parametrization proved in part 5 of Appendix~\ref{detail:A.3} therefore applies. A perimeter arc of length $P$ on a square of side $P$ meets at most one corner in its interior. Reverse the arc if necessary so that the shorter portion next to this corner comes first.

After an isometry, reversing the calculation from both ends if needed, the ideal endpoints are $(0,-\ell)$ and $(P-\ell,0)$ on the square $[0,P]\times[-P,0]$, with $0\le\ell\le P/2$. Endpoint errors including the contact lines are below $e/10$. Write $b=25$ or $125$ for the lower and upper rail, respectively. The four nominal longitudinal parameters are $500,900,P-900,P-500$ up to $\eta$. They are the same in either traversal order. For any point on the central rail whose elapsed distance from the first column is $u+b$ we have
\[
|x|+|y+\ell|\le u+b+e,\qquad
      |P-\ell-x|+|y|\le P-u+b+e.                       \tag{A.2.2}\label{local:A.2.2}
\]
At the four origins we can use the nominal $u$ directly. In particular the total rail length is $P+2b$ up to $e$. For each anchor of radius $r$,
\[
x\le-r+e\qquad\text{or}\qquad y\ge r-e.    \tag{A.2.3}\label{local:A.2.3}
\]
Otherwise its southeast guaranteed square intersects the trimmed wall. The extreme east and south sides are excluded by \eqref{local:A.2.2} since the anchor parameters are at least 499 from the ends.

At the last lower anchor $x>0$, so $y\ge25-e$. A lower anchor with $x\le-25+e$ would now incur at least $50-2e$ extra horizontal and $50-2e$ extra vertical variation in total, whereas the available extra length is only $50$ up to errors. Thus every lower anchor has $y\ge25-e$, and $\ell\le500+2e$ by the first one. The upper anchors at parameters 900 and $P-900$ have $x>0$ and hence $y\ge75-e$. By \eqref{local:A.2.2}, at these parameters the lower and upper horizontal errors from $u-\ell$ are at most $2e$ and $50+2e$. The lower height is at most $25+e$. Since the separation of the corresponding origins must be at least $100-e$, the upper height is at least $125-2e$.

It follows throughout the portion of each rail between the middle two anchors that
\[
|y-b|\le10e,\qquad |x-(u-\ell)|\le12e.       \tag{A.2.4}\label{local:A.2.4}
\]
Indeed the two endpoint heights there are at least $b-2e$, while the total vertical variation is at most $\ell+2b+3e$. A dip to $b-10e$ would already exceed that variation. The upper bound follows by adding \eqref{local:A.2.2}, then the horizontal estimate by either inequality.

All other boundary points of the rail polygon lie within Manhattan distance 1100 of one of the two ideal endpoints, by their path lengths from the bracketing columns. Put $z=x+\ell$. In the region
\[
2000\le z\le P-2000
\]
only the parts of the boundary in \eqref{local:A.2.4} can occur, since $\ell\le500+2e$. Every vertical section of the enclosed region there is contained in $[25-10e,125+10e]$. This uses only the extreme boundary heights on that line and does not require either subwalk to be a graph. Everywhere in the polygon the rough bounds $-1200\le z\le P+1200$ and $-1700\le y\le1200$ hold, by the endpoint neighborhoods and \eqref{local:A.2.4}.

\proofstep{Cutting off the ends effectively}

Use the vector from the second lower anchor to the third, in rank order, to select the forward cardinal axis by largest projection. Choose its perpendicular sign toward the upper anchor. Place the second lower anchor at $(900,0)$ in these coordinates. This is within $20e$ per coordinate of $(z,y-25)$ throughout, reflecting $z$ to $P-z$ first if the analysis used reversed order. No estimate of the unknown corner location is needed.

Discard any remaining piece with any origin outside the longitudinal interval $[2100,Q-2100]$ in those coordinates. The number of such pieces is at most $10^6$. Indeed one offending origin per piece lies in one of two boxes of side 4000 at the two ends, by the rough bounds above. Distinct such origins are more than 16 apart in maximum norm since their radii are at least $8.5$. Subdividing each box into cells of side 10 suffices.

For every remaining square the entire guaranteed part is in the region where \eqref{local:A.2.4} bounds the polygon, since its radius is at most 44. Therefore the ideal box about its observed origin fits in $[0,Q]\times[0,100]$ up to $40e$ on each side. We used only the four guaranteed signed squares, each reaching within $e$ of its far sides. Replace the centers within each piece by their exact ideal positions, keeping its first origin and its observed cardinal direction. This adds at most $30\cdot21\cdot44/B_0<e$ error. All interpiece separation errors are below $3e$. The resulting ideal positions meet the two Appendix~\ref{detail:A.1} hypotheses with tolerance $\rho$, $E=4000$, and
\[
d_{\rm lost}\le672s/3+10^6 .
\]
Equation \eqref{local:A.2.1} follows immediately from that lemma. All tests and coordinate comparisons may be performed on polynomial-bit rationals.

\proofstep{Drawing the rails and leaving a free rectangle}

Here are all the paths for a realizing drawing except for the interior of the mobile program. Use physical units and put $K=1000w$. Draw guards horizontally through $x=0,S$ at heights $i$ for the two inner ends of the guard runs. Draw rows 0,1,2,3 exactly as in Appendix~\ref{detail:A.3}. Put the two rail programs on straight horizontal axes using the numbered blocks and F protrusions of Appendix~\ref{detail:A.3}. For each of their rows $i$, go from $(0,i)$ east to $100Z-i$, north by $H_1$ or $H_2$, then east to $200Z$. Use the reflected reverse at the other end. The two rail projections have the same anchor positions, up to the common margins already computed. Their vertical separation is $100Z+4K+12$ between center lines, clearing the combined radii and the $2w$ group margins. The lower rail clears row 3 by the extra lift $K$.

Approach the mobile program the same way, rising at $100Z-i$ by $H_0$ and continuing to $1200Z$. Use the symmetric other end. Row 9 rises at $100Z-9$ by $50Z+2K$ and row 15 at $100Z-15$ by $50Z+4K$. Between $1050Z$ and $S-1050Z$, lower row 9 by $25Z$ and raise row 15 by $75Z$. These two extra jogs give the precise bridge lengths.

The five mobile lanes and these two bridges pass through the anchor pairs. The top of a lower anchor box is at most $6+50Z+K+2w$, and the bottom of an upper anchor box at least $18+50Z+5K-2w$. The bridges and mobile lanes fit in this gap. The jogs at $1050Z$ and its reflection are clear since the nearest anchor has horizontal extent at most $75Z+2w$ about a center within $w\cdot100$ of $900Z$ or its reflection. Between the jogs the two bridges stay at least $K$ minus the small lane and numbered-mark widths from the rail center lines. The initial vertical rises are ordered because heights increase and the turning abscissas decrease with row number. The exterior joins and tails of Appendix~\ref{detail:A.3} fit at the chosen lengths.

Translate the point $(1200Z,25Z+3K+12)$ to the origin. This leaves a completely empty rectangle for the mobile program of width $S-2400Z$ and height $100Z$, except for the prescribed endpoint columns. The five mobile rows enter at $(0,25Z+i-12)$ and leave at $(S-2400Z,25Z+i-12)$ for $10\le i\le14$. A drawing confined to the interior except for those endpoints will therefore suffice. Its width allowance in $Z$ units exceeds the total frame lengths by at least 1600. Each anchor and each guard contact can be retained.

This finishes the boundary drawing. The arbitrary-permutation routing in Appendix~\ref{detail:A.4} is independent of the proof of \eqref{local:A.2.1}.

\section{Geometric details of the strip argument}\label{detail:A.3}\label{route:sq.3}
We justify the geometric assertions used in Appendix~\ref{detail:A.2}, beginning with the extraction of columns. Each of the 21 arms has between $G=1000A$ and $N=1001A$ H ranks, including $G/2$ guards on each end. A ranks are read along the word, B ranks in reverse. The ten B arms are the odd rows. The alphabet says nothing about the rows in space. We must derive the required structure from a score $D-s$.

\proofstep{1. Can an unrelated arrangement saturate the minority color?}

The square lattice is bipartite, so only A to B contacts are possible. Every H is internal with two backbone neighbors, both P. Thus $D$ is an upper bound and $s$ is the sum of all B degree shortfalls from two. No P has two H neighbors \textbf{along the backbone}, by the spacings.

The contact graph is a linear forest. Four H's cannot occupy one unit face since the disjoint backbone portions joining the two A corners and the two B corners would connect alternating endpoints in the complementary disk on the sphere. At a bend with two degree-two neighbors the fourth corner would have to serve both these neighbors as a backbone P, impossible. This proves the bend rule and excludes cycles, which have to bend somewhere.

Use the contacts as additional edges in the drawing of the backbone. Unit lattice edges cannot cross. Both P tails lead into the exterior of the finite core by their lengths. Indeed a connected drawing of length $L$ has all its bounded faces inside a box containing at most $(L+1)^2$ lattice sites. We can join the two ends outside to close the backbone to a Jordan curve. The tails themselves, added as pendant paths, do not split the exterior. On each of the two pages cut out by the curve, the contacts are monotone between the A and B orders, by alternation of endpoints. In particular edges with different endpoints on both lists have the same strict comparison at both ends. At an H of contact degree two, the contacts are on opposite pages precisely when the two contacts are straight through that H. This follows by considering the four directions taken by the two backbone and two contact edges.

\textbf{A direct check of the forest on arms.} Remove all joins, tails and closing arc, retaining arms and contacts. The retained length is at most $E$ in Appendix~\ref{detail:A.2}. All removed runs are in the common exterior face apart from endpoints. Each join has more interior sites than any bounded face can hold. The same holds for tails and the closing arc was chosen outside. Contract each arm to a vertex in the surface drawing. Such contractions preserve the faces. The gaps between successive vertices around the old circle, including the closing gap, are all in that same face.

Let $n=21$ and let $a_+,a_-$ be the numbers of contact edges on the two pages, keeping parallel edges. Write $c_+,c_-,c$ for the component counts of the two page graphs and of their union, including isolates. Euler's formula gives $a_++a_--n+c$ faces other than the gap face for the union. Each such face is confined to one page, since the only parts of the circle away from vertices are gaps. Conversely the faces of a page graph alone other than its outside face are exactly these gap-free faces on its side. To see this, view the other page as empty. All open gaps communicate across that empty disk. Every face disjoint from the open gaps lies in the first disk and is unchanged upon drawing the other page. Thus
\[
a_++a_--n+c=(a_+-n+c_+)+(a_--n+c_-).
\]
Make a node per page component and one edge per arm joining its two nodes. This graph has $c_++c_-=n+c$ nodes, $n$ edges and $c$ components, so is a forest. In particular two arms cannot share both pages.

On a contact path restrict to the portion from its first to last degree-two B. If there is more than one such visit, all strictly intervening sites are straight, by the bend rule. In the forest just constructed an intervening site traverses the edge of its arm, and a contact stays at the page node. Include also the first and last B arm edges, traversing them formally into and out of the appropriate page even if those B's bend. Successive arm edges have different colors, so the traversal never immediately reverses. It is a simple path. In particular each B arm has at most one degree-two visit on any given contact path.

For three successive visits $b_1,a_1,b_2,a_2,b_3$ starting with B, compare $b_1a_1$ with $b_2a_2$ on one page, and $a_1b_2$ with $a_2b_3$ on the other. The same strict order holds between successive B arms and the corresponding A arms. Hence the B visits can be oriented in increasing order. This comparison concerns arms, not individual ranks.

\proofstep{2. Can the long guards conceal large shifts?}

Return the empty matching if $s\ge M/672$ as in Appendix~\ref{detail:A.2}. Otherwise let $T=2A+M$. The contact forest has $G+T+s$ components, by subtracting the edge count from the vertex count. At least $G-s_i$ different paths visit B arm $i$ at degree two, where $s_i$ is its deficit. A union bound leaves at least
\[
H=G-9T-10s\ \ge G-37A
\]
paths visiting all B arms at degree two. They traverse the same nine internal A arms between them, by uniqueness of the incidence path between the first and last B arm edges. Two such contact paths have the same strict rank comparison at every arm in this segment, by successive page comparisons.

At the first B, the second contact of a bend lies on the page of the contact with the first internal A. Except at two extreme ranks, the latter contacts of other paths bracket the second contact inside the same A arm. Every such bend consumes an extra rank on that arm, since paths are disjoint. Thus at most $N-H+2\le38A+2$ of these first B's bend. The last B obeys the same bound. There is a path with both ends straight. The incidence path now extends at both ends to use all 21 edges of the forest, without reversal. The extra A arms are first and last in order by comparing to the next same-page contact, just as above. Consequently \textbf{all} contacts are between adjacent rows, with alternating pages. More than $880A$ disjoint full straight columns occur in common strict rank order across all rows. At most $121A$ ranks per row are omitted, so the first and last of these columns are in opposite guard runs on every row.

For a five-row list write $n'$ for its common arm count. On one of its B arms let $l$ sites have degree below two, $f$ bend toward the outer A and $a$ toward the central A. Use primes for the other B arm. Distinct degree-two sites of this B cannot share an A neighbor. Such an A would bend on a single page with two degree-two neighbors. Counting occupied outer sites gives $n'-l+f-a\le n'$. The number of occupied middle sites is $n'-l+a-f\ge n'-2l$. Each inward bend needs at least one middle neighbor of degree one, unavailable to the other B. Hence $a\le 2l'$ and $a'\le 2l$. At least $n'-2(l+l')$ middle ranks are shared by degree-two sites on both sides, of which at most $a+a'$ touch inward bends. The rest give straight columns on all five rows. Take all these columns, including the two global brackets. Their order is common by page monotonicity and they omit at most $6s'$ ranks per row, where $s'$ is the two B arms' combined deficit.

For two columns and any two boundary rows in their range, the boundary subwalks and column segments form a simple polygon. Every intervening row has its open subwalk between the columns inside it. The opposite continuation from the first column leads to an exposed end without touching this polygon again, since ranks are strictly ordered. Thus it is on the exterior side. The path crosses the column transversely so its other direction enters the interior and cannot leave before the other column. For successive five-row columns the resulting four-step polygons have disjoint interiors. Adjacent ones are on opposite sides of their common column by this transverse crossing. Nonadjacent ones cannot nest since the end column of either can reach an exposed end without meeting the other. The central walk cuts each into two polygons on consistent sides of the central walk. Consistency follows along each common column, where the central walk is straight. Polygons from disjoint lists or from rows 0--2 have disjoint boundaries and cannot nest by the same exposure argument.

\proofstep{3. Could a long P run support the wrong numbered mark?}

Fix a five-row list with spacing parameter $g'$ and $f_0$ omitted ranks per row. In each interval between successive local columns, count every skipped rank on all five rows as cost. Total cost is at most $5f_0$. All programs are bracketed. For one inner row, take for each block the interval range covering its four numbered spacers. At most $2f_0/g'$ blocks are lost by removing all that share an interval with another range. Indeed an interval shared by $k\ge2$ ranges includes a numbered spacer from each such block and skips at least $(k-1)g'$ ranks on this row. Discard remaining ranges costing at least $g'/4$, losing at most $20f_0/g'$ more.

The four spacers occur in distinct intervals. The span of spacer indices on any row of the range is less than $3g'+g'/4$, since the interval count is at most $3g'+1$. There is at most one central movement and at most two non-numbered outer exceptions in this span, counting guard links. Each single interval contains at most one mark per row. At least one inner numbered spacer therefore has no such exception on either boundary. Its $V^2-V-1$ open sites require perimeter at least $4+4\sqrt{V^2-V-1}>4V$ by the bounding box and the arithmetic-geometric mean. The outer and central boundaries must \textbf{both} have a numbered spacer as $4+3(0.251w)+2Nd<4(0.249w)$. Their $8g'$ clearance rules out exceptions on both boundaries throughout this range. Thus both use all four numbers of a single block in order.

With inner, outer and central indices $i,o,c$ starting at one, perimeter gives $4V_i<4+3V_o+V_c+2Nd$. The width formula is $V_j=w/4+(10Nd)u_j$, where $u_j$ runs through $j,-j,j^2,-j^2$. Since $10Nd>4+2Nd$ the two signs force $4i=3o+c$ and $4i^2=3o^2+c^2$. Subtraction gives $3(o-i)^2+(c-i)^2=0$. Both inner rows now synchronize with the very same central spacer intervals.

Allow the looser loss $23f_0/g'$ on each inner row. Remove groups next to lost blocks, at most $92f_0/g'$. Between the last synchronized number before each remaining group and first after it, discard ranges of cost at least $g'/4$. The ranges are disjoint, losing at most $20f_0/g'$ more. Within each surviving range every spacer index minus its interval ordinal differs from the corresponding value at the initial synchronized spacer by at most the total skips on its row. This includes the two endpoint intervals. Since marks are at multiples of $g'$, distinct marked indices cannot meet or reverse across rows. An inner activation with more than $z^2$ open sites now needs its own outer activation. No central movement is present in that interval, so without the outer activation the perimeter would be at most $4+2Nd$. All central subarcs used by these activations are within the ordinary central portion of the group between its two bounding movements.

The loss per list is at most $112 f_0/g'\le672s'/g'$. Both rails use $g'=M>672s$, so every anchor survives. For the mobile list this costs at most $224s$ groups. Discard every touched mobile piece.

\proofstep{4. Can an intact piece turn a corner?}

Normalize a surviving activation by its own $z=rZ$, writing $\epsilon=1/B_0$. The four polygons of that group each contain more than $z^2$ interior lattice sites before scaling. Their normalized areas exceed one by Pick's formula. They have perimeter at most
\[
(4+4(z+1)+2h-d+2Nd)/z <4+0.03\epsilon^2.
\]
The box side lengths therefore differ from one by less than $\epsilon$, and area missing from the box is below $0.016\epsilon^2$. The sum of side lengths is at most $2+0.015\epsilon^2$ and their product at least one, giving these bounds by the quadratic formula. In each coordinate, the measure of lines on which the interior slice has multiple components is at most $0.015\epsilon^2$. Indeed a generic such line costs at least two extra boundary crossings beyond the two required on each line through the box. Integrating crossings counts the corresponding part of the perimeter.

The box trimmed by $\epsilon$ on all sides lies strictly in the polygon. Otherwise an exterior point at depth greater than $2\epsilon/3$ can be joined through the exterior to its first maximum-norm displacement $\epsilon/3$. Such a point also exists if the trimmed box meets the boundary. In one projection the path spans $\epsilon/3$. For each generic single-component slice there, the exterior point on that slice forces at least $\epsilon/3$ of its length to be absent. This exceeds the missed-area budget after integration.

Take the origin at the first central H of the group. All four boxes contain a point within $Nd/z<\epsilon/10$ of the origin. Each polygon therefore contains a signed copy of $[2\epsilon,0.45]^2$. All four signs must be represented once, by disjointness. Each box can extend at most $3\epsilon$ in a direction opposite its assigned sign, since otherwise the trimmed box would contain the point with both magnitudes $2\epsilon$ of an adjacent sign. Thus all four signed copies of $[2\epsilon,1-5\epsilon]^2$ are inside.

\textbf{Direct corner test.} In the square of radius $0.4$ about the origin each of its corners can be reached from the corresponding central attachment through that polygon's interior, staying inside the reading square until the last point. To prove this reflect axes so the assigned corner is positive in both coordinates. Choose a vertical line $x=u$ and a horizontal line $y=v$ with $0.2<u,v<0.3$ on which the polygon's open slices are each single intervals. Such choices exist by the crossing estimate. Their intersection is in the guaranteed square. Start just inside the polygon from the midpoint of an edge of its central subarc. Follow an interior path to $(u,v)$ until first reaching either line. Prior to the hit both coordinates are bounded above by $0.3$ and below by $-3\epsilon$ by the box bounds. At the hit continue within the slice straight to $(u,v)$, then through the guaranteed square to the corner. This proves the test without any assumption about how a thin entrance winds.

Return to units of $Z$. The four signed squares imply separation of distinct origins of radii $r,r'$ by at least $(1-5\epsilon)(r+r')$ in maximum norm. Indeed on either axis let $r\ge r'$ by swapping. For a positive displacement of the smaller origin, same-sign positive intervals overlap from displacement zero to $(1-5\epsilon)r-2\epsilon r'$. Opposite-sign intervals overlap from $2\epsilon(r+r')$ up to $(1-5\epsilon)(r+r')$. These ranges overlap since $1\le r',r\le75$. Use reflection for negative displacement and choose signs independently in each axis. This proof applies also to different lists.

Between successive origins in one intact piece the central length is at most $r+r'+(5w+Nd)/Z<r+r'+\epsilon$. Hence the displacement has one main signed axis, with both the error on that axis and transverse drift at most $(5(r+r')+1)\epsilon\le441\epsilon$ for mobile pieces. At an interior origin both neighbors are outside its reading square of radius $0.4r$. The first hit toward either must be on the side facing its main displacement. A hit on a transverse side would need at least the main displacement plus $0.8r-441\epsilon$ of path, already too much. A hit on the opposite side costs even more.

The portion of central walk between these two first hits cuts the reading square into two parts. The attachment subarcs are all on that portion because they stay within $Nd/Z$ of the origin. No continuation along this walk enters the polygon interiors, by the interval decomposition of part 2 of this section. By the direct corner test each side of the cut therefore has exactly two corners, from the two activations on that side. Neither hit can be a corner. The hits are on opposite sides. This gives the same signed forward direction on consecutive steps, as required. The two ends of a piece need no continuation property. This argument uses no assumed direction or first hit across a flexible interpiece movement.

\proofstep{5. Can the mobile pieces escape the strip?}

The two global brackets give the row 6 to row 18 polygon, using just these two rows as its longitudinal boundaries. The central mobile origins are between the brackets, hence inside by part 2 of this section. The polygon boundaries for every retained mobile activation lie in its interior. The corresponding subwalks are on intermediate rows, and the short column segments cannot cross the rail polygon or reach its end columns. Thus all guaranteed squares lie inside as well. The same argument for non-nesting in part 2 of this section keeps the rail activations separate from the large wall even if the two groups of rows are very far apart in space.

For the quantitative confinement use the calculation in Appendix~\ref{detail:A.2}. Here are additional checks on its hypotheses and fine error margins.

\begin{itemize}
\item The large wall encloses at least $S^2-1$ sites. In $Z$ units its perimeter is at most $4P+(4Nd+4)/Z$. With $\eta=\rho/10^8$, the area missing from its box is less than $\eta^2/100$, the side errors from $P$ are below $\eta/10$, and perimeter excess is below $\eta^2/100$. These follow as in part 4 of this section, using $P<5000(m+1)$ and $(2Nd+2)/Z<1/B_0^2$. The trimmed box of margin $\eta$ is interior by the same slice argument.
\item Ideal square corners have boundary representatives at Manhattan distance below $3\eta$ by starting at trimmed corners and going out to a box side. They must occur in cyclic order, as the other order costs at least $6P-24\eta$. The four successive arc lengths lie between $P-6\eta$ and $P+20\eta$ by the total length. For a point at arclength $a$ along one arc, distances to its ideal endpoints are bounded by $a+3\eta$ and $P-a+23\eta$. Thus the longitudinal position differs from $a$ by at most $23\eta$ and transverse distance is at most $13\eta$ by adding the bounds. Following the square perimeter at unit speed from the first corner gives error below $200\eta$ even with all preceding length errors. Row 2 has length $P$ up to $2Nd/Z$. The two bracket sites on each central rail are within another $20/Z$. This proves the endpoint estimates in Appendix~\ref{detail:A.2}, including the case when row 2 goes around a corner.
\item At the last lower anchor, $x\ge P-500-\ell-25-e>0$. The lower length budget forbids also reaching $x\le-25+e$ anywhere, since reaching $y\ge25-e$ already consumes its vertical slack. After the first lower anchor bounds $\ell$, both middle upper anchors must be over the wall. Their horizontal errors of $50+2e$ are insufficient to separate them from the corresponding lower anchors by $100-e$. The required height follows. Total variation between the bracket sites then excludes dips between these two anchors on either rail. No bound on the \textbf{mobile} path length is used here.
\item For either choice of traversal direction the end boxes used for discards have longitudinal extent below $3301$ and vertical extent below $3000$ in the wall coordinates. The shift to the second observed anchor costs at most $20e$ per coordinate. Two boxes tiled by $400^2$ cells each suffice. An origin not discarded has margin at least $99$ to the ends of the central region, more than the maximum mobile radius. Each of its ideal squares after straightening respects strip boundaries within $41e$ and pairwise separation within $3e$ since $30\cdot441/B_0<e$. Both are below $\rho$.
\item Thus Appendix~\ref{detail:A.1} applies even with arbitrary reversals, unaccounted-for folded remnants and $4000$ extra width. The matching deficit is bounded by
\[
150(224s+10^6)+3(4001)<40000s+2\cdot10^8 .
\]
For the empty-matching fallback $40000s\ge40000M/672>q$. Every comparison can be made directly on integer lattice coordinates or rationals. The unknown corner parameter never has to be computed.
\end{itemize}
\proofstep{6. Are the prescribed lengths and end contacts realizable?}

Here are explicit local details that allow checking the forward construction without the switch and turn gadgets in older notes. Use physical lattice units.

\textbf{Activation.} On one side put the outer lane at height zero, the inner at $-1$, central at $-2$, and direct travel to the right. Write $W_0=z+1$. For the backward protrusion set $l=d-W_0$, for the forward one set $l=0$. The outer walk goes via
\[
(0,0),(0,h),(l,h),(l,h+W_0),(l+W_0,h+W_0),(l+W_0,h),(d,h),(d,0)
\]
with repeated consecutive points suppressed. Its length is $2h+4W_0-d$. On the inner lane replace the second eastward step by going up from $(1,-1)$ to $(1,h+1)$, visiting every site of
\[
[l+1,l+z]\times[h+1,h+z]
\]
once ending at $(2,h+1)$ and descending to $(2,-1)$. The total length is $d+2h+2+z^2$. Both abscissas belong to this rectangle even for the backward protrusion since $z>d$. For a rectangle of even width, traverse the nearest row and snake in vertical pairs of columns through the remaining rows, returning to the start. Delete the edge between the two specified sites on the nearest row of this cycle. Use backward then forward protrusions and reflect the pair for the other side. The two on one side extend away from each other. The central lane goes straight. Each projection beyond the activated spacer on the outer lane begins at height $h$ or above.

\textbf{Numbered marks.} For width $V$, the outer walk goes up, across, down by $V$ each. On the inner lane the rectangle is $[1,V-2]\times[0,V-1]$, entered and left at $(1,0),(2,0)$ by replacing the second eastward edge. This gives length $V+(V-2)V=V^2-V$ and fits under any activation overhang. The central lane advances by $V$. Consecutive marks are separated by at least two ordinary spacers since $g'\ge3$. This matters as abutting marks would reuse a vertical segment. The four widths sum to $w$, and there are $19g'-5$ ordinary steps of length $d$ between the two movements of a block. A full group has $14g'-1$ internal spacers. Exactly $10g'-1$ initial and as many final ordinary spacers finish the rank count, since
\[
2(10g'-1)+(t'+1)(19g'+1)+t'(14g'-1)=g'(39+33t')-1 .
\]
A full group lies within its $rZ+2w$ box. Inside one piece successive origins are separated by $(r+r')Z+5w$ plus ordinary steps, so even with both overhangs the boxes clear. The same is true at the straight frame-to-frame gap. No prescribed turn occurs inside a group.

\textbf{Wall and joins.} The outside guard ranks run horizontally from $-X$ to 0 and $S$ to $S+X$ on row $i$ at height $i$. Between them row 0 goes down by $S$, right by $S$, up by $S$. Rows 2 and 3 go straight. Row 1 goes straight except that the edge from $(1,1)$ to $(2,1)$ visits the rectangle $[1,S-1]\times[1-S,0]$ through the two adjacent sites at height zero. Traverse its top row, snake through the remaining rows except the left column and return up that column. The height is even, so this cycle works despite the odd width. Deleting the top edge gives the required path. The resulting length is $S+S(S-1)=S^2$.

After translating by $X$, write $C=S+2X$. For $0\le i\le18$, put $u_i=R+20-i$. Route from $(C,i)$ to $(0,i+2)$ via
\[
(C+u_i,i),(C+u_i,20+u_i),(-u_i,20+u_i),(-u_i,i+2).
\]
Reverse odd routes. The length is $C+6u_i+38-2i$. The nested order is strict. The bar beyond the right ends of rows 20 and 19 extends by $R$ and returns one row below, of length $2R+1$. Straight westward tails from the left ends of rows 0 and 1 clear all joins. The programmed sections stay strictly inside the two end lines with height below the lowest overhead bar. These drawings join all rows into one open word. All guard columns attain both contacts at every B rank. Away from guards the only B ranks are the two inner lanes per programmed list. Every aligned five-lane column attains its four contacts.

\textbf{Interpiece travel.} The two bridges in Appendix~\ref{detail:A.2} have no internal H ranks, so have no alignment obligation in the strip. For heights measured from the translated base of Appendix~\ref{detail:A.4}, their central portions are strictly below 0 and above $100Z$ respectively. The approach with center at $25Z$ and the last exit are straight at the two mobile ports. Within an object column, all passages around the object belong to the same mobile list. Each earlier pass dips below the object. Its depth and both its abscissas are nested with the next, so even the horizontal segments leading into later dips clear earlier verticals. The later straight passes go over the object. The movement adjustments are on the object's \textbf{own} eastern approach, strictly inward from all earlier verticals. This is why no permutation has to be encoded by crossings.

At the end of an adjustment fan a lane offset $i$ incurs extra fixed length $2|i|(8d_0-1)$ for the two horizontal moves combined. The variable excursions use disjoint pairs of levels within each lane and transverse intervals of width at most $d_0$ separated by $8d_0$ between lane starts. Since $\lfloor Z/4\rfloor\ge \lceil Z/5\rceil$, the middle half has room for the required number of choices. Parity is automatic because endpoints of a movement have equal checkerboard color in a given lane. Reverse traversal on B arms reverses the whole adjusted path.

\textbf{Labels of unequal length.} Only the internal H placements in a wrong token are forfeited. Its neighboring movement is geometrically longer or shorter by the original minus the drawn token length, computed separately in each lane. The combined segment spells the original word exactly. Even if an H moves into the geometric movement, the segment's two endpoints retain their ranks. In the formula for the squared radii, the coefficient linear in $t$ apart from $2\lambda t$ is $-26+506-480=0$. The remaining size correction fits in a single adjustment because $J/Z^2$ is between the squared-radius error scale and the available $\lambda/5000$. Each token spans exactly $5(14g)+4(19g)=438$ ranks, counting both endpoints. Giving up all four contacts on every one of them is conservative. Any incident accidental extra contact can only add to the count. The operation changes no prescribed distance in the word.

\proofstep{Length of the word}

For the fixed scale of Appendix~\ref{detail:A.4}, $N=O(m)$, $w=O(m^3)$, $Z=O(m^{43})$ and $S=O(m^{44})$. Activation lengths are $O(Z^2)$, as are the flexible movements since $(m+1)^2\tau^2<1$. Thus $E=O(m^{88})$ including the $S^2$ chamber. The fixed number of joins have length $O(m^{176})$ and the two tails give a total word bound $O(m^{352})$. The degree of this polynomial makes the construction impractical. The asymptotic argument uses an explicit word throughout. One can translate a fold to start at the origin without changing its score or imposing an end condition.

\section{Routing the five lanes}\label{detail:A.4}\label{route:sq.4}
We complete the mobile drawing of Appendix~\ref{detail:A.2}. There is no restriction on the permutation of the tokens relative to their places in the word. The key is to make many horizontal passes with \textbf{no intermediate H's needed for the turns of those passes}. At a prescribed rectangle all earlier passes go underneath it in nested order, the pass assigned to it traverses the piece, and later passes go over it.

\proofstep{Realization bound}

Fix the word of Appendix~\ref{detail:A.2} with the following choices. Write $J=10^5(m+1)^2\tau^2 Z^2$. Use $Z=100B_0^2w$ from Appendix~\ref{detail:A.2}, or any larger polynomial multiple of this value. Between consecutive frames use a straight block of nominal length $88+\lambda$. In every other block \textbf{between pieces}, and in the two outermost mobile blocks, give each of the two movements the common length $J$. Keep the internal blocks of each piece as in Appendix~\ref{detail:A.2}. These lengths are even integers. They depend only on the instance.

Select any $q$ frames. Assign the $3q$ tokens bijectively to the $3q$ wells of these frames in any order, and assign the covers to the other frames. Let $b$ be the number of tokens assigned to a \textbf{different label}. There is a fold of the one word with score at least
\[
D-1800 b .                          \tag{A.4.1}\label{local:A.4.1}
\]
In particular a perfect matching realizes the full degree bound. In a disjoint union of matching instances we can use a perfect matching on every solvable part and arbitrary placements on the remaining parts, at a loss at most 5400 times the sum of their class sizes.

The construction below uses ordinary nonconsecutive HH contacts. Part 6 of Appendix~\ref{detail:A.3} details the lane templates and joins.

\proofstep{The coordinates and the spaces between them}

Use $Z$ units until lane construction is discussed. Let $W=S/Z-2400$ be the mobile width, so $F+1600\le W<F+1601$. The rectangle has heights 0 to 100. Its left and right central ports have height 25, with the other lanes at spacings $1/Z$. Use the perfect-packing layout of Appendix~\ref{detail:A.1} starting at $x=800$. \textbf{For the drawing only} give each token the radii of its destination. Each object above a frame (token or cover) has a bounding rectangle $[l,r]\times[B,T]$ in this layout, with center height $h_c=(B+T)/2$. There are $k=m+2q\le3m$ such objects. Assign them indices $j=1,\ldots,k$ in mobile word order, regardless of physical position.

\begin{itemize}
\item The frames have center height $44+\lambda/4$ and successive gaps $\lambda$. Their eastern end is before $F+801$.
\item For each token, $B=74+t+3\lambda/4$ where $t$ is its target parameter. Its top is $100-5\lambda/4$, and it has $2\lambda$ free on each side in its well. For a cover, $B=82.5$ and $T=99.5$, with at least one unit of horizontal clearance to either terminal.
\item The columns $[l-\lambda,r+\lambda]$ are disjoint, with gaps at least one unit between columns since successive objects have at least a divider or a terminal between them. In each such column the highest frame point is at most $B-\lambda/2$. Below the frames there is clearance $\lambda/4$. In particular the strip from $B-3\lambda/8$ to $B$ in each object column is available for other passages.
\item All top objects have center height strictly between 86 and 92. There is clearance over all of them at heights from $100-\lambda/2$ to 100.
\end{itemize}
The preceding coordinates are ideal. Set
\[
\delta=\lambda/(16(k+1)).
\]
In the actual drawing the accumulated error needed at an object is much smaller than $\delta/100$. For clarity, in a horizontal object use the straight F construction of Appendix~\ref{detail:A.3} with its own radii. Place the first reference point at the ideal center of the first square rounded to even physical coordinates. Along the whole row of frames, start this way just once and use the straight blocks between frames. Along each token or cover start anew on its eastern side and draw west, using a half turn of the straight five-lane template, with lane indices unchanged. The displacement of every reference point differs from its ideal value by at most
\[
(5w(t_{\rm mob}+1)+Nd+10)/Z ,
\]
where $t_{\rm mob}=40m-15q$ counts all mobile groups. This follows from summing the two $2w$ movement margins, the four widths summing to $w$ per block, and the ordinary lengths. Enlarge by $2w/Z$ for group overhangs. Even
\[
1000(t_{\rm mob}+1)w/Z < \delta/10^4           \tag{A.4.2}\label{local:A.4.2}
\]
by the parameters. Each member of the row clears the next by the positive movement margins of Appendix~\ref{detail:A.3}. When a movement neighboring a piece is flexible, the lanes simply extend axially through the ends of the piece before turning. The protrusions at a straight F have the clearance $h=w+4$ above their own outer lane. These axial portions therefore use the same local construction as for the straight movements.

\proofstep{Order of traversal}

Use the following plan for the axis of the mobile program. The turns here occur on pure P portions of movements. The centers of the pieces and their internal marks remain exactly as just constructed.

\begin{enumerate}
\item From $(0,25)$ go east to $x=400$, north to the frame center height, and east through all frames. At $x=F+1200$ go north to the first pass.
\item Use $2k$ passes at increasing heights
\[
Y_i=100-\lambda/2+i\delta .
\]
The odd ones run west, the even ones east. At the left end connect a westward pass to the next eastward one by a vertical step at $x=400$. At the right end make the intervening turns at $x=F+1200$. Only pass $2k$ continues farther east, to $x=F+1400$.
\item At the column of object $j$ replace part of each pass with index at most $a=2j-1$, as follows. For $i<a$ take the two vertical lines
\[
x=l-\lambda+i\delta,\qquad x=r+\lambda-i\delta .
\]
Descend from $Y_i$ to $B-3\lambda/8+i\delta$ on the first encountered line, proceed horizontally across, and rise to $Y_i$ on the other. For $i=a$ instead go south at $r+\lambda/2$ to $h_c$, west through the object, and north at $l-\lambda/2$ to $Y_a$. For $i>a$ leave the pass straight.
\item From the end of pass $2k$ descend to height 25, then go east to $(W,25)$.
\end{enumerate}
\diagram{sweep}{One visit column, drawn with the five lanes collapsed to their common axis. Each earlier pass dips below the object. The two vertical sides of each new detour are closer to the object. A later pass runs straight above it.}

\textbf{Disjointness.} Within a column each successive earlier passage is nested inside the previous one. Its verticals are closer to the object, its bottom is higher and its top portions are higher. In particular horizontal segments from outside the column never cut lower verticals. The object's own verticals are strictly farther in than all those of earlier passes. Its square boxes fit between these two verticals, above all the underpasses, with clearance also from the overhead straight passes. At every earlier pass the bottom still clears the frame by at least $\lambda/8$. Different columns are separated horizontally. The two sets of end turns are outside all columns. On each end line the successive intervals used vertically are disjoint, including the approach from the frames on the right. The final descent is still farther east. The initial rise on the left ends below all the left return turns.

Nonincident straight segments in this description, excluding the interiors of the prescribed pieces, have clearance at least $\delta$ from one another. This follows also by reading the ordered horizontal levels and vertical abscissas within each column. The minimum separation between the two ends of any single straight run between turns is at least $\delta$. At the entries and exits of a horizontal piece the axial portion extends through the piece as in the local drawing above. Its first turn away from the piece is at least $\lambda/2$ away horizontally, up to \eqref{local:A.4.2}. Thus the plan survives the small coordinate rounding in \eqref{local:A.4.2}. Use the same rounded coordinate along each horizontal or vertical, and use the actual central height of the piece for its incident horizontal run. All other free coordinates can be rounded to even lattice integers with errors of at most $1/Z$. End heights and right endpoint $WZ$ are even already.

\proofstep{Five lanes and the positions of the numbered marks}

Return to lattice units. For travel in a cardinal direction put lane $i$, $10\le i\le14$, at offset $i-12$ in the direction to the left of travel. At a right-angle turn use the intersection of the two offset lines for that lane. This gives disjoint nested paths at the turn. For example at an east-to-north turn about the origin the intersections are $(-(i-12),i-12)$. The other turns follow by isometry and possibly reversing the order of offsets. The long runs between corners leave room for all offsets, even at the close end turns. The actual H sites at both ends of any flexible movement have lane parity $i-12$ modulo 2 by even central coordinates and all even straight lengths. Thus every base path between the two ends has even length.

Each block with the two flexible movements $J$ has one specific vertical run reserved for it. Between the movements is a straight portion starting at the H just after the first movement and ending at the H just before the second. This portion has four numbered marks and ordinary spacers of total central length $w+(19g-5)d$. Use the same rotated mark templates as on the rails. The table gives heights in $Z$ units. Start the marked portion at the indicated height and advance vertically in the current direction. Use the two listed intervals for adjusting the first and second movement, respectively.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{p{.19\linewidth}p{.23\linewidth}ccc}\toprule
Block & Vertical run & Start height & First adjustment & Second adjustment\\
\midrule
Initial & At 400 going north & 35 & 28--29 & 39--40\\
Before each token or cover & Its own eastern approach going south & 96 & 98--99 & 93--94\\
Final & At $F+1400$ going south & 65 & 80--81 & 40--41\\
\bottomrule\end{tabular}\end{center}
Before the initial movement and after the final one, put the $10g-1$ ordinary spacers on the end horizontal portions. The movements between two visits may have many turns. Their \textbf{only} internal marks are the intervening straight portion just placed between the two pure P runs. In particular the complete trip from one object to the next need not have the same shape or minimum length across solutions.

Each adjustment interval has room for a rectangle of width $\lambda Z/8$ centered on the vertical and height $Z$. For a top object the other verticals in its column are at least $3\lambda Z/8$ farther out, and the top and bottom horizontal passages lie outside both intervals. The same clearance holds at the two end runs, away from the close return turns. Each numbered portion also fits, by \eqref{local:A.4.2}, since its marks have transverse extent at most $0.251w+2$.

\proofstep{Independent length adjustment}

In any one of these rectangles write $d_0=\lfloor\lambda Z/1000\rfloor$. In local coordinates of increasing longitudinal travel let the five offsets, in transverse order, be $i=-2,-1,0,1,2$. Fan them to offsets $8d_0 i$ by horizontal moves, the outer two at longitudinal coordinate 10, the next two at 20 and the middle unchanged. Reverse the fan at the other end. The horizontal moves on opposite sides are disjoint, and those farther from the center have moved away before the inner ones need room. The fan leaves each lane at the original offset on exit.

In the middle half of the rectangle, use at least $Z/5$ alternating longitudinal edges in each lane. Replace any such edge by a horizontal excursion of $v$ steps toward the positive transverse direction, one forward step, and $v$ back, independently for $0\le v\le d_0$. Even for the last lane these excursions lie within $17d_0$ of the central vertical. The five excursion regions are disjoint. The alternating edges have disjoint pairs of levels. Thus every even increase from zero through at least $\lambda Z^2/5000$ can be realized separately in each lane after the fixed fan lengths are counted.

The length of any base movement including its fan is at most $10^6(m+1)^2 Z$. Indeed there are at most $6m$ passes of width below $700m+1700$ in $Z$ units, each with at most $3m$ descents and ascents of height at most 100. The entry, exit, end turns, offsets at the corners and the two fans fit within the displayed bound even if all are charged to one movement. This bound concerns the pure P portions only, excluding the lengths inside the numbered and activated spacers.

Put $\sigma=J/Z^2=10^5(m+1)^2\tau^2$. The scale choices give
\[
10^6(m+1)^2Z < J/10,\qquad
           \sigma/\lambda=10^{-5}(m+1)^{-4}<10^{-6}.
\]
The first inequality follows already from $Z\ge100B_0^2$ and $\tau=10^{-12}(m+1)^{-6}$. Each flexible movement can therefore be given any even length from $J/2$ to $2J$ independently on each lane. In particular all can be assigned their prescribed length $J$ in the case of a perfect matching.

\proofstep{Paying for a wrong label without changing the word}

For a mismatched token compare the \textbf{original} piece with the \textbf{drawn} one. In each lane measure from the first rank of its first F to the last rank of its last F. Include the four intervening straight blocks, but no neighboring flexible movements. Let $A_i$ be this length in the word and $B_i$ the length in the drawing at the destination radii. Both are even.

For a radii list $r_1,\ldots,r_5$ the radius-dependent terms of this length are
\[
\begin{array}{c|l}
 \text{all lanes}& Z\sum_{j=1}^4 (r_j+r_{j+1})\\
 \text{additional on either outer lane}&8Z\sum_{j=1}^5r_j\\
 \text{additional on either inner lane}&2Z^2\sum_{j=1}^5 r_j^2 .
 \end{array}
\]
The first line comes from the two movements of each internal block. Each F uses two activations on each side. The numbered mark indices and all remaining terms agree. The identity of Appendix~\ref{detail:A.1} therefore gives
\[
|A_i-B_i|\le 10^4 m\tau Z+2\cdot10^4m^2\tau^2 Z^2 < J/2 .
\]
The linear coefficient bound follows by bounding the change of any radius by $60m\tau$. The cancellation of the linear variation of the \textbf{sum of squares} is what makes the narrow adjustment rectangles sufficient.

Draw the second pure P movement just before this token with geometric length $J+A_i-B_i$ in lane $i$, within the range just proved. Between its starting H and the last H of the drawn token we now have exactly $J+A_i$ edges in that lane. On this whole portion read off the sites by the original HP word, ignoring the nominal H placements inside the replacement. In particular this operation does not alter any prescribed P run. It simply gives up the intended contacts internal to that portion. The two ends are at the required H ranks on every lane. This argument uses rank order, with the final word traversing odd rows in reverse.

The five F groups and four internal blocks span at most $(5\cdot14+4\cdot19)g=438$ possibly lost columns. Each contributes at most four intended contacts in this five-row list. All other groups, all guards and all numbered marks outside the replaced portions keep their intended contacts. The replacements are disjoint even for consecutive wrong tokens. Thus the score loss is at most $1752b\le1800b$. This proves \eqref{local:A.4.1}.

All lengths, including joins and tails, are polynomial in $m$. The drawing and reassignment take polynomial time.

\proofstep{Both estimates}

A matching of maximum size $\nu$ leaves at most $3(q-\nu)$ wrong labels after we choose any $q-\nu$ further frames. Together with the converse estimate this gives
\[
(q-\nu-2\cdot10^8)/40000\le D-\mathrm{OPT}
                              \le5400(q-\nu).
\]
Section~\ref{detail:A.2} decodes every fold of the same word without knowing either optimum.

\clearpage
\chapter{The triangular lattice reduction}\label{app:tri}
\section{Strategy and the quantitative statement}\label{detail:B.1}\label{route:tri.1}

The alphabet has only H and P. A long P interval can have a quadratic number of sites while contributing no contacts. We use its \textbf{area}. If a few contacts enclose the interval with sufficiently small perimeter, a fold must contain a nearly filled hexagon. Its position can then obstruct many different portions of the backbone at once.

The reduction uses a large disk with a flat upper side, called the roof. Inside it the chain first deposits smaller disks, called gates, hanging from the roof. Each variable has one gate whose horizontal position encodes a bit. Next the chain runs back and forth in rows under the gates, with both ends of each row attached to the roof. A final row controls the available depth. A clause row carries much smaller disks at selected times along it. Passing a false literal forces a delay unless the row has already incurred enough delay. Further tests propagate this requirement to the next literal. Three false literals would require more time than the row has. Conversely, choosing a true literal specifies one of three routes of exactly the same spelling. The row of an unsatisfied clause can be drawn by giving up the score of just one small disk.

All the contacts that hold this drawing together must be inferred anew in a competing fold. We protect the roof and the floor redundantly, index the rows by synchronization strings, and bound spurious pairings of local disks using planarity. This permits linear total H count even though the rows pass a quadratic number of columns in aggregate.

\textbf{Clause reduction.} Fix positive integers $t,p$. Consider $f\ge1$ clauses on three distinct variables per clause, with occurrence bound $D_v\ge1$, divided into $t$ nonempty levels on disjoint variable sets. Write $f_j$ for the number at level $j$ and $f=\sum_j f_j$. There is a polynomial construction of a single explicit word with computable upper bound $U\le C_U f$ on its score, such that

\begin{itemize}
\item any assignment with $u$ failed clauses permits a fold of score at least $U-C_{\rm rel}u$,
\item from \textbf{any} fold of score $S$ a polynomial algorithm finds one assignment with numbers $u_j$ of failed clauses satisfying simultaneously
\[
u_j\ \le\ 200D_v(U-S)+6000D_v f_j/p .
                 \tag{B.1.1}\label{local:B.1.1}
\]
\end{itemize}
The constants $C_U,C_{\rm rel}$ depend on $t,p$ alone. The period $p$ controls how often marker labels may be reused. The dependence on $f_j$ in the additive term is used in the weighting argument.

Throughout, integer coordinates use basis vectors at $120^\circ$, and distances use
\[
\|(x,y)\|=\max(|x|,|y|,|x-y|).
\]
This is the graph distance on lattice points, extended to a norm on the plane. Lattice edges of unit length in the drawing meet only at shared endpoints. We use ``disk'' for the closed region of a simple polygonal cycle and ``ball'' for a norm ball.

\paragraph{Following a lost contact.}
Section~\ref{detail:B.8} constructs the word and the intended folds. In reverse, put $\Delta=U-S$. The block estimate holds for every fold. If $\Delta\ge f$, any assignment meets~\eqref{local:B.1.1}. Otherwise the surviving contacts locate enough of the construction to use the remaining steps.
\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Sections & Information recovered from a competing fold\\\midrule
\ref{detail:B.2} & All but at most $22\Delta$ blocks fall into groups of six, restricting possible marker pairs.\\
\ref{detail:B.3}--\ref{detail:B.4} & A path enclosing nearly as many sites as its perimeter permits follows a nearly regular hexagon.\\
\ref{detail:B.5}--\ref{detail:B.6} & The roof locates rows and the smaller disks restrict their passage.\\
\ref{detail:B.7} & If the tests survive, the transit times rule out three false literals.\\
\ref{detail:B.9} & Rounding the variable columns gives one assignment for all surviving tests.\\\bottomrule
\end{tabularx}
\end{center}
A level may be charged for all $30\Delta$ bad anchors, at most $2D_v$ clauses each. Its local disks cost at most $D_v(22\Delta+5808 f_j/p)$ by~\eqref{local:B.9.2}. The term involving marker reuse must scale with the size of the level itself.

\section{Which contacts can survive?}\label{detail:B.2}\label{route:tri.2}

We use the six steps $\pm(1,0),\pm(0,1),\pm(1,1)$ in $\mathbb Z^2$, with basis angle $120^\circ$. There is one open chain, no geometric restrictions and no turn bound. A contact is an unordered nonconsecutive HH adjacency. Consider the subfamily
\[
P^+ A(k_1) P^{q_1} A(k_2)\cdots P^{q_{r-1}} A(k_r) P^+,
    \qquad A(k)=H(PH)^{k-1},\quad k_i\ge1,\quad q_i\ge2.
\]
The two end runs are nonempty. Thus all $h=\sum k_i$ H sites are isolated in the sequence. We call the $r$ occurrences of $A(k_i)$ blocks, and $k_i$ their sizes. Here $r$ denotes the block count $b$ of Section~\ref{sec:tri}. We reserve $b$ for exterior sites below. All H-site adjacencies score. The assertions hold for \textbf{every} self-avoiding fold of these words.

\textbf{Block lemma.} The score $S$ satisfies
\[
S\le U=2h-r/2 .
\]
Write $\Delta=U-S$. All but at most $22\Delta$ blocks can be grouped in disjoint sextuples. Each sextuple occupies one connected component of adjacent H sites. In circular order around that component, the sizes are
\[
(1,1,x,1,1,y), \qquad |x-y|\le1.          \tag{B.2.1}\label{local:B.2.1}
\]
\proofstep{Counting exterior neighbors}

Consider a finite connected set of $n$ lattice sites, with all $e$ induced edges. Let $b$ count distinct sites outside the set adjacent to it. Let $p$ be the number of bounded faces of the drawing that are not unit triangles. Let $z$ count outside sites with all six neighbors in the set. Then
\[
b\le 3n+3-e-3p+z .                     \tag{B.2.2}\label{local:B.2.2}
\]
This is Lemma~\ref{lem:outer}, which also gives $z\le p$. We keep the face correction in this application.

\proofstep{Two bounds on a connected H component}

Apply this to a connected component of H sites. Let $a$ count the P letters whose two covalent H neighbors both lie in that component. Put $t=n-a$. This counts pieces of alternating blocks in the component after splitting each block wherever its adjacent H letters across a P lie in different components. In particular $t\ge1$. Each H requires two distinct covalent P neighbors, hence $b\ge2n-a$. Substitution in \eqref{local:B.2.2} gives
\[
e\le 2n-t+3-3p+z.
\]
Define the local loss $D=2n-t/2-e$. We have $D\ge t/2-3$.

If $3p-z\ge3$, then $D\ge t/2>0$. It remains to consider $p=0$ and $p=z=1$. In both cases \textbf{every H lies on the outer face}. Otherwise both of its P neighbors must sit in bounded nontriangular faces of this component, as the interiors of the edges to those neighbors avoid all component edges. Such faces together contain at most one available site in the cases under consideration.

When $n\ge2$, the outer facial walk has length $l_0\ge n$. If the nontriangular bounded face lengths are $l_j$, the edge count satisfies
\[
e=3n-3-l_0-\sum_{j=1}^p(l_j-3)\le 2n-3 .
\]
The inequality is strict if $p>0$. Thus $D\ge 3-t/2$ in these remaining cases. The two bounds give $D\ge0$ and force $t=6$, $p=0$, $e=2n-3$, $l_0=n$ and $b=2n-a$ in case of equality. A single H has positive loss directly.

\proofstep{Summing and removing damage}

Let $E$ count single P gaps within blocks that join different H components. Then $\sum t=r+E$ and
\[
\Delta=\sum D+E/2 .
\]
Retain components of loss zero that touch no one of these $E$ gaps. They consist of complete blocks. Each positive loss is at least $1/2$, so its component has $t\le 2D+6\le14D$. The additional zero-loss components removed because of the split gaps number at most $2E$, with six pieces each. As splitting created $E$ extra pieces in the removed components, the number of omitted whole blocks is at most
\[
14\sum D+12E-E\le22\Delta .
\]
\proofstep{Equality shapes}

In a retained component $n\ge6$, and the outer walk is a simple cycle through all vertices. The interior is triangulated by occupied unit faces. At a vertex the angle is $(\deg-1)60^\circ\le180^\circ$ since each H has at least two neighbors outside the component. Thus its polygon is convex. Every lattice site in it is occupied and there are no interior lattice sites.

Here is an elementary classification. After translation the polygon is specified by its tight lattice bounds
\[
0\le i\le u,\qquad 0\le j\le v,\qquad c\le i-j\le d,
\]
because all sides have one of the three lattice slopes. In particular $c\le0\le d$, $c\ge-v$, $d\le u$. If all three widths are at least two, the integer intervals $[2-v,u-2]$ and $[c+1,d-1]$ must be disjoint, or we would have an interior site. Hence $u=2,c=0$ or $v=2,d=0$. In the former case $d=v=2$ by the width and tightness conditions. In the latter case the same conclusion holds with the coordinates interchanged. This is the six-site triangle.

Otherwise, after lattice symmetry the component consists of two rows. Write their abscissas as $0,\ldots,u-1$ on row zero and $l,\ldots,s$ on row one, reusing $u$ for the lower row length. The tight inequalities imply $l\in\{0,1\}$ and $s\in\{u-1,u\}$. The lengths differ by at most one and are both at least three since $n\ge6$.

\proofstep{Forced blocks and their cyclic order}

All $b$ outside neighbors of a retained component are occupied by P letters joined covalently to this component, by equality in the incidence bound. In the triangle $n=t=6$, so the six blocks are single H's. For two rows inspect the left pair of corners. If $l=0$, the upper left H at $(0,1)$ has two private outside neighbors $(-1,1),(0,2)$. Both must be used by that H. The lower left H at $(0,0)$ must use its private site $(-1,-1)$ and also the common site $(-1,0)$ since the upper H has no remaining port. Neither corner can use a P with another H in the component. For $l=1$ the left pair is the reflected configuration (apply $(i,j)\mapsto(i-j,1-j)$ to the configuration with $l=1$). The other end follows by a half-turn.

Every noncorner H has degree four and must use both remaining neighbors. Consecutive noncorner H's in either row must therefore share their common outside P covalently. These form exactly one block on each row with sizes the row lengths minus two. This proves \eqref{local:B.2.1}, including the cases of only one noncorner on a row.

We use only blocks of size one and odd sizes at least three. Call those of size $2j+1$ with $j\ge1$ \textbf{markers} of label $j$. Hence in the retained components each marker is paired with a marker of identical label. They have an actual HH contact between them. In the two-row description, take the first noncorner of each row from the left. Their displacement is $(0,1)$ or $(1,1)$. This gives a matching with at most $22\Delta$ omitted markers. All choices can be made deterministically by scanning the H components and their contacts. $\square$

\proofstep{A page restriction forced by the exterior face}

Consider a subchain of $s$ letters in an injective lattice walk. Add any matching of straight unit contact edges between interior letters of this subchain. This drawing is plane, since the lattice edges do not cross. Suppose the immediately preceding and immediately following portions each have more than $(2s+1)^2$ letters. Both ends of the subchain must be incident to the unbounded face of this drawing.

Indeed the drawing lies inside a coordinate box of side $2s$ centered at the first site. Every bounded face lies in that box. The preceding and following portions cannot cross the drawing or use any of its vertices. An outside portion entering a bounded face could therefore never leave it and would run out of sites. It follows that we can add a simple exterior curve joining the ends, with its interior disjoint from the drawing. For instance leave each end along its incident exterior sector, connect inside the open face and remove loops. Together with the subchain this is a Jordan curve. All the matching edges now lie on two pages in ordinary subchain order. Within either page alternating ends are impossible.

This is stronger than the doubled-slot condition on an open backbone. In particular it forbids three pairwise alternating matching edges. Adding a single long tail would not by itself justify the closure argument.

\proofstep{A periodic counting bound}

In a linearly ordered list of $t$ positions labeled cyclically $1,2,\ldots,p,1,2,\ldots$ with $p\ge2$, a noncrossing matching of equal labels has at most $t/p$ edges. For a matched interval with $a$ immediate children in the nesting forest, let $g$ count positions strictly inside it but outside all child intervals, including their ends in the excluded intervals. All $g$ are unused. Every matched interval has length congruent to $1$ modulo $p$ when both endpoints are counted. Hence
\[
2+a+g\equiv1\pmod p,\qquad a+g\ge p-1.
\]
The $g$ sets are disjoint and the sum of the child counts is at most the number of edges. If there are $e$ edges, then $t-2e\ge(p-2)e$. This proves the bound, which remains true for arbitrary omissions. Two pages together can cover at most $4t/p$ positions because the estimate applies to each page on the original list.

In all constructions take as \textbf{core} the word from its first through its last H, of length $s$. Put $(2s+1)^2+1$ extra P letters on each end. All marker blocks are internal to the core. Use the two pages for the \textbf{whole} matching, and select edges from it as needed. No competing fold is required to place the tails straight.

\proofstep{Protecting the order of two copies}

Use a fixed $\epsilon=1/8$ synchronization string $s$ of length $n$ with alphabet of constant size $b$. The external existence and algorithmic input here is Haeupler and Shahrasbi~\cite[Definition 3.4 and Theorem 4.7]{sync}. For our purposes this supplies a deterministic polynomial algorithm and the property that any two adjacent disjoint intervals of combined length $l$ have longest common subsequence of length less than $\epsilon l/2$. Indeed a common subsequence of length $a$ gives an insertion-deletion transformation of length $l-2a$.

We give the needed deletion estimate. In an increasing partial matching between two copies of $s$, match only equal symbols and let $u$ positions on the first copy be unmatched. Then at most $u/(1-2\epsilon)$ positions on the first copy fail to match \textbf{their identical indices}.

First restrict to a gap of $l$ positions between consecutive identical-index pairs, including the two end gaps. By monotonicity this gap matches into the same gap. Consider its pairs $(i,j)$ with $i<j$. Take the first such pair, split at its second index $j$, and include in this group all successive forward pairs whose first index is less than $j$. They give a common subsequence on the adjacent intervals from the first left index through $j-1$ and from $j$ through the last right index. Repeat. The spans of groups two apart are disjoint, since the next group's split is beyond this group's last right index, and the following group starts at or beyond that split. Thus total span length is at most $2l$, giving at most $\epsilon l$ forward pairs. Interchange copies for the backward ones. No fixed pair remains in the gap, so it has at least $(1-2\epsilon)l$ unmatched positions. Sum over gaps. This argument loses no additive fraction of the word when $u=0$.

\section{Metric control of a nearly full disk}\label{detail:B.3}\label{route:tri.3}

\textbf{Lemma.} Let $E,R$ be positive integers with $E\ge10$ and $R\ge10^{18}E$. Put $d=\lceil\sqrt{ER}\rceil$. Let a simple unit lattice cycle of perimeter $P\le6R+E$ contain at least $3R^2-ER$ lattice sites in its closed disk. There exists an integral center $o$ such that

\begin{enumerate}
\item the disk contains the ball of radius $R-10000d$ about $o$ and lies in the ball of radius $R+16d$,
\item traversing the entire cycle in either orientation, we encounter vertices within $120d$ of the six radius-$R$ corners in cyclic order,
\item measured from \textbf{any} starting point, the unit-speed traversal differs by at most $20000d$ in norm from a unit-speed traversal of that regular hexagon, with a suitable initial phase and orientation. Compare the two at equal elapsed times on $[0,P]$ using periodic continuation of the ideal path.
\end{enumerate}
In particular $d/R\le2\cdot10^{-9}$. Constants have been rounded upwards.

\proofstep{Widths and exact deficit}

After translation take the minimum first and second coordinates to be zero. Write the tight six bounds as
\[
0\le x\le u,\qquad 0\le y\le v,\qquad -v+c\le x-y\le u-f .
\]
Here $0\le c,f\le\min(u,v)$ by tightness. Write $w=u+v-c-f$ for the third width and $S=u+v+w$. The sum of the variations of $x,y,x-y$ around the cycle is $2P$ because a unit step changes two of these quantities by one each. Every variation is at least twice its width, hence $S\le P$.

The number $B$ of integral sites in the bounding hexagon is exactly
\[
\begin{aligned}
 B&=(u+1)(v+1)-c(c+1)/2-f(f+1)/2\\
 &= S^2/12+S/2+1
 -\tfrac12\sum_{z\in(u,v,w)}(z-S/3)^2
 -(c-f)^2/4 .
\end{aligned}
\]
The first identity removes two disjoint triangular corners of a rectangle. In the second, sum over the three entries with multiplicity. This formula uses no convexity of the original cycle.

The polynomial $S^2/12+S/2+1$ is at most $3R^2+3ER$ at $6R+E$ and strictly less than $3R^2-ER$ at $6R-4E$. It follows that $6R-4E<S\le6R+E$. The two nonnegative corrections and the number of sites of the bounding hexagon missed by the disk sum to at most $4ER$. In particular
\[
|z-2R|\le5d\quad(z=u,v,w),\qquad |c-f|\le4d,
        \qquad |c-R|,|f-R|\le10d .
\]
For the last estimates use $c+f=u+v-w$. At $o=(R,R)$ the bounding hexagon therefore lies between the concentric balls of radii $R-16d$ and $R+16d$. At most $4d^2$ sites of the smaller ball are missing from the disk.

\proofstep{Finding and ordering the corners}

At each corner of the smaller ball take all integer combinations of the two unit directions leading along its sides, with coefficients from 0 through $3d$, starting at the corner. This parallelogram lies in the smaller ball and has $(3d+1)^2$ sites. At least one is inside or on the cycle. Each of the two signed axial forms attaining $R-16d$ at the corner relative to $o$ has value at least $R-19d$ at that site. Indeed each such form is constant on one incident side and decreases by one per step along the other.

Maximize the sum of these two forms on the disk. A maximum is attained at a cycle vertex. Both forms there are at most $R+16d$, so each is at least $R-54d$. Since the remaining axial form is a signed difference of the two active forms, the vertex is within $108d$, hence $120d$, of the corresponding radius-$R$ corner.

The six witnesses are distinct. Between nonneighboring ideal corners the norm distance is $2R$, versus $R$ for neighbors. Any cyclic order other than the two boundary orders uses a nonneighbor step. Its perimeter would be at least $7R-6\cdot240d>6R+E$. This proves the asserted cyclic order.

\proofstep{Tracking arclength}

Break the actual cycle at the six witnesses. Let $p_j$ be the number of steps in part $j$, and $e_j$ the unit direction of the corresponding ideal side. Each $p_j$ is at least $R-240d$, so
\[
\sum_j |p_j-R|\le E+12\cdot240d<3000d .
\]
For each $e_j$ use the average of the two signed axial forms equal to 1 on that unit direction. This functional is norm-bounded by 1 and takes value at most $1/2$ on every other unit step. The projection of part $j$ is at least $R-240d$. Consequently the total number of steps in all six parts that disagree with their ideal directions is at most
\[
2(P-6R+6\cdot240d)<3000d .
\]
Compare each actual part to its ideal side by linear rescaling of time from $[0,p_j]$ to $[0,R]$. Starting error is at most $120d$, wrong steps cost at most $6000d$ in total, and rescaling on one part costs at most $E+5\cdot240d<1500d$. Thus the two closed curves under this correspondence are within $8000d$. Straight-line interpolation avoids any point of the radius-$(R-10000d)$ ball, so both curves have the same nonzero winding number about every such point. This proves the inner containment for the \textbf{actual} disk.

Finally the ideal arclength change under the correspondence differs from actual elapsed time by at most $\sum_j|p_j-R|$ over any single lap, including a start in the middle of a part. This follows by integrating the absolute speed discrepancy. Start the ideal unit-speed path at the corresponding point. It introduces at most $3000d$ extra error, proving the claimed bound with room to spare. $\square$

\proofstep{How many nearly full disks can share an attachment region?}

Suppose such cycles have disjoint open interiors, possibly with different radii $R_i$ and error parameters $E_i$. Assume each boundary comes within distance $D$ of one point $p$. Set
\[
b=D+10000\max_i\lceil\sqrt{E_iR_i}\rceil,\qquad
             \min_i R_i>100 b .
\]
Then there are at most \textbf{three} cycles. In the case of three, there are alternating unit lattice directions $u_i$ such that
\[
\|o_i-p-R_i u_i\|\le 10 b.
\]
In particular even their phases are pinned near the common attachment. The corner of cycle $i$ facing $p$ is within $10b$ of $p$ in the ideal hexagon.

Indeed $\|o_i-p\|\le R_i+b$ by the outer bound. Disjoint inscribed balls give $\|o_i-o_j\|\ge R_i+R_j-2b$. Write a vector as the three coordinates $(x,-y,y-x)$ with sum zero, whose maximum absolute value is the norm. Relative to $p$, some coordinate of $o_i$ differs from that of $o_j$ by at least $R_i+R_j-2b$. Thus along this coordinate they are at opposite extremes to tolerance $3b$. After normalizing $o_i-p$ by $R_i$ all coordinates are in $[-1.01,1.01]$ and a witnessing pair reaches at least $0.97$ and at most $-0.97$.

At a fixed center no coordinate can witness two other centers. Those two would have the same extreme sign in this coordinate. If both were positive there, their remaining normalized coordinates would lie in $[-1.01,0.04]$ by the zero sum. If negative, use the sign reversal. They could not witness opposite extremes against each other. Moreover no center can be extreme on all three coordinates, since their sum is zero. Its degree in the complete graph of pairs is consequently at most two.

In a triple, two coordinates of each center attain opposite extremes to tolerance $3b$ before normalization, and the last is within $6b$ of zero. This gives the asserted proximity to a corner direction. Two chosen directions cannot coincide or be neighbors. For neighbors the ideal center distance is at most $\max(R_i,R_j)$ by the norm and the unit distance between adjacent directions. Even after allowing $20b$ error this contradicts the lower bound. Hence the directions alternate. $\square$

\proofstep{A central arc estimate}

Use a simple unit lattice cycle as in Appendix~\ref{detail:B.3}, of perimeter $P\le 6R+F$ enclosing at least $3R^2-FR$ sites including the boundary, with $F\ge 10$ and $R\ge 10^{18}F$. Write $d=\lceil\sqrt{FR}\rceil$. Use the center, corner witnesses and \textbf{piecewise linear rescaling of arclength} to the six ideal sides in that proof. For a parameter $0<\alpha\le 1/100$ assume
\[
\alpha R\ge 10^6 d .
\]
On each side take the central portion of rescaled parameters in $[(1/2-\alpha)R,(1/2+\alpha)R]$, measured from its initial corner. Choose any family of subarcs there with vertex endpoints and disjoint step interiors. Let $S$ be the sum of the three axial widths and $M$ the number of sites of the tight bounding hexagon missing from the closed disk. Then
\[
\boxed{\displaystyle
  \sum_I \big(|I|-\|\mathrm{end}(I)-\mathrm{start}(I)\|\big)
             \ \le\ P-S+\frac{M}{(1-8\alpha)R}.}                 \tag{B.3.1}\label{local:B.3.1}
\]
The sum extends over all chosen subarcs on all sides, and $|I|$ counts steps. No convexity or monotonicity of the actual path is needed.

We need the stronger form of this estimate in which the summand for each subarc with ideal direction $e$ is its length minus the \textbf{projection} of its displacement onto the linear functional $L_e$ defined below. We prove this form directly.

\proofstep{Finding two high points on each side}

Use lattice symmetries and translation by the center to discuss one side from $(0,R)$ to $(R,R)$. Its supporting coordinate in the bounding hexagon is $Y=\max y$, within $16d$ of $R$. Use two bands of integer abscissas
\[
[\alpha R,(1/2-2\alpha)R],\qquad [(1/2+2\alpha)R,(1-\alpha)R] .
\]
In each column take the sites with $Y-\lfloor\alpha R/4\rfloor\le y\le Y$. They all lie in the bounding hexagon. Indeed the other two forms $x,x-y$ have absolute value at most $R-\alpha R+16d$ there, and all signed supports are at least $R-16d$. The twelve resulting regions on the six sides are disjoint. The active signed form in each is at least $R-16d-\alpha R/4$, strictly above the bound on the other forms, and the opposite form is negative.

Each region has at least $(1/2-4\alpha)R$ columns. If $m$ of its sites are missing, choose a column with at most $m/((1/2-4\alpha)R)$ missing sites. This is strictly less than $\alpha R/4$ since $M\le4FR\le4d^2$. So the column contains a site of the disk at height at least
\[
Y-\frac{m}{(1/2-4\alpha)R}.
\]
Continue vertically upwards to the highest point of the disk in that column. This is a cycle vertex because every edge is a lattice unit step. Denote its drop from $Y$ by $\delta$. Using the $8000d$ error under the rescaled correspondence, the vertex corresponds to this ideal side, outside its central portion on the specified end. In detail, its first coordinate stays at least $\alpha R$ from both ends of $[0,R]$ and its second is above $R-16d-\alpha R/4$. Within $8000d$ the ideal boundary at these coordinates can only be the top side, and the horizontal error is smaller than the band margin $\alpha R$ from the central portion.

We have proved that the two vertices bracket the whole central portion on each side. Their order around the cycle agrees with the order of the twelve bands. Summing over the disjoint regions gives
\[
\tfrac12\sum\delta\le\frac{M}{(1-8\alpha)R}.     \tag{B.3.3}\label{local:B.3.3}
\]
\proofstep{A simultaneous account of all variations}

For an oriented ideal side with step $e$, let $L_e$ be the average of the two signed axial forms which take value 1 on $e$. Each is chosen from $\pm x,\pm y,\pm(x-y)$. For example $L_{(1,0)}=x-y/2$. This average is bounded above by the norm. Since a unit step changes exactly two of the three forms by a unit, the quantity $1-L_e$ on that step is the sum of the following three costs, one per unsigned form.

\begin{itemize}
\item For a form constant on the ideal side, charge half the absolute change.
\item For a form increasing on the ideal side, charge its total decrease on the step.
\item For a form decreasing on the ideal side, charge its total increase on the step.
\end{itemize}
All charges are nonnegative. The sum of these step costs over an arc dominates its length minus the norm distance between its endpoints.

Fix one form $f$. It is constant on two opposite sides, one at its ideal maximum and one at its ideal minimum. Use the four bracketing vertices already found there. On each of the two bracketed arcs pay half the full variation of $f$. On the intervening descent pay all upward motion, and on the intervening ascent pay all downward motion. This pays for all chosen subarcs on the six sides, since the two sides between successive flat sides have the indicated common sign. The total payment is exactly
\[
\tfrac12\mathrm{TV}(f)-\mathrm{width}(f)
                              +\tfrac12\sum_{\text{four ends}}\delta .
\]
Indeed on a descent the upward motion equals half the variation minus half the net drop, with the analogous formula on ascent. Each net change in the intended direction equals the actual width minus the two endpoint drops from the respective supports. This identity does not require the true extrema to occur in the bracketed arcs.

Summing over the three forms uses $\sum\mathrm{TV}(f)=2P$, and counts each vertex drop just once. The drop estimate \eqref{local:B.3.3} proves the projection bound and thus \eqref{local:B.3.1}. $\square$

\section{A protected hexagon with two nearby openings}\label{detail:B.4}\label{route:tri.4}

\proofstep{Contact strips}

A triple of label $j$ consists of the three blocks of sizes $(1,l,1)$ with $l=2j+1$, with two P letters in each internal gap. All inter-triple gaps have at least two P letters. We realize two copies together as a strip of $2(l+2)$ H sites. Set $u=l+2$. Use both rows of sites $0,\ldots,u-1$ at heights 0 and 1. There are $2(u-1)$ horizontal edges and $2u-1$ edges across the rows, giving $4l+5$, exactly the contribution of the two triples to $U$.

On the bottom row, including the P sites just before and after the triple, use in order

\begin{itemize}
\item the left socket $(-1,0)$, H at $(0,0)$, then $(-1,-1),(0,-1)$,
\item H at $(i,0)$ followed by P at $(i,-1)$ for $i=1,\ldots,u-2$,
\item P at $(u-1,-1)$, H at $(u-1,0)$, then the right socket $(u,0)$.
\end{itemize}
The top row uses the half-turn of this visit around $((u-1)/2,1/2)$. Either visit can be reversed. These are disjoint unit paths. Both right sockets have abscissa $u$, both left ones have abscissa $-1$. The socket span is $l+3$, and the step count exceeds the span by $l+3$. The lower visit has no internal excursion below its right socket. The upper visit has none above its left socket.

\proofstep{Banks and a forced cycle}

In a frame unit take a multiple $k$ of eight. A bank contains $k$ triples with a set of eight consecutive labels repeated in increasing order $k/8$ times. Reserve these labels exclusively for that bank and its mate, which reverses the list and is denoted by a bar. When $\Delta<k/44$, every bank is linked to its mate by a retained marker contact. Indeed at most $k/2$ of its markers can pair within it by the periodic estimate on the two pages in Appendix~\ref{detail:B.2}. Fewer than $k/2$ are missing.

Use the order
\[
C\ A\ D\ \bar C\ B\ \bar D\ [G]\ \bar B\ [L]\ \bar A .
\]
Here $G,L$ are long portions of P, their lengths measured between the surrounding H letters. All other portions are short. We also use this construction for a local unit with $k=1$ and one distinct label per bank pair. In that case we will require that the four links are present, and separately account for local units where this fails.

Choose a retained marker edge from each bank to its mate. For the four edges the interleaving graph is the path $A,C,D,B$. Thus the edges for $A,B$ are on opposite pages. Take the simple cycle formed by the $A,B$ edges, the backbone between the first $A,B$ endpoints, and the backbone between the second $B,A$ endpoints. It contains $L$ on its boundary. Its interior contains the open interval between the two $B$ endpoints, including every internal letter of $G$.

Indeed on the sphere use the Jordan curve of Appendix~\ref{detail:B.2} obtained by closing the core. Each of the $A,B$ edges cuts off a disk on its page along its own interval, away from the exterior closing arc. Glue the two disks along the $B$ interval. The result has the stated boundary and excludes both core ends. The ends have access to the exterior by the long tails, so this disk is the bounded one. This argument applies equally under reversal. Cycles from disjoint such units have disjoint interiors. They are disjoint as curves, and neither can surround the other since the earlier one has access to the prefix and the later one to the suffix without meeting the other cycle.

\proofstep{Explicit short connections}

Set
\[
v=8k,\qquad T=100(256+100),\qquad J=1000T(v+1),\qquad K=100J .
\]
The frame units below use labels at most 88. Local units use the same rules with $k=1$ and with $T$ changed in Appendix~\ref{detail:B.6}. In each case $T$ exceeds the step count of a triple and the strip width by a factor greater than ten.

Match bank visits in reverse index order with their mates. Index strips in a bank from $0$ through $k-1$ by first visit. Name the incoming and outgoing sockets $a,b$ on the first visit and $c,d$ on the second, using these letters just for this paragraph and the slot list. Go along the bottom visit to the right and along the upper one to the left for families $A,D$, reversing both visits for $B,C$. The counterclockwise socket orders are $abcd$ and $adcb$ respectively.

Here is the full order of the $16k$ slots from left to right. A string of letters after a subscript prescribes those sockets in order, repeating the whole string separately for each index.
\[
\begin{array}{ll}
 C_0:ad,\quad B_{0,\ldots,k-1}:adcb,\quad C_0:cb,\quad
 C_{1,\ldots,k-1}:adcb,\\
 A_{0,\ldots,k-1}:ab,\quad D_{0,\ldots,k-1}:ab,\quad
 D_{k-1,\ldots,0}:cd,\quad A_{k-1,\ldots,0}:cd .
\end{array}
\]
An empty range is omitted. The list has the required cyclic order at each strip. Number slots from zero. The two free stubs are first and last. The two pairs of slots for $L,G$ are respectively
\[
(3,14k),\qquad(4k,14k-1).
\]
Every short join is disjoint from or nested with every other join in this order, and no short join encloses one of these four slots. To check this directly, the joins $b_i$ to $a_{i+1}$ are adjacent. In $A,D$ so are $d_{i+1}$ to $c_i$. In $B,C$ the latter enclose just the corresponding adjacent pair. Of the five short transitions between banks, three are adjacent, from $C$ to $A$, $A$ to $D$ and $\bar C$ to $B$. The join from the end of $D$ to the start of $\bar C$ spans from $C_{k-1}$'s $c$ to $D_{k-1}$'s $b$. It lies inside the one from the end of $B$ to the start of $\bar D$, spanning from $B_{k-1}$'s $b$ to $D_{k-1}$'s $c$. These two enclose whole intervening joins and lie strictly inside the $G$ pair. The check includes $k=1$.

Use slot spacing $10T$ at height $-2K$, translating horizontally so the four long slots are at
\[
0,\quad a=10T(4k-3),\quad c=10T(14k-4),\quad w=10T(14k-3).
\]
In particular $0<a<c<w<J$. For each short join between slots $i<j$ descend $j-i$ steps, go horizontally and ascend. The nesting gives disjoint routes. The four long slots and two stubs have clear descents.

Here are details for the region above that line. Strip spans in the slot list are disjoint or nested, with no socket of a containing strip inside a contained span. This follows immediately from the list, where $C_0$ surrounds the $B$ strips and the $A,D$ strips form one nested sequence. Order strips with contained ones first, breaking ties deterministically. Use heights $20T$ times their ranks starting at one, above the slot line.

For each strip before translation send the two left sockets horizontally left and the other two right to the perimeter of $[-T,T]^2$. Move the ends to four consecutive bottom sites starting at abscissa $T/5$ as follows. On each fresh square of radius one greater extend all four ends normally. Take the next occupied site counterclockwise after the target interval and move that end clockwise on the new perimeter to the leftmost unfilled target. This arc contains no other end. The other ends stay in place on the new perimeter. Normal extensions preserve the filled bottom abscissas. After four moves rotate the order if necessary. On another fresh layer send the last end the long way counterclockwise to the site immediately before the first, repeating at most three times. All parked sites are noncorners. The paths are disjoint because only one end travels along each fresh perimeter.

Translate the first exit directly above its slot with the strip's local origin at its prescribed height. From the four exits, indexed $i=0,1,2,3$ left to right, go down $4-i$ steps, right to the target abscissa, and down to the slot. The rightmost routes turn first and have farther right targets, so these paths do not meet. Disjoint spans have clearance because each drawing extends by less than $3T$ on each side. A containing strip and its horizontal legs are above all strips it contains. Its final vertical legs are outside the contained spans with the same clearance.

Every H-to-slot arm has length less than $J/4$, using at most $2T$ initial steps, seven moves costing at most $8(T+7)+1$ each, and horizontal and vertical distances each at most $20Tv+4$. Thus each short join between triples has length below $J$. The short drawing is within $|x|<J$, $|y+2K|<J$.

\proofstep{A nearly filled hexagon}

Place a regular hexagon of radius $R$ at center $(0,-3K-R)$. Its top side goes from $(0,-3K)$ to $(R,-3K)$. For $L$ descend from its two slots to that side. Connect the two bottom ends of these legs by the \textbf{long} boundary arc, omitting the segment between abscissas 0 and $w$. Including the upper arms, this gives between $6R$ and $6R+4K$ steps since $w<J<K$.

For $G$ descend from $a,c$ to height $-3K-1$. Inside the concentric radius-$r$ hexagon with $r=R-1$, write heights $z$ relative to the center. At height $z$ the integer row is
\[
[\,\max(-r,z-r),\ \min(r,z+r)\,] .
\]
Reserve the leftmost site of each row as a return path. Starting at abscissa $c$ of the top row, go right to its end. Sweep the rows at heights $r,r-1,\ldots,-r+1$ in alternating directions, omitting their reserved sites and traversing the full nonreserved part after the first row. The successive row ends on either side differ in abscissa by zero or minus one so all downward transitions are legal. There are $2r$ rows, so the last sweep ends at the second site from the left. Step to the reserved site. Follow the reserved sites back up, then go right along the top row as far as $a$. This meets the other descending leg. Read either path in reverse if the backbone order requires it.

This visits all $3r^2+3r+1$ inner sites except the bottom row and the open top gap between $a,c$, so at least $3R^2-ER$ P letters are internal to $G$ for the $E$ of Appendix~\ref{detail:B.5}. The two downward legs enter through the omitted part of the outer top side. There is no overlap with $L$ or with any short join.

\proofstep{Three consecutive sectors}

All details here are in lattice coordinates. Let $d_j$ be the six directions in counterclockwise order starting at $(1,0)$, so
\[
(1,0),(1,1),(0,1),(-1,0),(-1,-1),(0,-1).
\]
The base unit occupies the sector from $d_4$ to $d_0$ around $d_5$. Put $e=K/4$. From each stub slot go down $J$ and then horizontally outward to abscissa $-e$ on the left and $e$ on the right. These moves occur below the short joins and outside all four long legs. Go up at these abscissas to the ports $(-e,-K)$ and $(e,e-K)$ respectively. Both ports lie on the radius-$K$ hexagon about the origin. These extensions are P throughout.

The entire unit except the two ports lies strictly outside that radius-$K$ ball and strictly within the indicated sector. For example its long hexagon satisfies $y\le-3K$, $x-y\ge3K$. The upper part and leads satisfy $-y\ge K-e$ and $x-y\ge K-e$, as follows from the two terminal columns and the bounds on the short drawing. Along the columns the norm first reaches $K$ at the final port. Thus there is clearance from either sector boundary even after adding the leads.

\proofstep{Length and access bounds}

The completed frame unit has $L$ length between $6R$ and $6R+4K$, and costs at most $2vJ+20K$ away from $G,L$ including the two port connections and an allowance of $2K$ for a bridge. These are lengths of specified \textbf{word intervals}. In an arbitrary fold with the four links, the $A$ edge bypasses both long portions, so the same short budget plus a step suffices to move between the ends. This will allow us to locate three large cycles near a common point.

\section{A common roof with indexed contacts}\label{detail:B.5}\label{route:tri.5}

Two frame units as in Appendix~\ref{detail:B.4} will pin a corner of a third disk. Its special feature is a slit near the middle of one side. Its interior path touches the boundary at prescribed places on both sides of this slit. It has room for a rectangular insert that will hold the gates and rows. In this section $m$ denotes the midpoint abscissa and is local to this construction.

\proofstep{Parameters and interface}

Let $k$ be a multiple of eight, and let $v=8k,T,J,K$ be as in Appendix~\ref{detail:B.4}. Take an upper bound $B_0\ge1$ on the number of H letters in all nonguard portions combined, including the anchor triples on both sides of each comparison. Use
\[
E=10^6(v+1)(K+B_0),\qquad R\text{ even},\qquad R\ge10^{30} E,\qquad
 d=\lceil\sqrt{ER}\rceil .
\]
Use the same conventions for bank triples, isolated H letters, and long terminal tails as in Appendices~\ref{detail:B.2} and~\ref{detail:B.4}. Only straight stretches contribute long spacings along the reference boundary. More precisely the positions along the wall are specified by finitely many paired strip windows as below. There is no restriction on the P lengths of the inserted subword except the need for a positive drawing when proving completeness. Choose all integer dimensions polynomial in the source size.

Use the following limits on the rectangular region in reference coordinates before translating the center of the large hexagon.
\[
\begin{gathered}
 r=R-1,\qquad m=R/2,\qquad m-R/10^4<l<m-2K,\qquad
 m+2K<b<m+R/10^4,\\
 \mathcal N=[l,b]\times [r-H+1,r],\qquad
        H\text{ even},\quad 2\le H<R/10^4,\quad H(b-l+1)\le ER/10 .
 \end{gathered}
\]
The notation $H$ here is a height. The parameters of the region relative to $m,r$ can be chosen first, and $R$ increased afterwards.

In near-to-far reading, which reverses the word order on the interior path $G$, prescribe a unit walk in $\mathcal N$ from $(m+c_A,r)$ to $(b,r)$. The offset $c_A$ below is positive and less than $J$. This walk is the insert. All its data must be isolated H letters in alternating blocks, with at least two P letters separating blocks and the same separation from the rest of the construction. Its first and last letters are P. Reserve for the anchor markers odd block sizes at least 179, with disjoint sets for left and right and all sizes at distance at least two from all other nonsingleton types outside their intended families. The guard labels are 1 through 88, so their marker sizes are at most 177. No other internal data may act as a partner for a guard or anchor marker in the retained components of Appendix~\ref{detail:B.2}.

Place left wall anchors in $[l,m-2K]$ and right wall anchors in $[m+2K,b]$. All anchor windows fit in those intervals. Their reference starting abscissas differ from one another by at least $200E$. Read the left list towards decreasing $x$ and the right one towards increasing $x$. On each use a synchronization string of the prescribed length as in Appendix~\ref{detail:B.2}. The insert has a copy of each anchor list as a subsequence, in near-to-far reading. Its two lists may be interleaved arbitrarily. There are no other markers with these labels. In a positive drawing each prescribed anchor is an equal-row strip of the selected length, the upper visit on the wall at height $R$ with the lower visit in the insert at height $r$. The upper visit replaces the straight interval between its external sockets and the remaining wall stays straight. The two wall visits in each pair of matching lists (wall and insert) are read in the same horizontal direction in these auxiliary orders. An insert must be injective in a positive drawing. No other part of the construction visits $\mathcal N$.

\proofstep{Three patches and the core}

Take two frame units of Appendix~\ref{detail:B.4} with separate eight-label ranges covering labels 1 through 64. The third unit is now
\[
P_*\quad A\quad [X]\quad B\quad [G]\quad
             \overline A\quad [Y_1]\quad \overline {P_*}\quad
             [Y_2]\quad \overline B .
\]
Here $P_*$ denotes a bank, distinct from the polar letter. Use consecutive eight-label ranges beginning at 65, 73, 81 respectively for $A,B,P_*$. The connection between $P_*$ and $A$ is long. We give coordinates to specify the P gaps.

At each patch use the two rows of paired strips of Appendix~\ref{detail:B.4}, starting at left socket abscissa 10, with ten units between a right socket and the next left one. Let $c_D$ be the rightmost socket abscissa and $w_D=c_D+10$ for bank $D$. We use the subscript $P$ for $P_*$. All $w_D<J$. The two rows are at local heights $K,K-1$, upper facing right. Place $P_*$ at the top left corner $(0,R)$ and $A$ at $(m,R)$.

The ordinary connections in patch coordinates measured from its placement point are these. Extend the upper left socket left to $(-e,K)$ then up to $(-e,2K)$ with $e=K/4$. Extend the upper right socket right to $(w_D,K)$ then down to $(w_D,0)$. Extend the lower left socket left to $(0,K-1)$ then down to $(0,0)$. Extend the lower right socket straight down to $(c_D,-1)$. Connect successive strips horizontally on each row. The upper list uses the increasing periodic order from left to right and the lower list the same physical order.

\begin{itemize}
\item Use the ordinary near left incoming lead to the $P_*$ upper row, and \textbf{continue horizontally} from its right socket at height $R+K$ to the first upper socket of $A$.
\item From the right end of the upper row of $A$ follow the usual connection to $(m+w_A,R)$ and then take $X$ rightwards to $(R,R)$, down to $(R,0)$ and diagonally to $(0,-R)$. Use the right anchors on the first of these three segments.
\item Use the rotated, reversed $B$ patch at $(0,-R)$ obtained by a half-turn of the ordinary patch and reversal of its path, so the rotated lower list spells $B$ along the backbone and the rotated upper one spells $\bar B$. Its lower-row connection meets $X$, its upper one meets $Y_2$, and its inner connection is at $(-c_B,-r)$. Continue its free lead downwards. The other end of the inner path is at $(m+c_A,r)$, joined by the ordinary downward connection from the right end of the lower row of $A$.
\item The left end of the lower row of $A$ reaches $(m,R)$ by the usual left connection. Go horizontally leftwards through the left anchors to $(w_P,R)$. Ascend at $w_P$ to height $R+K-1$ and go left to the right socket of the lower row of $P_*$. Follow that row to the left, descending at abscissa 0 as usual to $(0,R)$. This starts $Y_2$ which follows the hexagon via $(-R,0),(-R,-R)$ to $(-w_B,-R)$.
\end{itemize}
In particular the long connection \textbf{above} the left anchors is outside the intended hexagon. Only the lower visit of $P_*$ lies on its closure through $A,B$. The upper row of each horizontal wall anchor reaches height at most $R+1$ and stays clear of the lead at $R+K$. At the right socket column of the lower row of $A$ there is no internal excursion below that socket. The three descending legs at $m,m+c_A,m+w_A$ are disjoint. Translate the new center to $(0,-3K-R)$ so its incoming port is $(-e,-K)$. Its near part, apart from this port, has $y<-K$ and $x-y\ge K-e$, while the hexagon and far patch have $y\le-3K+1,\ x-y\ge3K-1$. The inverted far port has abscissa $e$ and the final ray goes down. Thus this unit stays in the open sector of Appendix~\ref{detail:B.4} and outside the small radius-$K$ ball except at entry.

Rotate the two earlier units by $120^\circ$ and $240^\circ$ respectively, using the map $(x,y)\mapsto(-y,x-y)$ for one such turn. Their sectors are disjoint from each other and the new one. On the radius-$K$ hexagon about the origin, connect the right port of each to the left port of the next counterclockwise across the shared sector boundary, a path of $2(K-e)$ steps. For the initial tail, in the first unit's unrotated coordinates, continue from its left port along the small hexagon to $(-K+1,-K)$, then out along $(-1,-1)$. After rotation this is a horizontal ray going right at height $+1$ and starting at $(K,1)$. It misses the first unit by the sector clearance in Appendix~\ref{detail:B.4}, the second by its sector, and the new one by height. Set the two terminal lengths as in Appendix~\ref{detail:B.2} for the whole core, counting the outgoing and incoming P leads as part of those runs. Both lengths cover the leads since they are quadratic in the core size.

\proofstep{Filling outside the rectangle}

Starting at $(b,r)$ after the insert, fill the following parts of the inner hexagon. At depth $i$ below its top, for $0\le i\le H+2$ the full row is $[-i,r]$.

\begin{enumerate}
\item Sweep the right intervals $[b+1,r]$ for $i=0,\ldots,H-1$, alternately to the right and left. Since $H$ is even this finishes at $(b+1,r-H+1)$.
\item Descend one step then go left at depth $H$ as far as $l-1$. Climb that column back to height $r$. Sweep the left intervals $[-i,l-2]$ on the same $H$ rows, first left then right. Each left endpoint moves left by one on the next row. Finish at $(l-2,r-H+1)$.
\item Descend and complete the left part of the row at depth $H$ by going left to $-H$. Take two steps in direction $(-1,-1)$ to the leftmost site of row $H+2$. The intervening row has no other visits. Sweep full rows from there to the bottom, using the row bounds of Appendix~\ref{detail:B.4}. Begin towards the right. Because $H+2$ and $2r$ are even, the last sweep goes right. End it early at $(-c_B,-r)$.
\end{enumerate}
All the described steps are unit, and the only omitted sites outside $\mathcal N$ are the right end of row $H$ beyond $b+1$, the intervening row except its leftmost site, and the final bottom interval. These total $(r-b-1)+(r+H+1)+c_B<4R$. The full inner hexagon has $3R^2-3R+1$ sites. Thus even \textbf{ignoring the entire insert}, the interior portion of $G$ has more than $3R^2-ER$ letters. Reverse the specified path where required by the actual backbone. This completes the prescription of the word and preserves every intended contact in the insert. If a family of choices realizes the same insert spelling with the same terminals, it realizes the same overall word. In the absence of any anchors a straight horizontal insert gives one example.

\proofstep{Extraction from every near-saturating fold}

Write $\Delta=U-S$ as in Appendix~\ref{detail:B.2}. When $\Delta<k/44$, every guard bank has a surviving edge to its reverse by the periodic two-page argument. Use one edge for each bank. The $A,B$ contacts interleave. For endpoints $a,b,a',b'$ in order, glue the two page disks along the interval $b$ to $a'$, as in Appendix~\ref{detail:B.4}. The boundary goes from $a$ to $b$ on the backbone, across to $b'$, backwards to $a'$ and across to $a$. Again the disk excludes both ends of the core, so is bounded and encloses the open interval $b$ to $a'$, including the interior path $G$. The cycle traverses the lower $P_*$ bank and omits the long upper lead. It has perimeter at most $6R+E$. Indeed in the reference coordinates the long portions of the two boundary halves follow their ideal times except for the three short patches, the slots omitted at the openings and the anchor lengths. The short parts of a patch use less than $20K$ steps, and a triple with central length $j$ adds $j+3$ to the straight socket span. All such changes, the closing contacts and the earlier two units' short approaches are bounded in total by $E$.

The point to register for the three-center lemma is now in the lower $P_*$ bank. Reach its chosen edge endpoint by jumping the two earlier units by their $A$ edges, following their short bridges and taking the $P_*$ contact. This costs at most $E$ from the first core H. In particular the long upper lead is immaterial. The three disks have disjoint interiors by their exterior access in backbone order. All three satisfy the perimeter and site hypotheses of Appendix~\ref{detail:B.3}. For the first two this follows from Appendix~\ref{detail:B.4}, with their first $A$ endpoints also within $E$ of the initial H. Apply Appendix~\ref{detail:B.3} at the common initial H. To see the resulting phase precision, write $b'=E+10000d$. Replace the ideal third center by the initial H plus $R$ times the given unit direction, a shift at most $10b'$. The ideal point corresponding to the lower $P_*$ endpoint is now within $20000d+10b'+E$ of the corner at the initial H. This is less than $R$, so the point is on an incident side and the phase shift along it to the corner is at most this distance. Starting at the corner costs at most this additional error throughout. Orient the ideal top side towards $A$, following the cycle backwards through $Y_1$ and then forwards through $X$. This orientation can be found algorithmically by trying the twelve lattice symmetries and testing the coarse comparison, since the initial H is fixed and the start point of the traversal is known. For definiteness test both the forward and backward traversals from the same starting point. At elapsed time $R/2$ each identifies its own incident direction uniquely since distinct unit directions scaled by $R/2$ are separated by at least $R/2$. These two directions fix the symmetry. Up to a common symmetry, the actual boundary traversal, parametrized from the $P_*$ point, has error below $300000d$ from the ideal traversal starting at the top left corner. All reference times on the roof differ from their nominal abscissas by at most $E$. This is true along the whole roof, including the short detour through the $A$ contact. More explicitly compare every step inside a patch with the patch's nominal corner or slit location, and every step inside a window with its starting abscissa.

\textbf{Fine registration.} Take the contiguous cycle arc with elapsed times from $m-R/1000$ to $m+R/1000$ rounded inwards. Orient it rightward in the ideal coordinates. This includes the insert's whole reference range on the roof and contains the $A$ contact. By the phase and time-rescaling bounds it lies on the central $\alpha=1/100$ arc of Appendix~\ref{detail:B.3}. The parameter hypotheses follow from $R\ge10^{30}E$. Its total projection loss is at most
\[
5E+\frac{4E}{1-8/100}<10E
\]
by the variation estimate of Appendix~\ref{detail:B.3}. Thus there are fewer than $20E$ non-rightward steps on this arc. Relative to the point at elapsed time $m$, which we register at $(m,0)$, any point of the arc is within $40E$ in norm of its elapsed-time position on $y=0$. In particular \textbf{each wall anchor H is within $50E$ of its specified starting abscissa on this line}, including its own within-window shift and the total time error. The whole intervening roof has $|y|\le40E$.

In the vertical range $|x-m|<R/5000$ the entire disk lies below $y=50E$ in this registration. To see this, if the disk had a higher point on such a vertical line, the highest one would be on the boundary. The coarse comparison after the extra translation has error at most $600000d$. In those coordinates the ideal roof is at height zero and all other ideal sides at the specified horizontal range have height below $-R/2$. A higher point must therefore be near the ideal roof, with elapsed time within $R/1000$ of $m$, so the fine bound applies. The same argument holds in the continuous plane, by linear interpolation.

\textbf{Anchor recovery.} Distinct wall markers are too far apart to touch. Each retained one must therefore have an edge to a marker in the insert. A link from $X$ to $G$ interleaves the chosen $B$ edge and a link from $G$ to $Y_1$ interleaves the chosen $A$ edge. Each class is therefore on a single page, so its arcs are nested. Both wall lists are read in backbone order, whereas the insert is read backwards. This gives increasing matchings of their respective synchronization strings in the stated readings. At most $22\Delta$ wall markers are unretained. By the ordering estimate in Appendix~\ref{detail:B.2} at most $30\Delta$ wall indices fail to pair to exactly their intended insert markers. This estimate is for the two lists together. If the budget $k/44$ is exceeded the entire conclusion can be abandoned at a corresponding loss.

\proofstep{Which side contains the inserted obstacles?}

Suppose two surviving wall contacts are on different sides of the slit. Their edges and the intervening $G$ subarc constitute a simple chord of the large disk. Its ends are distinct and its open part is inside. The roof interval between these endpoints through the $A$ edge bounds a subdisk with the chord. \textbf{Everything earlier on $G$ in near-to-far order lies on this roof side}, since the path comes from the $A$ end of the opening. The remaining later portion lies on the other side by its access to the $B$ end. Formally the path between the closing $A,B$ edges, including any bank remainders, is inside the large cycle except at the two ends. The initial and terminal open parts cannot cross the chord. At the two ends of the path the boundary sectors incident to the interior lie in the specified components. Unit lattice edges have no interior crossings. The same proof holds after shortcutting disjoint internal intervals of the chord by actual unit contact edges.

Consequently an earlier obstacle bounded by a simple cycle of insert vertices and unit contacts, disjoint from this chord and internal to the large disk, is inside the roof subdisk if its boundary is connected to the earlier portion there. In particular its enclosed disk is there too, since the subdisk is simply connected. The conclusion does not require a straight chord. We will use an outermost protected chord to enforce the lower barrier in Appendix~\ref{detail:B.9}. $\square$

\section{Local disks, with alternative placements and a release}\label{detail:B.6}\label{route:tri.6}

We now use the $k=1$ unit twice in different roles, for a large gate suspended by its top side and for a much smaller test carried by a row. Either size can be realized without any boundary pinning in the input. The parameters in this section are local. The variable $s$ below is a horizontal coordinate in the normalized plane of Appendix~\ref{detail:B.7}.

\textbf{Coordinate convention.} In Appendix~\ref{detail:B.7} the horizontal test coordinate is $s$. The gate's point of attachment must be placed near \textbf{$s+1$} in those units. The top side of the unit ball centered at $(x_0,y_0)$ is $[x_0,x_0+1]$ at height $y_0+1$. Its bottom side covers $[x_0-1,x_0]$. Hence a fixed point at abscissa $s+1$ on the top side allows $x_0\in[s,s+1]$. The large-disk labels and row test times should use this one-unit offset consistently.

\proofstep{Constructing the word and the scored placements}

Let $b$ bound the positive marker labels in the four pairs, with the four labels distinct. Set
\[
T=100(2b+100),\quad J=9000T,\quad K=100J,\quad
 e=K/4,\qquad E_*=10^3 K .
\]
Take an integer radius $m\ge10^{18}E_*$. The H count depends only on the labels. Use the order
\[
C\ A\ D\ C\ B\ D\ [G]\ B\ [L]\ A
\]
of Appendix~\ref{detail:B.4} with one triple per occurrence. For the short part use the construction in Appendix~\ref{detail:B.4} with one occurrence per bank, ignoring the eight-label condition which is only used for the survival of large banks. In particular the slot scan places the left and right stubs outside the four openings $0,a,c,w$ with $0<a<c<w<J$ at height $-2K$. Use the explicit slot list there. For these eight visits the relative offsets are $a=10T,c=100T,w=110T$. The perimeter-and-fan proof in Appendix~\ref{detail:B.4} uses only the bound on the strip widths, so the short drawing lies in $|x|<J, |y+2K|<J$ with each short join of length less than $J$. Extend the two stubs down $J$ steps, horizontally outward to $x=-e,e$ respectively and vertically up to height zero. These leads avoid all short joins and the four openings. Their endpoints are the two P terminals of this subword.

For any integer $z$ satisfying
\[
w+2-m\le z\le0 ,
\]
place the large hexagon at center $(z,-3K-m)$. Its top side goes from $(z,-3K)$ to $(z+m,-3K)$. Keep the $L$ openings fixed and descend from 0 and $w$ to this level. Take the long boundary arc of length $6m-w$. At the $G$ openings descend to the level one below this, at $a$ and $c$. Use the filling sweep in Appendix~\ref{detail:B.4} of radius $m-1$ with the leftmost site of each row reserved for the return. Relative to the center the two top-row endpoints are now $a-z,c-z$. Both are positive and $c-z<m-1$. The same path proof applies, with exactly
\[
3(m-1)^2+3(m-1)+1-m-(c-a-1)
\]
sites in that inner sweep. In particular the \emph{sum} of the first outward and final return stretches on the top row is independent of $z$. All four legs, $G,L$ and the short joins have fixed lengths. Read off one HP word, including the two terminal P letters. It is the same for every $z$. Its total length $\lambda$ in steps satisfies $2m^2<\lambda<4m^2$.

All four strips attain their exact contributions to $U$. The only two sites of this drawing on $y=0$ are the terminals. The other sites lie strictly below. Outside the large hexagon the drawing is within $|x|\le e$, $-3K\le y\le0$. In particular a horizontal path at the terminal level can approach from the left and exit to the right without meeting the drawing elsewhere. It can be placed in a downward opening in a narrow layer below a roof.

For an \textbf{upward} opening rotate by 180 degrees and reverse the order of the resulting path, thus prescribing the reverse subword for that occurrence if it is read left to right. For any fixed reading convention all placements use the same spelling. The full upward drawing fits within $|x|\le 2m$, $0\le y\le 2m+3K$ and again meets the baseline only at the terminals.

\proofstep{What survives under adversarial folding}

Use the word in a core with long tails as in Appendix~\ref{detail:B.2}. Assume its four local marker pairs $A,B,C,D$ are retained and paired as prescribed, with an HH edge between each pair of markers. No assumptions on any surrounding positions are needed. The crossing path of Appendix~\ref{detail:B.4} forces $A$ and $B$ on opposite pages, so the backbone intervals and those edges enclose the open $B$ interval. The same holds under reversal of the whole subword. The cycle length is at most $6m+E_*$, and the enclosed count is at least $3m^2-E_*m$ by the fixed $G$ length. Indeed the total steps outside $G,L$ are at most $100K$ by the arm and lead bounds, and the legs add less than $4K$ to $L$ including the short upper arms. These estimates allow choosing any surviving edge of the indicated types.

By Appendix~\ref{detail:B.3}, for $d_*=\lceil\sqrt{E_*m}\rceil$ the closed disk contains a ball of radius $m-10000d_*$ and is contained in the concentric ball of radius $m+16d_*$. Replacing the subpath between the endpoints of the $A$ edge by that edge gives a simple path through the two terminals of length at most $E_*$. The first $A$ endpoint lies on the disk boundary. From \textbf{either} terminal the entire disk is within norm distance $E_*+2(m+16d_*)<3m$. These bounds use the actual shortcut, even if the P portions of this module have wandered far in the unshortened fold.

Two such disks from disjoint local intervals have disjoint interiors. Their cycles are disjoint. For each cycle the other interval has access to a core end along the backbone without meeting that cycle, and the core ends are exterior. This excludes nesting. The same access argument places short portions of other subwords and their unit contact shortcuts outside the disk.

Here is the precise conversion for a gate. Take $m=M$ and divide all lattice lengths by $M$. Suppose $\delta>0$ is small, $10000d_*/M\le\delta$, and there is a point of the disk within $\delta$ in norm of $(s+1,0)$. Suppose also the disk is contained in $-2-\delta\le y\le\delta$. If $(x_0,y_0)$ is its center, the inner ball forces $|y_0+1|\le2\delta$. The outer bound and the nearby point give
\[
|s+1-x_0|\le1+2\delta,\qquad
             |s+1-x_0+y_0|\le1+2\delta .
\]
Thus $s-2\delta\le x_0\le s+1+4\delta$. With $4\delta\le\epsilon$ this is the gate hypothesis of Appendix~\ref{detail:B.7}, including its inner radius. The proximity is intended to follow from a wall contact next to the module and the short approach to the $A$ endpoint.

In a positive reference drawing translated so its terminal midpoint is at $(s+1,0)$ in normalized units, choosing $z=w+2-M$ or $z=0$ gives $\gamma=(w+2)/M$ or $1$. The top side is below the terminal line by $3K/M$. A further small downward shift for the connecting path can be allowed in the budgets.

For a row test use $m=cM$ integral with $10000d_*\le m/20$. Then its interior contains a ball of radius $0.9c$ in normalized units, inside $3c$ of its entry terminal. This gives the local object in the test condition. Keeping it in the prescribed strip requires the separate floor argument. When computing the time of a later test one may use the terminal-to-terminal shortcut length anywhere in $[0,E_*]$, paying this uncertainty once for each previous module.

\proofstep{Releasing the disk while preserving both terminals}

For any even height $H\ge4$ with $H\le m$ set
\[
W=\lceil 4m^2/H\rceil+2 .
\]
There is an injective drawing of all $\lambda$ steps with the same two terminal positions, otherwise inside
\[
[-e-1,e+W]\times[1,H] .
\]
Only the terminal positions and total length are used, so this works for either spelling. No score is required.

From $(-e,0)$ rise to $(-e,H)$ and go right to $(e,H)$. At level pairs $(H,H-1),(H-2,H-3),\ldots,(2,1)$ start at abscissa $e$ on the upper level. Go right by $w_i$, down one, and left by $w_i$. Descend one more at $e$ to begin the next pair or finish at $(e,0)$. Each $w_i$ can be an integer from zero through $W$. To add one step replace the second upward step by a step left and a diagonal step up and right. Explicitly replace $(-e,1),(-e,2)$ by $(-e,1),(-e-1,1),(-e,2)$. This uses one additional site and keeps the base clear. All level pairs occupy separate rows, with no interference with the initial column or the first top stretch.

The length is $2e+2H+2\sum_i w_i$ plus the optional unit. The base is below $\lambda$, and $HW\ge4m^2>\lambda$. All required lengths are therefore obtained. For a lower release use the rotated and reversed path. This costs at most the contribution of the module to $U$, bounded solely in terms of its four marker sizes. It never needs a change to its P lengths, neighbor times in the word or the spatial distance between its terminals.

For example if the available thickness is $m/Q$ with an integer $Q\ge2$ and $m\ge8Q$, take the largest even $H\le m/Q$. Then $W\le8mQ+3$. A small disk with $m/M$ sufficiently small compared with $1/Q$ can be released in a layer much thinner than its radius, still using a small fraction of one column width. Appendix~\ref{detail:B.8} reserves such a layer for unsatisfied clauses. $\square$

\section{Testing a clause by transit times}\label{detail:B.7}\label{route:tri.7}

The next lemma is purely geometric. We specify conditions on a path and certain disks, prove the logical implication, and give clearances for the converse construction. Appendices~\ref{detail:B.8} and~\ref{detail:B.9} will implement and enforce the conditions.

\proofstep{Normalization and columns}

Use the triangular norm of Appendix~\ref{detail:B.3}, in real coordinates. Let
\[
0<c\le10^{-6},\qquad 0<\epsilon\le c/100,\qquad \tau=10^{-5} .
\]
The floor and the obstacles need the fine tolerance $\epsilon$. Travel times need only the coarser tolerance $\tau$, allowing a path to rise repeatedly over small disks. Think of $c$ as a small disk radius relative to a large one. The intended roof has height zero, the floor height $-2$. Every column has a horizontal coordinate $s$. Different columns are spaced at least 40 apart in a common order.

A working column has a closed obstacle containing the norm ball of radius $1-\epsilon$ centered at
\[
(s+\gamma,-1+\beta),\qquad
           -\epsilon\le\gamma\le 1+\epsilon,\quad |\beta|\le\epsilon .
\]
There are three uses for columns, all with this same shape.

\begin{itemize}
\item One variable column per variable. Round it to false for $\gamma\le1/2$ and true otherwise.
\item Additional columns for advancing a lower bound on elapsed delay. We force $\gamma>0.98$ there by a separate short-budget row per column.
\item Auxiliary columns for which any allowed $\gamma$ is acceptable. They force a passage close to the floor.
\end{itemize}
The columns are arranged in increasing variable order. Use three different variables per clause and put its literals in this same order. For each clause, immediately after its first variable and immediately after its second variable, add a private sequence of 23 advancing columns. When several sequences use the same gap, put them consecutively in any fixed order. Thus all 23 positions occur after the preceding variable and before the following one. Put an auxiliary column before and after each variable or advancing column, using distinct columns. This is a linear total number, including the case of many nonincident rows sharing a column.

\diagram{gates}{The two intended positions of one variable disk in the triangular coordinate chart. The attachment stays fixed. The highlighted lower side moves from the interval $[s-1,s]$ to $[s,s+1]$. Competing folds may use intermediate positions.}

\proofstep{Geometric hypotheses on a row}

A row is read from left to right, even if its physical orientation in the word is reversed. Use its path after taking shortcuts at specified small disk attachments. Parametrize by arclength $t$ so the coordinates $x,y$ are 1-Lipschitz in the norm. Set $x_L=x(0)$ and
\[
a(t)=t-(x(t)-x_L)-2 .
\]
Its total length is at most $x_{\rm end}-x_L+2+B+\tau$. Use $B=4$ for a clause and $B=0$ for a short-budget row. Its endpoints are more than 20 units to the left and right of the columns. We require the following only for the columns tested by this row and their adjacent auxiliary columns.

\begin{enumerate}
\item The row passes each required auxiliary column at some point with $|x-s|\le 2$ and $y\le-2+3\epsilon$. Its initial height is at least $-\epsilon$.
\item Each prescribed test has a particular point $P$ along the row at time within $\tau$ of $s-x_L+2+u$, where $u$ is a specified input offset. A connected small disk within distance $4c$ of $P$ (every point of it) contains a norm ball of radius at least $0.9c$. It lies in $y\ge-2-\epsilon$ and its open interior avoids the large obstacle interiors. The ball can be taken in the disk's interior by a negligible reduction of radius.
\end{enumerate}
These conditions are invariant under the common registration of the drawing. In particular the row need not be a graph over $x$, its path between columns is unknown, and a test need not touch any part of a large obstacle.

\proofstep{The delay test}

The delay $a$ is nondecreasing. It lies between $-2$ and $B+\tau$, and after the first required passage it is at least $-4\epsilon$. Indeed on every interval from $p$ to $q$
\[
a(q)-a(p)\ge y(p)-y(q),
\]
because the form $x-y$ is bounded by the norm. An auxiliary passage therefore imposes a lower bound as well as an upper bound on the possible height of earlier points.

The passages and tests of this row occur in column order for the offsets below. This follows just from their times. At a passage the time is within $2+2+B+\tau$ of $s-x_L$ by the delay bounds. All offsets have absolute value less than 5. The spacing 40 suffices even for a path revisiting a column. Fix any of the required passages in each auxiliary column.

Suppose $a$ is already at least $l$ by the test point and at most $h$ at the \textbf{following} auxiliary passage, with $0\le h-l\le0.17$. Then the test point satisfies
\[
x(P)-s\in[u-h-\tau,u-l+\tau],
       \qquad y(P)\le-2+3\epsilon+h-l .
\]
The following inequalities suffice for an obstruction.
\[
\boxed{\quad -0.986\le u-h-\gamma,\qquad
                         u-l-\gamma\le -0.014 .\quad}                \tag{B.7.1}\label{local:B.7.1}
\]
In fact the small disk has an interior point with height greater than $-2+c$. Its contained ball has vertical diameter at least $1.8c$ and its bottom lies above $-2-\epsilon$. This high point has height at most $-2+3\epsilon+0.17+4c$. Its first coordinate relative to the large center lies in $[-0.987,-0.013]$. Its second relative coordinate lies strictly between $-1+\epsilon$ and $-0.82$. Their difference has absolute value less than $1-\epsilon$ as well. The high point is in the open large ball, a contradiction. Thus under \eqref{local:B.7.1}, delay at least $l$ on entry forces delay \textbf{greater than} $h$ at the next passage. The interval need only be narrow during this one test.

\proofstep{Making the advancing columns reliable}

For each advancing column use a separate $B=0$ row with a single test of offset $u=-0.01$. If $\gamma\le0.98$, the left bound in \eqref{local:B.7.1} would fail at the upper endpoint, since $-0.01-0.98=-0.99$. We use the following slightly more precise constants for this test alone. With $l=-4\epsilon$ and $h=\tau$, the relative first coordinate of the high point is strictly between $-0.991$ and $-0.009$. Its relative second coordinate is strictly above $-1+\epsilon$ and below $-0.99$. The same norm calculation gives a contradiction. Thus every working short-budget row with its auxiliary passages forces $\gamma>0.98$. Its desired placement in a positive drawing will have $\gamma=1$.

\proofstep{The clause test}

For the $j$th literal of a clause put $p=2(j-1)$, so $p$ is 0, 2 or 4. The clause row has a test at the variable column with
\[
u=p-1/4\quad\text{for a positive literal},\qquad
 u=p+1/4\quad\text{for a negative literal}.
\]
If the rounded bit makes the literal false, apply \eqref{local:B.7.1} on $[p-0.08,p+0.08]$. For a false positive literal $\gamma\in[-\epsilon,1/2]$, and for a false negative literal $\gamma\in(1/2,1+\epsilon]$. In both cases the interval of offsets relative to the center is contained in $[-0.831,-0.169]$. Thus entry delay at least $p-0.08$ forces exit delay greater than $p+0.08$.

For the 23 advancing tests following that literal ($j=1,2$), use $k=0,\ldots,22$ and put
\[
\begin{aligned}
       l_k&=0.08+0.08k,\qquad h_k=l_k+0.08,\\
       u_k&=\min(1.96,\max(1.04,(l_k+h_k)/2+0.5)).
 \end{aligned}
\]
Their test offsets on this row are $p+u_k$. Since $0.04\le u_k-h_k\le u_k-l_k\le0.96$ and $\gamma\in(0.98,1+\epsilon]$, \eqref{local:B.7.1} applies on $[p+l_k,p+h_k]$. Induction forces delay greater than $p+1.92$, precisely the needed lower bound at the next literal. Other intervening columns can only increase delay.

If all three literals are false, the first auxiliary passage starts the induction. After the last literal the delay exceeds $4.08$, contrary to the total length bound. We obtain the following conclusion.

\textbf{Clause lemma.} Every clause with a working row and working required columns, including their short-budget rows and auxiliary passages, is true under a \textbf{single} rounding of the variable columns. A variable column with unverified conditions can affect at most its occurrence count of clauses. A failed advancing column or its associated short-budget row affects only the clause owning it. A failure of an auxiliary column can be charged to the variable or advancing column it accompanies. No charging to every row physically passing an unsuccessful nonincident column is needed. This last property is important when the number of columns grows.

\proofstep{Margins for positive drawings}

For a satisfying assignment take $\gamma=0$ on false variables and $\gamma=1$ on true ones, with $\gamma=1$ on the advancing columns. Choose a true literal $j$ in each clause and give its row delay close to the constant $p=2(j-1)$ throughout the test region. For the following checks use the nominal horizontal interval $[s+\gamma-1,s+\gamma]$ of the bottom side of the large ball.

\begin{itemize}
\item At the chosen literal the test abscissa is outside this interval by $1/4$. At the other literals the phase difference has magnitude at least 2, giving clearance at least $3/4$.
\item At an advancing column the test abscissa relative to $s$ is either in $[1.04,1.96]$ or differs from such a value by a nonzero multiple of 2. Its clearance from $[0,1]$ is at least $0.04$.
\item The short-budget row has clearance $0.01$ at its own test.
\end{itemize}
These are \textbf{numerical clearances}, leaving room to route sufficiently small disks and other rows. They do not alone establish simultaneous injective drawings of HP words. An unsatisfied clause can be given an arbitrary phase matching the first literal's index. Only that literal's disk then risks an obstruction in its own row. We pay for this test by a local release.

\section{Constructing the word and simultaneous folds}\label{detail:B.8}\label{route:tri.8}

\proofstep{Input and quantitative conclusion}

Use a nonempty list of $f$ clauses on three distinct variables each. Drop variables that do not occur and order the others. Use the columns in Appendix~\ref{detail:B.7}. There is one variable column per variable, 46 private advancing columns per clause, and two auxiliary columns around each variable or advancing column. Let $N$ be the resulting number of columns. There are $f$ clause rows, $46f$ short-budget rows, and one dummy row if this total is even. Call the resulting odd number $q$. Thus $N\le 147f$ and $47f\le q\le47f+1$. Add one more row, the floor.

Put columns in the specified order at normalized abscissas $s_j=100j$ for $1\le j\le N$. Each clause row has its 49 tests, each short-budget row its single test, the dummy none. The order of the rows may be fixed arbitrarily before layout. Give each of the $N$ columns and each of the $95f$ tests its own local disk subword of Appendix~\ref{detail:B.6}. The four labels of each disk must be distinct. They may be reused on different disks. For the intended linear H count use a bounded alphabet, with bounds independent of $f$. Reserve separate palettes for the frame, wall anchors and local disks.

Take $k=200f$ in Appendices~\ref{detail:B.4} and~\ref{detail:B.5}, and $b_0=100f$ anchors per floor end. The label assignment is given at the start of Appendix~\ref{detail:B.9} and uses only the combinatorial order of these lists. Then the HP word has $O(f)$ H letters, explicit polynomial length and isolated-H bound $U$. If $u$ clauses fail under a given assignment, there is a fold of score at least
\[
U-C_{\rm rel} u ,
\]
where $C_{\rm rel}$ can be taken as the largest total contribution of one test disk to $U$. In particular a satisfying assignment attains $U$. All constants here are for fixed alphabets and fixed linear replication factors. Appendix~\ref{detail:B.9} proves soundness for arbitrary competing folds.

\proofstep{Parameters and coordinates}

Use $q+2$ turns numbered $0,\ldots,q+1$. Even turns are on the right, odd on the left. Put one anchor at each turn except the final two, where there are $b_0$ anchors each. The top supply path has one anchor per column on the right. This determines the list lengths and hence the synchronization strings in Appendix~\ref{detail:B.5}. They can be chosen before the metric parameters. Use the actual total nonguard H count for $B_0$, and hence $E$ of Appendix~\ref{detail:B.5}. Use a common upper bound for the local labels, giving common $K_*,e_*,E_*$ (called $K,e,E_*$ in Appendix~\ref{detail:B.6}). The lengths of the local subwords in steps, including their P terminals, depend on the radius and labels but never the assignment.

Use the scales below. Require $m$ divisible by $10^8(q+1)$ and define
\[
\begin{aligned}
 S_c&=10^{24}(q+1)^6,\qquad c=1/S_c,\qquad M=S_c m,\\
 T_0&=m/(10^6(q+1)),\qquad \epsilon=c/1000,\qquad \tau=10^{-5}.
\end{aligned}
\]
Here $T_0$ is a vertical spacing, divisible by 100. Use $M$ for each large disk radius and $m=cM$ for each small one. Take $m$ large enough that
\[
\begin{gathered}
 m\ge10^{18}E_*,\qquad
 T_0>10^6\big((b_0+1)(E+E_*+1)+K_{\rm frame}\big),\\
                  10^5\lceil\sqrt{E_*M}\rceil<T_0 .
 \end{gathered}
\]
Here $K_{\rm frame}$ is $K$ in Appendix~\ref{detail:B.5}. The last requirement also controls the small radius. These are polynomial lower bounds, since $T_0$ is linear in $m$ and $M=S_c m$. Doubling successive admissible values until they hold is sufficient.

In reference coordinates take $(R/2,R)$ of Appendix~\ref{detail:B.5} as $(0,0)$, keeping exact integer lattice units. The roof is on $y=0$ and the insert lies at $y\le-1$. Use
\[
Z=100(N+2)M,\qquad
                    l'=-(100+20q)M,\qquad b'=Z+(100+20q)M.
\]
Take $l,b$ of Appendix~\ref{detail:B.5} by adding $R/2$ to $l',b'$. Use notch height $4M$. Choose $R$ last, even and large enough for all the inequalities of Appendix~\ref{detail:B.5}. There is ample space at both ends of this rectangle.

\proofstep{Turns, leads and the upper supply path}

A turn group consists of the lower visits of paired wall strips at height $-1$, with intervening horizontal P stretches. Each individual window has horizontal span $j+3$ for marker size $j$, and between its two sockets its path length exceeds that span by $j+3$ steps. At each turn number $i$, put the first outer socket encountered on the lower level at
\[
Z+(30+10i)M\quad(i\text{ even}),\qquad
                      -(30+10i)M\quad(i\text{ odd}) .
\]
Traverse the sockets on the right going right, and on the left going left. For the two multi-anchor groups space successive first sockets by $1000E$. Thus each group extends outward by much less than $T_0/100$. Use an additional 10 straight horizontal steps before entering and after leaving each group. Denote the resulting two lead feet at height $-1$ by the inner and outer feet, in that order. External sockets are the leftmost and rightmost sites of the respective visits, allowing ties in abscissa. The ten-step margins avoid their internal P excursions.

For each column let $x_j=(s_j+1)M$. Place the large downward disk with midpoint of its two terminals at $(x_j,-T_0)$. Its left and right terminal abscissas are $x_j-e_*,x_j+e_*$. Put the rightmost lower socket of its roof anchor at $x_j-e_*-20$, and let $v_j$ be the leftmost one. The supply path starts at $(c_A,-1)$ at the slit, descends to $-T_0$ and proceeds right at that level. Before column $j$ it rises at $v_j-10$ to $-1$, crosses the lower visit left to right, descends at $x_j-e_*-10$ back to $-T_0$ and reaches the disk's left terminal. Insert the disk with the chosen extreme placement. Resume horizontally at its right terminal. After the last disk rise to $-1$ at $Z+28M$ and proceed to turn 0. The whole supply path is therefore fixed in spelling and uses every anchor on $X$ before the first turn. Spacings on $X,Y_1$ exceed $200E$, with each window inside its allotted interval, well away from the slit. All large disks are mutually disjoint since their centers have horizontal separation at least $98M$. They are below their terminal line except at the terminals. The upper approach segments and anchor visits are clear of them.

Row $i=1,\ldots,q+1$ joins the outer foot of turn $i-1$ to the inner foot of turn $i$. In the following description always read a row left to right. Reverse its whole subword in the insert if necessary. Let its left and right foot abscissas be $x_L,x_R$ and set
\[
y_i=-2M-(20+i)T_0 .
\]
Descend vertically at $x_L$ to $y_i$. Return from $(x_R+y_i+1,y_i)$ diagonally by $(1,1)$ steps to $(x_R,-1)$. Between the two base points the row runs horizontally except for the modifications below. Before modifications its length is exactly
\[
x_R-x_L+2M+(20+i)T_0-1 .
\]
The floor $i=q+1$ has \textbf{no} modifications. After the last turn group the insert goes right at $-1$ to $(b',-1)$, its exit to the outer sweep.

These approaches are disjoint. On the left the descending lines occur in strictly decreasing order of $x$ as row number increases. On the right the rising lines occur in strictly increasing order of $x-y$. On the same turn their separation is the positive group span plus the margins. At different turns the groups are separated by much more than the depths. At the height of an earlier row, the later lead lies outside the earlier horizontal segment. The two families of leads are confined to opposite ends. At the initial turn the supply rise finishes to the left of the group, at $Z+28M$, and terminates far above the first row. Its line cannot meet the first descending diagonal from the outer foot of turn 0, which throughout the height of the supply rise is farther right. The final extension is outside all these intervals. The complete insert stays between $l'$ and $b'$ and above $-4M$.

\proofstep{Phases and horizontal positions}

Use left placement ($\gamma$ nominally zero) for false variables, and right placement ($\gamma=1$) for true variables and every other large disk. The actual left position has offset $(w+2)/M$ as in Appendix~\ref{detail:B.6}. Each satisfied clause chooses any true literal and takes $p=0,2,4$ for the first, second or third respectively. Each unsatisfied clause chooses $p=0$. Short-budget and dummy rows have $p=0$. Use $B=4$ for clause rows and zero otherwise.

The phase $p$ here is local to a row and independent of the marker period of \eqref{local:B.1.1}. The actual abscissa of a test of offset $u$ in column $s$ on this row will be
\[
(s+u-p)M .
\]
All these positions are integer multiples of $d_0=M/100$. Use one equal-width cell at every abscissa $j d_0$, $1\le j\le J_0=Z/d_0-1$, with half-width $d_0/4$. These cells are separated and the number $J_0$ is less than $10^5(q+1)$. Tests on a row are strictly ordered in their input order by column spacing, at most one per cell. An unsatisfied clause releases just its first literal's test. All other tests use their full upward disks. By the positive margins of Appendix~\ref{detail:B.7} each full test center has horizontal clearance at least $0.01M$ from the nominal bottom interval of the large disk in its column. The release center is within that interval by $0.25M$ from the nearest end. These statements use that a false literal with $p=0$ at its own phase is on the blocked side. Nonincident columns are far away.

Use a \textbf{raised} cell whenever any full test is assigned there. No release shares such a cell. All other cells are low. This rule applies simultaneously to all rows $1,\ldots,q$.

\proofstep{Routing in a cell}

For row $i$ write
\[
b_i=6(q+1-i)m .
\]
In a raised cell the row rises vertically $b_i$ steps and descends by the same amount. Use the ascending column at
\[
x_{\rm cell}-d_0/4+10i
\]
and its reflection about the cell center for the descent. Run horizontally in between, replacing the central $2e_*$ steps with an upward full disk subword at the test if one is assigned. Top rows rise first and descend last. At the ascending column of row $i$ all higher rows are already above it and all lower rows are still below it. At descent the argument reverses. The raised levels have spacing $6m+T_0$, more than the disk heights. Each disk lies within $2m$ horizontally of the center, so it misses the legs. All other rows continue horizontally at their own raised levels. Below these excursions the floor remains clear.

No large disk meets a raised cell's occupied sites. Their heights are at most $-2M+(6q+3)m$. A large disk reaches down to $-2M-T_0-3K_*$, and within this low band its horizontal extension beyond its nominal bottom interval is at most $(6q+3)m+T_0+3K_*+w+2$. This follows directly from the horizontal sections of a norm ball and the shifted extreme. The short patch and leads are far above the band. The extension is below $0.001M$, and the half-width of the cell is $0.0025M$. This leaves strict clearance. Along all the low levels the highest unraised row is more than $10T_0$ below the lowest large disk.

In a low cell use the base height $y_i$. If there is a released test replace its central $2e_*$ steps by the thin release of Appendix~\ref{detail:B.6}, of even thickness $T_0/2$. Its half-span is at most $e_*+1+\lceil8m^2/T_0\rceil+2<d_0/20$. All other centers are unchanged. Add $b_i$ steps on each side of the central portion by replacing $b_i/2$ separated horizontal edges by three sides of unit parallelograms, detouring one level up. Use the portions at distances between $d_0/8$ and $d_0/5$ from the center. The width exceeds $2b_i+10$. This leaves the release clear and stays strictly below the layer of the row above. Both the raised and low routes have now added exactly $b_i$ steps \textbf{before} and \textbf{after} the test socket interval, or the same cost on each side of the center when there is no test.

\proofstep{Keeping the spelling unchanged}

In the left approach interval $[-25M,-5M]$ add
\[
pM+200p b_i
\]
steps. In the right interval $[Z+5M,Z+25M]$ add $(B-p)M+200(B-p)b_i$. Each is a nonnegative even integer below $5M$. Use the same separated two-step increases as for low cells. Both stretches are clear of all leads, and these detours are separated vertically by the spacing of the row heights.

Without the disk replacements, the elapsed time from the left foot to the center of cell $j$ is exactly
\[
2M+(20+i)T_0-1 + jd_0-x_L
                      + pM+200p b_i +(2j-1)b_i .
\]
At a prescribed test $j=100(s+u-p)$ so this expression is \textbf{independent of $p$}. Subtract $e_*$ for the time of entry to the subword, and add $\lambda-2e_*$ for every earlier test with subword length $\lambda$. Every term remains independent of the assignment, including releases. Since the total extra length on the two approaches is also fixed, the row has exactly the same binary spelling and length for every choice. All changes of height are made with P letters. No condition that the fold actually use these approaches is placed on the input. One can generate the word using the all-false assignment.

All contact strips of the frame, wall and large disks, and all unreleased small disks, realize their full contributions. A release costs at most $C_{\rm rel}$ even if none of its H sites make contacts. Hence the stated bound on $U-S$ follows. The final tails are recomputed from the fixed core. $\square$

\proofstep{Index estimates for soundness}

The same fixed lengths give the following useful statements in any fold. Consider a row whose two turn contacts survive at their correct indices and whose local disks have all four marker pairs. Measure the row between its two contacted H letters on the insert, in left-to-right order. Replace each disk by its shortcut through $A$ as in Appendix~\ref{detail:B.6}. This changes the effective length of its interval of horizontal span $2e_*$ to some value in $[0,E_*]$. It adds an error of at most $2E_*$ relative to simply using those horizontal steps. The statement applies whether or not the drawing being analyzed used any of the prescribed spatial routes.

For each ordinary row use the anchor adjacent to its lead at both ends. In particular if its left end is in a floor group, require that \textbf{specific} anchor. For the floor itself allow any surviving anchor in each of its end groups. Register the roof as in Appendix~\ref{detail:B.5} and divide distances by $M$. Writing $x_L',x_R'$ for the actual abscissas of the contacted insert letters after scaling, the error in replacing $x_L/M,x_R/M$ by these is less than $T_0/M$ at each end, including the floor case. Each endpoint lies within $\epsilon/2$ of height zero. The portions through the groups from the contacted letters to the feet cost less than $T_0$ per end, even on the floor.

The shortcut length on a working ordinary row is at most
\[
x_R'-x_L'+2+B+\tau
\]
in scaled units, and its test entry times differ from $s-x_L'+2+u$ by at most $\tau$. Indeed an upper bound for all absolute errors in lattice units is
\[
(30+q)T_0+(2J_0+800)b_i+100 E_* < 10^{-5} M .
\]
Here there are at most 49 test disks per row, and the cell count, approach costs and conditional shortcut estimates have all been included. The floor has no cells or tests. Its length is at most $x_R'-x_L'+2+\epsilon/2$, since $(30+q)T_0<\epsilon M/2$. Notice the different tolerances. Raised rows require time to make excursions, while the floor does not. The estimates concern word lengths after shortening and use no unproved regularity of the rows.

\section{Soundness for all folds}\label{detail:B.9}\label{route:tri.9}

We now finish the clause reduction of Appendix~\ref{detail:B.1}. The period $p$ again denotes the positive integer in that statement. Columns, rows and all their disk occurrences are known before the lengths of the P runs are chosen. The level of a variable column is the level containing its variable. The level of an advancing column is that of its clause. Give each auxiliary column the same level as its associated column. Give each small test the level of its row.

\proofstep{Labels and scoring}

Use the two wall alphabets of Appendix~\ref{detail:B.5}, followed by disjoint sets of local disk labels. On each level list all its local disk words in \textbf{actual backbone order}, both large and small. Number them periodically from 1 through $p$. For each level and each residue use a fresh set of four labels for the four different pairs of Appendix~\ref{detail:B.6}. No level shares labels for these pairs with another level. Use their common upper size bound throughout the drawing, also when an individual set has smaller labels.

For explicit constants write $b$ for the largest possible positive label in these palettes including guards. With synchronization alphabet size $b_s$ one can take $b=88+2b_s+4pt$. A triple contributes at most $4b+6$ to $U$. The first two units and the three new patch pairs have $22k$ guard triples. There are $N+q+2b_0$ wall anchors, each using two triples. Each local disk has eight triples and there are $N+95f\le242 f$ of these disks. Thus one may take $C_U=8000(4b+6)$ and $C_{\rm rel}=8(4b+6)$. Here $22k+2(N+q+2b_0)+8(N+95f)\le8000 f$. The forward assertion follows from Appendix~\ref{detail:B.8}. These coefficients include the terminal closures and require no inference that a small fraction of P sites implies a small fraction of score.

\proofstep{Damaged anchors and disks}

If $\Delta\ge f$, return any assignment, since \eqref{local:B.1.1} is then automatic. Otherwise $\Delta<k/44$. All frame closures exist and Appendix~\ref{detail:B.5} gives a registered roof. Call a wall anchor good if one of the marker links retained by Appendix~\ref{detail:B.2} joins it to its prescribed indexed partner. Choose one actual contact in the two markers for each good anchor. At most $30\Delta$ anchors are bad, so each of the two floor groups has a good anchor. All uses of the frame argument are simultaneous, since the chosen links are a matching.

Call a local disk good when all four prescribed marker pairs are present in the retained matching. On each level, at most $22\Delta$ of its disks can have an unretained marker. We bound further failures due to partners in other disks. Group the level list into periods of $p$ disks, allowing the last to be incomplete. Inter-disk links can only join the same residue in different periods. Restrict the ordinary two-page matching of Appendix~\ref{detail:B.2} to the markers in this level list. Deleting other positions preserves the linear order and noncrossing on each page. The simple graph of interacting periods is planar by contraction on that restricted spine. For a fixed pair of periods and one page the residue is constant on all links, since different residues would interleave. Thus at most four disks are incident to such links for each pair of periods over the two pages. With $m_j$ local disks on this level there are no inter-period repairs if $m_j\le p$. Otherwise at most $12\lceil m_j/p\rceil\le24m_j/p$ disks participate. Since $m_j\le242 f_j$, at most
\[
22\Delta+5808 f_j/p                        \tag{B.9.2}\label{local:B.9.2}
\]
local disks on level $j$ are bad. This estimate does not charge a smaller level for a fraction of the much larger ones.

All good disk units have actual enclosing cycles, by Appendix~\ref{detail:B.6} and the two terminal tails on the complete word. They are mutually disjoint with disjoint interiors. Each lies inside the large frame cycle since it belongs to its open filling path and the extra unit contacts cannot cross that cycle.

\proofstep{Common bounds on the vertical region}

Use the registration of Appendix~\ref{detail:B.5} with its midpoint translated to the origin. In this paragraph use lattice units. The good floor contacts, one from each group, close a chord of the frame disk. Together with the central roof arc through the slit it encloses the entire earlier insert, including all disk cycles. This follows from the order lemma of Appendix~\ref{detail:B.5}, regardless of how many earlier turn edges or gate anchors were lost. The chord consists of the floor subpath between the two contacted letters and the two contact edges. It contains \textbf{no long test subwords}. The unused earlier part of the left group and later part of the right group are irrelevant.

The roof has $|y|\le40E$ on this arc. The two floor contacts on the insert have height of absolute value at most $50E+1$. By the last estimates of Appendix~\ref{detail:B.8} the floor path length exceeds its horizontal span by at most $2M+(30+q)T_0$. The same estimates hold with an extra four units for the two contact edges. On a left-to-right path from $L$ to $R$ every descent from $L$ is at most length minus total horizontal displacement, by applying the $x-y$ bound on the prefix and the $x$ bound on the suffix. Therefore no point of the chord has height below
\[
-2M-(30+q)T_0-50E-5 .
\]
The upper bound on the floor chord itself requires care. A long chord can rise. Instead, use the upper bound on the \emph{frame} disk from Appendix~\ref{detail:B.5}. Every point of this chord has abscissa within $R/5000$ of the slit because the endpoints are within $R/10^4+50E+1$ and the chord cannot overshoot its horizontal span by more than its excess. The rectangle bounds and the choice of $R$ allow this margin. Thus $y\le50E$ along the chord as well. Both half-plane bounds hold throughout the enclosed subdisk by convexity of those half-planes.

In the normalized units of Appendix~\ref{detail:B.7}, all good gate and test disks consequently lie in
\[
-2-\delta\le y\le\delta,\qquad
                      \delta=\epsilon/10,\quad\epsilon M=m/1000 .
\]
Indeed $(30+q)T_0+50E+5<\delta M$, using $q\ge47$ and the inequalities of Appendix~\ref{detail:B.8}. Here $m$ denotes the small radius, independent of the notation $m_j$ in \eqref{local:B.9.2}.

\proofstep{Recovering the obstacles and passage conditions}

A column is working when both its anchor and its large disk are good. Its contacted insert H is within $50E+1$ of its specified roof location. The nominal socket offset to the terminal midpoint abscissa $(s+1)M$, the approach down to the gate, the local shortcut to the first $A$ endpoint and all within-anchor shifts together cost less than $4T_0$ including the $50E+1$. This estimate bounds \textbf{word length} from the anchor to the next disk and allows an arbitrary route. The large disk therefore contains a point within $\delta$ of $(s+1,0)$ in scaled norm. Since $10^5\lceil\sqrt{E_*M}\rceil<T_0$, Appendix~\ref{detail:B.6} gives exactly the working-column ball in Appendix~\ref{detail:B.7}. Find a center as in Appendix~\ref{detail:B.3}, by minima of its two coordinate forms after fixing the registration. This calculation does not require knowing an intended shape for any of its internal letters.

An ordinary row is working if its two \textbf{adjacent} turn anchors are good and every small disk on it is good. Use the anchor closest in backbone order to the lead in each case, including when it belongs to a repeated group. Close a chord with these contacts and take all local $A$ shortcuts on that row. This leaves a simple path since each replaced subinterval has distinct endpoints, the shortcut edges are actual lattice units, and no other vertices are added. No intervening interval contains an unrelated test or a turn anchor used for this chord. In the left-to-right reading, the end positions, total length and entry times meet the hypotheses of Appendix~\ref{detail:B.7} by Appendix~\ref{detail:B.8}. In particular the first height is at least $-\epsilon$ and both ends are horizontally more than 20 units beyond every column. At a test, the small disk lies within $3c$ of its entry terminal and contains an interior ball of radius $0.9c$ by Appendix~\ref{detail:B.6}. It avoids every working large disk in its interior.

Every working auxiliary disk is on the roof side of the shortened chord, by its earlier location on the insert and the topological conclusion of Appendix~\ref{detail:B.5}. The interior of the disk is disjoint from the shortened chord. On the vertical ray down from the interior point $(s+\gamma-1/2,-1+\beta)$, the first exit from this roof region must be on the chord, since the other boundary is the roof arc at height at least $-\epsilon$. In the auxiliary ball the ray stays in the interior down to height $-2+\beta+\epsilon$ exclusive. The exit point is thus at height at most $-2+2\epsilon$ and within two horizontal units of $s$. It cannot be on an endpoint contact, by the horizontal separation. This proves the auxiliary passage condition. This proof uses no contacts between the row and any of the gate disks.

\proofstep{Decoding}

Round each working variable column by the center rule of Appendix~\ref{detail:B.7}, using arbitrary bits on the others. A clause is satisfied if the following objects all work.

\begin{itemize}
\item Its clause row and its three variable columns.
\item Its 46 private advancing columns and their 46 short-budget rows.
\item The two auxiliary columns bordering each of those 49 tested columns.
\end{itemize}
Indeed the short-budget rows first force the 46 center inequalities. The clause lemma then rules out three false literals. The rows need not obey any constraints at nonincident columns in this argument. Even if an auxiliary or variable column is destroyed, losing the resulting obstruction changes the analysis only for the listed tests.

For a fixed level, one bad disk there can invalidate the condition for at most $D_v$ clauses. A failed supply anchor has the same bound. One failed turn anchor affects at most two ordinary rows, hence at most two clauses. The two protected floor groups have already supplied their required contacts. Charging all $30\Delta$ bad anchors globally to this one level at cost $2D_v$ each, and adding \eqref{local:B.9.2} at cost $D_v$ per disk, gives
\[
 u_j\le D_v(60\Delta+22\Delta+5808 f_j/p)
       \le 200 D_v\Delta + 6000D_v f_j/p ,
\]
as claimed in~\eqref{local:B.1.1}. All calculations use word indices, the retained components, unit edges and finite cycle coordinates. They are polynomial in the explicit word size. $\square$

\clearpage
\chapter{The simple cubic lattice reduction}\label{app:cu}
We prove the geometric part of the reduction. Given a balanced graph, the construction turns an edge-disjoint triangle packing into a fold with bounded contact deficiency, as in \eqref{local:C.3.1}. Conversely, from an arbitrary fold we recover local packet comparisons with bounded loss, as in \eqref{local:C.7.2}. Together with the local code of Section~\ref{sec:code} these give the global triangle packing estimate \eqref{local:C.7.3}. Only the forward construction prescribes any geometry.

\section{Messages and the chain}\label{detail:C.1}\label{route:cu.1}

Take a simple tripartite graph with classes $A,B,C$, having $g$ edges of each of types $AB,BC,AC$. A vertex name is represented by a sequence of $M$ packets of $w\ge 1$ bits each. Here $M$ is the packet count denoted by $P$ in Section~\ref{sec:code}. Write $K=4+6w$, $m=KM$. There are $g$ data strands of type $AB$, $g$ data strands of type $BC$, $g$ supply strands of type $AC$, and $3g$ idle strands. These names describe the encoder only. The target input is a single ordinary binary word.

A strand program is specified by a list of nonnegative integers $q$. Spell a triple $T=HHH$, then for each list entry append $q$ dimers $D=HH$ followed by a triple. Put exactly three P letters between consecutive H runs, no padding at either end of a strand. An entry $q$ gives $q+1$ ordinary joins. The distance along the word between initial sites of its two triples is $6+5q$.

The common schedule has $m$ gates, between triple levels $0,\ldots,m$. Its nominal entries repeat the packet
\[
0,\ 0,\ 2,\ 0,\ \underbrace{2,\ldots,2}_{6w}.
\]
For each bit use six slots in order $A_0,A_1,B_0,B_1,C_0,C_1$. Use the bits of the incident vertex names in the current packet to specify events.

\begin{itemize}
\item An $AB$ edge has events at $A_a,B_b$.
\item A $BC$ edge has events at $B_{1-b},C_c$.
\item An $AC$ edge has events at $A_a,B_0,B_1,C_c$.
\end{itemize}
Idle strands use the nominal entries. A data strand changes its event entries to four. In particular no data strand has a one. For a supply strand cut the list of triple levels into intervals at its event gates, so that each event is between consecutive intervals. Traverse each interval forward, backward, forward. Within each pass use the nominal entries in the corresponding order. At the two reversals within an interval use a one each time. Between intervals use a two, the nominal entry of the event gate. This defines the input with no knowledge of a triangle packing. An interval of one level, for example, gives three triples separated by two ones. Every interval has at most $2K$ levels since every packet has events.

Choose the parity of each strand's first H along the whole chain so data and supply strands start black and idle strands start white, using the two index parities. All data triples start black. In a supply strand the first and third passes of every interval start their triples black, and the middle or return pass starts them white. Triple ends have the same parity as their starts. These colors are determined by the input up to global exchange, and translate to site checkerboard colors in every fold.

Take any fixed strand order. Before the first and after the last strand put one P. From the last H of one strand to the first H of the next prescribe $10000(g+m+10)$ steps, plus one if their assigned colors differ. Fill with P's. Thus there are only $O(g)$ run ends at exceptional joins or free ends. Let $h$ be the H count. It is $O(gm)$ since each level is visited at most three times by a strand and each list entry is at most four. For every fold with score $s$ put $d=4h-2s$. This is the sum over H sites of the nonnegative deficiencies from four contacts.

\section{Realization of a triangle}\label{detail:C.2}\label{route:cu.2}

Use $x$ along the stack and $(y,z)$ for lanes. At a triple level starting at $x$ fill $x,x+1,x+2$ with H's along every lane. For a nominal zero the next triple starts at $x+6$. For a nominal two put two H layers of thickness two at $x+6,7$ and $x+11,12$ (numbers are offsets from $x$) and start the next triple at $x+16$. The intervening planes are P. In a straight lane, traverse these sites in order. The geometry is independent of the bit values. Let $X$ denote the last H plane.

A cross is a white center $b$ with four black neighboring lanes. Put one $AB$, one $BC$, and one $AC$ strand from a triangle on it. Their schedules have the crucial property that the two data event sets disjointly partition the supply event set. In any interval between supply events, the two data strands each travel in one leaf lane. The supply passes use leaf $c$ forward, center $b$ backward, leaf $e$ forward. All four leaf lanes are distinct, counting the two data lanes.

At an event gate write $a$ for the lane of the active data strand. Leave the other data strand straight, and keep the final supply pass in $e$ straight through this gate, becoming the first pass of the next interval. Starting from the left triple face, the active data strand goes forward to offset 11 in $a$, sideways to $b$, backward to offset 7 in $b$, sideways to $c$, then forward in $c$ to the next triple. Its four dimers are the normal pair at 6,7 in $a$, a lateral pair at 11, a lateral pair at 7, and the normal pair at 11,12 in $c$.

On the left, join the incoming supply pass in $c$ to the return in $b$ by a lateral dimer at offset 6. On the right join the return in $b$ to the final pass in $a$ by a lateral dimer at offset 12. This accounts for every site in the involved lanes exactly once. The active data strand now uses $c$ and the next supply interval uses $(e,b,a)$. This update works for either data strand and for consecutive events. It realizes the three prescribed passes in their word order, so there is no internal cycle. At the extreme left join the return to the final pass with a lateral dimer four steps before the first plane. At the extreme right join the first pass to the return four steps beyond the last plane. The other two data ends and one supply end at each extremity are free for routing.

\diagram{switch}{A width-two gate in the three lanes affected by a data event. Filled circles are H and open circles P. The data path changes lanes at offsets 11 and 7. The supply reversals use the lateral dimers at offsets 6 and 12. The two unaffected lanes run straight.}

\section{Packing many crosses and routing a single chain}\label{detail:C.3}\label{route:cu.3}

Use the centers $(y,z)$ with $y$ odd and $y+z\equiv 1\pmod4$. Every black point of the plane has exactly one such neighbor. The centers form an affine lattice with basis $(2,2),(2,-2)$. A cross and three additional white lanes, for example the three remaining white coset representatives relative to this lattice, form a tile of eight lanes. One can take the three additional displacements $(2,0),(1,1),(1,-1)$ from a center. Translation by the basis tiles the plane. A patch of $g$ tiles with $O(\sqrt g)$ boundary edges is obtained by taking rows of length $\lceil\sqrt g\rceil$ in basis coordinates with at most one incomplete row. This follows also by bounding the number of adjacent tiles a fixed tile can meet and their bounded basis distance. Translate by an even vector to positive coordinates. Use the three extra lanes of each tile for straight idle strands.

Suppose a packing uses $g-j$ edge-disjoint triangles. Assign those crosses as in Appendix~\ref{detail:C.2}. Leave the remaining crosses empty, reserving their three idle lanes as usual. Fold the unused $3j$ nonidle strands straight on separate lanes outside the patch with even coordinate sum, separated sufficiently and disjoint from it. They fit in a transverse rectangle with both dimensions at most $100(g+1)$ by using, for example, one row of even-spaced points beyond the patch. Extend every incoming and outgoing tip by P's to common planes before and after the whole construction (omit unnecessary extensions at the free ends, which need just one P). The planes may be $-6$ and $100(m+1)$ since even the unused strands have length below $100(m+1)$. These extensions avoid the lateral caps because those use the two other lanes at the corresponding end of a cross. All exposed tips used at a given end are on distinct lanes.

Route the remaining joins in the exterior as follows. Rank the tips separately at each end in decreasing $y$, with distinct ranks. Continue along $x$ outward to that rank. At that private level go to a common $y$ above all lanes, then to a private $z$ beyond the lanes, then increase $y$ by one plus an adjustable amount. The crossing segment is parallel to $x$ at the latter $y,z$. The first leg in $y$ cannot meet any longer ray with the same $z$ by the rank order. The other legs are above the lanes, and the crossing segments have their own $z$. The two extensions and the route before adjustment cost less than $10000(g+m+10)$ steps, by the stated coordinate and rank bounds. The end colors give exactly the prescribed parity. Adjusting the two final rises equally adds any needed even length. This also works if strand order and physical order are unrelated.

All H sites in the main stack of a filled lane with its four neighbors also filled have four contacts. For example, a terminal has its exterior P on the chain and five H neighbors, exactly one of them covalent. The matching at a switch does not change this. Boundary lanes cost $O(m\sqrt g)$ deficiencies, missing crosses and unused strands $O(jm)$, and caps and end corrections $O(g)$. Thus the optimum deficiency $d^*=4h-2\OPT$ satisfies
\[
d^*\le c_0(m\sqrt g+jm+g) .                 \tag{C.3.1}\label{local:C.3.1}
\]
For instance $c_0=10^7$ suffices. To see this, put $n=\lceil\sqrt g\rceil$ and use centers $(3+2(i+j),2+2n+2(i-j))$ for $0\le in+j<g$, $0\le j<n$, after translation. Tiles with neighboring lanes differ by at most three in each basis coordinate, since each lane is within two steps of its center. All potentially exposed tiles are in the first or last four rows or columns of the containing $n$ by $\lceil g/n\rceil$ rectangle, at most $16n\le32\sqrt g$ tiles. An omitted cross additionally exposes at most twenty neighboring lanes. Charge each affected lane for at most $4\cdot100(m+1)$ deficiencies, each straight unused strand the same, and all four H sites of the two end caps per filled cross for at most 16 in total. The P extensions themselves cost no H sites. The word and this realization are polynomial in $g,m$.

\section{Identifying the gates in an arbitrary fold}\label{detail:C.4}\label{route:cu.4}

A seed is a deficient H site or an H in an end run of any strand. There are at most $d+36g$ seeds. All local arguments below take place away from seeds. We give explicit margins later. A plane of triples will mean the three-layer slab containing those triples. Its transverse lane positions can be taken on either terminal plane since the two terminals have the same color.

\prooflead{Local slab rule} Use the maximum-coordinate norm. Consider a box of radius 20 around an H site with no seed in the box. At a saturated H the four sites outside its two backbone neighbors must all be H. Each P is covalently adjacent to at most one H. Consequently a non-H site, occupied or empty, cannot be adjacent to two saturated H's.

Every connected H component in the box is a product of integer intervals. Indeed, in an H path any two consecutive perpendicular steps may be interchanged by filling the fourth corner of the square. The new corner stays in the box. Sorting such a path by axis lets one copy any one coordinate of its last site to its first, leaving the other two coordinates fixed. Repeating this operation gives the product of the coordinate projections, which are intervals by connectivity.

Every terminal of a run has one exposed direction, and a triple middle has none. There is a terminal within one step of the center. On its exposed face the two transverse intervals reach both walls of the box. An earlier endpoint on this face would have two exposed directions. The normal thickness is at least two for the same reason. If the thickness were at least four, the H just inward of the terminal would be a triple middle. Its four transverse neighbors and its next inward neighbor would also be interior sites. This leaves at most one terminal neighbor for a middle that must bond to two, a contradiction. Therefore the component is a slab of thickness two or three.

In thickness three all middle sites must bond normally to both faces, accounting for all nearby terminals. Thickness two has no middles and consists of matched dimers, which can be lateral or normal. These conclusions concern the central portion of the box, so a bonding partner is always available for inspection.

\prooflead{Straight joins} On an exposed face, the first P of each join occupies the outward normal site. The second P is forced another step outward, since its transverse alternatives are already first P's and its backward alternative is occupied. Similarly the third P is forced by the neighboring second P's, and the next H by the neighboring third P's. We lose at most three rows of transverse margin. That next H has its exposed direction back toward the gap. The slab rule applied there therefore gives the same normal. This reasoning works from either direction of the chain. A stack read along a lane is also seen on neighboring lanes. For each successive step we apply the local rule anew, retaining the common normal and transverse coordinates.

Call the region between consecutive physical triple slabs a gate of width $k$ if it contains $k$ dimer layers. Every path leaving a triple and arriving at the next triple of its word reads $q\in\{0,1,2,4\}$ dimers. A crossing changes the slab index by $q+1$ signed unit steps in total from 0 to $k+1$ (the first step is positive). On meeting any triple slab the intervening list of dimers must end. Each dimer either passes through its slab at fixed lane or reverses on the same face to a neighboring lane. In particular one cannot skip a triple slab. A return to slab 0 requires $q$ odd. Thus zero is an immediate passage, two crosses a width-two gate straight, and four crosses a gate of width two or four. Width zero cannot carry a positive $q$. A one either reflects from the first dimer layer or crosses a width-one gate.

\prooflead{The two ones belonging to an interior supply interval both reflect} First follow the three traversals of this interval. The gates within the interval are all zeros or twos, so each traversal is straight. Its two outside gates along the word, just before the first pass and just after the third, are both twos. If the first one reflects, the second one reaches the width-two gate where this interval started. It too reflects. The same implication holds in reverse order starting with the second reflection. In this case both one gates have physical width two, as witnessed by the outside twos.

Suppose instead both ones cross. Along one and the same physical lane there would be two width-one gates, with the white return pass of $l$ triple levels between them. On each outer side there are $l$ black triple levels up to a width-two gate inclusive of the levels, exclusive of that gate. No other width-one gate occurs within these three traversals. In gate-index coordinates the two exceptional gates are at 0 and $l$, with twos at $-l,2l$ and no further ones between. The word is read monotonically through all three traversals.

Look at the neighboring transverse lane at gate 0. It sees the same widths. It too must use a one crossing there, since a one reflection in a complete interval has already been shown to occur only at width two. The adjacent triple on the side toward gate $l$ is black in the neighboring lane, by bipartiteness. Consequently in that lane the \textbf{outer} pass abuts gate 0 on this side, with a white pass on the other side. If its interval has length $l'$, the next gate at distance $l'$ toward $l$ must be a two, and none up to it can be one. This gives $l'<l$. But its white pass requires a one at $-l'$, impossible. This contradiction excludes width one locally. Intervals touching the end of a strand are excluded by our margins.

All reflections therefore occur at width two. A width-four gate could now use only straight four-dimer crossings. Each such trajectory is data and has black triples. Adjacent lanes have opposite colors, which excludes this case as well. This exhausts the possibilities even if at first we know only the triple on one side. From one of its incident paths we find the far triple within four dimer slabs if it crosses. If it reflects, the outside two of the same supply interval witnesses the other triple at width two on a neighboring lane. The slab faces extend to our lane. Every gate between triple slabs is consequently zero or two.

\prooflead{The remaining switch} At width two a four-dimer crossing goes through the first layer, reflects on the second, reflects on the first, and exits through the second. These are the only choices that allow four dimers before the next triple. Denote its transverse path by $a,b,c$, consecutive neighbors with $a\ne c$. The inequality $a\ne c$ follows since the final crossing uses the inner site of the second slab in lane $c$, already used in lane $a$ by the first reflection. The first and last lanes are black and the middle one is white. Here and below lane colors refer to the triple terminals.

\section{Permanent centers and the count of four leaves}\label{detail:C.5}\label{route:cu.5}

In each triple layer put a center at every white triple belonging to a return pass of a supply interval. All other white triples are idle. The black triples are data or the two forward passes of supply intervals.

The centers persist at the same transverse positions from layer to layer. At zero gates all paths go straight. At width two, white triples that go straight keep their type. If a white lane belongs to a lateral pair on the outer face of the first dimer layer, its inner-face site must also pair laterally. Every such inner dimer lies on a four-dimer data crossing, since the only other paths are straight twos and outer-face ones. Its white site is the intermediate $b$ of that crossing. The same lane $b$ therefore has another inner lateral dimer on the second layer and an outer lateral pair on the far side. To justify tracing the inner dimers from outside, each is within four dimers of both bounding word triples. Between these triples the path cannot leave the physical gate, since it would first meet a triple slab. Thus a component confined to the inner faces cannot evade the classification. Its white triples on both sides are returns. This works from either side regardless of how the two faces are matched. In particular the white sites involved in outer reflections on either face are exactly the intermediate sites of the four-dimer crossings, one per crossing.

Every black triple neighbors at least one center within its own slab. For the first or third supply pass, follow it to its reflection in the same interval. Its partner there is a return. Both passages are straight and occupy the same range of levels. For a data triple, follow its strand to the next event. Until that event it remains in its lane. At the event the intermediate white lane is adjacent, and persistence brings the center back to the original level. Data event distances are bounded by $2K$.

Count incidences between centers and black triple terminals at adjacent transverse sites in the same layer, counting a pair just once. For this count one can define the graph globally by joining two triples if they are parallel unit translates transverse to their length, one a center and the other black. A nonstraight triple has no graph edges. Every center has degree at most four by injectivity. The number of centers, including all white return triples even at defects, is $g(m+1)$. The number of black triples is exactly $4g(m+1)$, from two data strands and two forward passes per supply. Thus if $E$ black triples fail the local coverage conclusion, at most $E$ black triples have degree greater than one. Indeed the sum of all excesses over degree one cannot exceed the number of zeros.

Away also from these overlap exceptions, each center has four black neighbors and each black neighbor belongs to just that center. Hence each cross persists with its own four leaves. In particular at a data event the two outer pairs at the intermediate white lane must use the leaves $c$ on the left and $a$ on the right. For instance $c$ cannot pass straight across the first dimer layer since its inner site is already used. Its outer pair must reach its unique white center $b$. The same reasoning applies to $a$. A center with no active event has only straight passages. Two distinct data events at a gate cannot use the same center.

\section{A local packet decoder}\label{detail:C.6}\label{route:cu.6}

Fix a supply strand and an interior packet. Start at its return triple at the first level of this packet. Work in a neighborhood where the previous conclusions hold. At each level of the packet its first and third passes use two of the four leaves of that same center, by their reflections and unique ownership. For an interval boundary, the third pass of the old interval crosses straight as the first pass of the new one. This shared black lane has only one center, so the white returns in the two intervals use the same center. A single supply therefore accounts for the center and two leaves all along the packet and nearby whole intervals.

All three passes traverse exactly the same logical levels in space, since the two reflections reverse the direction and the intervening nominal gates cross straight. At each interval boundary the third pass crosses the gate in the original direction. Hence the supply advances monotonically in its logical levels throughout the packet, even as it changes lanes.

No other supply pass can use either remaining leaf. A forward supply pass would have to be paired to this center's return at this level and hence be one of the two passes already accounted for. Both remaining leaves are data. Through each gate they carry the same two data paths forward in physical coordinates, with a change of leaf possible at an event. Indeed a data passage either stays in its lane or has a pivot adjacent to the lane it leaves. That pivot must be its unique center. The other endpoint is again a leaf of this center, and no data passage can reverse back into the original slab. A supply interval boundary has an outer reflection on either side of its gate. This is possible only at the intermediate lane of a four-dimer crossing. Conversely a four-dimer crossing using this center requires those reflections. Hence the data event sets at this cross are disjoint and have union equal to the supply event set.

For this assertion one may initially read a data path in either direction. Each path sees the actual gate widths, where a data four is read as two. For supply read the logical level order, counting each interval once. Its actual widths are also the nominal list because the returns take it back to the same levels. The periodic list has just one double zero per period and the isolated zero sits a single two after that double zero, but $6w$ twos before the next. It cannot equal a rotation of its reversal. Agreement on a full period thus forces coorientation and equal packet phase. The three packets may at this point have different absolute packet indices.

We can now use~\eqref{eq:slots}. The clock has fixed the order of the slots and the four leaves have fixed the two data packets that must supply them. Neither conclusion alone suffices.

At each bit there is one $A$ slot and one $C$ slot requested by the supply. This forces one data strand of each type. The $A$ and $C$ bits of the corresponding data packets equal those of the supply. Covering both $B$ slots without overlap forces equality of the two data $B$ bits, since one data type uses the complement. We have three packetwise identifier comparisons, at the intended packet phase. In particular the two data strands are distinct, even if before reading the clock one could not exclude two neighboring pieces of the same trajectory.

A packet of a given data strand is used by at most one decoded supply packet. Its first triple is a black leaf with a unique center. The return at that center at that level belongs to a unique position of a unique supply strand. There is a single return triple per logical level of that strand, even if the interval has length one. This also proves injectivity of the decoder across separate neighborhoods.

\pagebreak
\section{Margins, computation, and loss}\label{detail:C.7}\label{route:cu.7}

Here are deliberately loose bounds to quantify the uses of locality. In physical coordinates a level step moves at most 30 lattice steps even with four dimers. A supply interval has at most $2K$ triple levels. Its three passes and the bounding two-gates have total length less than $300K$. A level in an extreme interval is within this distance of a strand end. The width-one argument needs the first such window and the corresponding window of the neighboring interval plus one transverse step. Any short path beginning at a gate lies within 30 steps of a triple along its word, since $q\le4$. A box of radius $2000K$ around a triple, free of seeds, therefore suffices to classify that gate and its immediate neighborhood, including the margin 20 for every slab check. The local slab rule may be applied anew along the whole interval. To compare two parallel lanes one transverse step apart at successive levels, use the common face at each step. This continues the same widths and does not require a face of growing width.

Coverage and persistence at a triple can be checked within $r=10^4 K$ of it, by the preceding gate bound and following a data or supply trajectory through at most $2K$ levels. A box of radius $10r$ around the return at a packet start more than includes the two transverse neighbors, the packet, the adjacent intervals and the coverage and gate checks there. Any interval touching a strand end in this neighborhood would already imply a seed within the stated margin. We may additionally discard the first and last two supply packets of each strand. Mark black triples within $r$ of a seed as possibly uncovered. There are at most $(2r+1)^3(d+36g)$ of them, using any fixed designated site of each triple and enlarging the initial margin by two if needed. Mark also all black triples of graph degree greater than one. There are at most as many by Appendix~\ref{detail:C.5}. Discard supply packets with starts within $10r$ of seeds or these marked triples. In these distance tests use the middle H for triple positions. All remaining supply packets admit the decoder above. Indeed, their nearby black triples are covered exactly once, and the full local boxes needed to classify their gates and follow adjacent intervals avoid seeds. The number discarded is bounded by
\[
C_1 K^6(d+g)                              \tag{C.7.2}\label{local:C.7.2}
\]
for an absolute effective $C_1$, by counting sites in the two successive boxes. One can use $C_1=10^{37}$, absorbing the $O(g)$ end packets. A decoder can simply perform the incidence and packet checks from the coordinates. The margins are only for the proof of abundance.

The two compared endpoints for each packet test are on strands whose packet locations lie within $O(K)$ of one another. A supply packet may run back and forth over an interval, but every involved triple is within $O(K)$ along the word from the chosen packet reference. More precisely take the first forward visit of a packet's initial level for supply and the initial triple for data. Reference distances at a comparison are at most $2000K$. Within a strand the union of all traversals over $l$ consecutive packets has diameter at most $2000 K l$ in any fold, by including the two end intervals and using at most three traversals of each level.

Combining the comparison with the local codes, suppose at most $\zeta gM$ packet incidences were flagged by the coding step. Discard any decoded packet involving one of them. A flagged incidence can invalidate at most one decoded group, by data injectivity and by using each supply packet just once. The remaining comparisons identify the original vertices and also the packet indices. The $AB,BC,AC$ edges of every retained group therefore form a triangle. By injectivity no edge is used twice for the same index. Choosing the best common index gives an edge-disjoint triangle packing missing at most
\[
C_1 K^6(d+g)/M+\zeta g                         \tag{C.7.3}\label{local:C.7.3}
\]
triangles from $g$. This is a polynomial-time construction from the fold, not a search for an optimum decomposition.

\clearpage
\chapter{The FCC lattice reduction}\label{app:fcc}

A path could turn away from its intended neighbor or follow the right neighbor at the wrong offset. Either error could make the decoder compare the wrong positions. We first locate the paths, then locate the bits on them.
\begin{center}
\small\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
Sections & Question & Object to follow\\ \midrule
\ref{detail:D.1}--\ref{detail:D.2} & Which sides meet? & The pairing translation on an interface far from bad sites, and its relation to nearby interfaces.\\
\ref{detail:D.3} & Where can a path turn? & The alternating stretch between consecutive bends.\\
\ref{detail:D.4} & Can the pattern repeat? & An exact stack realizing the intended local geometry.\\
\ref{detail:D.5}--\ref{detail:D.6} & Which positions meet? & A clock synchronizing slabs, then seven lanes implementing the three comparisons.\\
\ref{detail:D.7} & How do the ends join? & The connections at the ends of a finite stack.\\
\bottomrule
\end{tabularx}
\end{center}

\section{The boundary and the contact deficit}\label{detail:D.1}\label{route:fcc.1}
We derive the consequences of the two-mark rule of Section~\ref{sec:commonfcc} for arbitrary folds, including those with long alternating stretches.

\proofstep{Statement}

Take the even-sum sublattice of $\mathbb Z^3$ with squared-distance-two adjacency. Color the H sites black, every other site white, including unused sites. Mark every HP backbone edge, including at the ends. Write $m$ for the number of marks, $b$ for the number of sites with two marks, $h$ for the number of H sites and $r$ for the number of H runs. Write $S$ for the score and put
\[
U=5h+r-\tfrac32 m+\tfrac34 b.
\]
A boundary site has at least one neighbor of the opposite color. An interface in a region means a connected component of the graph on boundary sites using \textbf{only} opposite-color edges with both ends in the region. Include isolated boundary sites when their opposite neighbors are outside the region.

Let $Q_R(o)$ denote the closed maximum-coordinate cube of radius $R$ about a lattice site, $R\ge1$ integral. There is an explicit set of at most $4(U-S)$ bad sites such that, if $Q_{100(R+1)}(o)$ has no bad site, the following hold.

\begin{enumerate}
\item Every interface in $Q_R(o)$ admits a fixed nearest-neighbor translation $d$ from black toward white. For every black site $v$ in the interface $v+d$ is white. For every white site $u$ in it $u-d$ is black. When both sites are in the box the assignment is a bijection between paired sites of that component. The directions may be different for different components.
\item Decompose the word at every HH and PP bond into maximal alternating pieces. Discard pieces with one letter. Assign each remaining piece charge $+1$ for two H ends, $-1$ for two P ends, zero for unlike ends. In each interface sum the charges of the pieces entirely inside that interface. The \textbf{sum of the absolute values} of these totals over the interfaces in the box is at most $2((2R+1)^3-(2R-1)^3)$.
\end{enumerate}
In particular a substantial net charge cannot be hidden in the interior by leaving sites unused. This conclusion remains true when both colors have long runs, when a strand changes its direction of travel, and when the interface has straight folds.

\proofstep{Loss and elementary geometry}

Identify the directions in $O_v,M_v$ of Lemma~\ref{lem:crown} with their endpoints. The subset claimed by each mark consists of the opposite-colored neighbors in its crown. Use the loss $d_v$ from that lemma. Equality in the intersection bound for two crowns requires adjacent centers. Their three common elements are those centers and the remaining common neighbor in the link. A good site has $d_v=0$, so the marked subsets cover $O_v$. If it has two marks then the other endpoints are adjacent, and the fourth point of their tetrahedron with $v$ has the opposite color from $v$.

Each edge belongs to two tetrahedra, meaning four-site cliques. Each triangle is in just one. For the edge $0,(1,1,0)$ the four common neighbors form the two pairs $(1,0,\pm1),(0,1,\pm1)$ with equal last signs in each pair. There are no other adjacencies among the four. By~\eqref{eq:lossall} the sum of the nonnegative integer losses is $4(U-S)$, with $r$ here in place of $a$. Use sites with $d_v>0$ as bad sites.

\begin{center}
\begin{minipage}{.42\linewidth}
\centering
\begin{tikzpicture}[x=1.1cm,y=.78cm,font=\small]
\coordinate (o) at (-1.55,0);\coordinate (p) at (1.55,0);
\foreach \s/\t/\colorname in {1/+/sea,-1/-/clay}{
 \coordinate (a\s) at (0,2.1*\s);
 \coordinate (b\s) at (0,.76*\s);
 \draw[\colorname,thick] (o)--(a\s)--(p)--(b\s)--(o) (a\s)--(b\s);
 \node[fill=white,inner sep=1.6pt,text=\colorname] at (a\s) {$a_{\t}$};
 \node[fill=white,inner sep=1.6pt,text=\colorname] at (b\s) {$b_{\t}$};
}
\draw[ink,line width=1.4pt] (o)--(p);
\node[fill=white] at (o) {$0$};\node[fill=white] at (p) {$p$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.55\linewidth}
\captionsetup{type=figure,hypcap=false}
\caption{The two tetrahedra through one FCC edge. This drawing records adjacency. Take $p=(1,1,0)$, $a_\pm=(1,0,\pm1)$ and $b_\pm=(0,1,\pm1)$. The edge $0p$ is shared. There is no edge from the upper pair to the lower pair.}\label{fig:twotetra}
If a good site $0$ has marks to $p$ and $a_+$, then $b_+$ must also have the opposite color to $0$.
\end{minipage}
\end{center}

\proofstep{No two-against-two tetrahedron}

A balanced tetrahedron has two sites of each color. Its internal marks form a matching if all four vertices are good, since two marks at a vertex would force the other three sites to have a common color.

First suppose there are two internal marks. Consider either unmarked mixed edge $xy$. In the other tetrahedron through it the two further vertices are adjacent to neither of the two internal mates. At $x$ an additional mark, if any, must point into the other tetrahedron of the \textbf{marked} edge at $x$, by the double-mark condition. Of the two further vertices of $xy$, at most one can be covered this way. For clarity take $x=0$, its internal mate $(1,0,1)$, $y=(0,1,1)$ and its internal mate $(1,1,0)$. The two further vertices are $(-1,1,0),(-1,0,1)$. The possible extra mates at $x$ are $(1,-1,0),(0,-1,1)$, neither adjacent to $(-1,1,0)$. Hence $(-1,1,0)$ has the color of $x$. Interchanging $x,y$ gives that $(-1,0,1)$ has the color of $y$ (the possible extra mates there are $(0,2,0),(1,2,1)$). Thus \textbf{both} $x,y$ need extra marks. Applying this to the other unmarked mixed edge gives two marks at every vertex. But both ends of a marked edge in a balanced tetrahedron cannot have a second mark. Each would require both remaining sites of the other tetrahedron of that marked edge to have its own opposite color. This proves impossibility using goodness just at the four vertices.

With zero or one internal mark, choose opposite-colored vertices $x,y$ both lacking an internal mark. To cover $xy$, each must have a mark to a third vertex in the other tetrahedron of $xy$. The two chosen vertices are distinct by color. This gives a balanced tetrahedron with two internal marks, already impossible if its vertices are good. Therefore any balanced tetrahedron must have a bad site on it or at distance one from it.

\proofstep{The three local types}

Work henceforth inside the good region with a margin of at least three. For a boundary site with one mark the opposite neighbors consist of the mate and zero, one or two full pairs from the two tetrahedra on that mark, by the preceding exclusion.

At a site with two marks the opposite triangle through the two mates is present. Each mark can contribute in addition one full pair in its outer tetrahedron. Both contributions cannot occur simultaneously. Normalize the site to $0$ and the two mates to $(1,0,1),(0,1,1)$. If both contribute then $(0,-1,1),(-1,0,1)$ are opposite. The fourth point $(-1,-1,0)$ of their tetrahedron with $0$ is covered by neither mate and has the color of $0$, giving a balanced tetrahedron.

Consequently the opposite neighbors of a boundary site are exactly one of

\begin{itemize}
\item a single neighbor,
\item a triangle of three neighbors,
\item a central neighbor and both pairs of their common neighbors, five in total.
\end{itemize}
In the third case the central edge is marked, and the central neighbor can only see one opposite site. Indeed both tetrahedra of the central edge have their other two vertices of that neighbor's color, excluding a second mark there. Conversely a site with just one opposite neighbor is marked to it and it has five. Call either end of this edge a fold. We will also use the consequence that two adjacent opposite neighbors of any site always lie in an opposite triangle of neighbors, immediate in the three types.

\proofstep{Propagation of a folded interface}

Only local goodness is needed for propagation. In particular an unmarked interior H is allowed.

By interchanging colors temporarily and using lattice symmetries put a five-neighbor site at $0$ with central edge $d=(1,1,0)$, directed from black to white. Put $w=(1,-1,0)$ and $s=x+y,\ t=x-y$. The site $w$ is black by the five-neighbor list and $w+d$ white by the one-neighbor list. The two whites $(1,0,\pm1)$ touch $w$ and are not adjacent to one another. Thus $w$ has type five. Its central neighbor must touch both whites. Their common neighbors are $0,d,w,w+d$ and $d$ is unavailable by its type one. This proves that the fold continues at $w$ with the same direction and colors. The other direction follows by symmetry. This gives a row at $z=0$ with black sites at $s=0$ and white sites at $s=2$.

Suppose a row at $z$ has black sites at $s=f_z$ and white sites at $s=f_z+2$, paired by translation by $d$. No actual mark along $d$ is required at this step. The sites at $z+1,s=f_z+1$ are monochromatic along the row. Indeed each consecutive pair there completes a tetrahedron with one of the mixed translation edges. If white, each sees two adjacent black sites in the old row. The opposite-triangle property forces the fourth vertex, one step $-d$ away, black. If black, the symmetric argument forces the fourth vertex one step $+d$ away white. Thus $f_{z+1}=f_z\pm1$. Repeat in both directions.

There is no escape from this front by an opposite-color edge. At a black front site the step $-d$ gives black, since opposite neighbors cannot be antipodal. At a white front site $+d$ gives white. These facts at adjacent rows account for the neighbors one row away that are behind the front. More explicitly from a black site at $s=f_z$ the possible $s$ at a neighboring row are $f_z-1,f_z+1$. If $f_{z+1}=f_z-1$ they are the black and white front values. If $f_{z+1}=f_z+1$ they are the black site behind the front and the black front value. The same argument applies downwards and with colors reversed. Neighbors in the row follow immediately from its two colors and the antipodal exclusion.

All the propagation is local. For a fold in $Q_R(o)$ place the origin at that fold, or its mate if interchanging the choice of endpoint. Set $K=4(R+2)$. Construct the initial row out to $|t|\le 2K$, and for $|z|\le K$ keep $|t|\le 2K-|z|$, losing one unit at each induction step for the two neighbors used. Since $|f_z|\le |z|$, the construction including the constant margins lies inside $Q_{100(R+1)}(o)$. This front includes the needed coordinate range for the whole box and its neighbors, since there $|t|\le4R+4$ and $|z|\le2R+2$ in the new frame. Every site in the same mixed-edge component in the box is therefore on this front. The translation along $d$, or its reverse after a color exchange, gives the asserted pairing.

For a component without a fold, every opposite triangle is the set of three outward steps of a triangular plane. The orientation is consistent across each mixed edge with both ends flat. For example if the black endpoint at $0$ has whites $(1,1,0),(1,0,1),(0,1,1)$, the white endpoint $(1,1,0)$ sees $0,(1,0,-1),(0,1,-1)$ black, by the black site's exact list. These are the three reverse steps. Propagate through the component and use any one of the three steps as the translation. The argument works also at isolated boundary vertices.

\proofstep{From geometry to charge}

Within each component, summing $+1$ per black site and $-1$ per white site cancels on the translation pairs that stay in the box. Every unpaired site is on the outer shell. This bounds the sum of absolute imbalances by the shell size. Every boundary site is incident to a mark by goodness, so the sites counted are exactly the vertices of nontrivial alternating pieces intersecting the box. Marks are mixed edges. A whole piece belongs to one component and contributes exactly its charge. Each maximal fragment cut off by the box contributes at most one in absolute value and has a shell site, with disjoint fragments using distinct sites. Removing all partial fragments costs at most the shell size again. The claimed bound follows.

One can use this simultaneously on a regular partition into boxes. For example, side $2R+1$ boxes centered at arbitrary integer points may have centers off the lattice. Move the origin of the propagation proof by one lattice step in ambient coordinates if necessary, keeping the actual partition boxes unchanged and using the same generous margins with $R+1$ in place of $R$. Each bad site spoils only $O(1)$ boxes, costing $O(R^3(U-S))$ in total charges. A uniformly shifted partition has expected total shell occupation $O((m+1)/R)$ among sites of nontrivial alternating pieces. This follows by testing the three coordinates of at most $2m$ sites. Each whole-piece estimate used \textbf{occupied} shell sites only. One can enumerate all shifts and retain a minimizing one. A length bound on pieces is unnecessary for counting fragments.

The theorem supplies a physical scalar balance with a boundary error and a loss term. It does not identify the names of the charges or establish that multiple comparisons are synchronized.

\section{Alignment of nearby interfaces}\label{detail:D.2}\label{route:fcc.2}
This is a finite-box theorem for unrestricted FCC folds. It uses Appendix~\ref{detail:D.1} with arbitrary singleton runs. It does not require stationarity, a prescribed slab pattern, or a matching covering the H sites.

Use the four coordinates
\[
q=\tfrac12(x+y+z,\ x-y-z,\ -x+y-z,\ -x-y+z).
\]
They identify the FCC lattice with the integer points of $\sum_i q_i=0$. Steps are exactly $e_i-e_j$ for distinct indices. Write $B_r$ for a maximum-coordinate ball in these four coordinates. Distances here and in the original Cartesian maximum norm differ by at most a factor two.

Call the black end of a mixed edge with local opposite counts one and five a bend site. We count only sites in good neighborhoods, so the central edge of such a pair is unique. Let $D$ be the number of bad sites from Appendix~\ref{detail:D.1}, at most $4(U-S)$. Fix integers $R\ge10$ and $T\ge100R$.

\textbf{Alignment theorem.} Except for
\[
O\big(Rh/T+T^3 D\big)                             \tag{D.2.1}\label{local:D.2.1}
\]
bend sites, the following holds in $B_R$ about the bend. All black-white interfaces there have the same pair of axes $\{i,j\}$ in the sense defined below. The constants in the estimate are absolute. One may take the implied constant arbitrarily generously, for instance $10^{50}$.

\proofstep{Charts of a single interface}

Write a front as a black sheet with its adjacent white sheet. In a chart with ordered axes $i,j$ the black points are
\[
q_i=a_n,\qquad q_j=n-a_n,\qquad n=q_i+q_j,\qquad
                     a_{n+1}-a_n\in\{0,1\}.                    \tag{D.2.2}\label{local:D.2.2}
\]
For each $n$ the two remaining coordinates are arbitrary subject to their sum. The adjacent white sheet is the translate by $e_i-e_j$. Interchanging $i,j$ lets us represent the other orientation. Changing between the two kinds of increments of $a$ corresponds exactly to a bend. At such a row the axis pair is uniquely recovered from the central mixed edge.

Here and below a chart is used only well inside its domain. It contains all mixed neighbors of every point of its two sheets in that interior. Consecutive black sites in a row share a mixed neighbor if the front on that row has a black site with at least three white neighbors. Even on a row of black sites with only one white neighbor, a path \textbf{through the adjacent row} connects consecutive sites. To see this uniformly, between any two consecutive rows the mixed edges are the central translation pairs and the diagonals from one row's black sites to the other row's white sites. The diagonals alone form a zigzag with two incident edges on the participating side of each row. This permits moving along either row and between the rows, using translation pairs as necessary.

For the coordinates $s=x+y,t=x-y,z$ of Appendix~\ref{detail:D.1}, take $i=0,j=3$. Then $n=z$, $s=q_0-q_3$ and $t=q_1-q_2$. The construction $s=f_z$ gives $a_n=(f_n+n)/2$. Signed coordinate changes in the original lattice permute the four coordinates or negate and permute them. This proves \eqref{local:D.2.2} for a bent front. A flat front has an equation $q_i=\text{constant}$ and can be expressed with any other axis as partner, using the appropriate order.

For clarity, if $B_{10^5 L}$ around a black boundary point is good, such a chart extends through $B_L$ at that point, including the graph around it, for $L\ge10$. Indeed, if its mixed component meets a bend in $B_{10L}$ by a mixed-edge path inside that ball, launch the propagation in Appendix~\ref{detail:D.1} there far enough to cover $B_{20L}$ at the point. Its explicit margin of 100 in Cartesian coordinates suffices within the stated good ball. Closure under mixed edges puts the original point on that chart. Otherwise propagate the flat orientation through adjacent triangular-plane sites in $B_{10L}$. Two black sites one in-plane step apart share a white neighbor. The six planar steps in the coordinates with $q_i$ fixed are the differences of the other three basis vectors. Any target site on that plane in $B_{2L}$ can be reached by changing one deficient and one excessive coordinate at a time, with all intermediate black sites inside $B_{2L}$ and the intervening whites only one step farther. This gives the whole required plane patch. These arguments also justify restricting and comparing overlapping charts. In particular two charts sharing a black point cannot diverge along a path of mixed edges inside their common domain.

\proofstep{Comparing the axes}

Center coordinates at the bend. Discard those for which $B_{10^9 T}$ is not good, at a cost $O(T^3D)$. The volume here is cubic, since any three of the coordinates determine the fourth.

Choose the bend's own chart, centered with $a_0=0$. Call the bend rich if on \textbf{each} of the two intervals $[-T,0]$ and $[0,T]$ each kind of increment occurs at least $4R$ times. Then the values of both $a_n$ and $n-a_n$ on $[-T,T]$ include every integer from $-4R$ to $4R$.

Take any other black boundary point in $B_R$ with a chart extending across $B_{100T}$ about the bend. If its axes are disjoint from the first pair, the two black charts meet. Use the other point's two fixed coordinates in its own pair and solve \eqref{local:D.2.2} with the sum negating their sum. If just one axis is shared, take its coordinate value at the other point and find an $n\in[-T,T]$ realizing it in the first chart by richness. Keep the other point's value on its nonshared axis, and determine the last coordinate by the zero-sum condition. This too gives an intersection. For a flat chart choose the free second axis so that the pairs differ.

The intersection lies in $B_{4T}$ and is connected to the initial bend in the first chart within $B_{20T}$. For example first change $n$ to zero by successive rows, changing either of the free coordinates by at most one per row, then move along the row to the bend. The zigzags above implement these operations with at most one row of extra margin. Thus the second chart must contain that bend with all its mixed neighbors. It cannot be flat, and its axis pair must be the bend's own pair, a contradiction. This proves alignment for rich bends. If the boundary point under consideration is white, its black neighbor is within one more step and the same argument applies, since $R+1<4R$.

\proofstep{Counting the other bends}

Fix the ordered axis pair and one of the two other coordinates $q_k$. From a nonrich bend charge one unit to the black point in each of the $2T+1$ rows of its test interval with $q_k$ held at its starting value. These points exist by the front chart. Each is within $B_T$ of the sender.

At a recipient all such senders of the same ordered pair are on one chart, since they are within $2T$ of each other and their charts share the recipient. The propagation and the row paths just described identify the charts throughout the needed intervals. The common $q_k$ is fixed, hence there is at most one sender per row. For any given recipient their row numbers lie in an interval of length $2T$, which we divide into two intervals of length at most $T$. In each, consider senders short of a specified kind of increment to their right. From the first such sender to the last there are fewer than $4R$ increments of that kind. A binary sequence with so few occurrences of one letter changes at most $8R$ times internally, and we allow two extra endpoints. Thus there are at most $8R+2$ such senders per interval. The other kind and the left direction have the same estimate. Including the bounded number of axis choices, each black site receives only $O(R)$ units. Dividing by $2T+1$ gives the first term of \eqref{local:D.2.1}.

This proof counts bends. To use \eqref{local:D.2.1} at a different kind of site one must first locate a bend nearby and account for how many such sites might use the same bend.

\section{Alternating paths between bends}\label{detail:D.3}\label{route:fcc.3}
Long alternating pieces have an H end belonging to an HHH run and a P end belonging to a PP run. The exact mixed-edge accounting is Appendix~\ref{detail:D.1}, and the axes align locally by Appendix~\ref{detail:D.2}. The result here concerns \textbf{all self-avoiding folds} of such inputs. It does not assume that the given fold follows a stack.

\proofstep{1. Words and conclusion}

Use isolated H and P letters between successive long runs, which alternate between HHH and PP. In detail, cutting at the HH and PP bonds gives nontrivial alternating pieces with one end at an outer H of HHH and the other at a P of PP. Each such piece has even length in $[L,M]$ including the two ends, where $10^4\le L\le M$. A middle H of HHH is a trivial piece. Word ends and exceptions can be set aside as follows. Mark all HP backbone edges as in Appendix~\ref{detail:D.1}. Put seeds at exceptional letters so that off the seeds

\begin{itemize}
\item a black site with no mark is the middle of HHH, a black site with one mark is an end of HHH, and a white site with one mark is an end of PP,
\item each marked site belongs to one of the complete pieces just described.
\end{itemize}
Unmarked white sites have no further requirement. For a cut piece failing the description, seed its marked letters. In particular seams using arbitrarily long P strings need seeds only on exceptional pieces and their incident runs. Let
\[
d=4(U-S)+\#\{\text{seeds}\}.
\]
We count bad sites together with seeds as exceptions. Use arbitrary parameters $R\ge10^8M$ and $T\ge100R$.

\textbf{Length theorem.} Apart from
\[
O\big(M^4 h/R+R^4 h/T+T^3 d\big)                 \tag{D.3.1}\label{local:D.3.1}
\]
middle H sites, the following description holds at a middle H and its two incident alternating pieces.

In suitable signed and translated coordinates $s=x+y,t=x-y,z$, its H component locally has two boundary rows at each $z$, with a third H row inserted at isolated values $z_i$ (the markers). Rows run along $t$. Locally the middle sites of HHH fill the inserted row. For a middle at $z_i$ with distinct incident piece lengths, those lengths are
\[
2(z_i-z_{i-1}),\qquad 2(z_{i+1}-z_i) .          \tag{D.3.2}\label{local:D.3.2}
\]
More precisely, one face carries the alternating pieces across the strip from $z_i+1$ through $z_{i+1}$ and the other carries them from $z_{i-1}$ through $z_i-1$. A piece in \eqref{local:D.3.2} uses exactly two boundary sites on each of those rows of its face. This two-sided assertion requires that the two pieces incident to the same HHH have \textbf{distinct lengths} in the word. Without that condition each length is one of the two displayed values, with repetitions allowed. The two lengths are unordered along the word. Reading direction and which face is used first may vary. The same geometric widths govern neighboring centers in the same row.

The constants in \eqref{local:D.3.1} are absolute and intentionally loose. In particular one can take $R$ and then $T$ sufficiently large polynomials in $M$ to get an arbitrarily small inverse-polynomial fraction of intrinsic exceptions. The proof will count errors without ever requiring the fold to be periodic along a row.

\proofstep{2. Getting two parallel faces}

In the coordinates $s,t,z$ a step at fixed $z$ changes one of $s,t$ by two. When $z$ changes by one, both $s,t$ change by one in absolute value. At a good site, having no mark is equivalent to having no opposite-color neighbor. An HHH middle therefore lies inside the black region, one step from at least one black boundary site. The two neighboring H endpoints each start a distinct alternating piece. No two H ends belong to the same such piece.

\textbf{A bend is near.} Suppose there is no bend within $10^5M$ of a given middle, using the four-coordinate maximum norm of Appendix~\ref{detail:D.2}, and that we are well away from exceptions. The neighboring black boundary site propagates a flat front. All boundary sites within $10M$ must have the same plane orientation up to sign. Indeed a flat front extends by steps in its plane, as in Appendix~\ref{detail:D.2}, and two nonparallel such black planes $q_i=a,q_j=b$ already have a common point within $30M$ of the middle. At that point their exact opposite triangles cannot both hold. The extension needed here stays in the bend-free ball by the planar path argument in Appendix~\ref{detail:D.2}.

Normalize the nearby plane to $q_i=1$, with whites at $q_i=2$ and the middle at $q_i=0$. The middle cannot be on either of the first two planes. Throughout the central patch, the sites of $q_i=0$ are black by the opposite triangle at $q_i=1$. They are all interior, since any boundary point there would propagate a flat boundary containing the middle. Thus there are at least $M^2$ middles on a square in that plane obtained by choosing two free coordinates in $[0,M-1]$. Even just one H end per middle starts $L$ distinct sites on one of the nearby mixed planes. All these sites lie in a box of radius $4M$, and all their planes are within two levels of $q_i=0$ since the pieces stay on their own flat front. There are at most $5(8M+1)^2$ sites there on those levels. This contradicts $L\ge10^4$.

Choose a nearby bend. Discard middles within $10^{10}T$ of an exception, which costs $O(T^3d)$. Discard also those whose chosen bend is not rich in the sense of Appendix~\ref{detail:D.2}. By the nonrich-bend count away from exceptions, times the number of nearby possible middles per bend, this costs $O(R^4h/T)$. The surviving neighborhood is aligned on the common axis pair. This argument also works if we discard middles near \textbf{any} nonrich bend. Each nearby front chart is available on the range used below by the ample exception margin.

\textbf{Local slab.} Choose the coordinates for this common pair as in Appendix~\ref{detail:D.2}, and put the middle at the origin. Among boundary sites a fixed $s,z$ row is monochromatic and extends in $t$. A black boundary site sees a white neighbor at either $s+2$ or $s-2$ on its own $z,t$ line. This follows from the translation edge of its chart. Every black site is at most one step from a black boundary site, which by its chart gives a black boundary site on the same $z,t$ line at $s$ distance at most two. In fact a neighboring row of the chart changes height by one, and its $t$ coordinate is free subject to parity.

Consequently a contiguous black run on an $s$ line has length at most four. Both colors have runs of length at least two there, since antipodal opposite neighbors are impossible in the three local types. Write the first and last black heights around the middle as $g_z,f_z$. These continue by steps of $\pm1$ on each face. They enclose the same contiguous black run on the next row. To see this, a run of length at least two and at most four can change length by at most one between these continued heights. A coincidence or one-site run is excluded by the two exterior whites. A split would require two black runs of length two and an intervening white run of length two, requiring at least six sites, whereas the continued interval has at most five. Along $t$ the same argument is immediate since the extreme heights are unchanged. This proves the local slab description, with exactly
\[
k_z=(f_z-g_z)/2-1\in\{0,1,2\}
\]
interior rows of HHH middles. We may work on $|z|,|t|\le R/100$ and the full slab there, since the heights start within a constant of zero and change by at most one. No other boundary can occur on an interior row by the translation edge property.

\proofstep{3. A capacity bound on a short interval of rows}

On the top interface the black and white rows have heights $f_z,f_z+2$. On the bottom they are $g_z,g_z-2$. On either interface any mixed edge between consecutive $z$ rows connects \textbf{one specified color} on the first to the other color on the second, according to the slope. Within a row the only mixed edge is the translation at fixed $t$. These statements follow by the step rule. An alternating piece stays on its own interface.

Take an interval of $m\le L/100$ consecutive rows near the center of the patch. There are $q=\sum k_z$ rows of middles over that interval. Also count $b$ rows on the two faces there with a white site having exactly one black neighbor. Each such site is the P end of an alternating piece. For any segment $0\le t<2J$ with $J=10M$ there are exactly $J$ sites per row. The $qJ$ middles give $2qJ$ distinct H ends, possibly one row outside the interval. The $bJ$ white sites are distinct P ends.

From each of the $(2q+b)J$ ends take the first $\ell=\lfloor L/2\rfloor$ sites along its piece. These prefixes are disjoint, including when two start at opposite ends of one piece. Count those that leave the interval enlarged by one row at each end. There are only four cuts, two per face. On each cut every prefix crossing uses a distinct site of a single specified color on the inside row. Their $t$ coordinates range over at most $J+M+2$ sites of the required parity. All remaining prefixes use $\ell$ sites each in the enlarged interval. Therefore
\[
(2q+b)J\le
         4(J+M+2)+\frac{4(m+2)(J+M+2)}{\ell}<5J.                 \tag{D.3.3}\label{local:D.3.3}
\]
The same argument applies on either side of the origin, with the test segment inside the available patch. In particular $q\le2$.

There cannot be two units of interior thickness within distance $\lfloor L/400\rfloor$ of one another in the central patch, even on the same row. Otherwise enlarge the interval containing the two units by one row at each end. It still satisfies the length condition, and both exterior rows have zero thickness by $q\le2$. Each consecutive positive island has an incoming slope $+1$ and outgoing slope $-1$ on the top and the reverse on the bottom. Thus it contains a top maximum and a bottom minimum. At each there is a white row with just one black neighbor per site, by the mixed-edge rule. This gives $2q+b\ge6$, contradicting \eqref{local:D.3.3}. The isolated unit rows are the markers.

\proofstep{4. Alternating paths cannot cross a bend}

At a bend the site with one opposite neighbor must be marked to that neighbor. Its mate, with five opposite neighbors, already uses this mark. A marked path cannot go through that row from one side to the other, since continuing to both sides would require a third mark. Also the five-neighbor site must use one more mark, since a two-letter piece is too short. Thus the one-neighbor site is the end of a piece going to exactly one side of the bend.

Between markers, where $k_z=0$, the two height functions have identical slopes. A simultaneous bend farther than one from a marker is impossible. One of the two black sites would have only one white neighbor, so would have to be an HHH end without a possible middle within one step.

At a marker $i$ the top has a local maximum, the bottom a local minimum. At row $i-1$ exactly one of the faces has a black one-neighbor row. Indeed the common slope before entering the marker region is either $+1$ or $-1$, whereas the two slopes into $i$ are $+1,-1$. The changed slope gives this black row. The same holds at $i+1$. The black one-neighbor rows on the two sides must lie on \textbf{different} faces. Otherwise the white end at row $i$ on that face must proceed to one or the other adjacent bend, and then end there after just four sites, contradicting the length condition. It follows that the common slope before and after each marker is the same. Reverse $z$ if needed to make it $+1$.

With this convention the top white ends at $i$ send their pieces to the left, and the top black ends at $i+1$ send theirs to the right. Any use of the one-step interval between the bends would again end in four sites. At the bottom the black ends at $i-1$ send left and the white ends at $i$ send right. In particular the two required H ends for each axial position are on the bottom at $i-1$ and the top at $i+1$, up to the finite counting issue treated next.

\proofstep{5. Counting the exceptions to the clock}

On a whole interior row of middles take any $J$ successive positions in $t$, spaced by two. Their two mandatory neighboring rows of H ends, just identified, have at least $2(J-1)$ sites whose only possible middle belongs to this segment. Indeed the $J-1$ intermediate values of $t$ each have just the two adjacent choices, by the step rule and isolation. All those ends need a middle. Thus at most two incidences of the $J$ middles can go to nonmandatory ends. This argument works on any segment with a margin of one.

Each marked site belongs to a piece with an H end within $M-1$ steps, and that end is next to a middle. Thus every row of a face in the patch is within $M$ rows of a marker. In particular the markers on each side of the central one exist, and successive markers are at distance at most $2M+1$.

Take successive markers $i<j$ near the center. On top, the strip from $i+1$ to $j$ inclusive has a black end on the left bend and a white end on the right bend at every admissible $t$. On the bottom the strip goes from $i$ to $j-1$ with the opposite colors at the two bends. Treat the top first. Work on an interval of $J=\lfloor R/1000\rfloor$ successive axial positions, i.e. $2J$ consecutive integer values of $t$, with its middle near zero.

Each of the $J$ white ends at the right starts a piece confined to this strip, since it cannot go through a bend and takes its first lateral step into the strip. It must end at a black end. The only mandatory black ends available are at the left bend. Any nonmandatory black end must be next to a middle on one of the two bounding markers. There are at most four such ends within reach by applying the previous segment count to the two middle rows, each on an interval enlarged by $M+2$ positions. All but four of the $J$ pieces therefore run between the two prescribed bends.

Every such spanning piece has length at least $2(j-i)$. From the left it begins on black, and crosses from row $z$ to $z+1$ from white to black, since the slope is $+1$ throughout the strip. The first crossing of each successive cut requires both sites in the intervening row, one of each color. The final row has a black arrival and a white end. The disjoint pieces together use at most $2(j-i)(J+M+2)$ sites. Thus the sum of lengths above the minimum over the spanning pieces is at most
\[
2(j-i)(M+6)=O(M^2).
\]
For $R\ge10^8M$ this bound alone need not be smaller than $J$. However the \textbf{average} length of the spanning pieces is at most $M$, and existence of one spanning piece already implies $2(j-i)\le M$. The number of spanning pieces with any extra step is $O(M^2)$, which is sufficient for \eqref{local:D.3.1}. Equality in the minimum requires exactly one site of each color per row. The count applies in the other direction at the bottom.

To account also for the H ends in the central segment, enlarge the preceding interval for the P ends by $M+2$ positions on each side. All but $O(M^2)$ of the H ends in the original interval are reached by minimum-length spanning pieces. For example the $J-O(M^2)$ minimum paths starting from the original P interval end within its $M+2$ enlargement, which contains only $O(M)$ additional H-end positions. Apart from at most two of the incidences of the middle segment, the corresponding HHH ends occur on the mandatory rows.

There is a genuine turn ambiguity. A middle could use two mandatory ends on the \textbf{same} row, one on either side of it in $t$. The endpoint count alone does not rule that out. Minimum-length spanning pieces then have identical lengths, since they see the same strip. Requiring distinct incident lengths in the input eliminates this alternative. Without distinctness both incident pieces still have lengths from the displayed pair, because the middle has access only to those two mandatory rows outside the counted exceptions.

Finally a failing, still-aligned middle sends one unit to each of the $J$ middle sites on its own centered segment. At a recipient with at least one sender the sender's chart works throughout a segment twice this size about the recipient. The preceding counts on that segment give $O(M^2)$ failed middles in this orientation. Indeed the heights are just the extremes of the observed black runs along $s$, so two charts with the same coordinates on this segment use the same markers and strip widths. A constant factor covers all signed coordinate choices. There are at most $h$ recipients. Dividing by $J$ gives $O(M^2h/R)$ errors, safely within \eqref{local:D.3.1}. All uses of the strip count are inside the available chart since $R\ge10^8 M$.

\section{An exact stack of alternating paths}\label{detail:D.4}\label{route:fcc.4}
Here is a defect-free infinite construction for Appendix~\ref{detail:D.3}. The notation $s=x+y,t=x-y,z$ has all three coordinates of the same parity. This is a realization of the local geometry. We give the end connections in Appendix~\ref{detail:D.7}.

Let $(a_i)_{i\in\mathbb Z}$ be strictly increasing integer marker positions with $w_i=a_{i+1}-a_i\ge3$, taking $a_0=0$. If the long-piece condition of Appendix~\ref{detail:D.3} is desired take $2w_i\in[L,M]$. Put
\[
f(z)=z-2(i+1)\quad(a_i<z\le a_{i+1}),\qquad
 g(z)=f(z)-2-2[z\text{ is a marker}] .
\]
For each integer $m$ take all black sites at $10m+g(z)\le s\le10m+f(z)$. There are two layers in the $s$ direction at an ordinary row and three at a marker. The outer P layers of successive slabs are adjacent at markers, with an unused middle white layer at ordinary rows.

For any even integer $e$, keep $t=z+e$. The following passage begins at the middle H of marker $i$ in slab $m$ and finishes just before the middle H of marker $i+2$ in slab $m+1$.

\begin{enumerate}
\item At $a_i$ use $s=10m+f(a_i)-2$.
\item In increasing order on $a_i<z\le a_{i+1}$ use $s=10m+f(z)$ and $s=10m+f(z)+2$, reading HP in each row.
\item In increasing order on $a_{i+1}\le z<a_{i+2}$ use $s=10(m+1)+g(z)-2$ and $s=10(m+1)+g(z)$, reading PH in each row.
\end{enumerate}
Continue at $(m+1,i+2,e)$, with the inverse rule in the other direction. The initial step of part 2 changes $s,t,z$ by $(1,1,1)$. In either run of ordinary pairs, a within-row step changes $s$ by two and the next-row step has increments $(-1,1,1)$. At the intervening PP the two sites differ by two in $s$. The step to the next middle has increments $(1,1,1)$. These are all allowed. Thus the H at the end of part 3 belongs to a triple with the next middle and the H following it. The lengths between the triple and PP are $2w_i$ and $2w_{i+1}$.

In the union over all triples $(m,i,e)$ a middle is used just once, and the top and bottom intervals each partition their respective rows with each admissible $t$ taken once. The passages form disjoint bi-infinite self-avoiding strands. All H are covered and every white site touching an H is used. The third white layer in the ordinary gap, where present, touches no H, by the adjacent-row heights or the two-step rule. At a bend the one-neighbor vertex is marked to the central opposite and the five-neighbor vertex has this mark and a second one in an opposite triangle. At the flat sites the two marks point into the opposite triangle. The interiors see no opposite vertices. These are precisely zero-loss cases in Appendix~\ref{detail:D.1}.

\diagram{stripe}{A straight passage between two HHH middles in the sheared coordinates $(z,s-z)$. Filled sites are H. The boxed PP bond joins the slabs. Equal widths of six illustrate the local geometry at reduced scale.}

\proofstep{A reversible PP operation}

Consider the PP between $m$ and $m+1$ at $z=a_i$. Each through bond normally joins equal $t$ values. Select two neighboring such bonds with $t$ differing by two. Replace the two through bonds by one bond on each side, joining the two sites of that side in $t$. The degrees and HP marks are unchanged. Each replacement is an allowed lattice step, and the two passages now reverse their travel direction. Any collection on disjoint pairs of positions is possible at the level of bonds. The finite realization in Appendix~\ref{detail:D.6} traces the resulting path components to exclude unwanted cycles.

In this fixed placement the inverse is precise. A traversing PP has its other end at the same $t$. At a turn the sites on the other side with those same two $t$ values cannot traverse. In a finite interval bounded by through bonds, the remaining turn positions on the two sides coincide. Each side pairs consecutive positions within each maximal run in the unique perfect matching of that finite path. On an infinite all-turn row the two matchings could differ by a shift. This statement uses aligned layers of the displayed construction. Extending it to an arbitrary fold requires proving the location of the opposite PP endpoints.

\section{Synchronizing adjacent slabs}\label{detail:D.5}\label{route:fcc.5}
This lemma controls a failure mode of Appendix~\ref{detail:D.3}. Without it an intended reversal could be a passage into a differently labeled neighboring slab. The proof allows skew between adjacent slabs and does not assume that the ordering of the letters along the word agrees with geometric order.

\proofstep{Program convention}

Choose a cycle of $q\ge16$ labels, $q$ even. Label $j$ means an alternating piece of length $2w_j$, where all the $w_j$ are distinct integers in $[b,1.1b]$ with $b\ge5000$. Indices in the label alphabet are modulo $q$. Physical indices down a slab are ordinary ordered integers and need not agree a priori with label indices.

An HHH has \textbf{type} $i$ if its two incident pieces have labels $i-1,i$ in either order. Its plus arm has label $i$, its minus arm label $i-1$. An occurrence consists of this HHH and its two legs out to the adjacent PP runs. A program joins occurrences at their PP ends according to these rules.

\begin{itemize}
\item A normal join pairs arm $\sigma\in\{+1,-1\}$ of type $i$ to arm $-\sigma$ of type $i+2\sigma$.
\item A reversal joins two copies of the same arm of the same type. Permit reversals only on designated arms. All odd types are free of designations. At most one arm per even type is designated. If $(i,-\sigma)$ is designated then \textbf{neither} arm of $i+2\sigma$ is designated.
\end{itemize}
For example designate the facing arms of a collection of disjoint pairs $i,i+2$ of even types and leave at least one undesignated even type between pairs. Reversals are instructions in a binary word. They are determined by the two types and arms appearing consecutively on the chain. The claim below identifies their physical location.

\proofstep{Local statement}

Work in a clean patch of the length theorem. Every HHH there uses both mandatory rows, and both pieces are minimum-length traversals of the corresponding strips. All marked sites there belong to the programmed pieces. The participating slabs are aligned as in Appendix~\ref{detail:D.2}. Keep a margin of $100M$ in all coordinates for neighboring markers, the other ends of strips and the local arguments below. Exceptional neighborhoods can be discarded in polynomial volume as explained in part 5 of this section.

Then the following hold in the interior.

\begin{enumerate}
\item Along any slab the successive marker types form consecutive labels, all in one direction. The same arm ordering holds for all HHH on any one marker row.
\item Every normal PP joins adjacent slabs. Every reversal PP pairs two axial neighbors on the \textbf{same} marker row. The reversal has an opposite-side reversal within bounded distance. A one-to-one correspondence with bounded distance holds locally except for the choice of an alternating pairing on a row of turns extending out of the patch.
\item At a normal join the two adjacent slabs have the same clock orientation. Their corresponding PP rows can be offset by one in $z$. The left-to-right correspondence of the marker rows is maintained also at the turn positions.
\end{enumerate}
\proofstep{1. The physical order of two adjacent slabs}

Use the $z$ direction in which the long slopes of the lower slab are positive. Index its markers by $r$, at positions $a_r$. Call the interval from $a_r$ to $a_{r+1}$ interval $r$. The HHH at marker $r$ has its bottom arm in interval $r-1$ and top arm in interval $r$. The PP on the top is at marker $r+1$, the bottom PP at marker $r-1$. All PP endpoints are now at the white one-neighbor rows, because the pieces span their strips exactly. In particular a PP starting on the top at $z=a$ has its first site at $s=f(a)+2$.

Its other site is either on that same row, displaced by two in $t$, or on a bottom PP row of the next higher slab. Indeed other markers are far apart, the other face of this slab is too far away, and any intervening black slab would require at least two black positions and separating white layers. More explicitly, at $a$ the nearest possible next black height above $f(a)$ is $f(a)+6$, by the two white positions required between black runs. At $a\pm1$ the corresponding bound is $f(a)+5$ since $f(a\pm1)=f(a)-1$. To reach the next bottom PP by a step, the bottom height $g'(a')$ must therefore satisfy precisely
\[
\begin{array}{c|c|c}
 a'-a&g'(a')-f(a)&t'-t\\\hline
 0&6&0\\
 \pm1&5&\pm1 .
 \end{array}                                                     \tag{D.5.1}\label{local:D.5.1}
\]
There is at most one possible marker $a'$. We call a PP joining slabs a crossing.

Whenever two slabs are this close their long slopes agree. If the upper had negative long slope, moving ten rows in increasing $z$ would reduce $g'-f$ by at least 16, since each face has at most one exceptional step in that range. The starting gap at $a$ is at most six. This contradicts the separation. The faces continue throughout the argument by the common charts. The adjacent slabs remain consecutive over the interval. A new black run cannot start between them, since any black run there has continued upper and lower faces extending back to the contact. Nor can those two faces cross a pre-existing face, since their boundary sites have an exact opposite-neighbor list with just one outward direction along $s$.

Two consecutive crossing rows from a slab go to consecutive rows in the next slab, in order. Their spacings are in $[b,1.1b]$ on both sides, and each correspondence changes $z$ by at most one. In particular it is impossible to skip a row. The same conclusion holds with the upper slab as the starting one. This assertion concerns \textbf{consecutive physical markers both having crossings}.

\proofstep{2. Ruling out a change of clock direction}

Let $x_{r-1},x_r$ be the labels of the two intervals incident to marker $r$. All axial positions see the same pair because the labels have distinct widths. Define its orientation $\epsilon_r$ by
\[
x_r=x_{r-1}+\epsilon_r,\qquad \epsilon_r=\pm1.
\]
If its type is $i$, the top arm has sign $\epsilon_r$. For consecutive markers the possibilities are
\[
\begin{array}{c|c}
 \text{next orientation}&\text{next type}\\\hline
 \epsilon_r&i+\epsilon_r\\
 -\epsilon_r&i .
 \end{array}                                                     \tag{D.5.2}\label{local:D.5.2}
\]
Both statements follow directly from the shared interval label. A normal join uses different labels, so it cannot be a same-row PP. If the top of a type $i$ marker with orientation $\sigma$ has a normal join, it therefore reaches the bottom arm of type $i+2\sigma$ in the next slab. Since that bottom arm has sign $-\sigma$, the reached marker also has orientation $\sigma$. This marker is one marker \textbf{after} the upper PP landing point.

Two consecutive lower markers with opposite orientations cannot both have normal joins at their tops. By \eqref{local:D.5.2} their types would be equal, say $i$. Their upper destinations would have types $i+2$ and $i-2$. But those upper destinations are consecutive by part 1 of this section, contradicting \eqref{local:D.5.2}.

Suppose now that two consecutive lower markers change orientation. Their common type $i$ cannot be wholly undesignated by the previous paragraph. Precisely one of their top arms is undesignated, say of sign $\sigma$. It has a normal crossing. Its destination $i+2\sigma$ is wholly undesignated by the program convention, since the other lower arm $-\sigma$ is designated.

Look at the next upper marker on the side corresponding to the other lower marker, i.e. to the right if the normal source was first, and to the left otherwise. This upper neighbor cannot have the same type as the destination. Otherwise it and the destination would be consecutive markers of the same wholly undesignated type and opposite orientations, already ruled out by applying the preceding two-normal argument to their \textbf{tops}. Hence it differs by one in type, and its type is odd. Its bottom arm therefore also has a normal crossing.

This forces a normal join on the other lower top, a contradiction. Indeed the two bottom PP rows just used in the upper slab are consecutive, so their lower destinations are consecutive in the same order. One is the original crossing row. The other belongs to the other lower marker's top. This argument needs no assumption that a designated arm actually turns, and allows an entire row of would-be reversals as a possibility until the contradiction is obtained.

Thus \eqref{local:D.5.2} always takes its first alternative in the clean interior. Orientations are constant down each slab. In particular every other marker has odd type and must cross normally at both its ends.

\proofstep{3. Identifying reversals}

A crossing from a lower slab to the next higher one has a neighboring compulsory crossing between those same slabs, since odd types occur every other marker. That normal crossing fixes their orientations to be equal. A repeated arm of the same type would require opposite orientations to cross, since the same sign would have to appear on a top and a bottom. Thus a reversal is necessarily a same-row PP. The converse already follows from the different lengths at a normal join.

The neighboring normal crossing also pins the label phase. Its two HHH types differ by $2\sigma$ along the crossing, and each slab advances by $\sigma$ per marker. Taking the PP row as reference, the two marker rows at that PP have \textbf{equal types}. Indeed the lower source is one marker behind the PP, and the upper destination one ahead. Hence the interval widths on both sides of that marker agree across layers, by the labels. Propagating to consecutive markers keeps the $z$ displacement in \eqref{local:D.5.1} fixed, including at all-turn rows. The height gap in \eqref{local:D.5.1} also persists, because the two slopes change by the same total over corresponding marker intervals. Thus every lower top PP row has a uniquely corresponding upper bottom PP row in the interior, and vice versa.

\proofstep{4. Reversals on opposite sides}

With displacement zero in \eqref{local:D.5.1}, the crossing sites have the same $t$ on the two rows. The remaining positions on each side pair nearest neighbors within that row. Between two crossing positions they have exactly the same pairing on both sides. A run extending out of the patch may have pairings shifted by one. Each turn then still has a nearby opposite turn and the turns can be matched locally in order, ignoring at most one at either cut endpoint.

For nonzero displacement the $t$ parities on the two sides differ. If a lower turn joins $t$ and $t+2$, the upper site at $t+1$ has lost \textbf{both} possible crossing neighbors. It must turn and its turn uses $t+1$ and $t-1$ or $t+3$. The midpoint of that upper turn is an endpoint of the lower turn. Applying the same rule from the upper side therefore gives back the same lower turn. This is a local bijection. In particular the shift does not allow long-range transport of an unmatched turn as in the strip construction.

\proofstep{5. Clean patches and scope}

Use $R$ larger than $10^{10}M$ in Appendix~\ref{detail:D.3}. Discard a neighborhood of radius $1000M$ of each exceptional middle in that theorem and each original exception. This costs at most $O(M^3)$ sites per discard. Every alternating piece, HHH or PP under consideration is within $M+2$ of a middle. All the nearby slabs in use are aligned by the rich bend of any such middle. If different charts are used at different middles, their axis pairs coincide within the patch by uniqueness at a bend. Along one slab the black runs and marker heights are determined by the colors, independently of which chart supplied the length statement. The argument above uses at most a bounded number of adjacent strips and layers. For example fewer than twenty widths and twenty alternating pieces of length at most $M$ suffice, within the stated margins.

This proves the comparison of individual turns. Appendix~\ref{detail:D.6} controls the other strand compared at successive gates. The realization and gap analysis are given in Appendix~\ref{detail:D.7} and Section~\ref{sec:fcc}.

\section{Seven lanes for the three comparisons}\label{detail:D.6}\label{route:fcc.6}
Use a simple tripartite graph with $g$ edges of each of types $AB,BC,AC$. Use a stream of $P$ packets of $w$ bits for each vertex. Names and packet numbers will be handled by Section~\ref{sec:code}. The construction here is a binary word scheme. The names of strands, times and moves are instructions to its writer.

\proofstep{1. Program}

Use the alphabet and arm conventions of Appendix~\ref{detail:D.5}. One packet has $6w$ tests, each of six units, each unit of three consecutive even types. Thus $q=216w$ is the number of labels with odd types included. Take $b=5000+10q$, $w_i=b+i$ for $0\le i<q$, and $M=2(b+q)$. Designate the plus arm of types $6j-2$ and the minus arm of types $6j$. These are exactly the boundaries between units. Type $6j+2$ is left with neither arm designated, as required.

A visit to type $i$ in the forward direction reads
\[
(PH)^{w_{i-1}}\,H\,(HP)^{w_i}.
\]
For a backward visit reverse this string. In both cases the lone displayed H is the middle of HHH. Concatenate visits without inserting letters. Thus a join makes a PP at the successive ends. Take each chronological unit to consist of types $6j,6j+2,6j+4$ with $j$ starting at zero and with all types reduced modulo $q$. An excursion over an interval of whole units visits the entire interval forward, backward, forward, reading all three types of each unit in the order of travel. All other units are visited once forward. Excursions may abut. Intervals $[u,v)$ refer to units $u,\ldots,v-1$. The turn at $v$ joins passes 1 and 2, the turn at $u$ joins passes 2 and 3. There is one through join from a preceding interval to the next one, even at a cut used for turns. The program determines which joins are reversals by the arms, even in the absence of any particular geometry.

For each edge make one strand running through all the packets, in order. Call $AB,BC$ outer strands and $AC$ centers. For each bit use six tests in order $A_0,A_1,B_0,B_1,C_0,C_1$. Activate the following tests, writing $a,b',c$ for the local bits at the incident vertices of classes $A,B,C$, respectively. The symbols are read afresh on each strand.

\begin{itemize}
\item $AB$ donates at $A_a,B_{b'}$.
\item $BC$ donates at $B_{1-b'},C_c$.
\item $AC$ borrows at $A_a,B_0,B_1,C_c$.
\end{itemize}
The excursions of each test are as follows, with local unit numbers 0 through 5.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ll}\toprule
strand in this test & excursion intervals\\
\midrule
donor & $[0,1),[3,4),[4,5),[5,6)$\\
other outer & $[0,4),[4,6)$\\
borrower & $[1,2),[2,3)$\\
other center & none\\
\bottomrule\end{tabular}\end{center}
Include $7g$ idle strands that simply traverse the odd types in increasing order, starting at 1, for the same $P$ cycles. All caps and connections between distinct strands are treated separately. No bit of the word requires a choice of triangle.

\proofstep{2. An exact construction in seven lanes}

The lanes are in a line in the $t$ direction of Appendix~\ref{detail:D.4}. For a triple traverse using lanes in order $1,2,3$ write $+$ if the first forward pass is on the left, the second (backward) in the middle and the third on the right. Write $-$ for the opposite convention. The opening PP turn is on passes 2 and 3, the closing turn on 1 and 2. A single pass is denoted by 0.

For a triangle use the order $AB,AC,BC$. In each test one outer strand donates exactly if the center borrows, in which case the donor is unique. Here is the complete assignment for the six successive units. A sign in a long excursion stays on the same three lanes throughout that excursion. Three entries in a column use seven lanes in all.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lllllll}\toprule
donor & 0 & 1 & 2 & 3 & 4 & 5\\
\midrule
none & $-0+$ & $-0+$ & $-0+$ & $-0+$ & $+0-$ & $+0-$\\
left & $-0+$ & $0-+$ & $0++$ & $+0+$ & $-0-$ & $+0-$\\
right & $-0+$ & $-+0$ & $--0$ & $-0-$ & $+0+$ & $+0-$\\
\bottomrule\end{tabular}\end{center}
For example, the left donor uses lanes 1 through 3. At cut 1 its closing pair is 2,3 and the throughs in 1 and 4 belong to the donor and center. The opening center pair is 2,3. At cut 2 its closing pair is 3,4, which opens its second excursion. At cut 3 the pair is again 2,3 and reopens the donor. A triple ending and restarting in place changes its sign, so its closing and opening pairs agree. This verifies the rest of the table, including cut 6 to cut 0 of any next test. The right case follows by reflection. By Appendix~\ref{detail:D.4} the paired bonds at each such cut are actual PP steps, with the other through bonds unchanged. Tracking the first, second and third passes traces the prescribed intervals in word order, without a closed component.

\diagram{turns}{The six units of a test with the left donor. Arrows record order along each strand. The first turn makes positions 2 and 3 available to the center. Its two short excursions return these positions with the required orientation.}

\proofstep{3. A clean channel in an arbitrary fold}

Suppose the length theorem and Appendix~\ref{detail:D.5} hold in a sufficiently large neighborhood of an even-type packet, free of exceptional letters. Here and below it suffices to use a radius $F=10^8 q M$ in the Cartesian maximum norm about its first middle. One can choose $R\ge 10^{12} F$ in Appendix~\ref{detail:D.3}. Equation~\eqref{eq:decodeFCC} accounts for the removed neighborhoods.

Choose coordinates so that increasing physical height of the slabs and increasing marker index advance the labels. Indeed in Appendix~\ref{detail:D.5} a common negative orientation is turned into positive by reversing both $s$ and $z$, interchanging the faces. At a type $i$ marker the physical row of its plus PP is at the next marker, facing a minus PP of type $i+2$ in the next slab. This pairing of rows continues even if the two sites in question are turning. The phases advance by two along these successive rows of middles. The inverse pairing goes back one slab. Thus there is a sequence of rows, one for each successive even type, in both directions over the required packet. Refer to this sequence as a channel. Odd strands do not use it.

The axial sites on each such row have a linear order given by $t$. From a middle to either PP end the correspondence preserves order and uses all sites locally. In fact each full strip uses two sites in each row, one of each color, with fixed $t$ within that row. On changing $z$ by one the increment in $t$ is $\pm1$, including the step from the middle. Two consecutive axial positions differ by two, so injectivity rules out any inversion. Each such row map is also onto in the interior, since every site is on its prescribed minimum strip traversal and each middle uses exactly one arm of each kind. For the rows of HHH middles, this uses the distinct incident widths. Across a PP cut the unturned bonds likewise preserve order, by \eqref{local:D.5.1} of Appendix~\ref{detail:D.5}. The two positions of a turn are consecutive.

Take a section through a unit, for example the middle row of its second type. No turn is possible within the unit. In order on each side of a unit cut, delete all positions paired by turns on that side. The remaining two lists correspond in order by the through bonds. Moreover \textbf{the number of deleted pairs in any gap between consecutive throughs is the same on both sides}. At the physical PP rows the bounding values of $t$ each change by at most one, so the two numbers of intervening sites differ by at most one. Both are even. The order bijections along the arms transfer this statement to the sections. This proof includes skew PP rows.

The use of a list is local. A section at a given phase can contain occurrences with different absolute packet numbers. They all see the same test and unit numbers modulo the cycle. Indeed the types on the physical row agree, and the plus and minus arms of each occurrence are distinguished by length. A forward program step at a normal join follows the indicated channel, a backward step retraces its row sequence, and a turn reverses on the same side. In particular all three passes over an excursion occupy those same chronological rows. There is no choice of a new lift of time at a turn. Where a single long chain reappears in this description its different packet occurrences are kept distinct.

\proofstep{4. Order of the three passes}

At a section an excursion of length one occupies \textbf{three consecutive positions}. At its beginning the second and third are adjacent, at its end the first and second are adjacent. No turns intervene. The two neighbors of the second are therefore exactly the first and third. Collapse these three positions to one symbol for the strand. The order after collapse is the same whether retaining its first pass or its third.

Consider first the sections of units 0 through 3 of one test. The only longer excursions are those of the nondonating outer strands, which persist throughout these four sections. Collapse all one-unit excursions at each section. The resulting ordered list persists through all three internal cuts. Each collapsed triple leaves exactly one through, as does a single in that role. Each long triple retains all three throughs separately. Thus for a long triple the second and third are consecutive in this reduced list at the beginning, and the first and second at the end. They are consecutive as a triple in the reduced list everywhere. Expanding the short triples cannot separate them because the expansion replaces a symbol elsewhere by three consecutive symbols. This proves actual contiguity. On units 4 and 5 the same argument applies with the long interval $[4,6)$.

Consequently at every section each participating packet strand occupies one block of length one or three. \textbf{The order of these blocks persists.} At an interval boundary at which all triples are closing or opening, each block has a single through. The throughs preserve order. At an internal cut a continuing triple retains all its positions. This proves the same assertion throughout, including across test boundaries. It did not require any prior assumption about the distribution of the different kinds of strands among lanes.

\textbf{Locality of the order argument.} We explain why the comparisons need no complete finite cross section with a prescribed boundary. Fix a center packet and follow its visits, starting from its reference middle. The reference of an occurrence always means an actual position in the word. A whole packet has at most $3q/2$ visits, each of length at most $2M+1$. A section used by this packet therefore has a point within $5qM$ of the reference. A neighboring block at a given section is found within six axial positions once contiguity holds.

To verify contiguity at a particular site, first inspect its excursion if present. All the other passes are near it even before proving contiguity, since the full excursion uses at most $36(2M+1)$ letters. In the proof with the reduced list, transport two consecutive positions across at most three cuts, using the forward correspondence for passes 2 and 3 and the reverse correspondence for passes 1 and 2. At a given cut, to verify that adjacency is preserved, inspect the intervening throughs in the two section orders. A section-to-cut map and its inverse use at most a unit traversal each. The sites at the two ends move by at most $20(M+1)$ in $t$ on the way to a cut. Each intermediate site can be inspected by following its own excursion and its adjacent throughs, within a further $500M$ in all coordinates. The order proof uses the bijection of the remaining positions after the adjacent short pairs are deleted. No dependence on remote deletions arises, since a through between two image positions would have a through preimage between the corresponding positions. Transport in the opposite direction has the identical bound. A margin of $10^4 M$ per unit more than covers these operations.

In particular one may first use these bounded checks to establish block contiguity throughout a neighborhood of the center packet and then transport the adjacent blocks through the packet. Every adjacent block continues by at least one through per cut. There are fewer than $q$ units in a packet. Including the margins of Appendix~\ref{detail:D.5}, adjacent tests and all checked excursions stays within $F$ of the reference. No inference follows an unbounded run of caps. In this interior the curves inspected belong to programmed pieces, since every such piece has a middle within $M+1$ steps and the exceptional end runs have been excluded.

\proofstep{5. Recovering three comparisons}

At cut 1 the \textbf{only} closing pairs come from donors, and the \textbf{only} opening pairs from borrowers. In a gap between throughs a closing pair belongs to one of the two bounding blocks, by contiguity. That block has a through and is a donor. Likewise an opening pair requires a bounding borrower. Since the two roles are disjoint, the equality of gap counts implies exactly one pair on each side of any nonempty gap and the donor and borrower are neighbors. Neither a donor nor a borrower can be used twice at that cut. Each pair has bounding throughs nearby, since every block has length at most three and contains at least one through. This is why the potential shift along an unbounded all-turn row in Appendix~\ref{detail:D.5} is harmless.

Take a center packet. At each bit it borrows at one $A$ test and one $C$ test. It must therefore have an $AB$ and a $BC$ neighbor. By persistent order these are its same two neighbors for the entire packet. Every center has this property in the clean interior. A donor could a priori have centers on \textbf{both} sides. The following count addresses that issue.

In one bit the center requires four donations. The two neighboring packets have just four donations between them. All four must go to this center. Hence the $A$ and $C$ bits agree with the center's, and the two $B$ tests require complementary donations, giving equal $B$ bits. Moreover two such center packets cannot share either neighboring outer packet, since each would require all its donations. The assignment is injective on all three kinds of packet occurrences. The identifications use actual throughs and turns of the fold, so inspecting overlapping patches in different coordinate frames cannot change the partner at a cut. One may read off the paired donor at a borrowing turn from the two throughs bounding that turn.

We have proved a packet comparison with three coincident $w$-bit values at the correct phases. To make the vertices and absolute packet numbers coincide, the distance between the reference middles of compared packets is at most $2F$ by the same margins. The local code and the score analysis are used only after this geometric argument.

\proofstep{Why two short excursions are used}

Take $AB$ with bits $(1,0)$, $BC$ with $(0,1)$ and $AC$ with $(1,1)$. The same six slots as in the cubic decoder of Section~\ref{detail:C.6} now describe physical donations. Here $AB$ is on the left.
\[
\begin{array}{c|cccccc}
\text{test}& A_0&A_1&B_0&B_1&C_0&C_1\\\hline
\text{donor}& -&AB&AB&BC&-&BC
\end{array}
\]
The two successive left donations illustrate the role of the last two units of each test. After the borrower's second excursion the donor receives the pair back. The remaining turns reset both outer orientations for the next test. Changing just the $B$ bit of $BC$ to 1 would leave $B_1$ without a donor, even though the total number of donations is unchanged.

There is also a geometric obstruction to a shorter replacement. In an isolated ordered block let the left strand occupy positions 1 through 3 and a single receiver occupy position 4. Suppose the left strand donates a pair to the receiver and gets it back immediately after \textbf{one} unit excursion by that receiver. At the first cut the closing and opening pairs have to be 2,3, between the throughs in 1 and 4. During the excursion the returning pass lies between the two forward passes, so its closing pair is 3,4. But the left strand is now the through in position 1. For it to take back two positions while the receiver remains on its right, the pair must again be 2,3. A single excursion cannot do this. With the two excursions the middle turn is 3,4 and the final turn returns to 2,3 as required. This argument only rules out that specific one-excursion substitution.

\section{Finite realization and end connections}\label{detail:D.7}\label{route:fcc.7}
Use Appendix~\ref{detail:D.6}, with $N=qP$ labels counted with repetition across all $P$ packets. There are $10g$ strands counting the $7g$ idle ones. Fix their order before any packing is known. The first and last letters of each are P. From the final P of one to the initial P of the next require
\[
L=10^5(g+NM+100)
\]
steps, inserting $L-1$ additional P letters. Leave the extreme ends free. This is the complete binary input. Each strand has at most $3N/2$ visits, each of length at most $2M+1$. Thus $h=O(gNM)$, where $h$ counts H letters, and the total length including spacers is polynomial in $g,N,M$. Mark the first and last visits per strand as exceptional, with $O(gM)$ seeds in all. Off these letters a P of a long spacer has no mark, consistent with the hypotheses of Appendix~\ref{detail:D.3}. Additional complete visits may be marked at each end at the same cost.

\textbf{Realization bound.} If $g-j$ edge-disjoint triangles can be packed, the word admits a fold of score $S$ satisfying
\[
4(U-S)\le C \big((j+\sqrt g) NM + g M\big) .           \tag{D.7.1}\label{local:D.7.1}
\]
Here $U$ is the word-dependent upper bound in Appendix~\ref{detail:D.1} and $C$ is absolute. The construction is deterministic given a packing.

\proofstep{Finite part of the stack}

Let $D=\lceil\sqrt g\rceil$. Take the rectangular grid of pairs $(u,v)$ with $0\le u<D$, $0\le v<7D$. Each run of seven consecutive $v$ at fixed $u$, starting at a multiple of seven, is one tile. Use $g$ of the $D^2$ tiles. In the template of Appendix~\ref{detail:D.4} with all widths repeated cyclically and $a_0=0$, at marker index $i$ use
\[
m=u+\lfloor i/2\rfloor,\qquad t=z+2v .
\]
This is the slab and lane of the HHH middle. A straight passage reaches $(m+1,i+2)$ as required. A visit includes the incoming half from the bottom PP through the middle and the outgoing half through the top PP. By Appendix~\ref{detail:D.4} the union over all $(u,v)$, even and odd marker indices in the infinite extension, is disjoint and covers exactly the needed sites.

For the finite word take $i=0,\ldots,N-1$. Put seven forward idle strands at the odd indices in each used tile. At the even indices use one matched triangle in each of $g-j$ tiles, with the turns of Appendix~\ref{detail:D.6}. The lane index of the first, return and third passes within a triple is given by its sign. At a test boundary the exiting third pass connects to the entering first pass on the same lane. The same holds for the singleton throughs inside tests. At the first and last cuts take just the needed same-row turns and leave the single ends of the three strands free. Every even section of a filled tile uses each of the seven lanes once. No turn affects which sites are H or which edges are HP marks. In each of the other $j$ tiles leave the even visits empty. The $3j$ remaining graph strands will be folded separately.

\proofstep{Exiting the two ends}

Use integer coordinates
\[
X=z,\qquad Y=(s-z)/2,\qquad Z=(t-z)/2 .
\]
The unit directions are $(1,0,1),(1,1,0),(1,-1,0)$ in Cartesian coordinates. These are FCC steps and the difference of the first two is also a step.

At a free start or finish in the stack, continue outward along the corresponding unused part of the infinite straight lane, now reading only P. These continuations follow unused visits with $i<0$ or $i\ge N$ respectively. There is only one exposed end per through lane at a given end. The unused straight visits are disjoint from all the finite visits regardless of their switches. Stop on the incoming side at $X=a_{-2}-1$ and on the outgoing side at $X=a_N+1$, including both sites of the corresponding ordinary row in the continuation. These planes lie strictly beyond all initial finite visits since the earliest incoming PP is at $a_{-1}$ and the latest outgoing PP at $a_N$. In the straight template $X$ is nondecreasing along the lane. The tips on either plane therefore have distinct $(Y,Z)$ and can continue by straight $X$ rays. The planes were chosen at ordinary rows so the two sites per traversal are exactly those in Appendix~\ref{detail:D.4}, with no PP switch there.

Put $B=g+NM+100$. Throughout the stack and these short continuations $|X|,|Y|,|Z|<10B$. For example $|m|\le D+N+3$, $|f(z)-z|\le 2(N+4)$ and $Z=v$. Fold each unmatched strand straight in increasing $X$ from 0 on its own new line with $Y=20B+\ell$, $1\le\ell\le 3j$, $Z=0$. They have length below $5NM$. Extend their ends with P rays as well. Continue all rays to planes $X=\pm 30B$, omitting continuations at the two global free ends. These operations use fewer than $100B$ extra steps per tip, since a straight template traversal uses at most two sites per ordinary row and at most a constant number at a marker, and the first continuations travel at most four widths. The main and auxiliary lines are disjoint.

\proofstep{Routing exactly the specified lengths}

Rank the continuing tips separately on the two planes in decreasing $Y$, breaking ties arbitrarily, starting with rank 1. For each join go outward at each end by the rank in $X$ and then up in $Y$ to $40B$. At that level move in $Z$ to a new value $40B+\ell$ private to this join, with $1\le\ell<10g$. Go up again by an equal positive integer $d$ on both ends and connect the resulting tips by a straight segment parallel to $X$.

At a rank plane the first rise cannot meet another outward ray of the same $Z$ continuing that far. Such a ray would have smaller $Y$. Other rises and the $Z$ segments are at distinct rank planes. The second rises are at private $Z$ and the long crossing segments are above $40B$ at their respective private $Z$. This proves disjointness also when the physical order of the strands has nothing to do with their prescribed order along the word.

With $d=1$ fewer than $1000B$ total steps suffice for each join, including the extensions. Increasing $d$ adds two steps at a time. For the opposite parity use one more step than prescribed before shortening by one. At the outgoing corner of the right end replace the final $+Y$ and the initial $-X$ by their diagonal. It is an FCC step and only deletes a vertex. Thus the prescribed $L$ is attained in both parities.

\proofstep{Counting the losses}

The incidence losses of Appendix~\ref{detail:D.1} depend only on colors and HP marks in a one-step neighborhood. They are bounded by an absolute constant per site and vanish at all sites of the complete infinite stack. A site with positive loss must be an H or touch an H. Extra P's from exterior routing have the same color as vacant sites and introduce no marks.

Here are details of the boundary estimate. In the infinite stack assign a visited site to its visit $(i,u,v)$. Its $z$ lies between $a_{i-1}$ and $a_{i+1}$ inclusive, $s$ differs from $10m+f(z)$ by at most six, and $Z=v$. Two visited sites within two steps have $|i-i'|\le3$ by the width lower bound, $|v-v'|\le2$, and $|m-m'|\le 3$ by the slope bound. Hence $|u-u'|\le5$. If an H is farther than these margins from every missing visit, its own neighborhood and the neighborhoods of its adjacent whites agree with the template in color and marks. In fact each HP mark is entirely inside a single visit. The auxiliary straight strands are far from the stack.

The number of potentially affected lane pairs is $O(D+j)$ over the full length, counting the rectangular boundary, the $D^2-g\le 2D$ unused tiles, the $j$ missing triangles and bounded neighborhoods of all these. Near the two ends only $O(g)$ additional visits matter. Each visit uses $O(M)$ sites. Add the $O(jNM)$ letters on the auxiliary lines. Counting the H sites just listed and all their neighbors proves \eqref{local:D.7.1}. The estimate is independent of the length of the all-P joins.

\bookmark[level=part,dest=appendix.E]{Verification and references}
\addtocontents{toc}{\protect\tocgroup{Verification and references}}
\clearpage
\chapter{Lean verification and use of AI}\label{sec:record}
\section{Eight statements and their scope}
Two questions arise on each lattice. Does one polynomial-time machine achieve the stated ratio on every word? Can a good fold of one constructed word yield a good solution to an arbitrary problem in APX? The eight Lean~4.36.0 developments~\cite{lean} use the model of Chapter~\ref{sec:intro} with different encodings. The identifiers below record the original source revisions. The links open the corresponding files in the public archive~\cite{formal}.

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\subsection{Approximation algorithms}
Nanoda~\cite{Nanoda} independently checked the Lean proofs of all four guarantees in Theorem~\ref{thm:positive}. The source identifiers link to the theorems. The last column counts declarations in each accepted export. The counts include dependencies and overlap across exports.
\begin{center}
\small\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllr@{}}
\toprule Lattice & Proof & Lean statement & Declarations\\ \midrule
Square & \repo{SquareFold/Lean/SquareFold/FinalTheorem.lean}{6b3fc7cc} & \texttt{SquareFold.beyond\_one\_third} & 191,513\\
Triangular & \repo{HP2DTri/Lean/Ratio/Final.lean}{6376bc05} & \texttt{Ratio.t13} & 244,261\\
Simple cubic & \repo{HPCubic/Lean/CubicHP/Verified.lean}{4bde970b} & \texttt{CubicHP.Ratio.cubic\_199\_500\_optimum} & 31,651\\
FCC & \repo{HP3D/Lean/HP3D/ThreeQuarters.lean}{d47acfb6} & \texttt{HP3D.three\_quarters\_optimum} & 555,567\\
\bottomrule
\end{tabular*}
\end{center}
The solver and polynomial bound precede the quantifier over inputs. A step list gives a fold compared with the unrestricted optimum. The square proof uses its own verified interval calculations and compares against walks of bounded crossing number as an intermediate step (Section~\ref{sq:sec:row}). For the large square and FCC modules run \texttt{python3 restore.py both} from the repository root. The formal triangular solver achieves both inequalities simultaneously. Sections~\ref{tr:sec:lean}, \ref{cu:sec:verification} and~\ref{fc:sec:verify} describe the other solver constructions and the proof data.

The supplement includes the acceptance records. The square and FCC receipts are at \repo{SquareFold/Lean/NANODA_RESULT.json}{3f09dc46} and \repo{HP3D/Lean/NANODA_ACCEPTED.json}{3b97c595}. The FCC export covers all four formulations of the $3/4$ guarantee and all 113,974 strip links. A custom driver used the unmodified Nanoda library. For twelve declarations it temporarily changed the order of unfolding transparent definitions. The proof terms and checking rules were unchanged.

The checks cover the formal statements. External folding programs and illustrations are outside their scope. Proposition~\ref{prop:truncate} is a mathematical consequence of the two routing lemmas.

\subsection{APX-hardness reductions}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

Chapter~\ref{ch:common} gives common proofs where the formal developments proceed separately. For example, the crown calculation proves a single identity with four sets of constants. The source package checks these local counts and the opening examples directly. We describe the scope of the formal hardness statements below.

Four separate Lean developments~\cite{lean,software} prove the APX-hardness assertion of Theorem~\ref{thm:main} for unrestricted folding. For each problem a separate specification defines the lattice, legal placements, the contact score and the approximation requirement without importing the HP proof library. A bridge proves this statement using the library theorem. Lake Comparator checked agreement of the challenge and the proved solution. The identifiers link to the specifications and the theorem names link to the proofs. The hardness archive includes the manifests, local copies of the planar dependencies and instructions for replay.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule Lattice & Revision & Comparator targets\\ \midrule
Square & \repo{HPSquare/Lean/Validation/Spec.lean}{8163da4e} & \repo{HPSquare/Lean/Validation/Solution.lean}{SquareChallenge.squareHP}\\
Triangular & \repo{HPTriAPX/Lean/HPStatement.lean}{1ea731e8} & \repo{HPTriAPX/Lean/HPSolution.lean}{HPClaim.apx}, \repo{HPTriAPX/Lean/HPSolution.lean}{HPClaim.gap}\\
Simple cubic & \repo{HPAPX/Lean/Review/Statement.lean}{e4ea5a32} & \repo{HPAPX/Lean/Review/Solution.lean}{HPReview.target}, \repo{HPAPX/Lean/Review/Solution.lean}{HPReview.reduction}\\
FCC & \repo{HPFCCAPX/Lean/Comparator/FCCSpec.lean}{f91fc0aa} & \repo{HPFCCAPX/Lean/Comparator/FCCSolution.lean}{FCCSpec.certified}\\
\bottomrule
\end{tabularx}
\end{center}

The statements quantify over the competing physical walks. The programs use binary input and solution strings with deterministic machine time bounds for each fixed rational request. Square and simple cubic allow a source domain specified as a promise. The FCC formulation requires a polynomial-time domain test and a joint evaluator returning either infeasibility or a value. An ordinary NPO evaluator can be extended this way by rejecting invalid instances first. The square comparison requires a computable accuracy map. The other three also prescribe an increasing bijection with a computable inverse. The FCC statement places the two polynomial-time machines inside the quantifier over precision. The mathematical constructions here also describe how to choose parameters effectively.

The formal proofs establish their own amplification and recovery lemmas. The planar developments reuse pinned releases of the cubic complexity library. Square converts edge-disjoint triangles back to a matching, with padding accounted for in the extraction loss. The triangular development constructs its synchronization labels and proves the sharp-ceiling gap of Theorem~\ref{thm:gap}. The spatial developments include the code, finite layouts and polynomial bounds for recovery. Their implementations differ in details such as the size of the punctured torus and witness encoding. The triangular comparison includes the documented proof patch to its pinned dependency.

These certificates cover unrestricted hardness and existence of a triangular gap at the sharp ceiling. This paper proves membership, the common weights and the explicit gaps. For Corollary~\ref{cor:numbers}, a separate Lean file \texttt{GapBounds.lean} checks the arithmetic conditional on the reduction and geometric estimates. Those hypotheses still require the mathematical proofs in Chapter~\ref{sec:numbers} and the appendices.

\section{Kernel checks of the hardness statements}
\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}l X r@{}}
\toprule Lattice & Accepting checks on the solution export & Negative controls rejected\\ \midrule
Square & Lean, con-ron, con-leche & 6\\
Triangular & Lean, Lean paranoid, Lean4Lean, Nanoda, con-leche, con-ron & 5\\
Simple cubic & Lean, Lean paranoid, con-leche, con-ron & 4\\
FCC & Lean, con-ron & 2\\
\bottomrule
\end{tabularx}
\end{center}

Lean and Lean paranoid are modes of one implementation. The two Con checkers share a design. Square's con-leche check was a separate invocation on the same bytes. The solution audits allowed only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Unanswered questions in the challenge inputs are deliberately separate from the proofs. Controls included changing the contact definition to include backbone pairs and trying to submit an unanswered question. The triangular comparison used a Linux sandbox. The other comparisons used local macOS restrictions and trusted builds. The statements were written with knowledge of the proofs. This checks the formal formulations against separately expressed definitions and gives additional kernel evidence. Independent human review of the mathematics and the correspondence with the intended problem remains valuable.

\pagebreak
\section{Contributions and measured work}
Serafim Batzoglou posed the algorithmic and approximation-hardness questions, proposed studying local rules indexed by polar gaps, directed the investigations across the four lattices and requested the formal verification and synthesis. OpenAI Codex using GPT-6.3 Astra contributed to mathematical discovery, developed constructions, reductions and proofs, wrote and ran computational checks, produced formalizations and comparison specifications, and drafted the manuscript and diagrams. Lean checked the formal proofs described above.

The measured work below covers the four \emph{hardness} projects through their comparison reports. It excludes the four approximation projects, the later numerical refinements and the writing of this paper.

\begin{center}
\small\renewcommand{\arraystretch}{1.27}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Project & Completed turns & Recorded time & Lean files & Lines & Theorem lines\\\midrule
Square & 29 & 12:14:55 & 488 & 34,265 & 2,358\\
Triangular & 17 & 10:31:55 & 641 & 45,984 & 3,304\\
Simple cubic & 13 & 11:54:40 & 719 & 42,585 & 2,903\\
FCC & 16 & 11:24:33 & 1,119 & 62,831 & 4,023\\\midrule
Total & 75 & 46:06:04 & 2,967 & 185,665 & 12,588\\\bottomrule
\end{tabular*}
\end{center}

Recorded time is the sum of application-reported durations of completed research, formalization and verification turns through the four comparison reports on 18 December 2026. Across projects, 11 h 33 min went to proof development and checks, 32 h 46 min to formalization and 1 h 46 min to final statement and kernel review. The aggregate is 165,963,504 milliseconds. Each table entry is rounded independently. Turns include tools, compilation and waiting. The four histories overlap, spanning 19 h 11 min from first start to last completion. Shared history is counted once. Four failed and two interrupted turns, the earlier exact-hardness work and manuscript preparation are excluded. These times measure neither human labor nor processor time.

Source counts are for the named library subtrees \texttt{SquareHP}, \texttt{TriAPX}, \texttt{CubicHP} and \texttt{FccHP} at the recorded revisions. They exclude external dependencies, top-level import files, audit programs and comparison adapters. Lines include comments and blanks. The last column counts explicit theorem headers by a line pattern, so it does not count distinct mathematical results. Related developments share some source text. From the public repository root, run \texttt{python3 records.py -{}-check} to recompute the table from \texttt{timing.csv} and the four libraries. This also checks the archived records against their manifests without rerunning the kernels.

For the combined text, \href{\hpGit/blob/v1.0.0/paper/checks.py}{\texttt{paper/checks.py}} tests the $97{,}320$ local configurations of Lemma~\ref{lem:crown}, the cyclic cuts of Lemma~\ref{lem:cuts} through length ten and all walks of Proposition~\ref{prop:seven} up to translation and symmetry of the first step.

For the hardness arguments, a separate finite check exercised Proposition~\ref{prop:approx} on every binary word of length at most 15 in both step conventions, then on 2,500 longer words per convention. It enumerated the 636 surviving faces of the original torus and all 64 input patterns in~\eqref{eq:slots}. For the smaller torus it checked 60 flows and recovered a packing violating $p\le2e$ with $p=15,e=6$. Additional tests covered skipped square ranks, triangular phase choices, cubic gate widths and FCC orientation changes. The script \repo{gaps.py}{gaps.py} reproduced the four gaps in Chapter~\ref{sec:numbers} using exact fractions. The independent calculation in \repo{GapBounds.lean}{GapBounds.lean} checked the four rows of torus weights, the conditional arithmetic and explicit counterexamples to the four implications with tenfold larger gaps. These counterexamples concern only the inequalities, with no claim of realizable folds. These additional checks and the combined paper are outside the totals above.

\clearpage
\begingroup\normalsize
\renewcommand{\bibname}{References}

\endgroup

\end{document}